\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[hmargin=34.5mm,top=28mm,bottom=26mm,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{pxfonts}

\DeclareMathAlphabet{\mathcal}{OMS}{cmsy}{m}{n}
\DeclareFontShape{OMS}{cmsy}{m}{n}{<-5.5>cmsy5 <5.5-6.5>cmsy6 <6.5-7.5>cmsy7 <7.5-8.5>cmsy8 <8.5-9.5>cmsy9 <9.5->cmsy10}{}
\AtBeginDocument{\medmuskip=4mu plus 2mu minus 1.5mu
  \thickmuskip=5mu plus 4mu minus 1mu}
\usepackage{microtype,booktabs,xcolor}
\usepackage[bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
hidelinks,pdfauthor={Roy van Rijn}]{hyperref}
\definecolor{ink}{gray}{0}
\definecolor{copper}{gray}{.34}
\pdfmapfile{=Raleway.map}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127}
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5> rsfs5 <6.5-8> rsfs7 <8-> rsfs10}{}
\definecolor{accent}{HTML}{6C342A}
\newtheoremstyle{book}{10pt plus 2pt minus 1pt}{9pt plus 2pt minus 1pt}{\itshape}{}{\normalfont\scshape}{.}{.66em}{\textcolor{accent}{\thmname{#1}\thmnumber{ #2}}\thmnote{ {\normalfont(#3)}}}
\theoremstyle{book}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\subtitle}[1]{\def\papersubtitle{#1}}
\newcommand{\runningtitle}[1]{\def\papermark{#1}}
\makeatletter
\newcommand{\classicface}{\normalfont}
\newcommand{\raleway}[2][m]{\normalfont\fontfamily{Raleway-LF}\fontseries{#1}\fontsize{#2}{11}\selectfont}
\newcommand{\caps}[2][95]{\textls[#1]{\MakeUppercase{#2}}}
\newcommand{\Folio}{\classicface\fontsize{9}{11}\selectfont\thepage}
\def\ps@papers{%
  \def\@oddhead{\raleway{7.8}%
    \ifodd\c@page
      \hfil\caps[112]{\papermark}\hfil\llap{\Folio}%
    \else
      \rlap{\Folio}\hfil\caps[130]{\@author}\hfil
    \fi}%
  \let\@evenhead\@oddhead
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\newcommand{\openerline}[1]{\hbox to\linewidth{\hfil\smash{#1}\hfil}}
\newcommand{\displaytitle}[1]{{\raleway[l]{14.15}\caps[93]{#1}}}
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \vspace*{1pt}%
  {\centering
   \vbox{\offinterlineskip
     \kern10.378pt
     \openerline{\color[gray]{.265}\raleway{7.95}\caps[116]{Modular forms and elliptic curves}}%
     \ifdefined\papersubtitle
       \kern26.8pt\openerline{\displaytitle{\@title}}%
       \kern19.3pt\openerline{\classicface\itshape\fontsize{10.95}{13.5}\selectfont\papersubtitle}%
       \kern23.65pt
     \else
       \vbox to 64pt{\vfil\centering\raleway[l]{14.15}%
         \baselineskip=19.7pt\lineskiplimit=0pt\caps[93]{\@title}\par\vfil}%
       \kern5.75pt
     \fi
     \openerline{\raleway{8.3}\caps[132]{\@author}}}\par
   \vspace{3pt}\rule{26pt}{.40pt}\par}
  \vspace{16pt}}
\renewenvironment{abstract}
  {\small\list{}{\leftmargin=1em\rightmargin=\leftmargin
     \topsep=0pt\partopsep=0pt\parsep=0pt}%
   \item\relax\textsc{Abstract.}\enspace\ignorespaces}
  {\endlist}

\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.4ex plus -.5ex minus -.2ex}{1.6ex plus .1ex}%
  {\centering\classicface\fontsize{12}{16}\selectfont\scshape}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.85ex plus -.4ex minus -.2ex}{1.1ex}%
  {\classicface\fontsize{10.95}{13.5}\selectfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex plus -.5ex minus -.2ex}{.8ex plus .2ex}%
  {\normalfont\normalsize\itshape}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.8ex plus .4ex minus .2ex}{-.65em}%
  {\normalfont\normalsize\itshape}}
\renewcommand{\l@section}[2]{%
  \par\begingroup\leftskip=2.9em\rightskip=1.8em\parfillskip=-\rightskip
  \parindent=0pt\interlinepenalty\@M
  \def\numberline##1{\llap{\makebox[2.9em][l]{##1}}}%
  \leavevmode #1\nobreak\hfil\nobreak\hb@xt@1.8em{\hfil #2}\par\endgroup}
\renewcommand{\tableofcontents}{%
  \par\addvspace{19pt}\centerline{\classicface\scshape Contents}\nobreak\vspace{10pt}
  \noindent\hspace*{1em}\begin{minipage}{\dimexpr\linewidth-2em\relax}
    \small\setlength{\parskip}{2.7pt}\@starttoc{toc}%
  \end{minipage}\par\vspace{14pt}%
  \noindent\hspace*{1em}\textcolor[gray]{.56}{\rule{\dimexpr\linewidth-2em\relax}{.34pt}}\par\vspace{2pt}}
\AtBeginDocument{%
  \let\baseNormal\normalsize
  \renewcommand{\normalsize}{\baseNormal\fontsize{10.62}{13.5}\selectfont}%
  \normalsize}
\makeatother
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\curve}[3]{\href{https://www.lmfdb.org/EllipticCurve/Q/#1/#2/#3}{#1.#2#3}}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\newcommand{\Sha}{\mathord{\text{\usefont{U}{wncy}{m}{n}\char88}}}
\hypersetup{pdftitle={Modular degree and two-Selmer groups}}
\title{Modular degree and two-Selmer groups}
\subtitle{An integral functional for Watkins's conjecture}
\runningtitle{Modular degree and two-Selmer groups}
\author{Roy van Rijn}
\date{}
\begin{document}
\maketitle

\noindent
Consider two elliptic curves of rank one,
\[
\begin{array}{ll}
142.\mathrm d1 & y^2+xy+y=x^3-x^2-12x+15,\\
 92.\mathrm a1 & y^2=x^3-x+1.
\end{array}
\]
Neither has a rational point of order two. Both have a one-dimensional
two-Selmer group. Both conductors have two prime divisors. Yet their
modular degrees are \(36\) and \(6\). What became of the second factor
of two?

For the first curve Patrick Allen's theorem predicts both factors.
For the second, the discriminant is \(-16\cdot23\). The prime 2
occurs twice in the conductor and Allen's theorem makes no prediction.
Section~\ref{examples} gives both descents and recovers the degrees
from the single Hecke operator \(T_3\).

\medskip
\begin{abstract}
We present a proof of the following strengthening of Watkins's
conjecture. For every elliptic curve over the rationals, the least
modular degree to that curve is divisible by \(2^{r+t}\), where
\(r\) is its rank and \(t\) is the dimension over \(\mathbb F_2\)
of the two-torsion in its Tate--Shafarevich group. For transitive
two-division, an integral functional on the Hecke algebra turns
Selmer classes into a lower bound for the denominator of the
elliptic projector. The resulting estimate recovers Allen's exponent
on his family. With rational two-torsion we use two-isogeny descent
and quadratic twists. When the Fricke cusp has nonzero image,
we use real fixed points, a quadratic trace and the specialization
of a point of order four.
\end{abstract}
\tableofcontents
\clearpage
\section{What has to be integral}\label{intro}
Write \(N=N_E\) for the conductor of \(E/\Q\), \(m_E\) for the
least degree of a nonconstant rational map \(X_0(N)\to E\) over
\(\Q\), and put
\[
 V=E[2](\overline{\Q}),\qquad s(E)=\dim_{\F_2}\Sel_2(E/\Q),\qquad
 v=v_2,\quad v(2)=1.
\]
Use the usual Kummer local conditions, including the real one.
Watkins conjectured that \(v(m_E)\ge\operatorname{rank}E(\Q)\)
\cite[Conjecture 4.1]{Wat}. Allen \cite[Theorem 1.2]{r2487}
proves
\[
 v(m_E)\ge s(E)+\omega(N)-1
\]
when \(2\parallel N,\ E(\Q)[2]=0\), and \emph{every} multiplicative
prime has odd minimal discriminant valuation. Here \(\omega\) counts
distinct prime divisors. Additive reduction away from two is allowed.

\begin{theorem}\label{main}
If \(E(\Q)[2]=0\), then
\[
                         v(m_E)\ \ge\ s(E).
\]
More precisely, with \(b\) as in \eqref{odd}, the bound is
\[
 v(m_E)\ \ge\ s(E)+b-1+\delta_2 ,
\]
where \(\delta_2=1\) if the global image is \(S_3\) and reduction
at two is multiplicative with either split torus or odd minimal
discriminant valuation. Otherwise \(\delta_2=0\). For cyclic
cubic image \(b=u+\sum_{p\in R}(a(p)-1)\), where \(u\) counts
the odd additive primes and \(R\) the odd multiplicative primes.
\end{theorem}
On Allen's family multiplicative inertia at two contains a
transvection, so the global image is \(S_3\). We have
\(b=\omega(N)-1\) and \(\delta_2=1\), recovering his exponent.

Write \(\Sha(E/\Q)\) for the Tate--Shafarevich group and put
\[
             u(E)=s(E)-\dim_{\F_2}E(\Q)[2].
\]
The subtraction matters for the specified target. An isogeny
of even degree can change \(u(E)\).

\begin{corollary}\label{rank}
Every elliptic curve \(E/\Q\) satisfies
\[
 \boxed{\displaystyle
 v_2(m_E)\ \ge\ u(E)
   =\operatorname{rank}E(\Q)+\dim_{\F_2}\Sha(E/\Q)[2].}
\]
In particular \(2^{\operatorname{rank}E(\Q)}\mid m_E\).
\end{corollary}
\begin{proof}
The Kummer sequence identifies the quotient of \(\Sel_2(E/\Q)\)
by \(E(\Q)/2E(\Q)\) with \(\Sha(E/\Q)[2]\). This gives the
equality without a finiteness assumption on \(\Sha\).
If \(E(\Q)[2]=0\), the nonzero points of \(E[2]\) form one
orbit, so Theorem~\ref{main} gives \(v(m_E)\ge s(E)=u(E)\).
Otherwise apply Theorem~\ref{torsionall}.
\end{proof}

Tang's Theorem 1.1 \cite{r2852} gives rank divisibility with
rational two-torsion. Positive rank kills the translation by
the image of the cusp \(0\) in his argument. The Selmer bound
must also account for rank zero. In Section~\ref{fricke}
we keep this translation and ask which involutions can detect it.
The two-isogeny argument is independent of the transitive case.

When a twist at two changes additive reduction to semistable
reduction or to defect three, Corollary~\ref{gain} gives at
least one further factor of two. Its proof keeps track of which
local Selmer coordinates we really need to kill.

\paragraph{Inputs and scope.}
We do not assume Tang's rank theorem or Allen's complete
intersection theorem. For local calculations at two we
use the ordinary charts of Khare--Wintenberger, Kisin's rings,
the block and compatibility results of Pašk\=unas--Tung and
Colmez--Dospinescu--Pašk\=unas. Appendix~\ref{oddcycles}
proves the multiplicity relation at five and seven by using
Serre modularity and auxiliary primes of Khare--Wintenberger.
At eight we use quadratic twists directly.

For the modular comparison we use Barnet-Lamb, Gee, Geraghty and Taylor,
then adjoint vanishing from Newton--Thorne and Kato. For the
differential we use the cusp and model comparisons of
\v Cesnavičius--Neururer--Saha. We give the precise versions
at their points of use.

The Fontaine--Mazur argument at 2 of
\cite{r2846} (FM) guides two steps. Its Theorem 7.1 on families
requires a characteristic-zero point. For our characteristic-two
curve we derive the support statement in Lemma~\ref{vertical}
from the finite levels of FM. Identity (Act) compares the two
trace actions at every integral depth. A tree calculation gives
a large enough Hecke component to start. For cyclic cubic
image Lemma~\ref{fields} bounds the reducible locus by using
the conjugacy of the two character ratios. To cross between
components we count lengths at auxiliary level. A missing
component would lower the growth exponent by one. This proves
the case of FM Theorem 5.1 we need in Lemma~\ref{levelsupport}.
Section~\ref{weighttwo} proves modularity at the weight-two
points. At two, a trace can forget which character is the
subline. Identity (Line) recovers it from smooth vectors if
the extension is nonsplit, even at multiplicative reduction.
At a direct sum both lines pass the test. On a curve through
that point we find a depth where neither line lifts, and
(Arrows) turns this information into a smooth vector.

\subsection{The argument in one calculation}
Let \(f_E\) be the normalized newform and \(e_E\) its projector.
An integral functional on Hecke operators gives a cusp form with
integral coefficients. Its \(f_E\)-coefficient is the value of the
functional on \(e_E\). If the corresponding differential is integral
on a regular model, pulling back to \(E\) shows that the denominator
of this value divides the modular degree at two. We will also see
how to make the differential integral without changing that denominator.

A small ring explains why we look for a functional. In
\(\Z_2[x]/(x(x-2))\) take the coefficient of \(x\) in the linear
remainder. It is integral and its value on the projector \(x/2\)
is \(1/2\). The same answer is obtained by dividing the value of
the numerator 1 at \(x=2\) by the derivative of \(x(x-2)\).
In several variables the derivative becomes a determinant. A
singular local condition changes the numerator too.

Allen follows Dummigan in putting Selmer classes in the adjoint
tangent space \cite[\S\S1.3,5]{r2487}. We use his sign choices and
his distinction between scalar and plane directions. In Allen's
Theorem 4.3 the deformation and Hecke rings agree as flat complete
intersections. His Corollaries 4.4--4.5 then compare the tangent
dimension with a congruence length. His Lemma 5.9 accounts for
one lost scalar dimension on passing to strict equivalence.
We keep that last calculation in the \(S_3\) case. Even the
odd scalar primes, however, lead here to rank-one matrix cones.
A complete intersection comparison would require new hypotheses.
We first put a differential on the product of the local spaces.
On a rank-one cone a single slope gives the required form.
We then cut by the remaining equations. Lemma~\ref{residue}
turns that form into an integral functional even when the cut
has higher Koszul homology or the local resolution continues
past the codimension.
At a scalar local image we must sometimes divide a volume twice
by two. At a quadratic image one division usually suffices. Where
even that division fails we exhibit an extra tangent satisfying
the Kummer condition.

For a cyclic cubic field there is another obstruction. The residual
eigenlines leave a diagonal change of basis free. We take weight
zero before dualizing, and the contraction with the orbit vector
costs exactly one power of two. Complex conjugation supplies an
extra class compensating for that loss. This explains why keeping
the real place in the calculation pays even though no real
condition occurs in the final bound.

Sections~\ref{global} and \ref{functional} give the global argument,
including the exact estimates needed from each local calculation.
Sections~\ref{good}--\ref{quat} establish them. We then prove the
finiteness and rigidity assertions used in taking the determinant
and pass from Hecke operators to differentials. The last two
sections assemble the inequalities and test their scope.

\section{One choice at every multiplicative prime}\label{global}
\subsection{The curve and its twist}
We work with the given curve except in the following cases. If
a quadratic twist at two changes additive to good or multiplicative
reduction, make that twist. Also twist defect six to defect three.
We may take the discriminant of the twisting character to be
\(-4,8\) or \(-8\), since the remaining ambiguity is unramified
at two. These cases and choices follow from
\cite[Table 1 and \S\S6--7]{r2908}. Call the resulting curve \(F\),
so \(F=E\) when no change is made. We compute with \(T_2F\) and
use Selmer classes of \(E\). Their binary representation \(V\)
is unchanged. When twisting we restrict to classes zero locally
at two. Denote the cost by \(\lambda\), so
\[
  \lambda\le 1+d_2,\qquad d_2=\dim_{\F_2} V^{G_{\Q_2}}.
\]
Indeed the local Kummer group has this dimension by the open
formal subgroup. Set \(\lambda=0\) without a twist.

At odd primes the twist is unramified. Partition the bad primes
there as follows.

\smallskip\noindent\(\bullet\)\ \(U\) consists of all additive primes, \(u=|U|\).

\smallskip\noindent\(\bullet\)\ \(P,Q,R\) are multiplicative, with sizes \(k,t,r\). Write
  \(n_p=v_p(\Delta_F)\). At \(P\) it is odd. At \(A=Q\cup R\)
  it is even, with residual Frobenius a transvection at \(Q\)
  and scalar at \(R\).

\smallskip\noindent\(\bullet\)\ Put \(m_p=v_2(n_p)\) on \(A\). At \(R\), \(a(p)\) is the
  largest depth at which inertia is trivial and Frobenius equals
  \(a_p(F)I\) on torsion of that depth, i.e. on \(F[2^{a(p)}]\).
  The Tate matrix gives \(1\le a(p)\le m_p\).

Let \(j\) count the primes in \(Q\) at which \emph{the target}
\(E\) is nonsplit. The toric point and \(a(p)\) are unchanged
since Frobenius and its sign change together. Put
\begin{equation}\label{odd}
                 b=k+u+t-j+\sum_{p\in R}(a(p)-1).
\end{equation}
For \(S_3\) we have \(k+u\ge1\). Otherwise only two could
ramify in the two-division field. Inertia there cannot be \(S_3\)
since its wild subgroup is normal and its tame quotient cyclic.
Cubic inertia would leave the quadratic subfield unramified
everywhere finite. For smaller inertia that subfield would be
\(\Q(i),\Q(\sqrt2)\) or \(\Q(\sqrt{-2})\), each of class number
one by Minkowski, with an everywhere unramified cyclic cubic
extension. This is impossible by class field theory.
In the cubic case \(P,Q\) are empty and \(u\ge1\), since the
Tate curve acts on two-torsion through a group of order at most
two and an abelian cubic field cannot ramify at two. Indeed
Frobenius would act by squaring on tame inertia. In particular
there is an odd bad prime in every case. For a cyclic cubic field the same definition gives
\(b=u+\sum_R(a(p)-1)\), since \(P=Q=\varnothing\).
On Allen's family
\(b=k+u=\omega(N)-1\), so the strengthened clause of
Theorem~\ref{main} recovers precisely his exponent.

\subsection{Local equations}
Take \(O\) a sufficiently large unramified extension of \(\Z_2\),
meaning its integer ring. We allow finite residue extensions
throughout. Use arithmetic Frobenius, Tate modules with cyclotomic
determinant \(\chi\), and weights \(0,1\) with \(\chi\) of weight
one. A framed lift is a representation in a specified basis.
A mark is an additional local variable. We use completed local
rings at the specified binary matrices and marks. All dimensions
of formal spaces are relative to \(O\) unless specified.

Take \(S=\{2,\infty\}\cup P\cup Q\cup R\cup U\). Deform over
\(G_{\Q,S}\) with fixed determinant, unrestricted at \(U\).
At infinity require trace zero. With determinant \(-1\)
this already gives an involution. At a scalar residue we have
one equation in three variables. At a transvection use \(y,cy\)
as basis for complex conjugation \(c\), leaving two variables.
At two we use a four-dimensional condition described below.
At every multiplicative prime we keep the new condition with
\emph{both} signs. This avoids all changes of odd level.

We follow the local conventions of Allen \cite[\S\S2.2,2.7,5.8]{r2487}.
At an odd multiplicative prime let \(P_p\) be the matrix of a
pro-two tame inertia generator minus the identity, \(F_p\) the
Frobenius matrix and \(U_p^2=1\) the sign equation. All other
inertia is killed. At \(P\) take fixed \(y\) with \(P_py,y\)
a basis. Give \(P_p\) the matrix \(E_{12}\) in that basis,
and \(F_p\) the upper triangular matrix with diagonal
\(pU_p,U_p\) and free upper entry. The two coordinates of
\(P_py\) are also free. At \(Q\) choose a cyclic basis \(z,F_pz\).
The coordinates of \(F_pz\) and \(h_p\) are free, with
\[
 F_p=\begin{pmatrix}0&-p\\1&U_p+p/U_p\end{pmatrix},\qquad
 P_p=h_p\binom{-U_p}{1}(1\ \ U_p).
\]
At \(R\) take the rank-at-most-one cone
\[
 [P_p\ M_p],\qquad M_p=U_p^{-1}F_p-I,\qquad
 \tr P_p=0,\quad\tr M_p=p-1.
\]
These prescriptions contain the Tate representation. They give
actual lifts since \(P_p^2=0\), \(F_p P_p=pP_p F_p\) and the
determinants are as stipulated. For example, on the cone
\(\operatorname{adj}(X)Y=0\) for any two constituent matrices
\(X,Y\), so \(XY=(\tr X)Y\). Conversely at \(Q\) the eigenline
and its annihilator in the cyclic basis give the displayed
column and row. At \(R\) the two traces cut the five-dimensional
cone properly. Modulo two the common image line has one parameter
and each trace-zero matrix on that line has one more. Thus the
expected dimension in all three cases is three.

\subsection{Counting global relations}

Let \(T=\{2,\infty\}\cup P\cup A,\ S=T\cup U,\ L=\operatorname{ad}^0 F[2]\).
Use one global frame. With the \emph{entire} local equations at \(T\)
already imposed the product has relative dimension
\(4+2+3(k+t+r)=3|T|\). Set
\(g=\dim\ker(Z^1(G_{\mathbf Q,S},L)\to\bigoplus_T Z^1(G_v,L))\).
Use \(g\) relative variables by complete Nakayama. The marks are part of
the local data, so a change of a mark is never invisible here.

In a small pushout of the relation space, the two successive obstructions
are the global multiplication defect in the kernel of restriction on
\(H^2\) to \(T\), then a matching discrepancy in the cokernel on \(Z^1\)
to \(T\).  Set-theoretic lifts have fixed
determinant, prescribed local lifts are representations, and a compatible
lift would kill the tested relation since no relative variable has a
linear relation. This counts equations over singular local rings too.

Here are details on the bound. For a minimal relative presentation
with relation ideal \(I\) in a power series ring \(B\) over the
local product, test a functional on \(I/\mathfrak m_B I\) by pushing
out \(B/\mathfrak m_B I\) to a one-dimensional kernel. Equivalently
work first with that entire kernel. Lift the universal matrices
continuously with prescribed determinant. The multiplicative errors
are a two-cocycle in \(L\) tensored with the kernel. Where the
local conditions have been imposed it restricts to a coboundary,
using the prescribed local matrices. After its class vanishes
correct the lifts by a cochain. The remaining discrepancies with
the local lifts are now cocycles modulo the restrictions of one
global cocycle. These are linear tests, by splitting the spaces
of binary cochains. If both vanish we have a section over the
local product by representability. Changing the relative
generators by kernel elements cannot alter any relation, since
its relative linear coefficients are in the maximal ideal.
Hence the tested functional is zero. This argument also works
in complete rings by continuous sections across a finite
square-zero kernel, obtained by first separating the kernel
in a finite quotient.

Suppose first \(U\ne\varnothing\).

Restriction on \(H^2\) to \(T\) is \emph{surjective}. In the Poitou--Tate
last map the summand at any one place of \(U\) surjects onto the dual
of the global invariants of \(L^\vee(1)\), by duality and injectivity
of restriction in degree zero. It can therefore cancel the sum of any
prescribed local invariants at \(T\). Use the truncated Euler
characteristics of \cite[I.2.8, I.4.10, I.5.1]{r387}.
With \(\chi_*=h^0-h^1+h^2\), the global value \(h^0_\infty-3\)
is the sum over \(T\) since the deleted odd terms are zero.
Using \(\dim Z^1=3-h^0+h^1\) gives
\[
 \dim\ker H^2+\dim\operatorname{coker} Z^1
       =g+3(|T|-1)+\chi_{\rm glob}-\sum_T\chi_v=g+3(|T|-1).
\]

For \(S_3\), strict equivalence removes three more variables
by three slice equations. Indeed the centralizer is scalar, so three
linear functions on matrix entries have independent derivatives
on the conjugation orbit. Solve for a change of basis near the
identity modulo scalars by formal inversion.

Now suppose \(U=\varnothing\), necessarily in the strict case. Write \(z=1\) for scalar complex
conjugation and zero otherwise. The real chart has \(2+z\) variables
and \(z\) equations (trace zero for determinant \(-1\) near the
identity, or the basis \(y,cy\) at a transvection). Take one global
frame. Let \(g\) be the kernel dimension on restricting global
\(Z^1(\operatorname{ad}^0 V)\) to all local cocycles at \(S\).
With the local marks fixed this is exactly the relative tangent.
Use \(g\) more variables and defer the \(k\) sign squares at \(P\).
The ambient relative dimension before imposing the real equation is
\[
                  l=4+3|A|+4k+2+z+g .
\]
After the real equation, in a one-dimensional small pushout of the
relation module, the prescribed lifts at 2 and \emph{all} of \(A\) have
zero multiplication defect. No equations of these local rings are
being deferred. At \(p\in P\) the tame relator contributes
\((U_p^2-1)E_{12}\) in the binary kernel. The global invariant in
\((\operatorname{ad}^0 V)^\vee(1)\) represented by an order-three
matrix pairs to one with each such \(E_{12}\). These invariants
have dimension one, since conjugation changes a representative by
a scalar character of \(S_3\) and the centralizer is scalar.
Reciprocity therefore saves one of the \(k\ge1\) equations.

For functionals killing those squares the remaining tests are the
restriction kernel on \(H^2\) and cokernel on \(Z^1\). The marks
are already supplied locally, so matching the matrices matches the
local data with those marks. As above, Poitou--Tate
and Euler characteristics bound the sum of test dimensions by
\(g+3(|S|-1)+1\). Removing the frame costs three equations.
In total \(z+(k-1)+g+3(|S|-1)+1+3=l\). This argument uses the
bounded number of \emph{global} relations over the already imposed
local rings, including the singular factors.

In this last count \(U\) is empty. The saving can equivalently
be seen by first allowing the sign at each \(P\) to vary freely
with Frobenius diagonal \(p/U_p,U_p\). Its square relation is
then among the relations tested by pushout. Evaluation of the
tame relator on \((1+P_p)\) gives the indicated matrix up to a
binary unit. Pairing with the invariant functional is nonzero
in local \(H^2\), since in the scalar tame presentation the
relator generates the relation module modulo commutators and
squares (or by the inertia--Frobenius cup product). The sum of
these evaluations is zero by reciprocity. This is why the
additional global invariant does not cost a further equation.

\subsection{What changes for a cyclic cubic field}

Extend coefficients to \(O=W(\mathbf F_4)\), enlarging unramifiedly
if needed. Work with fixed cyclotomic determinant. Diagonalize one
fixed element \(g_*\) with residual eigenvalues of order three
in the chosen order, by setting its two off-diagonal entries to
zero. Retain the diagonal conjugation action modulo scalars,
parameterized by \(\operatorname{diag}(t,1)\), of weights \(+1,-1\)
on the upper and lower coordinates. This is a slice for two frame
coordinates, even over Artin rings, by the unit eigenvalue difference.
Choose \(g_*\) in an odd inertia group with residual image of order
three. The two eigenlines at the elliptic point are conjugate over
\(\mathbf Z_2\). Write \(A\) for the resulting deformation ring.

Use the same local conditions. At an odd multiplicative place
only the scalar cone occurs. At good or multiplicative two
the residue is trivial, giving the scalar cones below. In the
additive cases the local image is trivial or cyclic cubic.
Choose the local frame as the global one. At a cubic image the
residual matrices are diagonal in this frame.

Restore independent entries for all cones, keeping the trace
relations among the ordinary equations. Use additional variables
for the dyadic chart when necessary. We denote the ambient ring by
\(L=O[[z,b,c]]\) with lists of weights \(0,1,-1\). In this
calculation \(b,c\) denote lists only. The opposite lists have
equal length \(m\ge2\), enlarging by dummy pairs and their
equations if necessary. Write \(n\) for the total variable count.
The ordinary equations \(f\) include the global relations, slice,
traces, and any separate sign equations. Let \(\rho_*\) be the
codimension of the additional dyadic ideal, zero when represented
by a cone or smooth parameters alone. The presentation satisfies
\[
       \#f+\rho_*+\sum_{\rm cones}(l-1)=n-1,\qquad
                       l=\text{number of columns}. \tag{C2}
\]

Here are the presentation details. Use the
one-frame count
before removing any frame, with \(T=S\setminus U\). Surjectivity
on \(H^2\) follows from any place of \(U\), independently of
absolute irreducibility. The multiplication defect and matching
discrepancy bound the number of global equations over the local
product by \(g+3(|T|-1)\), with \(g\) relative generators, the
kernel dimension on \(Z^1\). This is equivariant. On each of the
three weight summands of \(\operatorname{ad}^0\) the Euler difference
is zero (the same real term occurs on both sides and the omitted
odd Euler terms vanish). Thus on weight \(i\) use \(g_i\)
generators and at most \(g_i+|T|-1\) equations, by the same
pushout, with coordinates transforming as matrix entries. The
opposite counts agree by coefficient conjugation. One takes
homogeneous lifts by projection in finite jets and passage to the
limit. Pad with zero equations if necessary. The local relative
dimension is \(3|T|\). Two slice equations now give (C2).
All prescribed traces and sign squares have weight zero.
This count makes no assertion that the equations are regular
on the entire framed space.

Let \(A_0\) denote the weight-zero ring. Invariants are exact by
coefficient projection, including on finite equivariant modules
by passage through the homogeneous jets. Thus \(A_0\) is a quotient
of \(L_0\), the completed ring in \(z\) and the entries
\(u_{ij}=b_i c_j\) with all two-by-two minors of \(u\). This description
follows by pairing factors in each monomial and interchanging
pairs. It also shows every fixed-weight module of \(L\) is finite
over \(L_0\). Intrinsically \(A_0\) is generated topologically by
traces and the local marks. Indeed one can first present by
matrix entries and marks using tangent generation, then take
invariants. The two projectors from \(g_*\) express individual
diagonal entries and opposite products as traces of products with
projectors. The projectors are polynomials in \(g_*\) over the
trace ring by Hensel. This also applies to the diagonalizing slice
over coefficient fields.

For the strict problem the right side is \(n\). In either case
we may present the local conditions separately before imposing
matching. Each redundant coordinate adds a graph equation.
For a framed quotient use matrix entries as generators, choosing
a basis in the cotangent space, with the marks. Redundant
entries can be restored in this manner. The opposite counts
in the cyclic case follow also by descent to the original binary
frame, since residue conjugation interchanges the axes. All
statements about torus weights refer to the split algebraic torus,
including its actions on finite jets.

\subsection{Where the independent directions come from}

Let \(\nu=1\) if \(E\) has nonsplit multiplicative reduction
of even discriminant depth at two and zero otherwise. First
test each \(q\in Q\). We also describe the same test for two
when the reduction there is multiplicative in the strict case.
At each tested place impose vanishing of the pairing of the
local Kummer cocycle with the toric point \(v\) represented by
\(-1\). This is an actual quadratic character since \(v\) is fixed.
For split multiplicative reduction a point is represented by a
rational element and its half gives a cocycle in the line of \(v\).
For nonsplit reduction take a representative \(x\) in the unramified
quadratic extension with norm \(u^h\), \(u\) the Tate parameter.
Such a representative exists by the Tate quotient over the splitting
field and inversion descent. For elements fixing that field the
half cocycle still lies in the toric line. On the other coset it
is represented by
\(1/(\sigma(\sqrt{x})\sqrt{x})\), whose square is \(u^{-h}\).
The pairing is unramified with bit \(h\bmod2\). Since
\(2v_p(x)=hn_p\), the bit vanishes for odd \(n_p\). This proves
the cost at most \(j+\nu\) also at residue characteristic two.
It explains the change from Allen's norm-one calculation when
\(n_2\) is even.

Choose linear cocycle representatives for these surviving Selmer
classes. Use the equivariant section
\(v\mapsto I+N_v\) on nonzero vectors, where
\(N_v(x)=\langle x,v\rangle v\), and send zero to zero.
The three \(N_v\) sum to \(I\), giving a linear splitting of the
plane quotient of \(\operatorname{ad}^0 V\). Add an arbitrary scalar
quadratic character \(\lambda_0\) unramified outside \(S\). Write
the lift as \((I+\xi Z)\bar\rho\) where \(\xi^2=0\).

\smallskip\noindent\(\bullet\)\ At \(P\) the plane class is unramified. Indeed the split case
  allows a representative of even valuation by multiplying by the
  Tate parameter. In the nonsplit case \(h\) is even and one can
  take norm one. A half then gives zero on inertia, since the prime
  is odd. After a local coboundary only a scalar inertia variation
  remains and the transvection trace stays zero modulo two. The
  tame basis gives the required chart. The real trace condition
  holds for every such cocycle by the involution relation (at a
  transvection the cocycle value commutes with it).

\smallskip\noindent\(\bullet\)\ At \(q\in Q\) the restricted plane cocycle has form \(\theta_q v\)
  by the pairing test. Prescribe \(\lambda_0=\theta_q\) on inertia.
  Its matrix variation there is then a multiple of \(N_v\).
  The Frobenius trace variation vanishes because the lower left
  entry is zero. These are precisely sufficient in the cyclic basis
  above. The derivative of \(U_q+q/U_q\) is zero modulo two, and
  the residual nilpotent in the formula for \(P_q\) spans the maps
  with image and kernel the fixed line. At \(R\) the two matrices
  vanish residually, so no linear minor condition remains and the
  traces follow from determinant. All \(t+r\) added signs are free
  to first order.

\smallskip\noindent\(\bullet\)\ The global scalar characters have basis the classes of \(-1,2\)
  and all odd bad primes. The \(t\) inertia prescriptions are
  independent, leaving \(k+r+u+2\) scalar dimensions. No extra
  ramification occurs at good odd primes.

Before the test at two we retain at least
\(s(E)-\lambda-j\) plane dimensions. After the additional
multiplicative test the bound is \(s(E)-\lambda-j-\nu\).
For an actual twist at two we already killed localization there.
The pairing test at odd primes uses the sign of \(E\).
At \(U\) nothing is imposed. Removing strict conjugacy
costs at most one dimension, since the trace-zero coboundaries
have already been removed and the full matrix space modulo the
trace-zero space has dimension one.

For the cyclic case let \(\mathcal P\subset H^1(G_{\Q,S},V)\)
be unrestricted except as follows. At good two require both
coordinates to be unit Kummer classes. At multiplicative two
require that of the toric pairing to be a unit class. Write
\(d=\dim\mathcal P\). The retained Selmer subspace lies in
\(\mathcal P\), by the preceding calculation and the split
ordinary calculation below.

There is always a nonzero real test on \(\mathcal P\), even without a
mixed-signature unit. Lift the order-three representation of \(V\)
to the unramified quadratic integer ring acting on a free
lattice of rank two over \(\mathbf Z_2\), by Teichmüller units.
Take its difference from \(T_2F\) modulo four, i.e.
\((\rho_F\widetilde\rho^{-1}-1)/2\bmod2\). Project this matrix
cocycle along the centralizer \(\mathbf F_4\) onto the plane
\(V\), using the identification
\[
 \operatorname{End}(V)/\mathbf F_4
      \simeq\operatorname{ad}^0(V)/\mathbf F_2 I\simeq V
\]
of the plane construction.
At good 2 each column is the Kummer class of a rational two-torsion
point, hence has unit coordinates by the split finite flat
sequence. At multiplicative 2 any nonunit part comes only from the
upper entry in a Tate basis (the diagonal bits are unramified or
from \(-1\)). Its projection is in the toric line. Thus the class
belongs to \(\mathcal P\).

At the real place conjugation is diagonal \(1,-1\) in an integral
basis, since its two rational projectors \((1\pm\rho(c))/2\) are
integral. In the reduced basis \(v_+,v_-\) the difference is
\(\operatorname{diag}(0,1)\). Subtracting a matrix of order three
gives plane class \(v_++v_-\) (the two choices differ by a scalar).
The real Kummer line is \(v_-\), by halving in the complex
uniformization with rectangular period lattice. For the other real
twist it is \(v_+\). This proves the claimed nonzero test for either
twist.

Thus \(d\ge s(E)-\lambda+1\). In the slice we lose no further
dimension from a trace-one coboundary since the centralizer
contains a trace-one element. We remove the two off-diagonal
coboundaries uniquely at \(g_*\). The same real calculation
will control the denominator of the orbit vector.

\section{One numerator suffices}\label{functional}
Our aim is to evaluate one integral functional at a rational
projector. We first specify exactly what information the local
calculations will have to provide.
\subsection{The four-dimensional factor}
For a potentially crystalline condition at two write \(D\) for
the reduced flat framed closure, with the type and, when indicated,
the Weil extension fixed. Before matching at an irreducible
inertial type include an additional sign \(a^2=1\) and multiply
the local representation by \(a^{\nu(g)}\), where here \(\nu\)
denotes unramified parity. Put \(h=1\) in this case and \(h=0\)
when this extra sign is absent. At fixed sign untwisting recovers
the framed quotient. Write \(\mathcal T\) for the lattice in
the generic tangent cut out by integral ambient coordinates
at the elliptic point and \(W\) for its reduction. In an ambient
power series ring \(L'\) of relative dimension \(d'\), set
\[
  \omega_D=\operatorname{Ext}^{d'-4}_{L'}(D,L')
                   \otimes\det\widehat\Omega_{L'/O}.
\]
A canonical form of gain \(g\) is a class in this module whose
value on a basis of \(\mathcal T\) has valuation \(-g\).
This is a statement of existence. We never need the largest
possible \(g\). In the cyclic case we require a weight-zero class.

Call \(c\) the codimension imposed by \(W\) on local trace-zero
cocycles whose plane class is Kummer. For \(d_2=\dim V^{G_2}\)
the full cocycle space has dimension \(7+d_2\), by local Euler
characteristic and the splitting into scalars and the plane.
Here \(G_2\) denotes the local image acting on \(V\). The Kummer condition removes
\(1+d_2\) dimensions. If \(p\) denotes plane projection followed
by passage to cohomology and \(L_E\) the Kummer space, then
\[
 c=2+\dim((pW+L_E)/L_E)\le3+d_2.                         \tag{D}
\]
Indeed \(W\) is four-dimensional, and the rank on the right is
at most \(1+d_2\). When localization has already been killed we
can still use this cost on the smaller subspace with the base
Kummer condition. We shall need
\begin{equation}\label{cost}
                              c-g-h\le2 .
\end{equation}
For semistable reduction at two we compute the net cost directly,
since a mark can move at fixed residual representation.

\subsection{Cutting a singular space by equations}\label{cut}

Separate the local geometry from the equations that match it
globally. Start with the ambient power series ring \(L\) in
\(n\) variables over \(O\). In \(L\) impose just the independent
rank-one cones and the dyadic ideal of \(D\) when present. Denote
this quotient by \(T\). Keep the traces on the cones, the separate
sign equations and all remaining relations in the list \(f\).
Write
\[
  \eta=\begin{cases}0&S_3,\\1&C_3,\end{cases}
  \qquad N=n-\eta,\qquad
  \rho_T=\rho_*+\sum_{\rm cones}(l-1),\qquad e=\# f=N-\rho_T .
\]
Here \(\rho_*\) is the codimension imposed by \(D\), or zero in
its absence. We use the counts of Section~\ref{global}. An upper
bound on the number of equations suffices, by padding. In fact at
a smooth transverse point none can be redundant. In the strict
case all weights are zero and the subscript 0 has no effect.
In the cyclic case the coordinates of \(L\) have weights
\(0,1,-1\) with equal opposite counts as in (C2), and the
equations in \(f\) have total weight zero.

Write \(\Omega_L^n=\det\widehat\Omega_{L/O}\) and similarly for
other power series rings. The following observation is the
reason one local form suffices.

\begin{lemma}[Integral residue]\label{residue}
Let \(T\) be an equidimensional homogeneous quotient of \(L\) of
codimension \(\rho_T\), with the preceding weights and counts.
Let \(f\) be the list of \(e\) homogeneous equations. Suppose
\(A_0=(T/(f))_0\) is finite over \(O\). There is a map
\[
 \left(\omega_T/(f)\omega_T\right)_0
      \longrightarrow \operatorname{Hom}_O(A_0,O),\qquad
 \omega_T=\operatorname{Ext}^{\rho_T}_L(T,\Omega_L^n).
\]
At a transverse simple section in characteristic zero its value
on the projector is the local form divided by the wedge of
the equation differentials, up to orientation. In the cyclic case
assume some opposite product is nonzero there and contract the
form with the orbit vector before dividing. This calculation
requires no regularity of the cut on the closed fibre.
\end{lemma}

\begin{proof}
Use the Koszul complex \(K=K_T(f)\) over the already singular
ring \(T\), placing its \(i\)-th term in degree \(-i\). Give
each Koszul generator the weight of its equation. Project onto
the last exterior power, then apply a representative of
\(\Theta\in(\omega_T)_0\). In the derived category this reads
\[
            K\longrightarrow T[e]
                  \xrightarrow{\ \Theta\ }\Omega_L^n[N].
\]
The first arrow is a chain map because there is no term beyond
\(e\) in \(K\). The second is an Ext class. On a free resolution
of \(T\) it kills the incoming differential in degree \(\rho_T\),
even if that resolution continues. Homogeneous resolutions are
obtained by lifting weight bases modulo the maximal ideal at each
step by projection in finite jets and Nakayama. The cocycle
representing \(\Theta\) can be projected to weight zero as well.

Changing \(\Theta\) by \(\sum f_i\Theta_i\) changes the composite
by zero. Indeed move \(f_i\) through the projection to \(K\),
where multiplication by \(f_i\) is null homotopic by exterior
multiplication by the corresponding generator. Use opposite
weights for \(\Theta_i\) and \(f_i\). This argument also works
after inverting invariant elements. It will remove the entire
reducible contribution.

Taking weight zero term by term is exact, so preserves
quasi-isomorphisms. Trivializing \(\Omega_L^n\) by the ordered
coordinate volume gives a map \(K_0\to L_0[N]\). To convert it
to a scalar residue we must fix a volume on the quotient.
In the strict case put \(B=L_0=L,\ a=N\) and use the same
coordinate volume. In the cyclic case write
\(B=O[[z,(u_{ij})]]\) with independent entries, of relative
dimension \(a\). Then \(L_0\) has codimension \(q=a-N=(m-1)^2\)
in \(B\). Use the class in \(\operatorname{Ext}^q_B(L_0,\Omega_B^a)\)
given off the vertex by
\[
  \omega=\iota_{\mathcal E}\Omega,\qquad
  \mathcal E=\sum b_i\partial_{b_i}-\sum c_i\partial_{c_i},
  \qquad\Omega=dz\,db\,dc .                                          \tag{C3}
\]
On \(u_{ij}\ne0\) the quotient coordinates are \(z,b_k/b_i\)
for \(k\ne i\) and \(b_i c_h\) for all \(h\). The equal list
sizes give \(\Omega=\pm d\log b_i\wedge\omega\), with \(\omega\)
the ordinary coordinate volume there. This is the Koszul
adjunction on the solved minor equations. One can first make
this calculation on polynomial charts and then complete.

We recall why such a class extends uniquely across a subset of
codimension at least two. For an equidimensional quotient \(R\)
of a regular local ring \(P\) of codimension \(j\), dualize a free
resolution. It is exact below \(j\) by grade. At a prime of height
\(h\) in \(R\), the cokernel of the differential into term \(j\)
has depth at least \(h\) by the depth lemma, since the ambient
local dimension is \(h+j\). Its image in the next free term is
torsion free over the ambient domain. Thus the kernel, the
canonical module up to volume, has depth at least \(\min(2,h)\).
Vanishing of the first two local cohomology groups gives extension
and uniqueness. For (C3) the vertex has codimension \(2m-1\ge3\)
by the monomial description of \(L_0\).

Now compose
\[
             K_0\longrightarrow L_0[N]
                         \longrightarrow\Omega_B^a[a].
\]
Every homology of \(K_0\) is finite over \(O\). Before taking
invariants it is a finite \(T/(f)\)-module by the Koszul homotopies,
and fixed weights are finite over \(A_0\).
For a finite \(O\)-module \(M\) with continuous local \(B\)-action,
Ext into \(\Omega_B^a\) vanishes below \(a\) and in degree \(a\)
is naturally \(\operatorname{Hom}_O(M,O)\). For \(O\)-free \(M\)
resolve it on \(B\otimes_O M\) by the Koszul complex of the
commuting operators \(X_i\otimes1-1\otimes X_i|_M\). Successive
evaluation is exact by power series division since the actions
are topologically nilpotent. Dualize and evaluate the transpose
operators, pairing with the coordinate volume. For \(O\)-torsion
use a composition series and the residue field resolution on
the uniformizer and all \(X_i\), then separate torsion from the
free quotient.

It follows that precomposition with \(K_0\to H_0(K_0)=A_0\)
gives an isomorphism
\[
 \operatorname{Ext}^a_B(A_0,\Omega_B^a)
   \ \xrightarrow{\ \sim\ }\
 \operatorname{Hom}_{D(B)}(K_0,\Omega_B^a[a]).
\]
Indeed truncating by the positive homologies \(H_i\) gives only
Ext degrees \(a-i\) and \(a-i-1\) in the two relevant positions,
both below \(a\). This proves integrality.

At a simple section the resolution on translated coordinates
pairs with their volume with value one. Replacing these coordinates
by a transverse system divides the numerator by the Jacobian,
by comparison of the last exterior powers. This gives the stated
rule by adjunction, first for \(T\), then for the cut. In the
cyclic case invert the nonzero \(u_{ij}\). Every weight \(w\)
module now identifies with its weight-zero part times \(b_i^w\).
Indeed \(b_i^{-1}=c_j/u_{ij}\). Dividing a homogeneous equation
by this power scales its differential at a zero by the same
factor. The matching change of Koszul basis scales the numerator
equally. Thus the calculation descends to the quotient coordinates
above, with precisely the contraction (C3).
\end{proof}

\paragraph{A cut with higher homology.}
Over \(O=\Z_2\) take two coordinate three-planes meeting along
the zero section. Their ring is
\(T=O[[x,y,z]]\times_O O[[u,v,w]]\), with maps to \(O\) given
by constant terms. Cut by
\[
                (x-2)(x-4)+u,\qquad y+v,\qquad z+w .
\]
These are regular on each plane separately. The difference
of constant terms maps their direct sum onto \(O\) with kernel
\(T\). The resulting Koszul sequence gives
\(H_1(K_T)\simeq H_2(K_O(8,0,0))=O/8\).
Yet the volume \(dx\,dy\,dz\) on the first plane and zero on the
second extends across their intersection by the depth argument.
The residue is the coefficient of \(x\) on restriction to
\(O[x]/((x-2)(x-4))\). Indeed the three projector values are
\(-1/2,1/2,0\) at \(x=2,4,0\) by the derivative rule, and they
determine an integral functional uniquely. Thus the factor of
two is detected even with nonzero positive homology.

\subsection{The form on a rank-one cone}

Write the rows of an independent two-by-\(l\) cone as \(x,y\).
All our \(l\) are even. On the chart \(x_i\ne0\) write
\(y_j=t x_j\). For \(0\le k\le l-2\) take
\[
                       t^k\,dx_1\cdots dx_l\,dt .
\]
On the opposite row chart \(x_j=s y_j\) this becomes
\(-s^{l-2-k}\,dy_1\cdots dy_l\,ds\). Hence it is regular away
from the vertex. In the cyclic basis the columns occur in pairs
of matrix columns. The top entries have weights \(0,1\) in each
pair and \(t\) has weight \(-1\). Choose \(k=(l-2)/2\) to make
the form invariant.

For the numerator relative to the \(l-1\) pivot equations
\(p_j=x_i y_j-y_i x_j\), use \(y_i=t x_i\) and
\(y_j=t x_j+p_j/x_i\) for \(j\ne i\). The Jacobian in the
\(y\)-variables is \(\pm x_i^{2-l}\). Thus the numerator is
\[
                x_i^{l-2}t^k=x_i^{l-2-k}y_i^k                     \tag{C4}
\]
up to sign. For two matrices (\(l=4\)) this says simply
\(x_i y_i\) in the cyclic case. In the strict case choose the
endpoint giving the pure power of a least-valuation entry.

Here are the ring details for using these forms together.
The cone is finite free over the variables
\(x_1,y_l,x_{i+1}-y_i\ (1\le i<l)\). Indeed, modulo these
linear forms the minors kill every quadratic monomial. The two
rows become \((0,t_1,\ldots,t_{l-1})\) and
\((t_1,\ldots,t_{l-1},0)\), and a minor moves the two indices
apart until one hits the zero boundary. Thus \(1\) and lifts of
the \(l-1\) linear variables span over the parameter ring by
graded induction. In degree \(j\) the monomial basis obtained by
pairing row and column indices has size
\((j+1)\binom{j+l-1}{l-1}\), exactly the coefficient of
\((1+(l-1)X)/(1-X)^{l+1}\). This proves freeness over \(O\)
with the stated parameters, and completion preserves it.

Consequently the product \(T\) is finite free over a power series
extension of \(D\) (use \(O\) when \(D\) is absent), of the
claimed pure codimension in \(L\). Setting a cone to its vertex
costs \(l+1\) dimensions. Off these vertices combine the cone
forms with the given dyadic class and the volume on the remaining
variables. This is adjunction for the pivot equations over \(D\).
More explicitly, extend a resolution of \(D\) by flat base change
and use the Koszul complex of the pivot equations, which solve
independent variables over \(D\) on the polynomial charts. The
calculation persists under flat completion at the original closed
point followed by localization. The two row formulas agree on
overlaps, so the resulting section of \(\omega_T\) extends
uniquely by the depth argument in Lemma~\ref{residue}. In the
cyclic case it has weight zero since the remaining ambient
variables have total weight zero. This supplies \(\Theta\).

\subsection{The value at the elliptic projector}
Here we use the finiteness of \(A_0\) proved in
Section~\ref{finite} and the simplicity of the generic elliptic
point proved in Section~\ref{generic}. Apply Lemma~\ref{residue}
and write \(\Lambda=\Lambda_\Theta\).
For each cone use a pivot column \((x_i,y_i)\) containing an
entry of minimum valuation \(a_p\) at the point. In the cyclic
slicing basis both entries of this column have the same valuation,
since a primitive vector on the common rational image line has
two unit coordinates in the conjugate eigenbasis. Thus (C4)
has valuation \((l-2)a_p\) in both cases. At an odd scalar place
\(a_p=a(p)\) by definition. At a dyadic cone it is one, as
shown below.

Form \(J\) from the differentials of \(f\), the pivot minor rows
divided by \(2^{a_p}\), and a basis for the saturated dyadic
conormal when \(D\) is used. At an extra sign \(a\), expand on
the row \(2\,da\) and delete its row and column in \(J\).
Thus the sign is held fixed in this matrix. The conormal is
saturated in the local variables before matching. The fixed-sign
tangent is smooth in characteristic zero and rigidity makes the
rows independent. Let \(j_0\) be the minimum valuation of maximal
minors, the determinant valuation in the strict case. Then
\[
 -v\Lambda(e_F)= j_0+\sum_{\rm cones}a_p+g+h-\eta,\qquad
 \eta=\begin{cases}0&S_3,\\1&C_3.\end{cases}                      \tag{J}
\]
Here \(g=h=0\) for semistable two with its marks counted in \(f\).
Indeed the \(l-1\) divisions contribute \((l-1)a_p\), and the
numerator in (C4) costs \((l-2)a_p\). At the additional sign
the omitted derivative contributes one. A canonical class of
gain \(g\) gives exactly the numerator of valuation \(-g\)
in coordinates dual to the saturated conormal, by comparison
with the Koszul resolution at the smooth generic section.

In the cyclic case the orbit vector \(\mathcal E\) has entry
ideal \((2)\). All nonzero weights vanish residually, and the
real calculation with \(F[4]\) gives an entry of valuation one.
Before the cone row divisions the cofactor vector of the fixed-sign
matrix is a multiple of \(\mathcal E\). Its multiplier has valuation
\(j_0+\sum(l-1)a_p-1\) by primitivity of \(\mathcal E/2\).
Equivalently the wedge of the undivided rows equals that multiplier
times (C3). Thus this is exactly the Jacobian on the quotient.
The dyadic numerator and the deleted sign row give \(g,h\)
as in the strict case.

In particular (J) involves a loss of one for contraction in
addition to the loss of one in passing from the nullity of a
rectangular matrix to a bound on its maximal minors.

\subsection{Reducible points}
The functional must descend to the image on irreducible factors.
In the strict case all generic points are absolutely irreducible.
For the cyclic case the only possible reducible points occur at
semistable two, since the additive local types occurring there
have irreducible Weil representation.

We show the composite above is zero locally over every reducible
characteristic-zero point, including possible thickening. Choose
the diagonal representative, with lines ordered for this paragraph
so the cyclotomic line at 2 is first. Both characters are globally
finite order times powers 1 and 0 of the cyclotomic character.
Indeed their restrictions on dyadic inertia have this form by
the chart. Removing the powers leaves characters of bounded
conductor by abelian class field theory. The ratio for the lower
entry is consequently \(\theta\chi_{\rm cyc}^{-1}\) with \(\theta\)
finite order.

There is no lower off-diagonal tangent in the slice at this
diagonal point. Locally at 2 such a deformation is a coboundary,
since the distinguished image line lifts by the nonzero trace
of a cone matrix and projecting away its shear kills the lower
entry. Globally, after restriction to a number field splitting
\(\theta\), we have a class in \(H^1(-,\mathbf Q_2(-1))\) trivial
at 2. At every odd place the local group is zero by local duality
and Euler characteristic. Thus it is unramified outside 2 and
strict there. This strict group vanishes by
Rognes--Weibel, Theorems 4.9(a) and 4.10~\cite{r2941}
with \(i=2,\ \ell_{\rm coeff}=2\) over the ring of 2-integers.
Indeed the dual strict group for \(\mathbf Q_2/\mathbf Z_2(2)\)
is zero. Pass to rational coefficients by clearing denominators
and killing any local torsion, and descend by corestriction.
The slice kills the remaining coboundary by the eigenvalue
difference at \(g_*\). There is no independent lower mark. The strict vanishing used
here is \(\ker\beta^1(R;\mathbf Z_2(-1))=0\) in the notation of
Rognes--Weibel, dual to \(\ker\beta^2(R;\mathbf Q_2/\mathbf Z_2(2))\).
The integral local class at each real place is also killed by
multiplication by two.

For the scheme-theoretic consequence, localize the weight modules
at the corresponding prime of \(L_0[1/2]\), which has \(u=0\).
Each lower-weight equation of weight \(-1\) is a linear combination
of the \(c_j\) with invariant coefficients, using here the ordering
just chosen. Their coefficient matrix at the diagonal point has
full column rank by the tangent vanishing, including the minors
among the equations. Hence \emph{all} \(c_j\) belong to the localized
equation ideal, with homogeneous expressions. This argument only
inverts invariant units at that point.

In the dyadic cone choose the first entry in the first column
of a matrix of nonzero trace at the diagonal point as pivot.
It is an invariant unit there. In \(T\) the lower entry of
this column therefore belongs to \((f)\), since the minors
already vanish. The slope \(t\) belongs to the same ideal.
The dyadic cone has \(l=4\) or \(6\), so its middle form
contains a positive power of \(t\). Hence locally
\(\Theta\in(f)\omega_T\), including at vertices of other cones.
Indeed form the product with the other factors first, extending
their section by depth as above, and then use the regular dyadic
pivot chart. Exchanging the ordering of the two axes exchanges
the two slope formulas with the same middle exponent.
Lemma~\ref{residue} now kills the functional on this entire
local factor, including nilpotents.

Consequently \(\Lambda\) factors integrally through the image
of \(A_0\) on the irreducible factors. Indeed the kernel maps to
zero after inverting two and the target is torsion-free.

\subsection{The count to be proved}
A matrix over \(O\) of full row rank, with \(\eta\) more columns
than rows, has every maximal minor divisible by \(2^{D_0-\eta}\)
when its binary kernel has dimension \(D_0\). Indeed, for
\(m\) rows the binary rank is \(m+\eta-D_0\). Each square
submatrix on \(m\) columns has at most this rank. Reduce that
submatrix over the residue field to rank normal form and lift
the row and column changes arbitrarily. Their determinants are
units. The last \(D_0-\eta\) rows are divisible by two whenever
this number is positive, proving the bound.

Each divided odd cone costs at most three dimensions
and contributes \(a(p)\) in (J). Before the local change at two,
the strict lower bound is therefore
\[
 \begin{aligned}
 &s(E)-\lambda-j+(k+r+u+2)+(t+r)-1-3r+\sum_{p\in R}a(p)\\
 &\hspace{42mm}= s(E)-\lambda+1+b .
 \end{aligned}
\]
Here the minus one is strict conjugacy. The chosen directions
solve the integral equations to first order before division.
When using \(D\) we impose \(W\) directly. It costs at most \(c\)
and satisfies every integral differential, so its net effect in
(J) is at least \(g+h-c\).

In the cyclic case, before the local change at two, the bound is
\[
 d+(r+u+2)+r-3r+\sum_{p\in R}a(p)-2=d+b.
\]
There are \(r+u+2\) scalar characters and \(r\) odd signs. The two deductions are for the rectangular matrix
and for the orbit.

In fact no local Kummer test at two is needed for cyclic image
in the additive case. We take all of \(\mathcal P\) and use
\(c_{\rm all}=7+d_2-4=3+d_2\) in place of \(c\).
At a split residue two divisions and the sign pay three of
the five conditions. At cyclic residue either one division or
the sign suffices for three conditions. Thus the real class
remains available.

\section{Good and multiplicative reduction at two}\label{good}
We prove the net loss is at most two, and at most one for
multiplicative reduction of odd depth or with split torus in the
strict case. In local computations
\(F\) also denotes a Frobenius lift when it is a group element.

Fix cyclotomic determinant \(\chi\) and weight two. For ordinary
reduction we use Khare--Wintenberger II (KW),
\S\S3.2.2--5~\cite{r2418}. The Serre weight at 2 is two by
good reduction.

\subsection{Good ordinary reduction with scalar residue}
Take inertia \(\tau\) over \(-1\) and arithmetic Frobenius \(F\)
over \(2\) by arithmetic reciprocity. This is the inverse of
the geometric reciprocity used for smooth representations in
Sections~\ref{compact} and~\ref{diff}. Thus
\(\chi(\tau)=-1,\chi(F)=1\).
Mark the unramified quotient value \(\alpha=1+t\) at \(F\).
Take the closure of marked crystalline points over all finite
extensions. Put \(H=\rho(\tau)-I,\ J=\rho(F)-\alpha I\).
By KW Lemma 3.5 and Proposition 3.6 these points are ordinary.
The image line gives the minors of \([H\ J]\) and the traces
are \(-2,\alpha^{-1}-\alpha\).

We explain why these coordinates generate. Every finite
reduction of a stable lattice at such a point is finite flat by
Liu \cite[Theorem 2.2.1]{Liu5}. The same holds for a tangent
representation of the closure. Indeed for any open ideal in
the closure a finite intersection of kernels of reductions at
coefficient points lies inside it, by compactness and separation
by those points. Over that smaller quotient the universal
module embeds in a product of the corresponding finite modules.
Take a subgroup and then a quotient by schematic closure and
finite flat quotient over the DVR \cite[III, Appendix B]{r387}.
A binary scalar-residue infinitesimal lift has additive matrix
entries. Each bit is represented by an extension of a trivial
binary group by another, by taking one vector modulo the
infinitesimal subspace and one quotient of the latter. The two
rank-two models are constant or \(\mu_2\). Indeed their coordinate
order has basis \(1,(0,2^a)\) and the coefficient of the tensor
square of the second vector in its coproduct is \(-2^{1-a}\).
Equal factors give unramified characters by \'etaleness or
duality. A constant subgroup with multiplicative quotient splits
by the unique section through the identity on the henselian
connected base, compatible with multiplication by uniqueness.
In the reverse order the fibre above one is a \(\mu_2\)-torsor,
so gives a unit class. Thus the characters are all unit classes.
The classes of \(-1,5\) are distinguished on \(\tau,F\).
Together with the mark these entries therefore generate by
complete Nakayama.

Let \(D\) be the ring given by these minors and traces, eliminating
the two bottom diagonal entries. It surjects onto the closure.
Write \(W=O\) temporarily.

\emph{The size and integrity of the matrix ring.}
Use the four parameters
\[
               t,\quad H_{12},\quad J_{21},\quad H_{21}-J_{12}.
\]
After killing them and two, the matrices become
\[
 \begin{pmatrix}a&0\\c&a\end{pmatrix},\qquad
 \begin{pmatrix}b&c\\0&b\end{pmatrix}.
\]
Their minors generate \((a,b,c)^2\). Thus \(1,H_{11},H_{21},J_{11}\)
span \(D\) over the indicated four-variable ring. We verify
independence and at the same time prove that \(D\) is a domain.

In \(W[[t,u,v,s]]\) conjugate
\[
 \begin{pmatrix}-2&u\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}\alpha^{-1}-\alpha&v\\0&0\end{pmatrix}
 \quad\text{by}\quad
 \begin{pmatrix}1&0\\s&1\end{pmatrix}
\]
with this last matrix on the left. The common image line
gives a map out of \(D\). Reduce modulo two and take initial
forms in \(t,u,v\), keeping \(s\) in the coefficients. The
four parameters have initial forms \(t,u,v s^2,u s^2+v\).
The proposed basis has initial forms \(1,us,us^2,vs\).
Put \(w=u s^2+v,\ y=v s^2\). Over \(k(t,u,w)\), \(s\)
is transcendental and \(y=u s^4+w s^2\) has degree four in
\(s\). Hence the parameters are independent and
\[
             [k(t,u,w,s):k(t,u,w,y)]=4 .
\]
Indeed the powers \(1,s,s^2,s^3\) are independent by degrees
modulo four after clearing denominators in \(y\). Since
\(vs=ws+us^3\), the four initial basis elements are independent
over the smaller field. Taking the least total order in any
putative relation, counting the last three basis vectors with
order one, proves injectivity on their span modulo two.
Cancelling common powers of two in the target proves it
integrally. This gives both assertions and shows that \(D\)
is Cohen--Macaulay of type three.

The unmarked crystalline closure has relative dimension four
by KW Proposition 3.6. The mark is finite over it by
\(\alpha^2-\tr\rho(F)\alpha+1=0\). Thus the surjection is an
isomorphism by the domain calculation and dimension. After
inverting two the mark is recovered from
\(2\alpha=\tr((\rho(\tau)+I)\rho(F))\). In particular all
binary unit matrix characters of trace zero and a free mark
satisfy this chart to first order. The pivot depth is one by
the first trace.

\subsection{Unramified ordinary transvection}

Take the residual Frobenius upper unipotent with
upper entry 1. We describe explicitly the quotient used for \(D_2\)
in this case. It is smooth of relative dimension four. Only the
following marked condition is used, so no assertion about equality
of different integral flat deformation functors is necessary.

First in the \emph{scalar} chart prescribe
\[
 H=\begin{pmatrix}-2&u\\0&0\end{pmatrix},\qquad
 J=\begin{pmatrix}\alpha^{-1}-\alpha&v\\0&0\end{pmatrix}
 \quad\text{over }\mathbb Z_2[[T,u,v]] .
\]
This gives a representation by the scalar chart. It is upper triangular with
diagonal \(\chi\psi^{-1},\psi\), where \(\psi(F)=\alpha\) is
unramified. Indeed after inverting 2 the \(-1\) line of \(\tau\)
is the first line and the ordered identities give both characters.
Torsion-freeness descends the identities. Each upper entry is
\(u f_g(T)+v h_g(T)\), linear in \(u,v\). Conjugating by
\(\operatorname{diag}(3,1)\) scales both variables by 3, and the
entries on \(\tau,F\) and the mark determine the representation.
Comparing homogeneous terms gives linearity. In particular these
formulas still define a continuous representation on putting
\(v=1+v'\) with \(v'\) a formal variable. The coefficient functions
are continuous by extraction from the universal formulas. The
group law for the upper entry is linear.

Use this last family conjugated by the lower unitriangular shear of
slope \(s_0\), over \(\mathbb Z_2[[T,u,v',s_0]]\). This is a framed
quotient. The second column of \(J\) recovers the slope by its ratio
of bottom to top, then undoing the shear recovers \(u,v\).
The chart is stable under strict changes of frame. In fact these
send its line to another line of this form. In triangular bases
the remaining changes are diagonal scalings and upper shears.
The formulas are linear and include all upper coboundaries, by
conjugating the diagonal family in the scalar chart. This proves
stability also on Artin rings. Every characteristic-zero point is
crystalline, since multiplying the two upper parameters by 2 gives
a scalar-chart point isomorphic after inverting 2. Conversely every
ordinary crystalline integral lift with this residue and unramified
quotient belongs to the chart. The saturated line reduces to the
unique invariant line, and scaling the upper entries by 2 puts the
lift in the scalar chart. There the scalar chart determines it by the scaled
parameters, so cancellation gives the claim.

We record the binary tangent test. In an adapted frame write
\(\bar\rho(F)=1+N_0\) with \(N_0=E_{12}\). Over the dual numbers
with variable \(\xi\), it suffices that
\[
 \rho(i)=1+\xi\,c(i)N_0\quad(i\text{ in inertia}),\qquad
 \operatorname{tr}\rho(F)=0 ,
 \tag{O1}
\]
where \(c\) on inertia is the restriction of a unit Kummer character
of \(\mathbb Q_2\) and the determinant is fixed. The mark can vary
freely. Here are details about the other group elements. On inertia
the upper entry of the \(v\)-family vanishes modulo 2 identically
in \(T\). Indeed conjugating the diagonal family to give parameters
\((-2,\alpha^{-1}-\alpha)\) gives upper entry \(\chi(i)-1\).
Reduce modulo 2 and cancel \(\alpha^{-1}-\alpha\) in
\(\mathbb F_2[[T]]\). At \(T=0\) the \(u\)-coefficient modulo 2 is
a unit character by the finite flat test
on the scalar dual numbers. It takes value 1 at \(\tau\) and
therefore spans the unit restrictions to inertia. Finally the
determinant and trace of Frobenius force equal diagonal variations
and zero lower variation. The shear adjusts the common diagonal
variation for any given mark, and \(v'\) adjusts the upper entry.
Inertia and Frobenius determine the representation. This proves (O1).

\subsection{Ramified ordinary chart}

Use the triangular family
with unramified quotient \(\psi(F)=\alpha=1+T\), upper entries
\(u f_g(T)+v h_g(T)\) and lower shear of slope \(s_0\).
The parameters \(u,v\) are the upper entries on \(\tau,F\)
before shearing. The character of the residual upper extension
is \(c\), with \(c(\tau)=1\) since the ramified unit class
is \(-1\) or \(-5\). Put \(u=1+u'\), \(v=c(F)+v'\) using
the binary lift \(0,1\). The same linearity proof gives the
representation over \(\mathbb Z_2[[T,u',v',s_0]]\).
This time the second column of \(\rho(\tau)-I\) recovers the
line, with a unit top entry. In particular the unramified quotient
is already determined by the matrices. The chart is stable under
change of frame for the same reason as in the unramified case.
Scaling both upper parameters by 2 and cancelling on lattices
gives exactly the ordinary crystalline points, including after
coefficient extension. The ordinary shape here also follows from
KW Lemma 3.5 and Proposition 3.6. The ring is smooth of relative
dimension four.

Here is the precise binary test used below. Write \(N_0=E_{12}\)
and \(\bar\rho=1+cN_0\). For any two quadratic \emph{unit} characters
\(A_0,B_0\) the deformation
\[
          (1+\xi(A_0 I+B_0 N_0))\bar\rho,\qquad \xi^2=0 ,
 \tag{O2}
\]
lies in the chart. Indeed the variation of the mark contributes
the unramified diagonal bit and the shear contributes \(c\) on
the diagonal. These span the unit characters. To check the upper
entry, divide the triangular representation by its quotient.
The upper cocycle then has twisting character \(\chi\psi^{-2}\).
On inertia the \(T\)-linear terms of the two upper coefficients
vanish modulo two. Twisting the triangular family by the unramified
quadratic character sends \((\alpha,u,v)\) to
\((-\alpha,u,-v)\) and fixes inertia, by the determining property
of the scalar chart. Thus \(f_i(T)=f_i(-2-T)\) for inertia \(i\).
Comparing linear coefficients gives \(2f_i'(0)\equiv0\bmod4\)
since \(n(-2)^{n-1}\) is divisible by four for \(n\ge2\).
Thus \(f_i'(0)\equiv0\bmod2\). For \(h_i\) use the identical vanishing
modulo two proved in the cited chart. Over the binary dual numbers
the twisting character is trivial, so the resulting normalized
upper variation is a character with zero inertia for a pure mark
change. The shear adds \(c\) to the normalized upper variation
per unit slope, since \(c^2=c\). Finally the two upper variables
give the two unit characters by their values on \(\tau,F\)
and the scalar finite flat test. They correct the upper variation
to any desired \(B_0\), proving (O2).

\subsection{Supersingular chart and its Kummer line}

We will use two good curves twice. Their difference modulo four
gives the Kummer line here. In Section~\ref{compact} it will
also give an integral parameter for the unframed crystalline
ring, proving this ring is a disk. Framing adds three variables.
There is no ordinary mark.

\paragraph{Lemma (The supersingular crystalline tangent projects onto the Kummer line).}

Under \({\rm ad}^0 V\to V\) with scalar kernel, the local unframed
fixed-determinant crystalline tangent maps onto the image of
\(E(\mathbb Q_2)/2\) in \(H^1(\mathbb Q_2,V)\).

\par\noindent\emph{Proof.} Take a good integral model, with \(a_1\) even and
\(a_3\) odd by supersingularity and nonsingularity modulo two.
Completing the square gives \(y^2=f(x)\) with
\[
 f(x)=x^3+A_2 x^2+A_4 x+A_6+1/4,\qquad A_i\in\mathbb Z_2 .
\]
In fact \(a_3^2\equiv1\bmod8\). Write \(\pi^3=2\) and
\(L=\mathbb Q_2(\pi)\). Substituting \(x=z/\pi^2\) and multiplying
by four gives \(z^3+1\) modulo \(\pi^2\). The simple root \(-1\)
lifts to \(z=-1+O(\pi^2)\). The resulting root \(r_0=z/\pi^2\)
of \(f\) has valuation \(-2/3\), so generates \(L\). The splitting
field is its normal closure with group \(S_3\), as asserted.
This gives absolute irreducibility and identifies all such
two-torsion modules by matching the root in \(L\).

Pairing with the point \(v=(r_0,0)\) over \(L\) identifies local
cohomology with the square-norm subgroup of \(L^\times/L^{\times2}\)
by the cubic permutation description.
Indeed the three pairings identify \(V\) with the kernel of
summation in the permutation module on the roots. Summation
is split by the diagonal, so Shapiro's lemma and Kummer theory
give the assertion. For a point \(P_0\) its
Kummer coordinate is \(x(P_0)-r_0\). Indeed, putting
\(X=x(H)-r_0\) for \(2H=P_0\) gives
\[
 x(2H)-r_0=\left((X^2-f'(r_0))/(2y(H))\right)^2 .
\]
Translation by \(v\) fixes this square root. Its sign character
under translations by \(V\) is nontrivial since \(x-r_0\) is
not a square on the elliptic curve (its half-divisor is nonprincipal).
This is precisely pairing with \(v\).

The local quotient by doubling has dimension one by the open
formal subgroup and absence of rational two-torsion. Choose the
point of formal parameter \(-x/y_{\rm original}=2\).
Then \(4x(P_0)\equiv1\bmod4\) by the formal expansion
\(x(t)=t^{-2}-a_1 t^{-1}+O(1)\). Hence its square class is represented by
\[
                4(x(P_0)-r_0)\equiv 1+\pi^4
                             \pmod{\pi^6}.
\]
After division by \((1+\pi^2)^2\) this becomes \(1+\pi^5\)
modulo \(\pi^6\). It is nonsquare. The first nonzero valuation
of \((1+h)^2-1\) below six must be even. Moreover two square-norm
representatives agreeing modulo \(\pi^6\) among units have the
same class. Their quotient is in \(1+4\mathcal O_L\), representing
at most the unramified quadratic character by the equation
\(Y^2+Y=(u-1)/4\). Its nontrivial class is the restriction of the
unramified class over \(\mathbb Q_2\), with nonsquare norm by odd
degree.

Now compare the good supersingular curves
\[
              E_i:\quad y^2+y=x^3+i x^2,\qquad i=0,1 .
\]
Their discriminants are \(-27,-43\). Work first over \(\Z_2\)
and match residual bases. The difference of their crystalline
maps modulo four, divided by two, is a binary derivation with
cocycle \((\rho_1\rho_0^{-1}-I)/2\bmod2\).
On \(G_L\) the pairing of its plane projection with \(v\)
is the lower left entry in a basis starting with \(v\), by the
plane section.
This is the difference of the two permutation characters on the
pairs of cyclic order-four subgroups over \(v\). Indeed such
subgroups are the two lift lines generated by \(e_1+2b e_2\)
modulo four, and the change in \(b\) is the lower left entry
divided by two.

For each model the halves of \(v\) modulo sign have coordinates
\(x=r_i\pm\sqrt{f_i'(r_i)}\) by the same duplication identity,
where \(r_i\) is the root in \(L\). The resulting difference
therefore has square class
\[
 \frac{3r_1^2+2r_1}{3r_0^2}
       \ \sim\ 1+\frac{2}{3r_1}
       \ \equiv\ 1+\pi^5 \pmod{\pi^6}.
\]
It has square norm since it comes from the plane. Thus the
projection is exactly the nonzero Kummer class. Changing a frame
does not affect it in plane cohomology. Indeed trace-zero
coboundaries give plane coboundaries, and conjugation by a
trace-one matrix of order three gives the scalar sign cocycle.
This proves the claim given the tangent dimension.

Independently, on \(G_L\) write \(Z\) for the difference
cocycle and \(\xi\) for the residual upper entry. Then
\[
        (\operatorname{tr}\rho_1-\operatorname{tr}\rho_0)/2
                    =\xi Z_{21}\pmod 2
\]
by trace zero of \(Z\). Both characters are nonzero, \(\xi\)
by the transposition and \(Z_{21}\) by the computation above.
Some element has both values one. \(\square\)

\subsection{The good reduction count}
At scalar ordinary two the connected--\'etale sequence of
\(F[2]\) splits integrally because the generic section extends
by properness. Both Kummer coordinates are unit characters by
flat Kummer theory and unramifiedness on the \'etale side.
Retain unit scalar characters (remove the class of 2), add the
mark, charge three divided rows and add the depth one. The
change is \(-1+1-3+1=-2\), in both global cases.

At a nonscalar ordinary point kill the connected pairing.

This costs at most one dimension. Indeed the Kummer class
  extends over \(\mathbb Z_2\) by good reduction. Its pairing
  with the connected point is the image in the constant étale
  quotient, hence unramified. If this vanishes then the flat
  class comes from \(H^1(\mathbb Z_2,\mu_2)\) by exactness,
  since the unramified character injects into generic cohomology.
  Consequently locally the plane cocycle can be represented by
  \(\theta v\) for a unit character and the connected vector \(v\).

Require unit scalars. At the unramified transvection use
\(-1\) to cancel the remaining diagonal inertia bit. The free
mark then gives a change of at least \(-1-2+1=-2\).
At a ramified transvection the test permits both unit diagonals
and gives \(-1-1=-2\).

In the supersingular case the local Kummer class lifts to
  the crystalline tangent by the lemma. The difference from
  the chosen global lift at 2 can be corrected by a scalar
  character up to conjugacy, by the equivariant splitting.
  The unramified scalar character is already a coboundary in
  the full matrix module. Conjugate infinitesimally by the
  matrix of a three-cycle. It commutes with inertia and gives
  the identity difference at a transposition, which is exactly
  the unramified sign character here. Thus it suffices to
  correct modulo the unramified character. The classes of
  \(-1,2\) span that quotient of the local square-class space.

This costs at most two dimensions. These adjustments at two
do not affect the prescribed odd inertia bits.

\subsection{Multiplicative reduction}

Let \(\chi\) be cyclotomic. Mark an unramified character \(\psi\)
with \(\alpha=\psi(F)\), \(\alpha^2=1\), for arithmetic Frobenius
\(F\). Put \(X(g)=\psi(g)^{-1}\rho(g)-I\). Take
\(g_1,g_2,g_3\in G_{\mathbb Q_2}\) dual modulo two to the Kummer
characters of \(-1,5,2\), respectively. Choose compatible roots
to define the three integral Kummer cocycles in \(\mathbb Z_2(1)\).
Their evaluation matrix is invertible over \(\mathbb Z_2\). Use
linear combinations \(f_i\) giving the identity matrix of evaluations.

These evaluations determine any continuous cocycle with coefficients
in a finite 2-primary module with scalar action \(\chi\). Indeed the
assertion for a binary coefficient is Kummer theory, and a filtration
with binary factors proves injectivity in general. The \(f_i\) give
surjectivity by scalar multiplication. Pass to inverse limits for
complete coefficients. In particular
\(\chi(g)-1=\sum f_i(g)(\chi(g_i)-1)\), by the cocycle identity.

\paragraph{Proposition (The framed sign chart).}

For \(X_i=X(g_i)\) use the three traces \(\chi(g_i)-1\) and all
two-row minors of
\[
                              [X_1\ X_2\ X_3].                           \tag{Mult}
\]
Complete at the given residual matrices and \(\alpha=1\), with the
independent equation \(\alpha^2=1\). This defines a framed local
condition of fixed determinant \(\chi\), flat Cohen--Macaulay of
relative dimension four. At nonscalar residue there are four smooth
coordinates besides the sign. At scalar residue every trace-zero
binary matrix character and every infinitesimal sign are allowed.

\par\noindent\emph{Proof.} Define \(X(g)=\sum f_i(g)X_i\). The minors say
\(\operatorname{adj}(X_i) X_j=0\), hence
\(X_i X_j=(\chi(g_i)-1)X_j\). Therefore
\[
 X(gh)=X(g)+\chi(g)X(h)=X(g)+X(h)+X(g)X(h).
\]
The trace and determinant give \(\det(I+X(g))=\chi(g)\).
This construction is stable under conjugation and recovered from
the representation and mark. It contains every marked triangular
lift with diagonal \((\chi\psi,\psi)\), since after untwisting the
upper entry is a cocycle. In particular it contains the Tate lift,
with the splitting sign at 2.

In a basis starting with the toric point the residual matrices are
\(c(g_i)E_{12}\) for the Kummer character \(c\) of the Tate parameter.
If \(c\ne0\) a unit second-column entry determines the common image
line by its slope. In the basis obtained by a lower unitriangular
shear all lower rows vanish, the first diagonal entries are prescribed
and the three upper entries are free. This works over Artin rings.
If \(c=0\), modulo two all traces vanish. The generic two-by-six cone
has relative dimension seven and is Cohen--Macaulay by the
explicit free basis of Section~\ref{functional}. The three trace equations cut its special fibre to dimension
four. Away from the origin choose the common image line in
\(\mathbb P^1\), then each trace-zero matrix with image there is
one free multiple of a map from the quotient to the line. This
homogeneous dimension count holds at the vertex. Thus two and the
three traces form a regular sequence, and adjoining the monic sign
preserves flatness and dimension. There is no linear minor condition
at the vertex. \(\square\)

If \(n_2\) is odd, \(c\) is ramified. For even \(n_2\) the unit
square class can be ramified, unramified nonzero, or trivial.
All three cases are covered by (Mult). Over characteristic zero a
nonzero trace supplies a pivot and the representation is an
unramified sign twist of an extension of \(1\) by \(\chi\).
At scalar residue the elliptic entry ideal in (Mult) is exactly \((2)\).
Indeed all entries are even and \(\chi(g_1)=-1\bmod4\) by its action
on \(i\).

In the strict case let \(v\) be the toric vector. Write \(\bar\rho=I+cN_v\). By the imposed test, \(Z\) on
this group is \(D I+\theta N_v\), with \(D=\theta+\lambda_0\)
and \(\theta\) a quadratic character. If \(c=0\), these variations
and an independent sign variation satisfy (Mult). In particular all
\(dX_i\) are upper triangular with equal diagonals.

If \(c\ne0\), introduce the shear variation \(l\) and the sign
variation \(a\). With \(u_{\rm nr}\) the unramified binary
character the only requirement is
\[
                        D=a u_{\rm nr}+l c .                            \tag{Shear}
\]
Indeed conjugation by \(1+\xi l E_{21}\) varies both diagonals
by \(\xi l c\). After removing the shear and untwisting the sign,
the upper variation is a character and the three free upper
coordinates realise it. Explicitly the variation of the upper
entry after both operations is \(\theta+l c\) since \(c^2=c\).
Conversely the pivot recovers the shear.
Equation (Shear) costs at most three dimensions, the whole local
character dimension. Even when \(c=u_{\rm nr}\), the two variables
here introduce no spurious tangent. The sign is marked and once
it is given the shear is determined.

Hence for nonscalar residue the change is at least
\(-\nu+2-3=-1-\nu\).

If \(c=0\), divide \emph{all five} dyadic pivot rows by two as well.
To see the effect on the preceding subspace use a Tate basis, in
which the elliptic matrices have zero bottom row. The top left
entry of \(X_1\) is \(\chi(g_1)-1\), of valuation one, so this is a
pivot without row changes. If \(2w_i\) are the six top entries,
\(w_1\) a unit, and \(dY_i\) the bottom variations in column order,
the divided rows are
\[
                      w_1 dY_i-w_i dY_1,\qquad 2\le i\le6.
\]
On the constructed subspace \(dY_1=dY_3=dY_5=0\), the three
lower left entries. At most three new conditions remain.

The change is now at least \(-\nu+1-3+1=-1-\nu\)
by the free mark and the pivot depth. For cyclic cubic image
we imposed only a unit pairing. The divided rows cost at most
four.

Here \(dY_5=0\) on our subspace because the lower left entry on
the generator dual to 2 is the valuation bit of the pairing with
the toric point. Also \(w_5=0\bmod2\), since that generator fixes
\(i=\sqrt{-1}\) and its cyclotomic difference is divisible by four.
These ranks are basis independent. The span of the divided pivot
rows is the span of all minor differentials divided by the common
entry depth, by elimination with a minimum-depth pivot.

Thus the change in this case is at least \(1-4+1=-2\).
This completes the semistable calculation.

\section{Which local representations occur}\label{types}
We turn to additive two after the possible twist. In the rest
of the local argument \(E\) denotes the curve being deformed,
\(n\) its conductor exponent at two and \(e\) the order of inertia
on an auxiliary Tate module for potentially good reduction. We
write \(U,R,C\) locally for unramified quadratic, ramified
quadratic and unramified cubic image respectively. We use only
the inclusions in the following table.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lll}\toprule
\(e\) & \(n\) & \(G_2\) \\
\midrule
1 & 0 & \(1,U,R,S_3\) \\
2 & 4, 6 & \(1,U,R,S_3\) \\
3 & 2 & \(U,R,C,S_3\) \\
6 & 4, 6 & \(U,R,C,S_3\) \\
8 & 5, 6 & \(1,U,R,S_3\) \\
24 & 3, 4, 6 & \(1,U,R,C,S_3\) \\
24 & 7 & \(R\) \\
4, 8 & 8 & \(R\) \\
\bottomrule\end{tabular}\end{center}

\par\noindent\emph{Proof.} The conductor and twist inputs are
Dembélé--Freitas--Voight (DFV), Main Theorem, \S\S6.4--7 and Theorem 7.1.2~\cite{r2908}.
It suffices to find one member of each quadratic twist family.
Two-division is unchanged under twisting, even at exceptional \(j\).
Bases of exponent \(0,2,3,5\) have respectively \(e=1,3,24,8\).
Twist by \(-1\) and by \(\pm2\). The exponents become \(4,6\)
respectively, except that at 5 the unit twist stays at 5. This
also follows from the single upper break of an irreducible
ramified Weil representation, which is \(n/2-1\), compared with
the quadratic breaks 1 and 2. At 2 tame cubic inertia acquires
order six, and at 3 and 5 the projective images are unchanged
with the same inertia orders 24 and 8. The central double covers
do not split over \(A_4\) or the Klein four group inside
\({\rm SL}_2\), which has only one involution. An unramified twist
does not affect the table.

We use Cremona, Chapter III, \S3.2, steps 4--81~\cite{r1746}
for Tate's algorithm. All valuations below have \(v(2)=1\).
Complete the square and take a monic cubic with roots \(r_i\).
Over their splitting field the change to Legendre form has
\(\lambda=(r_3-r_1)/(r_2-r_1)\) and an overall quadratic twist.
Thus
\[
 j=2^8(\lambda^2-\lambda+1)^3/(\lambda^2(1-\lambda)^2).
\]
When one pair is closer by \(t>0\), take that pair in the
numerator. Then \(v(j)=8-2t\), so \(t\le4\).

\subsection{Unramified two-division}

Scale and translate so that the minimum root distance valuation is
zero, allowing a rational quadratic twist. Indeed a common dilation
of roots by a power of 2 is such a twist up to isomorphism, and
subtracting the mean makes all roots integral since 3 is a unit.
The residue field in the split case is binary, so a closest pair
is forced. For \(C\) the distances are equal by transitivity.
There is no ramified cyclic cubic over \(\mathbf Q_2\), since a
tame Frobenius squares a generator.

In the equidistant case the depressed cubic is \(x^3+Ax+B\)
with separable reduction, so \(B\) is odd. Its discriminant as
an elliptic equation has valuation 4. Even \(A\) gives \(U\),
odd \(A\) gives \(C\). Choose the sign of \(B\) by twisting so
\(B\equiv1\bmod4\) for even \(A\), \(A+B\equiv0\bmod4\) for
odd \(A\). Move the singular point \((0,1)\) or \((1,1)\)
respectively to the origin. Now \(4\mid a_6,\ v(b_6)=2\).
For even \(A\), \(b_8=-A^2\), and for odd \(A\),
\(b_8=12(1+A+B)-(3+A)^2\). Steps 24--27 give

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lllll}\toprule
\(A\bmod4\) & 0 & 1 & 2 & 3 \\
\midrule
Kodaira & IV & III & III & IV \\
\(n\) & 2 & 3 & 3 & 2 \\
\bottomrule\end{tabular}\end{center}

In the unequal case the isolated root is rational. Write the
pair as \(z\pm2^{t-1}\sqrt d\) with \(d=1\) or \(5\) and
\(z\in\mathbf Z_2\), since the minimum distance valuation is zero
and \(t\ge1\). These choices give split and \(U\) respectively.
The elliptic discriminant has valuation \(4+2t\).

\smallskip\noindent\(\bullet\)\ At \(t=1\) translate to \(f=(x+a)(x^2-d)\) with \(a\) even.
  After translating \(x\) by 1, the constant is divisible by 4
  and the linear coefficient is 2 modulo 4. Thus \(v(b_8)=2\)
  and III gives \(n=5\).

\smallskip\noindent\(\bullet\)\ At \(2\le t\le4\) translate the pair to
  \(2^{t-1}(-1\pm\sqrt d)\). Write
  \(f=(x+a)(x^2+b x+c)\), with \(v(b)=t,\ v(c)\ge2t\).
  The isolated root is odd. Change signs of all roots if needed
  so \(a\equiv1\bmod4\). Replacing \(y\) by \(y+x\) gives
  \(a_1=2,\ 4\mid a_2,\ a_3=0,\ v(a_4)=t,\ v(a_6)\ge2t\).
  At \(t=2\) the auxiliary cubic is \(T^3+T\). Translating
  \(x\) by 2 gives \(a_3=4,\ 16\mid a_6\), so the first
  quadratic separates, giving \(I_1^*\) and \(n=3\).
  At \(t=3\) the cubic is \(T^3\) and step 77 gives III$^*$
  and \(n=3\). At \(t=4\) scale by 2 to good reduction.

These models exist for both \(d\), with \(a=0\) in the first
case and \(a=1\) in the second. The same calculation for \(t>4\)
gives multiplicative reduction after scaling, since the new
\(a_1\) is odd. Equidistance implies \(v(j)\ge8\). This proves
also the cyclic assertion for potentially multiplicative reduction
by the special twist conductor formula.

\subsection{Ramified two-division and realization}

With ramified irreducible cubic the image is \(S_3\). Depress the
cubic. The conjugate roots have one valuation, necessarily
nonintegral. Otherwise scale them to units. Their residues agree
since the cubic field is totally ramified, contradicting trace
zero. Normalize to \(v(B)=1\) or 2 by a twist. Then
\(v(A)\ge\lceil2v(B)/3\rceil\).

\smallskip\noindent\(\bullet\)\ If \(v(B)=1\), twist by 2 to \(v(B')=4,\ v(A')\ge3\),
  and arrange \(B'/16\equiv1\bmod4\) by a sign. The discriminant
  has valuation 12. Replacing \(y\) by \(y+4\) gives III$^*$ at
  \(v(A')=3\) by step 77 and allows scaling to good reduction
  at \(v(A')\ge4\).

\smallskip\noindent\(\bullet\)\ If \(v(B)=2\), arrange \(B/4\equiv1\bmod4\). The discriminant
  has valuation 8. Replacing \(y\) by \(y+2\) gives \(a_3=4\)
  and \(16\mid a_6\). For \(v(A)=2\) the auxiliary cubic is
  \(T^3+T\) and translation by 2 gives \(I_1^*\) as above.
  For \(v(A)\ge3\) it is \(T^3\) and step 70 gives IV$^*$.
  The exponents are 3 and 2, respectively.

All choices occur by taking the indicated valuations, since the
fractional root valuation forces irreducibility. This exhausts
everything except \(R\) by the subgroup list of \(S_3\). In
particular DFV's realizations in \S\S6.7 and 7.3 at 7 and 8 must
have ramified quadratic image.

\subsection{Cubic inertia}

Use Dembélé--Freitas--Voight, Table 1, Theorem 6.1.4 and \S6.6~\cite{r2908}.
At conductor exponent two the inertia characters are the two
nontrivial cubic characters, and monodromy is zero. Frobenius swaps
the lines. With determinant value \(d\) at the chosen Frobenius its
matrix in a suitable eigenbasis is
\(\left(\begin{smallmatrix}0&-d\\1&0\end{smallmatrix}\right)\).
Thus in the weight-two convention with determinant value 2 its
square is \(-2I\). This fixes the whole WD representation, including
the unramified ambiguity. In particular every potentially crystalline
lift here is absolutely irreducible, since a stable line would give a
WD line. With trivial central character the conductor new line
transports to the invariants of \(K(1)\), the kernel of reduction of
\(K=\mathrm{GL}_2(\mathbf Z_2)\). Indeed conjugating \(K_0(4)\) by
\(\operatorname{diag}(2,1)\) gives precisely \(K(1)\). By CNS \S3.1~\cite{r1757}
the space is one-dimensional, with no Iwahori invariants by
minimality. Indeed scalar units enlarge their \(K_1\) to \(K_0\)
and act trivially. This gives the sign of
\(\mathrm{GL}_2(\mathbf F_2)\simeq S_3\).

Here is a short way to classify the residual possibilities. Put
\(\pi^3=2\). The curve has good reduction over \(\mathbf Q_2(\pi)\)
by the inertia criterion, since its inertial kernel cuts out the
unique tame cubic extension over the maximal unramified field.
A minimal equation over \(\mathbf Q_2\) can be chosen with
\(v_2(a_i)\ge ik/3\), where \(v_2(\Delta)=4k,\ k=1,2\).
Indeed the scale to a good equation has \(\pi\)-valuation \(k\)
by the discriminant transformation. Take scale \(\pi^k\) by a unit
change. Write the change as
\(x=\pi^{2k}x'+r,\ y=\pi^{3k}y'+s\pi^{2k}x'+t\).
Over the
Galois closure any two conjugate good equations are related by an
integral change with unit scale. Thus differences of \(r,s\) have
valuations at least \(2k,k\) in \(\pi\), and
\(t'-t-s(r'-r)\) has valuation at least \(3k\) for conjugate
translations. Average the three triples over the cubic embeddings.
The same inequalities hold relative to the average by linearity,
so it still gives a good equation. Its translations are rational
and integral. To see integrality directly, a negative valuation of
\(s\) forces \(v(r)=2v(s)\) from the transformed \(a_2\), then
\(v(t)=3v(s)\) from \(a_6\). In the \(a_4\) formula the term
\(3r^2\) has strictly lowest valuation (including against \(2st\)),
which is impossible. Integral \(s\) forces integral \(r,t\) in
turn. This gives the claimed bounds before scaling. Minimality
excludes \(k\ge3\).

Write the resulting completed square as
\(y^2=x^3+C x^2+D x+B_0\), with \(s_0=a_1/2,\ t_0=a_3/2\),
\(C=a_2+s_0^2,\ D=a_4+2s_0t_0,\ B_0=a_6+t_0^2\).
Good reduction after scaling forces \(a_3/\pi^{3k}\) a unit since
the scaled \(a_1\) vanishes in the residue field and the reduction
would otherwise be singular. Thus \(v_2(t_0)=k-1\).
Depress the cubic to \(f=x^3+Ax+B\) by translating by \(-C/3\).

\smallskip\noindent\(\bullet\)\ For \(k=1\), \(B\equiv1\bmod4\) and \(A\equiv0,3\bmod4\)
  for \(s_0\) even, odd respectively. The two separable cubics
  modulo two give respectively unramified \(C_2,C_3\).

\smallskip\noindent\(\bullet\)\ For \(k=2\) and \(s_0\) even, \(8\mid A,\ B\equiv4\bmod16\).
  The root \(r\) over \(L=\mathbf Q_2(\pi)\) has
  \(r=-\pi^2(1+O(\pi^5))\) by substitution and Hensel. This is
  the \(S_3\) case. For odd \(s_0\), before depressing,
  \(C\equiv1\bmod4,\ D\equiv4\bmod8,\ B_0\equiv4\bmod16\).
  There is a simple unit root. The other roots have valuation one
  and cannot be unramified. Substituting \(x=2z\) and dividing by
  four forces \(z\equiv1\bmod2\) over an unramified ring, but then
  the result is 2 modulo four. This gives ramified \(C_2\).

\subsection{Fixing the Weil extension}\label{weiltraces}

Take \(O\) a sufficiently large finite unramified extension of
\(\mathbf Z_2\), residue field \(k_0\). Use fixed cyclotomic determinant
and weights \(0,1\). Use the reduced flat framed potentially crystalline
closure \(D\) at the actual residual representation. Fix the inertial
type of \(E\). If inertia is irreducible fix also the Weil extension
of \(E\) and set \(h=1\). Otherwise put \(h=0\). For \(h=1\) the
\emph{global} problem uses
\[
        D[a]/(a^2-1),\qquad \rho(g)\longmapsto a^{\nu(g)}\rho(g)
                                                                  \tag{Sign}
\]
with \(\nu\) unramified parity. There are exactly two extensions
since an inertia intertwiner is scalar and determinant is fixed.
They are distinct. For \(h=0\) use \(D\) itself. The unramified
quadratic twist fixes the induced representation at defect four
and preserves the whole principal series condition there.

First allow the determinant to vary. Kisin's Corollary 2.7.7
and Theorem 3.3.8~\cite{Kis08} characterize the potentially
crystalline quotient on finite coefficient algebras and give
formal smoothness of its entire framed generic fibre. The framed
statement applies also at scalar residue. Here \(K=\Q_2\), \(d=2\)
and the two Hodge weights are distinct, so the flag contributes one
dimension and the total is \(2^2+1=5\).

At each coefficient point the determinant divided by the
cyclotomic character is crystalline of weight zero, hence
unramified. Indeed the quotient has trivial inertial type,
and its filtered line is that of the unramified character with
the given unit Frobenius. Thus inertia has the prescribed
determinant on the whole generic fibre by reducedness and
density of coefficient points. At a fixed-determinant point
the ratio on Artin lifts therefore varies just by its Frobenius
value. This has a unique square root reducing to 1 in
characteristic zero. Untwisting by this unramified character
splits off one formal disk. The fixed-determinant completions
are formally smooth of dimension four. We take no square roots
over the integral ring.

\paragraph{One trace separates the signs.}
Let \(A\) be this generic ring before selecting an extension.
Choose a finite Galois extension \(L/\Q_2\) killing the inertial
type on \(I_L\), with maximal unramified subfield \(L_0\).
Kisin's Theorem 2.5.5(2), Proposition 2.7.2 and the proof
of Theorem 2.7.6~\cite{Kis08}, applied over \(L\), give a
rank-two projective module over \(L_0\otimes_{\Q_2}A\)
with commuting semilinear Frobenius \(\varphi\) and Galois
descent action. It specializes to the period module in Kisin's
dual convention. For a lift \(w\) of geometric Frobenius,
\[
                     U_w=w\varphi
\]
is linear since the two actions on \(L_0\) cancel. It gives the
Weil operator in that convention. Its trace lies in \(A\)
since it commutes with \(\varphi\), and the same holds for
\(U_{iw}=i U_w\) for any inertia element \(i\).

For absolutely irreducible inertia the matrices of inertia
span the matrix algebra over a splitting field. Since \(U_w\)
is invertible, the trace pairing gives an \(i\) for which
\(t=\tr U_{iw}\) has nonzero value \(t_E\) at the elliptic
point. The only possible values are \(t_E,-t_E\), by the two
extensions above. Thus \(t^2=t_E^2\) by reducedness and density.
The idempotents \((1\pm t/t_E)/2\) separate the two generic
loci. The elliptic value is defined over the ground field by
specialization, so no splitting field remains in the formula.
If we change the residual completion while keeping the same
two extensions, we can still use this reference value \(t_E\).
It depends only on the chosen Weil representation.
These rings are equidimensional by flatness and the generic dimensions.

The unramified sign in this construction is distinct from the
quadratic character used to replace \(E\) by \(F\) globally.
The latter is used only for the degree comparison. Quadratic
twists of a dyadic chart are transported locally, preserving
its conjugation action and cocycle coordinates.

\section{Two compact types and a trace parameter}\label{compact}
The same two-dimensional calculation will give the trace disk
for cubic inertia and for each sign at conductor eight. We
first find the rank by counting spherical vectors modulo two.
The rank leaves room for just one irreducible trace at a given
parameter. An elliptic curve in each block then supplies enough
points to determine the whole disk. The lattice this gives need
not be the elliptic lattice. We change it only after identifying
the disk.

Work with cyclotomic determinant and trivial central character,
the integral block we will use again in Section~\ref{finite}.
Use the block of the residual semisimplification and coefficients
\(O\) unramified, splitting the residual characters and simples,
with residue field \(k_0\). For the scalar block take just the
Steinberg projective \(P'\), for the other blocks take the entire
basic projective generator \(P'\). Let
\[
 C_\sigma=(P'\otimes_O\sigma)_K,\qquad \sigma=\mathrm{sph},\ \mathrm{sgn},
\]
with closed coinvariants, where \(\mathrm{sph}\) denotes the
trivial representation. We use Pašk\=unas--Tung (PT), \S\S4.1--2,
4.4, 5.2, Propositions 4.18, 6.6, 6.9, 6.11, Theorem 6.3 and (20)~\cite{r2847}.
In particular these modules are \(O\)-torsion free by compact
projectivity on restriction to \(K\) with central character (PT
\S5.2, following (17), or lift maps to the discrete dual through
multiplication by 2). They agree modulo 2 as modules for the
endomorphism ring, including the central pseudodeformation action.

Here are the actions and duals used in the pairing. Set
\(E'=\operatorname{End}(P')\), acting on the left on \(C_\sigma\).
For a stable Banach lattice \(\Theta\) its compact dual
\(\Theta^d\) has contragredient group action, and
\(\operatorname{Hom}(P',\Theta^d)\) is a right \(E'\)-module
by precomposition. Write \(R^{\rm ps}\) for the fixed-determinant
local pseudo ring and \(d=2\) in the supersingular block,
\(d=1\) otherwise. PT Proposition 4.18 and Theorem 6.3 give
a surjection of \(R^{\rm ps}\)-algebras
\[
  R^{\rm ps}[[G_{\mathbf Q_2}]]/J
       \longrightarrow M_d((E')^{\rm op}).                      \tag{CH}
\]
Here \(J\) imposes Cayley--Hamilton for the universal trace
and determinant \(\chi\). Indeed our \(P'\) is PT's \(P'_{\mathfrak B}\),
the sum over the noncharacter simples. By the proof of
Proposition 4.18 its modified Colmez module is free of rank
\(d\) as a left \(E'\)-module. The target of Theorem 6.3 is
the algebra of endomorphisms commuting with that left action,
which explains the opposite ring. On this module Proposition
6.6 identifies the central action of \(T^{\rm ps}(g)\) with
\(g+\chi(g)g^{-1}\), exactly the trace relation in (CH).
In particular if \(U\) is a left \(E'\)-module free over a
commuting coefficient ring \(B\), then (CH) acts on \(d\) copies
of \(\operatorname{Hom}_B(U,B)\). Precomposition with a left
endomorphism gives the opposite action, without inverting
Galois elements.

For a weight-two lift \(V\) with irreducible Weil parameter,
PT Propositions 6.9 and 6.11 and
Colmez--Dospinescu--Pašk\=unas (CDP), Theorems 1.1 and 1.3
and Corollary 1.2~\cite{r2851} give the nonordinary completion
\(\Pi\) at its central trace. Both correspondences send a
uniformizer to geometric Frobenius under reciprocity.
Indeed PT \S4.4 dualizes the Galois representation of CDP and
twists by \(\zeta\chi\) for central character \(\zeta\).
This gives back the representation by the determinant pairing
since its determinant is \(\zeta\chi\). Here \(\zeta=1\),
and CDP's filtration jumps \(0,-1\) give \(a=0,k=1\), hence
trivial algebraic factor. In comparing with Section~\ref{weiltraces}
one dualizes the period module there. This commutes with the
unramified sign twist. We label signs by the smooth induction
for this convention.

\paragraph{Which character survives on the compact dual?}
Here is an order check that will also work on the short
coefficient rings in Section~\ref{weighttwo}. Let \(\theta\) be a continuous
Galois character, hence of compact image. In geometric
reciprocity and upper unnormalised induction we have
\[
  \Pi=\operatorname{Ind}^{\rm cont}_B(\theta^{-1},\theta)
       \quad\Longrightarrow\quad
  \check{\mathbf V}(\Pi)=\theta^{-1}.                          \tag{Dual}
\]
The right side denotes a free line. Allow coefficients
\(K'[s]/s^n\) for a finite coefficient field extension \(K'\),
viewing \(\Pi\) over \(K'\). This order agrees with PT \S4.4
on reduction. In the notation \((\psi_1,\psi_2\varepsilon^{-1})\)
of PT Proposition 6.9 the modified character is \(\psi_1\).
The \(\psi_2\) printed in its proof on p.~28 is the
\emph{unmodified} character. The asserted central trace
\(\psi_1+\psi_2\) is unaffected.

To verify (Dual) directly, rescale \(s\) so the character
takes integral unit values, possible by compactness, and
reduce into \(C=(O_{K'}/\pi^m)[s]/s^n\). The compact picture
reduces onto the smooth induction over \(C\).
Use the duality on \(C\) given by the coefficient of \(s^{n-1}\)
divided by \(\pi^m\) modulo \(O_{K'}\). In the chart
\(\left(\begin{smallmatrix}0&1\\-1&z\end{smallmatrix}\right)\)
the action is
\[
  \begin{pmatrix}a&b\\0&1\end{pmatrix} f(z)
           =\theta(a)f((z-b)/a).
\]
Thus on dual measures it is pushforward by \(z\mapsto az+b\)
times \(\theta(a)^{-1}\).

We spell out why measures on \(\Z_2\) compute the whole
module. In Colmez \cite[Theorem III.3.1 and \S IV.1]{r2850}
choose a finite generating submodule \(W\) giving a standard
presentation at this depth. Put \(X\) equal to translation
by one minus the identity. His \(D_W^+\) consists of
functionals killing the translates of \(W\) for
\(a=2^i,\ b+2^i\Z_2\not\subseteq\Z_2\). Restricted to
\(\Z_2\) these translates have a common level of constancy.
For \(i\le0\) this follows from a common upper unipotent
stabilizer of \(W\). For \(i>0\) we have \(b\notin\Z_2\).
Then \(y=(z-b)/2^i\) lies outside the unit disk, and changing
\(z\) by \(2^r\Z_2\) changes \(y\) by a factor in
\(1+2^r\Z_2\). Use the other chart, where the value is
\(\theta(y)^2\) times a locally constant function of \(1/y\).

Consequently \(D_W^+\) contains \(X^M C[[X]]\) of disk
measures for large \(M\), since \(X\) is nilpotent on
functions of a fixed level at finite depth. Here the Dirac
mass at zero generates the measure module over the completed
translation algebra \(C[[X]]\). Inverting \(X\) gives an injection of \(C[[X]][1/X]\) into Colmez's
\(D(\Pi\bmod\pi^m)\). It is onto by length. Filter \(C\)
by a composition series of ideals and use exactness of
induction in the compact picture and \cite[Theorem IV.2.13 and Proposition IV.4.17]{r2850}.
Each residual induction contributes one, even when reducible.
The identifications respect change of depth by restriction
of measures to the submodule embedded by multiplication by
\(\pi\), using a common larger \(W\) as in Corollary III.1.15
and Remark IV.1.6 of the same source.

Frobenius and units on this module are therefore twisted by
\(\theta^{-1}\), by the pushforward formula with \(a=2\)
and \(a\in\Z_2^\times\). This gives the Galois character
\(\theta^{-1}\) by \cite[Theorem I.3.1]{r2850}. Indeed a
Frobenius-fixed basis is obtained by multiplying the Dirac
basis by an unramified unit \(z\) with
\(\varphi(z)=\theta(2)z\) in
\(W(\overline{\mathbf F}_2)\otimes_{\Z_2} C\).
Modulo the maximal ideal of \(C\), cycle through the residue
embeddings and solve one nonzero power equation. Lift through
successive layers by the surjectivity of \(x\mapsto x^q-x\)
over the algebraic closure, \(q\) the residue size.
Geometric Frobenius over \(2\) acts by \(\theta(2)^{-1}\).
Colmez takes the Tate dual, giving \(\varepsilon\theta\).
PT \S\S4.4--5 dualizes again and twists by \(\varepsilon\).
Passing to the limit and inverting two proves (Dual).

For use with (CH), when \(d=1\) this is exactly the action on
\(\operatorname{Hom}(P',\Theta^d)[1/2]\). Indeed the evaluation
from the Hom tensored over \(E'\) with \(P'\) has kernel and
cokernel killed by the noncharacter idempotent, hence killed
by the modified functor. Now tensor with its free rank-one
value on \(P'\) as in PT Proposition 4.10 and the proof of
Proposition 4.18.

\paragraph{From a filtered line to an inducing character.}
We need the same calculation twice, for spherical vectors
here and for classical forms in Section~\ref{finite}.
Write \(\varepsilon=\chi=x|\cdot|\) under geometric reciprocity,
with \(x\) the identity character. Take a two-dimensional
representation \(V\) of determinant \(\varepsilon\), crystalline
over a cyclotomic extension, with filtration jumps \(-j-1,j\)
for \(j\ge0\). Use covariant periods. Let \(\alpha,\beta\)
be its two smooth Weil characters after semisimplification,
so \(\alpha\beta=|\cdot|\). We treat distinct inertia characters,
and also the crystalline case at \(j=0\) with both slopes
strictly between \(-1\) and zero.

For a stable period line of character \(\eta\) and filtration
jump \(h\), the corresponding Robba module is
\(\mathcal R(\eta x^{-h})\). Importantly this holds even
when the line is not admissible. Use Berger's exact equivalence
on filtered modules and its identification on representations
\cite[Theorems II.2.6, III.2.4 and V.2.3]{BerFil}, carrying
along the coefficient action. Indeed the cyclotomic extension
is totally ramified. In a period basis \(e\) Frobenius acts
by \(\eta(2)\) and descent by \(\eta\) on units. With
\(t=\log(1+X)\), the filtration-zero lattice at each sufficiently
high cyclotomic level has basis \(t^{-h}e\). This gives the
Robba basis by uniqueness in \cite[Theorem II.1.2 and
Definitions II.2.2--4]{BerFil}, since localization rescales
\(t\) by a nonzero constant and we already have equality
after inverting \(t\). Frobenius on \(t\) multiplies by two,
and a unit acts by itself.

Each slope lies in \([-j-1,j]\) by weak admissibility and
their sum is \(-1\). Order the characters with \(\beta\)
of smaller slope, breaking ties arbitrarily. Its line has
the lower jump, and the quotient the upper one. This includes
a repeated root, using an eigenline. Thus exactness gives
a Robba submodule and quotient of characters
\[
  \delta_1=\beta x^{j+1},\qquad \delta_2=\alpha x^{-j},
  \qquad \delta_1\delta_2=\varepsilon .                      \tag{Order}
\]
Consider upper unnormalised smooth induction of
\((\alpha,\beta|\cdot|^{-1})\) tensored with
\(\operatorname{Sym}^{2j}\det^{-j}\). This is the polynomial
part of the analytic induction of
\((\delta_2,\delta_1\varepsilon^{-1})\) in CDP \S3.3.3.
Indeed evaluation on the bottom row contributes \(a^{-j}d^j\)
on the diagonal. On the lower unipotent chart these are
locally polynomials of degree at most \(2j\), by expansion
on small disks. They exhaust the locally algebraic vectors
since translation forces local polynomials and the opposite
operator \(2jz-z^2\partial_z\) bounds their degree.

In the interior \(V\) is absolutely irreducible, since
a Galois line would have slope equal to its jump.
The Robba extension is nonsplit by full faithfulness.
A filtered splitting would give a stable line of jump \(j\).
Now
\[
 0<v_2(\delta_1(2))<2j+1,\qquad
 \delta_1/\delta_2=x^{2j+1}\beta/\alpha .
\]
This ratio is neither \(x^{-i}\) nor \(\varepsilon x^i\)
for \(i\ge0\), since \(\beta/\alpha\ne|\cdot|\).
Thus the extension space is one-dimensional by CDP \S3.3.1.
This identifies the module of \(V\) with \(\Delta(s)\) for
\(s=(\delta_1,\delta_2,\infty)\in S_*^{\rm cris}\).
By CDP Propositions 3.3, 3.15 and Theorem 3.23(a)
the universal unitary completion is \(\Pi(s)\) with parameter
\(V\), using the determinant pairing above. The theorem
includes the exceptional case \(\alpha=\beta\). Only the
special ratio \(\beta/\alpha=|\cdot|\) is excluded.
PT Proposition 6.9(2) therefore gives the trace of \(V\).

At the endpoint the first line is admissible and
\(V^{\rm ss}=\delta_1\oplus\delta_2\). Both characters are
unitary. The completion is continuous induction of the same
pair \((\delta_2,\delta_1\varepsilon^{-1})\). Indeed polynomial
sections are dense. Partition a section of norm at most one
into polynomial pieces on disks, using the Weyl translate
at infinity. Translation and dilation carry each piece
isometrically to a section on \(\Z_2\). Interpolation at
\(0,\ldots,2j\) bounds all coefficients by one fixed constant.
Thus the unit ball lies in a fixed multiple of the integral
group span of these monomials supported on \(\Z_2\).
Every equivariant map into a unitary Banach space extends.
The inducing characters differ on units, so the induction
is absolutely irreducible by the proof of PT Proposition 6.9.
By (Dual) and (CH) its central trace is again that of \(V\).

\paragraph{The lattice pairing.}
Return to weight two. For either nonordinary completion
above there is a nonzero
equivariant map \(f:P'\to\Theta^d\) for a
lattice in \(\Pi\). Over a finite coefficient extension extend
\(P'\) by scalars and take the dual over the new DVR.
Projectivity and the Hom formula persist by adjunction,
with the extended envelope detected on its simple cosocle. Indeed
the full generator detects it by PT (20). If the Steinberg
summand alone missed it in the scalar block, exactness and
projectivity would leave only character factors in every
finite-length quotient of the compact lattice. Their modified
Colmez functor vanishes by PT \S4.4, contradicting
\(\check{\mathbf V}(\Pi)=V\). For any compact type lattice
\(L\) in the smooth representation, scale its embedding
\(i:L\to\Theta\) and use
\[
                       p\otimes l\longmapsto f(p)(i(l)).
\]
This pairing descends to diagonal coinvariants, kills the
central character relations by precomposition, and is nonzero
since the annihilator of the image of \(f\) in \(\Pi\) is a
proper closed invariant subspace. This proves
nonvanishing for the permutation sign at cubic inertia
and for the spherical vector at crystalline points of
interior slopes in weight two.

\subsection{Spherical calculation}

Let \(T\) act on \(C_{\rm sph}\) by the transpose of the usual spherical
double coset on invariants, the sum over the three neighbours.
Modulo 2 the dual consists of the \(K\)-fixed vectors of the
injective envelope killed by 2. Each lies in a finite-length smooth
subobject with finite-dimensional invariants, so \(T\) acts locally
finitely. For any eigenvalue \(a\), the kernel of \(T-a\) there is
computed by Hom from
\(\mathrm{c\!-\!Ind}_{KZ}^G1/(T-a)\), by reciprocity, into that
injective envelope. Here \(G=\mathrm{GL}_2(\mathbf Q_2)\), \(Z\)
its centre. Use Colmez, Theorem III.3.2, Remark III.3.4 and
Proposition III.3.5~\cite{r2850}
for the Barthel--Livné and Breuil classification, and PT \S4.1.
At \(a=0\) the quotient is the supersingular simple, at 1 it has
one character and one Steinberg, and at other nonzero values it
is the principal series with unramified values \(a,a^{-1}\) in
one order. Thus for our chosen projectives the kernel has dimension
one for each relevant eigenvalue and zero otherwise. The same
calculation for the \(j\)-th power has dimension \(j\) by exactness,
since \(T-a\) on compact induction is injective by the outermost
sphere in the tree. These generalized eigenspaces exhaust the dual
after splitting, so \(C_{\rm sph}/2\) is free of rank one over each relevant
\(k_0[[T-a]]\), taking the direct sum for two distinct roots.

This description lifts integrally. For each relevant root
let \(\tilde a\) be its Teichmüller lift. Powers of
\(\prod_a(T-\tilde a)\) kill each vector of the discrete dual,
first on the part killed by two, then by induction on its
order. Thus \(C_{\rm sph}\) is a module over the completion of \(O[T]\)
at two and this product, namely \(\prod_a O[[T-\tilde a]]\).
Lift the generator on each branch. Compact Nakayama gives
surjectivity, and a relation would be divisible successively
by every power of two by torsion freeness. Each branch is
therefore free of rank one. The action of \(E'\) commutes
with \(T\) and so is by scalars on each branch.

\paragraph{Two curves determine the supersingular disk.}
Here the only residual root is zero. Let \(D\) be the reduced
flat unframed crystalline closure. At any coefficient point
both covariant slopes are strictly between \(-1\) and zero.
Indeed an endpoint would give a Galois line by admissibility,
impossible by residual irreducibility. Apply (Order) with \(j=0\).
On the constant spherical vector the two upper triangular
representatives with diagonal \((2,1)\) each contribute
\(\alpha(2)\), and the one with diagonal \((1,2)\) contributes
\(2\beta(2)\). Thus the pairing evaluates central series at
\[
             T=2(\alpha(2)+\beta(2))
               =\alpha(2)^{-1}+\beta(2)^{-1}.                \tag{Sat}
\]
This is exactly the Frobenius trace on the dual periods of
Section~\ref{weiltraces}, even at a repeated root.

For \(E_0,E_1\) of Section~\ref{good} the arguments are
\(0,-2\) by point counting. At these arguments the central
trace series for the element with \(\xi Z_{21}=1\) takes
values distinct modulo four. Thus its linear coefficient
is a unit and \(R^{\rm ps}\to O[[T]]\) is onto by formal
inversion. Traces also generate \(D\). Indeed four group
elements giving a residual matrix basis lift to a basis.
The trace pairing gives coordinates and multiplication from
traces of products. Equal traces thus give conjugate lifts
by lifting matrix units, with scalar reduction of the
intertwiner. Apply this to tangent vectors.
By (Sat) the kernel of the spherical action vanishes at
every crystalline point. Hence \(O[[T]]\) surjects onto \(D\).

To see injectivity take any \(a\in2\Z_2\). Use a crystalline
filtered module over \(\Q_2\) of jumps \(-1,0\) with Frobenius
polynomial \(X^2-(a/2)X+1/2\). Both slopes are \(-1/2\),
so no rational line is stable. Any filtration line gives
weak admissibility. Berger \cite[Theorem V.2.1]{BerFil}
gives a crystalline representation, of determinant
\(\varepsilon\) by the filtered determinant. By (Order) it
has a spherical vector of eigenvalue \(a\) in its completion.
Scale this vector to have nonzero reduction. It generates
a nonzero quotient of \(\mathrm{c\!-\!Ind}_{KZ}^G1/(T)\)
there, hence the supersingular simple itself. Thus PT (19)
and Proposition 6.9 put the representation in our residual
block. Residual absolute irreducibility identifies the
residual representation from its trace. This gives points
of \(D\) at infinitely many arguments, proving injectivity
by Weierstrass preparation. In particular
\(C_{\mathrm{sgn}}/2=C_{\rm sph}/2\) as central modules on this
entire special fibre. The operator \(T_2\) needed in
Section~\ref{generic} is the integral coordinate \(T\) itself.

\paragraph{Ordinary spherical lines.}

For each nonzero root we can read the central action from
ordinary principal series. Take \(u\in O^\times\) reducing to
\(a\), with \(u^2\ne1\). Use continuous unnormalised induction
from the upper triangular subgroup, with unramified characters
of values \(u^{-1},u\) at 2 in that order. On the constant
compact-picture vector the spherical sum has eigenvalue
\[
  t_u=u+2u^{-1},\qquad
  \begin{pmatrix}2&j\\0&1\end{pmatrix}\ (j=0,1),\quad
  \begin{pmatrix}1&0\\0&2\end{pmatrix}
\]
by the three displayed right translates. Each of the first
two contributes \(u^{-1}\), and the last contributes \(u\). Since the inducing characters differ,
the representation is absolutely irreducible by the proof of
PT Proposition 6.9(1).
The dual of its integral lattice receives a nonzero map from
\(P'\). Indeed reduction of the lattice gives the corresponding
smooth induction, since locally constant functions on the
projective line lift in the compact picture. Its dual contains
the required simple as a constituent, including the Steinberg
constituent at \(a=1\). Projectivity gives a nonzero map
into the reduced dual and lifts it to the integral dual.
The evaluation pairing above is therefore nonzero on the
spherical vector, even if its reduction vanishes.

Write \(\mu_u\) for the unramified character of value
\(u\) at geometric Frobenius. By (Dual) the action of (CH)
on the functional is \(\mu_u^{-1}\), since precomposition
precomposes the map \(f\) in the pairing. Thus at \(T=t_u\)
the action for \(g\) of geometric degree \(n\) and its
central trace are respectively
\[
             u^{-n},\qquad u^{-n}+\chi(g)u^n.
\]
Both are series in \(u-\tilde a\). Use the residue exponent
on the Teichmüller factor and binomial expansion on principal
units with the two-adic component of \(n\). Substitution
\(T=u+2u^{-1}\) is an isomorphism of disks since \(1-2u^{-2}\)
is a unit. Infinitely many evaluations suffice by Weierstrass
preparation. Hence modulo two, with \(t=a+X\) the reduction
of \(T\), inertia acts trivially, geometric Frobenius acts
by \(t^{-1}\), and \(T^{\rm ps}(g)=t^n+t^{-n}\).

Consequently, for a Frobenius lift \(F\), put \(S=T^{\rm ps}(F)-s_0'\)
where \(s_0'\) is 0 for scalar residue and a lift of 1 for \(C_3\).
Modulo two, \(S=t+t^{-1}-\bar s_0'\). The scalar branch is free
quadratic over \(k_0[[S]]\) by \(S=X^2/(1+X)\), and Frobenius
acts cyclically by multiplication by \(t^{-1}\).
The two distinct branches have distinct Frobenius characters
already at the closed point and are each free of rank one over
\(k_0[[S]]\), since \(1-a^{-2}\ne0\).
It follows that \(C_{\mathrm{sgn}}\) is free of rank
two over \(B=O[[S]]\), again by compact lifting and torsion freeness.
The action of inertia reduces to the identity over the \emph{entire}
\(B/2\).

\subsection{From the compact modules to trace disks}

\paragraph{A matrix identity.}
We will use (CH) in two ways. For an absolutely irreducible
trace it gives a matrix algebra. For an unramified pair we
will keep the two roots together, even where they coincide.
In Section~\ref{finite} we need only see every simple module
on each fibre. This lets us ignore extensions between them.

In a finite algebra obtained from (CH), group elements span
over the base, even after passing to geometric fibres. Indeed the target is finite over \(R^{\rm ps}\)
by PT Corollary 6.4, and group elements span modulo its maximal
base ideal by density. Apply Nakayama before base change.

Suppose first that the base is a field and the trace and
determinant come from an absolutely irreducible representation
\(\rho\). After splitting, form the simultaneous image of
the group algebra in our algebra and in \(M_2\) via \(\rho\).
For \(a\) in this image put \(a^*=\operatorname{tr}(\rho(a))-a\).
Then
\[
             (ab)^*=b^*a^*,\qquad a^*a=\det(\rho(a)).            \tag{P}
\]
Indeed \(g^*=D(g)g^{-1}\) for the prescribed determinant \(D\),
so the first identity follows by linearity. For the second,
the diagonal terms are clear and each mixed term
\(g^*h+h^*g=\operatorname{tr}(\rho(g^*h))\) is scalar.
Read the scalar in the matrix factor.

If \(\rho(x)=0\), then \((xa)^*=-xa\), giving \(xa=a^*x\).
Applying this to \(xab\) in two ways gives \((ab-ba)x=0\).
Choose \(a,b\) mapping to the opposite matrix units by absolute
irreducibility. Then \(ab-ba\) maps to
\(\operatorname{diag}(1,-1)\), so is a unit by (P), even in
characteristic two. Thus \(x=0\). The simultaneous image is
\(M_2\) and so is every nonzero quotient.

\paragraph{What the spherical module sees.}
Let \(A=k_0[[s]]\) be the special fibre of the crystalline disk
in the supersingular case. In the other two cases take the
unramified trace disk of determinant one with \(s=S\) and
Frobenius trace \(\tau=s+\bar s_0'\). The map
\(R^{\rm ps}\to A\) is onto in each case by the spherical
calculation. Write \(H=E'\otimes_{R^{\rm ps}}A\).

\begin{lemma}\label{spherical}
At every geometric point of \(\operatorname{Spec}A\), with field
\(\Omega\), every simple right \(H_\Omega=H\otimes_A\Omega\)-module
\(S\) satisfies
\[
           S\otimes_{H_\Omega}(C_{\rm sph}\otimes_{R^{\rm ps}}\Omega)
                     \ne 0 .                                     \tag{K}
\]
\end{lemma}
\begin{proof}
At supersingular residue \(M_2((H/sH)^{\rm op})\) has dimension
four by (CH) and (P), since it acts on two copies of the dual
of a free line reduced at \(s=0\). Thus \(A\to H\) is onto by
Nakayama and injective by the free line.

Otherwise every inertia element on \(S\) squares to one by
(CH), so the inertia image is abelian. The commuting square-zero
operators \(i-1\) have a common nonzero kernel. On a minimal
nonzero inertia submodule each kernel is nonzero and stable.
By normality the common kernel is Galois stable, hence all of
\(S\) since group elements span.

The quotient of \(H^{\rm op}\) killing inertia is generated by
Frobenius, first modulo \(s\) by procyclicity and density, then
over \(A\) by Nakayama. Thus it is a quotient of
\(A[Z]/(Z^2+\tau Z+1)\). The spherical calculation identifies
\(C_{\rm sph}/2\) with the regular module of this quadratic algebra by
the cyclic vector \(1\) or \((1,1)\) and equality of ranks.
Hence (K) gives \(S\) itself, even at the double root.
\end{proof}

\paragraph{One elliptic point per block.}
The opening curve \(92.\mathrm a1\) supplies one of the six
points. Write \(E:y^2=x^3+ax+b\) and \(U\) for unramified
quadratic image, with scalar semisimplification.

\begin{center}\small
\begin{tabular}{ccllll}\toprule
\(n\)&\(G_2\)&\((a,b)\)&\(E\)&\(E^{(5)}\)&
\(\big(w_2(E),w_2(E^{(5)})\big)\)\\ \midrule
$2$ & $U$ & $(0,1)$ & \curve{36}{a}{4} & \curve{900}{g}{4} & $(-,-)$ \\
$2$ & $C_3$ & $(-1,1)$ & \curve{92}{a}{1} & \curve{2300}{h}{1} & $(-,-)$ \\
$2$ & $S_3$ & $(0,4)$ & \curve{108}{a}{2} & \curve{2700}{b}{2} & $(-,-)$ \\
$3$ & $U$ & $(2,1)$ & \curve{472}{a}{1} & \curve{11800}{h}{1} & $(+,-)$ \\
$3$ & $C_3$ & $(1,-1)$ & \curve{248}{c}{1} & \curve{6200}{h}{1} & $(-,+)$ \\
$3$ & $S_3$ & $(-4,4)$ & \curve{88}{a}{1} & \curve{2200}{k}{1} & $(+,-)$ \\

\bottomrule\end{tabular}
\end{center}

The first two images in each group follow by reduction of
the separable cubic modulo two. For the third the root valuation
is \(2/3\). The exponents follow from Section~\ref{types}.
At exponent three the unramified quadratic twist by 5 supplies
the opposite Weil extension. The last column gives the local
root numbers as a numerical check only. The proof uses the
twist itself and is independent of the labelling of the signs.
The supplement checks the LMFDB labels and these local data.

Fix one such point and initially keep its residual matrices.
Its fixed-determinant framed germ is smooth of dimension four
in characteristic zero by Section~\ref{weiltraces}. All lifts
here are absolutely irreducible since their Weil representations
are irreducible. A stable line would give a Weil line by exactness.
Infinitely many traces occur. Otherwise every trace is constant
on the component through the point by density of coefficient
points (complete local Noether normalization on horizontal
primes). The matrix basis argument above over dual numbers
would leave only three conjugation directions.

\paragraph{Filling the disk.}
Take \(M=C_{\rm sgn}\) for cubic inertia or \(M=C_\eta\)
in (E) below. Lift the spherical coordinate to \(s\in R^{\rm ps}\)
at supersingular residue and take \(s=S\) otherwise. Then \(M\)
is free of rank \(2/d\) over \(B=O[[s]]\) by lifting a basis
modulo two from the spherical calculation or (E).

For any lift of the prescribed type, let \(L\) be its coefficient
field with the corresponding map \(R^{\rm ps}\to L\). The
pairing says \(M_L=M\otimes_{R^{\rm ps}}L\ne0\). By (CH),
\(d\) copies of the field dual of \(M_L\) form a module over
the two-by-two matrix algebra just computed. Thus
\[
                 2\ \le\ d\dim_L M_L\ \le\ d\operatorname{rank}_B M=2 .
\]
The right inequality comes from first specializing only \(s\).
Equality says that imposing the remaining trace equations
kills nothing. In particular different traces have different
values of \(s\).

By Weierstrass preparation these infinitely many parameters
are dense. Thus \(R^{\rm ps}\) acts by scalars over \(B\),
since off-diagonal entries and diagonal differences vanish
on this set. Its closed image contains the parameter, so is
\(B\). On \(d\) copies of the \(B\)-dual we obtain a continuous
representation \(\rho_0\) of rank two. At each of these parameters
it is isomorphic over the coefficient field to the original
lift by uniqueness of the simple matrix module. Density now
gives its trace and determinant and the converse. Indeed
take the framed ring at the reduction of \(\rho_0\) itself.
The equations for the closure of the given type and sign
vanish on the dense set, regardless of the change of lattice,
so vanish in \(B\).

At absolutely irreducible residue the unframed ring for the
type and sign is this disk. The trace parameter gives a
closed immersion. Every coefficient point lies on it, which
proves equality by reducedness and density. Its
binary tangent is the crystalline tangent by the equality of the central
actions modulo two. Framing adds three variables. In the other
two cases the disk has unramified reduction on the entire
special fibre, with cyclic Frobenius even at the closed point.
These conclusions hold after unramified splitting extension.
The framed closures descend by their Galois-stable point
condition.

\subsection{Changing the lattice for cubic inertia}

Write \(\rho_0(i)=1+2D_i\) for inertia. We verify there is a
\(\tau\) such that, with \(D=D_\tau\),
\[
                         1,F_0,D,F_0D
\]
is a basis of \(M_2(B)\). It suffices to make the check at one
elliptic specialization of the block. The lattice at an unramified
elliptic section is stable under every \(D_i\) as is the lattice
of \(\rho_0\). If the asserted basis holds on the elliptic lattice,
these operators generate its full matrix ring, so any other such
lattice is homothetic to it. This justifies using that lattice to
prove the basis assertion. Work over \(\mathbf Z_2\) in the examples
before extending coefficients.

\smallskip\noindent\(\bullet\)\ Use \(y^2=x^3+1\) for scalar semisimplification. For the fixed
  point at \(r=-1\), in a basis starting with this point the lower
  left entry of \(D_i\bmod2\) is the character of
  \(\sqrt{f'(r)}=\sqrt3\) on inertia. This follows by permuting
  the two cyclic order-four subgroups over the point, as in the
  supersingular Kummer computation.
  Choose \(\tau\) nontrivial on this root. Then \(D_\tau\) moves
  the unique residual Frobenius line, giving the basis by triangular
  multiplication. Moreover all \(D_i\bmod2\) at the closed point
  belong to the same copy of \(\mathbf F_4\), since inertia commutes
  with the order-three automorphism over the unramified quadratic
  field. Thus \(D_i\bmod2\) there is a combination of \(1,D\),
  and \(\operatorname{tr}D=1\bmod2\) by the cyclotomic determinant.

\smallskip\noindent\(\bullet\)\ Use \(y^2=x^3+3x+1\) for unramified \(C_3\). Both examples have
  good reduction over the cubic by scaling after translating the
  singularity (for this one put \(x=X+1,\ y=Y+X+1\), giving
  \(a_2=2,\ a_4=4,\ a_6=4\)). Their discriminant valuation is
  four. If all \(D_i\) commuted with Frobenius modulo two, their
  lower entries at the three conjugate points in conjugate bases
  would agree. For a root \(r\), the class \(f'(r)\) is represented
  by \(3(1-2r/(r+1)^2)\). Its coefficient of 2 after subtracting
  1 is nonrational modulo two, since \(\bar r\) has degree three.
  Thus the conjugate classes differ even on inertia (a square
  congruent to 1 modulo two over an unramified ring is 1 modulo
  four). Choose a noncommuting \(D_\tau\). Its two off-diagonal
  entries in an eigenbasis are conjugate and nonzero, proving the
  assertion.

Put \(H_0=2D,\ t=\operatorname{tr}H_0,\ u=\operatorname{tr}(F_0H_0)\),
\(q=\det H_0\). Thus \(t,u\in2B,\ q\in4B\). For ramified \(C_2\)
choose \(F\) lifting Frobenius with nontrivial residual image,
possible by multiplying by inertia. In every case here the framed
matrices \(F',H=\rho(\tau)-1\) have equations
\[
 \operatorname{tr} F'=S+s_0',\quad \det F'=\chi_{\rm cyc}(F),\quad
 \operatorname{tr} H=t,\quad \operatorname{tr}(F'H)=u,\quad \det H=q.
 \tag{T}
\]
Complete at the elliptic residue. These are sufficient. In fact
\(1,F_0,H_0,F_0H_0\) span an order containing the image of
\(\rho_0\), since it contains \(2M_2(B)\) and inertia is trivial
modulo 2. Substitution of \(F',H\) respects multiplication, by
Cayley--Hamilton and its polarization for the mixed product.
This defines continuous matrices for every group element (division
by 2 on \(2B\) is continuous). In particular
\[
 \rho(i)-1=2a_i+2b_i F'+(w_i+z_i F')H,\qquad
 D_i=a_i+b_iF_0+(w_i+z_iF_0)D .
 \tag{I}
\]
The chosen elliptic lattice satisfies these identities by generic
conjugacy. All coefficient points of the required type satisfy
them by the same trace argument. Conversely, after inverting 2 the
order is the full matrix ring and all solutions at fixed \(S\)
are conjugate.

To justify density on this chart, choose a fixed cyclic vector for
\(F'\). Its image provides two smooth variables and in the resulting
basis \(F'\) is companion. The two linear trace equations on \(H\)
eliminate two entries with unit determinant. On their homogeneous
kernel modulo 2 the determinant is the binary norm form
\(x^2+\bar S_F xy+y^2\), where \(\bar S_F\) denotes the trace of
\(F'\) in characteristic two. Indeed the kernel there is spanned
by the two coefficient matrices of
\(\left(\begin{smallmatrix}x&y\\y+\bar S_F x&x\end{smallmatrix}\right)\)
in the companion basis
\(F'=\left(\begin{smallmatrix}0&1\\1&\bar S_F\end{smallmatrix}\right)\)
modulo two. The determinant equation is monic up to a unit in
one variable, and gives flatness over \(B\) with the other variables
by preparation at the zero residue of \(H\). At nonzero residue
the residual \(F'\) is a transvection and \(H=1+F'\) modulo the
maximal ideal. Here the derivative with respect to the trace
parameter is a unit. The residual determinant equation still
has order two in \(x\) with \(y\) and \(S\) fixed, so preparation
works here too. The generic chart is smooth by the matrix algebra
description (with conjugations modulo scalars). To see directly that
the potentially crystalline ideal vanishes on it, at the elliptic
point the closed immersion of the reduced Kisin locus has equal
generic dimension and therefore contains the germ. For the whole
chart, the special-fibre norm polynomial in the transvection case
is irreducible over \(k_0((S))\) by the ramified quadratic
\(X^2+SX+S\). In the distinct case the equation in the Frobenius
eigenbasis is \(bc=4v(S)\) for a unit \(v\), by the two unit
off-diagonal entries of \(D\). This is a domain by the
\((2,b,c,S)\)-graded initial form \(bc-\bar v(0)2^2\), with 2
interpreted as a graded variable. In the zero transvection case
the special-fibre domain assertion also follows by embedding the
monic quotient over \(k_0[[S,y]]\) in its quadratic fraction-field
extension (the \(y\)-adic valuation retains the nonsplit residue
extension). The nonzero transvection case is smooth. Thus the
chart is a domain in each case and equality at the germ suffices.
This proves (T) is the desired flat Cohen--Macaulay quotient of
relative dimension four, with no mark.

\subsection{The saturated tangent for cubic inertia}
For a hypersurface, after eliminating smooth equations by unit
pivots, the gain \(g\) of the adjunction form is the minimum
valuation of the gradient entries.
In (T) at cubic residual image this gives one from \(bc=4v(S)\).
All equations and ambient volume have weight zero in the
conjugate slicing basis. The unrestricted cost is three.
At quadratic or \(S_3\) image we use (D).

\smallskip\noindent(\textit{1})\ For \(S_3\) the smooth chart has the crystalline special fibre, hence
   its projected tangent is the good supersingular line. The
   point with \(x=5\) in the depressed model exists since
   \(f(5)\equiv1\bmod8\). The square-norm representative
   \(5-r\) is \(1+\pi^2\bmod\pi^6\). Divide successively by the squares of
   \(1+\pi,\ 1+\pi^2\) to obtain \(1+\pi^5\bmod\pi^6\).
   This is exactly the nonzero class of that proof. Hence \(c=2\).

\smallskip\noindent(\textit{2})\ In the ramified transvection case (T) is smooth with
   \(dS=0\bmod2\). Remove a framing change to hold \(F'\) fixed.
   The variation of \(H\) is in the span of \(1,N\), with
   \(N=\bar F'-1\). In (I) at the residue \(z_i=0\) and
   \(\bar\rho(i)=1+w_i N\). Thus the variation is that of a
   representation through the order-two inertia image upon restriction to inertia. More explicitly write
   \(dH=xI+yN\). The cocycle on inertia is
   \(w_i(xI+(y+x)N)\). Its plane projection on inertia is
   \((y+x)w_i v\) for \(v\) spanning the fixed line. On \(F\)
   it is zero. This last distinction matters since \(\bar F'\ne1\).
   Subtracting a coboundary leaves \(y+x\) times the unramified character times
   \(v\). This unramified plane class is Kummer. Indeed in the
   pre-depression model the rational root is odd and the other
   two are even in the valuation ring. The formal point with
   parameter 2 has \(4x\equiv1-4C\equiv5\bmod8\) by the short
   expansion with quadratic coefficient \(C\). Its rational
   coordinate \(4(x-r)\) is square. In the ramified quadratic
   factor it gives the unramified nonsquare 5 since the other
   roots have valuation one. These are precisely the coordinates
   of the unramified character times \(v\), by pairing with
   the three points. Thus \(c=2\).

\smallskip\noindent(\textit{3})\ At an unramified transvection \(H=2D\) in a suitable integral
   basis. The last row of (T) after elimination is divisible in
   differential by 2. Dividing by 2 gives the linear form
   \(\operatorname{tr}(\operatorname{adj}D\,dH)\bmod2\) with no
   \(dS\) term, since \(q\in4B\) and the particular solutions
   of the linear trace constraints can be taken even. The form
   takes value 1 on \(I\) and 1 on \(N\), so \(g=1\).
   Thus a variation with \(dS=1\) and \(dH=0\) modulo two
   belongs to \(W\). It is independent of the two frame
   directions, since they preserve the trace. By (I) its
   plane projection is unramified.

   The unramified line is Kummer. In the depressed model the
   formal point at parameter 2 has \(4x\equiv1\bmod8\), since
   \(x=t^{-2}+O(t^2)\). The coordinate \(4(x-r)\) at the
   rational root is 5 modulo eight. At a quadratic root \(r_j\)
   the coordinate is \(1-4r_j\bmod8\), an unramified class
   by the separable equation \(Y^2+Y=(4(x-r_j)-1)/4\).
   The rational coordinate shows nontriviality. The frame
   directions project to zero in cohomology. Indeed for a
   trace-one change of frame use a three-cycle, whose coboundary
   is scalar on this order-two group. Hence at least three
   dimensions of \(W\) pass the test. Thus \(c\le3\) by (D).

In all three cases \(c-g\le2\).

\subsection{The edge at conductor eight}

\paragraph{Proposition (Edge coinvariants).}

Use \(G={\rm GL}_2(\mathbf Q_2), K={\rm GL}_2(\mathbf Z_2)\),
centre \(Z\), trivial central character, cyclotomic determinant
and the projectives \(P'\) of the
tame compact calculation
over unramified \(O\), with splitting residue field \(k\). Thus
in the scalar semisimple block keep just the Steinberg projective.
Put
\[
 I=K_0(2),\quad w=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 \xi\begin{pmatrix}a&b\\2c&d\end{pmatrix}=(-1)^{b+c},\qquad
 H=ZI\langle w\rangle .
\]
The same calculation works at all three odd exponents
\(n=2m-1=3,5,7\). The Weil representation is irreducible
by DFV. Its higher ramification invariants are therefore
zero or the whole space, giving the single break \(n/2-1\).
A character has integral conductor, so no twist lowers this break. By Loeffler--Weinstein
\cite[Theorem 3.3, Proposition 3.4 and Theorems 3.5--6]{r3018}
the smooth representation is compactly induced from a
representation \(\lambda\) of \(H\), trivial on
\(1+\mathfrak P^{2m-2}\), where \(\mathfrak P\) is the
radical of the Iwahori order. The proof in \cite[p.~8]{r3018} gives
each upper unipotent character of conductor \(2^{m-1}\)
once in \(\lambda\), hence dimension \(2^{m-2}\).

At \(m=2\) this determines the inducing character. Indeed
\(\mathfrak P^2\) is twice the Iwahori order, so
\(I/(1+\mathfrak P^2)\) has just the two bits \(b,c\).
Conjugation by \(w\) exchanges them. Nontriviality on the
first forces \(\lambda|_I=\xi\). With trivial central character
the extensions \(\xi_\eta\) have \(\xi_\eta(w)=\eta=\pm1\),
exchanged by unramified quadratic twist.

The common \(K\)-type lattice is \(\sigma={\rm Ind}_I^K\xi\).
It is irreducible in characteristic zero by the two double cosets
and failure of intertwining on the nontrivial coset (test an
upper entry 2 against its lower transpose). Its reduction is
\[
       k[\mathbf P^1(\mathbf F_2)] = {\bf1}\oplus {\rm St}_{\mathbf F_2},
\]
the constants and the two-dimensional augmentation plane. In
particular the multiplicities are \(1,1\). The WD inertia is
irreducible by DFV. Its two possible Frobenius extensions with fixed
determinant differ by sign by Schur's lemma. In the weight-two
normalization use the corresponding compact induction to label
each extension, so no choice of root-number convention is needed.

Write \(C=(P'\otimes\sigma)_K=(P'\otimes\xi)_I\) and
\(C_\eta=C/(w-\eta)C\), with closed coinvariants. Recall \(C_{\rm sph}=(P')_K\).
Then
\[
 \begin{split}
 C/2&\simeq (C_{\rm sph}/2)\otimes_k (k[w]/(w^2-1)),\\
 C_\eta/2&\simeq C_{\rm sph}/2,\qquad
 C\simeq (B[w]/(w^2-1))^r,\qquad C_\eta\simeq B^r .
 \end{split}                                                     \tag{E}
\]
Here \(w^2=1\) on modules. The first line and the first isomorphism
on the second line respect the entire projective endomorphism
action. The integral isomorphisms are module statements over the
displayed rings. In the supersingular block \(B=O[[X]], r=1\)
with \(X\) a lift from the central pseudo of the crystalline
parameter modulo 2. In the other blocks \(B=O[[S]],r=2\) with
\(S=T^{\rm ps}(F)-s_0\) at a Frobenius lift, \(s_0=1\) for \(C_3\)
image and 0 for scalar semisimplification.

\par\noindent\emph{Proof.} The integral \(I\)-module of coinvariants is torsion free
by compact projectivity on \(K\) with central character, which
restricts to \(I\) by finite index. Use
Pašk\=unas--Tung (PT), \S5.2 following (17)~\cite{r2847}.
Let \(J=(P')^\vee[2]\) with smooth Pontryagin dual. It is injective
in the locally finite category over \(k\) with central character,
by restricting the injectivity property to objects killed by 2.
It has no \(G\)-invariants by its socle. The dual of \(C/2\) is
\(J^I\). The key map is
\[
                  J^K\longrightarrow (J^I)^{w=1},
                     \qquad v\longmapsto v+w v .
\]
On the lattice tree the vertex stabilizer is \(ZK\), the oriented
edge stabilizer \(ZI\), and the unoriented one \(H\), with \(w\)
exchanging the ends. On finite-support permutation modules the
sum of the two ends gives an exact sequence
\[
       0\longrightarrow k[G/H]\longrightarrow k[G/ZK]
         \xrightarrow{\rm sum} k\longrightarrow0 .
\]
A leaf proves injectivity and paths give every vertex difference.
Thus the displayed map on invariants is injective. For surjectivity
a map from edges to \(J\) has finite-length image, being generated
by one vector in a locally finite object. Push out the sequence
to \emph{that image}. The resulting extension by one trivial quotient
has finite length, so the inclusion of the image into \(J\)
extends across it. This proves surjectivity without assuming
injectivity on arbitrary smooth inductions.

Now the kernel of \(1+w\) on \(J^I\) is exactly \((1+w)J^K\).
For \(u\in J^I\) subtract \(v\in J^K\) matching \((1+w)u\),
then use the kernel description. This gives
\(J^I=J^K\oplus wJ^K\) with \(w\) swapping the summands. Duality
proves the modular assertions, including their endomorphism action.
In particular the sign quotient is taken without dividing by two.

Use the spherical calculation
for \(C_{\rm sph}/2\). It is free of rank \(r\) over \(B/2\).
In the nonsupersingular cases the dual Galois action is unramified
over the whole special fibre and Frobenius is cyclic at the closed
point. Lift a group-ring basis modulo 2. The resulting map is
surjective by compact Nakayama and injective by torsion freeness
and successive division by 2. Taking the two quotients proves (E).
In particular inside \(C_+\oplus C_-\) the integral image consists
of pairs with equal reductions in the common basis, by interpolation
at \(w=1,-1\). \(\square\)

\subsection{What the centre detects}

\paragraph{Proposition (Signed trace disks).}

For each sign the central pseudo acts by scalars over \(B\) with
image \(B\). The characteristic-zero traces on this disk are
precisely the potentially crystalline weight-two traces with that
Weil extension and residual semisimplification, allowing all
coefficient extensions. For the two nonsupersingular blocks the
action on the \(B\)-dual gives a representation \(\rho_0\) with
this trace. This describes one lattice over a trace
disk. It does not assert that every framed integral lift is
strictly conjugate to that lattice.

\par\noindent\emph{Proof.} Apply the compact pairing to the \(H\)-line with character
\(\xi_\eta\). The diagonal \(H\)-coinvariants are exactly
\(C_\eta\), since \(\eta=\eta^{-1}\). Thus every lift with this
extension gives a nonzero central fibre. Formula (E) gives
\(d\operatorname{rank}_B C_\eta=2\), with the parameter in the
image of the pseudo ring. These are precisely the two hypotheses
of the argument in Section~\ref{compact}. The exponent-three rows of
the table there supply the three starting points, and the
unramified twist gives both signs. The conclusion follows,
including for specializations where the disk lattice and the
elliptic lattice differ. \(\square\)

\subsection{Residual images containing a three-cycle}

Take the exceptional type of exponent three and fix the extension
belonging to \(E\). Use the closure of the framed points with this
extension, determinant cyclotomic and weights 0 and 1. We also
use the corresponding closures after quadratic twist. Twisting
the matrices defines an integral isomorphism of framed problems,
preserves traces up to the twisting character, and identifies the
binary cocycles and saturated tangents. The Kummer subspace must
be tested on the actual curve.

\smallskip\noindent\(\bullet\)\ At \(G_2=S_3\) the unframed ring is \(B=O[[X]]\) by the
  signed trace disk calculation. By (E) its tangent has the
  same map into cohomology as the good crystalline tangent.
  Consequently \(g=0\) and \(pW\) is the line of
  \(1+\pi^5\bmod\pi^6\) in the square-norm description for
  \(\pi^3=2\), by the supersingular calculation.
  Full framing coboundaries have zero plane class there.

\smallskip\noindent\(\bullet\)\ At \(G_2=C_3\) the framed ring is the
  chart (T)
  with the new trace disk. Here is the lattice check needed to
  transport that argument. Use the actual untwisted equation
  \(f=x^3+Ax+B_0\) from the equidistant case, so
  \(A\equiv1,\ B_0\equiv3\bmod4\). For any root \(r\),
  \[
        \frac{f'(r)}{3(r+1)^2}\equiv1-\frac{2}{r+1}\pmod4 .
  \]
  The three classes differ on inertia since their coefficients
  of 2 differ in the unramified residue field. For
  \(D_i=(\rho(i)-1)/2\) on the elliptic lattice, the lower entry
  in a basis starting with the point at \(r\) is the inertia bit
  of \(\sqrt{f'(r)}\) by the cyclic order-four subgroup calculation.
  If all \(D_i\) commuted with residual Frobenius these three
  entries would agree. For a noncommuting \(D_\tau\) both entries
  off the diagonal in a Frobenius eigenbasis are nonzero modulo 2
  by coefficient conjugation. Thus \(1,F,D_\tau,FD_\tau\) span
  the full matrix ring. This also identifies the lattice of the
  disk at that point, since it is stable under every divided
  inertia matrix by (E) and a lattice stable under the full matrix
  ring is homothetic to the given one.

  In particular the matrix basis persists over the local disk.
  The order generated by \(F\) and \(H_0=2D_\tau\) contains
  \(2M_2(B)\) and hence all Galois matrices. Substituting new
  matrices with fixed traces, determinants and trace of the
  product respects the order by polarized Cayley--Hamilton as in
  (T). In the varying Frobenius eigenbasis the two diagonal
  entries of the new \(H\) are determined by the two linear traces.
  With two smooth frame coordinates the remaining equation is
  \[
                         bc=4v(S),\qquad v(S)\in B^\times .
  \]
  The two variables are the off-diagonal entries. This is flat
  and a domain by the initial form argument of (T). Inverting 2
  gives precisely the conjugates of the disk representation by
  the matrix basis. Hence it gives the claimed closure and
  \(g=1\) since both entries at the section have valuation
  one. In either block the construction is intrinsic to the fixed
  extension, so descends from unramified splitting coefficients.

These rings are strict-frame-stable, Cohen--Macaulay of relative
dimension four and smooth at their generic sections. The
potentially crystalline quotient of Kisin, Corollary 2.7.7~\cite{Kis08},
maps onto them since its equations vanish at every coefficient
point. This uses reducedness, flatness and density as in (T).
In particular its finite-algebra condition holds for their
characteristic-zero infinitesimal points.

For either image \(3+d_2=3\), so even the undivided adjunction
form suffices in view of the extra sign. The diagonalization
at cubic image uses two frame parameters of opposite weights,
and the hypersurface equation is invariant.

\section{The exceptional order at a split point}\label{split}
The preceding disk gives one lattice. At a scalar residual
representation it is the wrong lattice to use for the tangent.
We first locate the elliptic lattice, then present the order
which lets us change it in families.
\subsection{Neighbours of a stable lattice}

Suppose \(G_2=1\) in one of the five wild triples with
split two-division. This local calculation works for both global images. Put \(T=T_2(E)\). After translation and quadratic
twist write the roots as \(0,2^t u,v\), with \(u,v\) odd units.
Set \(h=uv\bmod8\). The root classification above gives \(t=1\)
for \(e=8\) and \(t=2,3\) for \(e=24\). Scalar twists preserve
stable lattices, the generated order and all residual actions.

Up to homothety the stable \(\mathbf Z_2\)-lattices in \(T[1/2]\)
are given by the following table. A centre means a vertex with
trivial reduction. The last column counts leaves with nontrivial
unramified reduction in the \emph{whole} tree.

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{lllll}\toprule
\(t\) & \(h\) & Centres & Vertices & Unramified leaves \\
\midrule
1 & all & \(T\) & 4 & 0 \\
2 & 5, 7 & \(T\) & 4 & 2 \\
2 & 1, 3 & \(T\) and a neighbour of type \(t=3\) & 6 & 1 \\
3 & all & \(T\) and a neighbour of type \(t=2\) & 6 & 1 \\
\bottomrule\end{tabular}\end{center}

Every neighbour of a centre other than a listed centre is a leaf.
Over a finite unramified coefficient ring with residue cardinality
\(q\), take all \(q+1\) neighbours of each of the same centres.
The unramified leaves are unchanged. At \(e=24\) the specialized
signed disk lattice, transported by twist when necessary, is one
of the unramified leaves. Its distance from \(T\) is one at \(t=2\)
and two at \(t=3\).

\par\noindent\emph{Proof.} The neighbours of a stable lattice \(L\) correspond to
invariant lines in \(L/2L\), by taking inverse images. All vertices
between two stable ones are stable, since representatives can be
nested with cyclic quotient and its intermediate submodules are
unique. This also follows directly by elementary divisors.
A nontrivial unipotent reduction fixes just one line.

At \(T\) the neighbours indexed by roots \(r\) are the Tate lattices
of the quotients by the corresponding points of order two. In fact
identifying rational modules by the isogeny enlarges \(T\) by that
line in \(\tfrac12 T/T\). After putting \(r\) at zero, write the
equation as \(y^2=x(x^2+A x+B)\), so \(B=f'(r)\) for the original
monic cubic \(f\). The quotient has roots \(0,A\pm2\sqrt B\)
by Dujella~\cite{Du}, \S15.5, (15.29)--(15.30).
The formulas are identities over \(\mathbf Q_2\), with kernel
generated by \((0,0)\). Thus the neighbour is a centre exactly
when \(B\) is square. Otherwise the other two points are exchanged
by the character of \(B\), giving a leaf, unramified exactly for
square class 5.

Write \(x,y,z\) for these three square classes in the given root
order. Directly from the differences they are
\[
  2^t h,\qquad 2^t(2^t-h),\qquad 1-2^t h                         \tag{L}
\]
where one reduces the odd unit parts modulo 8. At \(t=1\) the
first two have odd valuation and the third is 3 or 7. At \(t=2\)
the classes are \(h,4-h,5\). For \(h=5,7\) these are \(5,5,7\)
in some order. Otherwise there is one square in the close pair.
Translating that root to zero gives \(A\) odd and \(v_2(B)=2\).
The two nonzero quotient roots are units differing at depth three,
so the adjacent centre has \(t=3\). At \(t=3\) only the isolated
root gives a square. There \(B\) is a unit, the nonzero quotient
roots differ at depth two and their product \(A^2-4B\) has valuation
six. Their valuations are therefore two and four. Dividing roots
by four gives type \(t=2\), whose unique adjacent centre is the
one just left. This proves exhaustion over \(\mathbf Z_2\).

For the coefficient extension and the integral order write
\[
 D_g=(\rho_T(g)-1)/2,\qquad
 \overline D_g=\begin{pmatrix}a_g&b_g\\c_g&d_g\end{pmatrix}.
\]
Bars denote binary reduction. The map \(g\mapsto\overline D_g\)
is additive. In a basis with the first two roots as coordinate
lines, the three characters of (L) are
\[
              c_g,\quad b_g,\quad c_g+b_g+a_g+d_g .
\]
Indeed, for the first line enlarge the first basis vector by
division by two. The lower entry of the new reduction is \(c_g\).
Changing basis gives the other two formulas. These three coordinates
identify the matrix space modulo scalars with the binary triples.
The trace is the character of \(-1\) by the cyclotomic determinant.

For a new residue line \(\ell\), its neighbour is again a centre
exactly when every \(\overline D_g\) preserves \(\ell\), by the
same basis change. A nontrivial neighbour is unramified precisely
when this preservation holds on inertia. There are no additional
such lines even for inertia. Otherwise a nonbinary line and its
Frobenius conjugate are invariant under all the binary inertia
matrices. In their common eigenbasis a nonscalar binary matrix
then has no binary eigenline, while a scalar fixes all three.
Thus the three binary characters would coincide on inertia.
This contradicts (L), by the different valuation parities for
\(t=1,3\), and by the presence of both an unramified and a
ramified class for \(t=2\). Here two characters agree on inertia
exactly when their quotient is trivial or unramified.
This proves the assertion over unramified coefficients.

At the elliptic point of the signed trace disk the two rational
representations agree by their traces and absolute irreducibility
(the WD inertia is irreducible). By (E) the residual disk
representation is unramified with cyclic Frobenius having repeated
eigenvalue 1. It is therefore nontrivial. The indicated leaves
and distances now follow from the table. In the two-leaf case
this criterion alone does not distinguish the two choices.
\(\square\)

\subsection{The order and the three conjugation directions}

The order \(\mathcal A=\mathbf Z_2[\rho_T(G_{\mathbf Q_2})]\)
can also be read off at the elliptic point. Write \(M=M_2(\mathbf Z_2)\)
and \(U\subset M/2M\) for the span of the identity and the
\(\overline D_g\). Then
\[
          \mathcal A=\mathbf Z_2 I+
            2\{X\in M:\overline X\in U\}.                         \tag{O}
\]
To see this, the right side is a subring containing the image,
and equality modulo \(4M\) follows by construction. It suffices to
obtain \(4M\) in the order. The dimension of \(U\) modulo scalars
is the rank of the classes in (L), by the three coordinates above.

\smallskip\noindent\(\bullet\)\ At \(t=1\), \(xy=-z\) in square classes. If \(z=3\) then
  \(xy=5\), and the classes have rank three since \(x\) has odd
  valuation. Thus \(U=M/2M\) and the result follows by lifting a
  basis. For \(z=7\) the first two classes agree and are independent
  of \(z\). At \(t=2\) with one centre two classes also agree and the
  remaining one is independent. Choose the equal pair as axes.
  Then \(U\) consists of all matrices with equal off-diagonals.
  Products of elements of \(U\) span the whole matrix space,
  using the diagonal matrix units \(E_{11},E_{22}\) and the swap matrix.
  Products of their doubled lifts in \(\mathcal A\) span \(4M\)
  by reduction modulo \(8M\) and Nakayama.

\smallskip\noindent\(\bullet\)\ With two centres work first at the one of type \(t=2\), taking
  the common edge as first line. Now \(U\) is the upper triangular
  space by (L). The characters \(b_g,a_g+d_g\) are independent
  unit classes. The character \(D_{g,21}/2\bmod2\) is the lower
  divided entry at the other centre, since its basis is
  \(e_1/2,e_2\). It is the character of the line of \(e_1/2\).
  The return line is that of \(e_2\), since adjoining \(e_2/2\)
  gives \(\tfrac12 T\). Thus the former character has odd
  valuation by (L) at \(t=3\).
  The three characters are independent. After subtracting scalars,
  the entries of \(\rho_T(g)-I\) in the coordinates
  \((12,11-22,21)\), divided respectively by \(2,2,4\), therefore
  span \(\mathbf Z_2^3\). This proves (O), and changing to the other
  basis exchanges the two off-diagonal divisibilities.

This also determines the saturated conjugation directions without a
family presentation. For a strict-frame-stable chart through the point
conjugations over \(\mathbf Q_2\) by \(1+\varepsilon X/2\),
\(\varepsilon^2=0\), give integral tangent vectors since
\([X/2,\rho_T(g)]=[X,D_g]\). In binary plane coordinates
(upper and lower off-diagonal entries) their projections are
\[
 \operatorname{tr}(\overline X)(b_g,c_g)
      +(a_g+d_g)(\overline X_{12},\overline X_{21}).               \tag{F}
\]
Here the plane quotient of a trace-zero matrix by scalars uses the
first and second binary basis vectors for \(E_{12},E_{21}\), respectively,
as in the plane calculation.
The three directions are independent. The trace character is nonzero
and \((b_g,c_g)\) cannot be a constant pair times that character
since the three classes in (L) have rank at least two. There are no
residual coboundaries at split two. Thus these three vectors already
give the saturated orbit lattice by the rank-three generic orbit and
independence modulo two. Formula (O) concerns the elliptic
point only.

\subsection{The order over the disk}

Take either signed trace disk at \(e=24,\ n=3\) in the scalar
semisimple block. Work over the unramified coefficient ring \(O\)
of (E). Choose a Frobenius lift of cyclotomic value 1, write
\(F\) for its matrix and put \(B=O[[S]],\ S=\operatorname{tr} F\).
This choice is possible since the dyadic cyclotomic extensions are
totally ramified (use the shifted cyclotomic polynomials). Changing
the lift preserves the parameter property by (E) modulo 2.

There is an integral basis on the disk in which
\[
 F=\begin{pmatrix}a&q\\1&d\end{pmatrix},\qquad
 q=ad-1,\quad r=a-d,\quad X=F-dI,\quad Y=2E_{11},\quad Z=8E_{12}.
\]
Here \(a,d\equiv1\bmod(2,S)\), \(q\) is another disk parameter,
and the order generated by the representation is
\[
 \begin{split}
 J&=(4,q)=(4,S-2),\\
 \mathcal A_B
   &= B I\oplus B X\oplus B Y\oplus 2J E_{12}
     = B[X,Y,Z]\subset M=M_2(B).
 \end{split}\tag{A}
\]
At every split elliptic point of type \(t=2\) the specialized
disk lattice is the neighbour through the \emph{isolated root}.
In particular at \(h=5,7\) the close root giving the other
unramified leaf is respectively \(0,4u\) in the coordinates of (L).
That leaf is not the specialization of a second free disk lattice.
At \(t=3\) the path runs through the other centre as before.

\par\noindent\emph{Proof.} First use one split \(t=2\) point with a unique unramified
leaf, for example \(u=v=-1\) in (L). The calculation of the triples
gives exponent three. Twisting by 5 supplies the other sign, with the
same \(t,h\). Write \(L\) for the lattice on the disk or its
specialization, as appropriate. By (E) every inertia element \(i\)
gives an integral \(D_i=(\rho_0(i)-I)/2\) on the disk. Take \(\tau\)
in inertia with cyclotomic value \(-1\). Then
\(\operatorname{tr}D_\tau\equiv1\bmod2\). At the chosen point both
\(T\) and \(L\) are stable under \(D_\tau\), since both reductions
are unramified. On \(L/2L\) the line of \(T/2L\), taking \(2L\subset
T\subset L\), is the unique Frobenius line. It is stable under
\(D_\tau\). The eigenvalues of \(D_\tau\) at the closed point are
0 and 1, as is also seen on \(T\) over the binary field by equality
of characteristic polynomials.

Thus \(D_\tau\) splits over \(B\) by simple lifting. Order its
eigenbasis with the Frobenius line second modulo the maximal ideal.
The lower left entry of \(F\) is a unit and rescaling gives the
displayed form. The spectral projector onto the first line is an
affine expression in \(D_\tau\) with unit denominator, so its double
\(Y\) is in the order. The derivative of \(ad-1\) modulo \((2,S)\)
is 1 since \(a+d=S\). At \(S=2\) we have
\(q=-(a-1)^2\in4O\), proving the claim about parameters and ideals.

For \emph{any} split section both lattices are preserved by both
projectors. Hence in the specialized eigenbasis \(f_1,f_2\),
up to homothety,
\[
 T=\langle 2^j f_1,f_2\rangle,\qquad
 j=1\ (t=2),\quad j=2\ (t=3).                                     \tag{B}
\]
Indeed the lattices split into eigenlines and the first step from
\(L\) must retain its unique residual Frobenius line. The distances
come from the tree. In particular
\(q_E=q(S_E)\in 2^{j+1}O\), since the upper entry on \(T\) is
\(q_E/2^j\) and \(F\) reduces to the identity there.

To determine the order, \(YX-rY=2qE_{12}\) and \(XY-rY=2E_{21}\).
For each \(D_i\) write \(b_i,c_i\) for its upper and lower
off-diagonal entries. Subtracting scalars, \(2c_iX\) and a multiple
of \(Y\) from \(2D_i\) gives \(2(b_i-qc_i)E_{12}\). Consequently
(A) holds initially with \(J'=(q,b_i:i\ \text{in inertia})\).
Indeed the displayed span with \(J'\) is closed under products
by the matrix units and \(X^2=rX+qI\). It is closed topologically
by finiteness over \(B\), and inertia and the lift generate densely.

Modulo \(q\) an ideal is just an ideal of \(O\), so
\(J'=(q,2^m)\), allowing \(2^\infty=0\). Use a split \(t=3\)
point, available for each sign by the same construction with roots
\(0,-8,-1\) and unramified twist. The \emph{image} of the specialized
order in \(M_2(O)\) has colength
\(2+\min(v_2(q_E),m)\), by the basis \(I,X,E_{11},E_{12}\).
Changing lattices preserves this colength since conjugation has
determinant one on matrices. By (O) it is four on \(T\).
Now \(8\mid q_E\) forces \(m=2\). This use of the second distance
detects an ideal supported at the closed point which would be
invisible on inverting 2.

For the calculation below we only need the distances in (B).
We can also identify the first direction for \(t=2\) intrinsically
by the following argument.

For \(t=2\) take the exponent-three model with roots \(0,4u,v\).
Here \(v\equiv-1\bmod4\) by the choice of sign in the triples
(the other unit sign has exponent four). Exactly one close root
has derivative class 1 or 5. Move that root to zero and write
\(f=x(x^2+A x+B_0)\). Then \(A\equiv-v\equiv1\bmod4\),
and \(s=\sqrt{B_0}\) belongs to an unramified field with \(v_2(s)=1\).
A half of the point at zero is
\[
                      (s,s\sqrt{A+2s}).
\]
The tangent there passes through zero, or one can use the duplication
formula. This half is unramified, since \(A+2s\equiv1\bmod4\)
and a square root of \(1+4b\) is obtained from the separable
residue equation \(z^2+z=b\). Thus the corresponding line on
\(T/2T\) has \(D_\tau\)-eigenvalue 0. Indeed \(\tau\) fixes this
lift modulo 4. The isolated line is also stable under \(D_\tau\)
by (L), and has eigenvalue 1 by the trace.

At the one-leaf point (B) enlarges the isolated line, so the first
eigenvalue on the disk reduces to 1. Its reduction is constant
at every section through the closed point. Hence (B) again enlarges
the isolated line even when two leaves are unramified. This argument
uses inertia on a half of a point. Unramifiedness of the neighbouring
two-division alone would leave the ambiguity.

There is also a uniqueness statement over the base. The full trace
function on the group determines the order abstractly. Divide the
group algebra over \(B\) by the radical of the pairing
\((u,v)\mapsto \operatorname{tr}(uv)\) extended from that function.
The radical is the representation kernel since (A) spans the
generic matrix algebra. Thus a second realization on a free lattice
is generically conjugate, by lifting the matrix units to a basis.
At every height-one prime away from 2 the order is full. At \((2)\)
the residue field is \(k((S))\), where \(F\) has irreducible
polynomial \(T^2-ST+1\) by Eisenstein at \(S\) after shifting by 1.
In either case two stable lattices are homothetic locally. Scale one
inside the other with nonzero reduction and use irreducibility and
Nakayama. The local scalings are realized simultaneously by one
fraction since \(O[[S]]\) is factorial and only finitely many
valuations are nonzero. Free lattices are intersections of their
height-one localizations, by the same factorization applied to
coordinates. This proves uniqueness up to homothety on the disk.
The argument uses the trace \emph{function}, including products of
group elements. This identifies the base together with its representation. \(\square\)

\subsection{Equations}

First work at exponent three. In a new frame use the same
letters \(X,Y,Z\) for variable matrices of traces \(r,2,0\)
respectively, so there are nine entries besides \(q\). Complete
at the zero matrices modulo \((2,q)\). Define \(R\) by
\[
 \begin{gathered}
 \det X=-q,\qquad \det Y=0,\qquad \operatorname{tr}(XY)=2r,\\
 \det Z=0,\qquad YZ=2Z,\quad ZY=0,\quad
 ZX=4Y,\; XZ=rZ+4(2I-Y),\; qZ=4Y(X-rI).                     \tag{R}
 \end{gathered}
\]
Write \(R_0\) for the first row alone without \(Z\).
These are identities in (A). On \(q\ne0\) the last equation
eliminates \(Z\), leaving precisely the first row. Indeed
\(X^2=rX+qI,\ Y^2=2Y,\ XY+YX=rY+2X\) by polarized
Cayley--Hamilton. Substitution gives all the other identities.

On \(z=Z_{12}\ne0\) use the unique lower unitriangular conjugation
\(g_w=\left(\begin{smallmatrix}1&0\\w&1\end{smallmatrix}\right)\)
writing the triple as \(g_w(X',Y',Z')g_w^{-1}\) with
\[
 Z'=zE_{12},\quad Y'=\begin{pmatrix}2&l\\0&0\end{pmatrix},\quad
 X'=\begin{pmatrix}r-4l/z&b\\8/z&4l/z\end{pmatrix},\quad
 H=q+(r-4l/z)4l/z-8b/z=0 .                                      \tag{Z}
\]
Indeed \(w=-Z_{11}/z\), then use \(Z'Y'=0,\ Z'X'=4Y'\)
and the traces. Substitution leaves only \(H\).
These eliminations can all be made in polynomial algebras over
\(B\) before localization at the closed point and completion.
There is an identical chart interchanging the axes. After inverting
2 these two charts cover, since \(\operatorname{tr}(ZX)=8\)
and \(Z\) is traceless of determinant zero. They are smooth in the
matrix variables over the base there by the \(b\)-derivative.
They give exactly the conjugates of (A). Indeed choose an eigenbasis
of \(Y\) with eigenvalues \(2,0\). Then \(Z\) is a nonzero multiple
of \(E_{12}\) and (Z) gives the assertion by rescaling.

\subsection{Flatness and the special fibre}

It is important to keep the part over \(2=q=0\). We give the
argument before completion, localized at the indicated closed
point. Write a bar for reduction modulo 2. In \(\overline R_0\),
setting \(q=0\) gives two traceless nilpotents with zero product
trace. Set-theoretically they are proportional. In a basis with
the first nonzero matrix equal to \(E_{12}\), the other has zero
lower entry and then zero diagonal. This locus has dimension three
(two for a nonzero nilpotent, one for the multiple). Thus the first
three equations followed by \(q\) have height four in the regular
seven-dimensional ambient ring over \(k[[q]]\). They are a regular
sequence. In particular \(\overline R_0\) is Cohen--Macaulay of
dimension four with \(q\) regular, and \(R_0\) is flat over \(O\)
by the same argument including 2.

For \(m=2,3\) let \(D_m\) be the graded ring generated over \(k\)
by the entries of \(m\) matrices
\[
               u_i\begin{pmatrix}st&s^2\\t^2&st\end{pmatrix},
               \qquad 1\le i\le m,
\]
in independent variables \(u_i,s,t\). Use their localizations
at the vertex below. There is an exact sequence of \(\overline R\)-modules
\[
 0\longrightarrow \ker(D_3\to D_2)
   \longrightarrow\overline R\longrightarrow\overline R_0
   \longrightarrow0 ,                                            \tag{V}
\]
where the kernel is the ideal of the third matrix, acting via
the map from \(\overline R\) to \(D_3\) sending \(q\) to zero.
More precisely restriction to \(D_3\) identifies the ideal of
\(Z\) in \(\overline R\) with this kernel.

Here is a monomial verification including nilpotents. On terms
containing \(Z\) we may put \(q=r=0\) by \(qZ=0\) and \(r(0)\equiv0\)
modulo 2. Label the upper, diagonal and lower entries by \(0,1,2\).
For a pair of factors with at least one from \(Z\), (R) permits
every redistribution of their labels preserving their sum. For
distinct matrices the two products in both orders vanish, giving
the swaps at sums 1 and 3 and the three equal products at sum 2.
For two \(Z\)'s use the determinant. This connects all monomials
with given counts of the three matrices and given total label.
A unit of label can pass between two other factors via a chosen
\(Z\) factor, first sending from it if full and first receiving
otherwise. The resulting classes have distinct monomials in \(D_3\),
which proves (V).

For clarity, \(D_m\) is Cohen--Macaulay of dimension \(m+1\).
It is the full section ring of
\(\mathbf P^1\times\mathbf P^{m-1}\) with \(\mathcal O(2,1)\),
since every monomial of bidegree \((2n,n)\) factors into the
generators. To see the depth assertion, the degree \(n\) part of
the \v Cech complex on these generators after the initial ring term
computes the cohomology of \(\mathcal O(2n,n)\) on that product
by the standard affine cover. Global sections agree with the
initial term, including zero for negative \(n\). The cohomology
in degrees \(0<i<m\) vanishes. In the tensor product of the two
projective-space \v Cech complexes only degree zero can occur for
nonnegative twists, and only the two top degrees together can
contribute for negative twists (the top group may also vanish).
Equivalently the Laurent monomials in each complex survive only
with all exponents nonnegative or all strictly negative. Thus local
cohomology at the vertex vanishes below \(m+1\).
The depth lemma for \(D_3\to D_2\) now gives depth four for its
kernel, and (V) gives depth four for \(\overline R\).

Flatness holds on the \(q\)-open by \(R_0\) and on the \(z\)-open
by (Z), since \(H\bmod2=q\). These opens meet every associated
prime of \(\overline R\) in the sense that their union contains
them all. Indeed the kernel in (V) embeds in the domain \(D_3\)
where \(z\ne0\), and \(q\) is regular on the quotient.
If the 2-power torsion ideal of \(R\) were nonzero, its reduction
modulo 2 would be a nonzero submodule of \(\overline R\) by
Nakayama and saturation of that ideal. This contradicts flatness
on those opens. Thus \(R\) is flat and Cohen--Macaulay, also after
completion. The generic charts show reducedness, since the six
independent matrix eliminations there retain their Jacobian rank
in the completed ambient ring after inverting 2.

\subsection{Identification with the framed problem}

The generic conjugacy check extends to the full group integrally.
Express each disk matrix in (A), writing its \(2J E_{12}\)
term using \(YX-rY\) and \(Z\). These two generators have just
the syzygy \(4(YX-rY)=qZ\), since \(q,4\) are a regular sequence.
Substitution is therefore a well-defined continuous \(B\)-linear
map (the finite module presentation is a compact quotient).
It respects multiplication by generic conjugacy and flatness.
It gives a continuous representation reducing to the identity
at the closed point, with the required determinant and traces.
Conversely \(S\) is a trace and \(X,Y,Z\) are in the integral
span of group elements over \(B\), so the framed map is surjective.

Every coefficient lift of the given type is generically conjugate
to its disk point by absolute irreducibility. The same expressions
therefore recover integral \(X,Y,Z\) satisfying (R), reducing to
zero for split residue by specialization of the scalar coefficients
at the elliptic section. Every coefficient point of (R) has the
given type by the signed disk. These points are dense in the
reduced flat ring. For example take four parameters modulo 2.
Completeness and Cohen--Macaulayness make the ring finite free over
the power series ring on their lifts (lift a basis modulo the
parameters and 2, using regularity for independence). Its generic
algebra is reduced and separable, so away from the discriminant
the finite fibres split over finite coefficient extensions. A
nonzero coordinate in a free basis and the discriminant can be
kept nonzero together on a small integral polydisk by successive
one-variable specialization. This gives density. Hence (R) is the
fixed-extension closure, stable under strict changes of frame.
This description by the closure also gives descent from unramified
coefficients. The same argument as for the three-cycle charts
gives the map from the potentially crystalline quotient.

\subsection{The divided form}
Use adjunction on the complete intersection charts, taking
ambient volume divided by the wedge of the equation differentials.

Use \(\omega_0\) for this last form from the three equations
of \(R_0\) on the \(q\)-open. On the chart (Z) let \(\omega_z\)
be the form from \(H\) in coordinates \(q,z,w,l,b\). Up to sign,
\[
                    \omega_0=\frac4{z^2}\,\omega_z.                \tag{Vol}
\]
To check the transition use the entries
\(X_{11}=x,X_{12}=b,X_{21}=c_0,Y_{11}=y,Y_{12}=l,Y_{21}=p\).
Evaluate at \(w=0\). In the first row of (R) the pivot determinant
in \(b,y,x\) is \(\pm4c_0\) since \(y=2,p=0\).
The remaining coordinates are \(q,c_0,l,p\).
On (Z), \(c_0=8/z\) at \(w=0\) and
\(p=2w-lw^2\), so their volume in \(q,z,l,w\) has factor
\(\pm16/z^2\). This gives \(1/(2z)\) up to sign, whereas
eliminating \(b\) from \(H\) gives \(z/8\). The calculation holds
for every \(w\) by lower unitriangular conjugation, which translates
\(w\), preserves \(z\) and preserves the ambient volumes and
equations of \(R_0\). It suffices to do this over the polynomial
charts with 2 and \(q\) inverted. The identity extends on their
overlap by flatness. Interchanging axes gives the counterpart for
\(Z_{21}\).

Consequently, as a fractional module with this trivialization,
\[
                 \omega_R=\left(R+\sum_{i,j}R\,Z_{ij}/4\right)
                                  \omega_0 .                       \tag{U}
\]
Here are the extension details. Use the union of the \(q\)-open
and the two off-diagonal \(Z\)-opens. Its complement has codimension
at least two by (V), flatness and the covering after inverting 2.
Both \(R\) and \(\omega_R\) extend uniquely across that complement.
Indeed the latter is maximal Cohen--Macaulay by dualizing the free
resolution (Ext vanishes below the grade), also locally, so the
first two local cohomology groups with that support vanish for both.
The \(q\)-open is dense since on either chart (Z) after inverting 2
it is the complement of a regular parameter at \(q=0\) by the
\(b\)-pivot. On the \(q\)-open, \(Z/4=Y(X-rI)/q\) is integral.
On the other charts (Vol) makes each claimed generator regular.
Conversely for any \(h\omega_0\) regular, \(4h\) is integral on
the union, hence in \(R\). On the \(q\)-open it is divisible by 4.
But \(R/(4,Z)=R_0/4\) has \(q\) regular by the special-fibre
calculation and flatness. Thus \(4h\in(4,Z)\) globally, proving
(U). In particular dropping the entries of \(Z\) from the top
form computation need not give the right lattice.

At the section (B) the matrices are
\[
 X_E=\begin{pmatrix}r_E&q_E/2^j\\2^j&0\end{pmatrix},\qquad
 Y_E=2E_{11},\qquad Z_E=z_E E_{12},\qquad z_E=2^{3-j}.
\]
Use the trace arc with \(dq=2^j\) and fixed change of lattice
in (B), and infinitesimal conjugations by
\(E_{11}/2,E_{21}/2,E_{12}/2\). These four integral tangents
are saturated. Indeed the last two give unit variations of
\(Y_{21},Y_{12}\), the arc a unit variation of \(X_{12}\),
and the diagonal conjugation a unit variation of \(X_{21}\)
at \(j=1\) or \(Z_{12}\) at \(j=2\). These entries give a
triangular minor after ordering, since the arc fixes \(Y,Z,X_{21}\).

In \(q,z,w,l\) the four directions have determinant up to sign
\[
                  2^j\cdot(z_E/2)\cdot(1/2)\cdot1 .
\]
Indeed the lower conjugation translates \(w\) and the upper one
changes \(l\) by a unit. By (Vol) the value of \(\omega_0\) has
valuation \(j-3\), using \(1/(2z_E)\) in these coordinates,
even at \(q_E=0\) by continuation in (Z). Formula (U) adds
\(\min(0,v_2(z_E/4))=1-j\). The result is \(-2\) in both cases.

For the cyclic case we must make the form invariant. In the
strict case we may make the same unramified change of frame.

For the dyadic factor use the form
\[
                         (Z_{11}/4)\,\omega_0                       \tag{L1}
\]
in the \emph{global slicing basis}. It is integral by (U).
The ambient volume has weight zero, as does \(\omega_0\) by
its three invariant equations on the \(q\)-open. Thus the Ext
representative can be taken of weight zero by projection. We
check its exact value since projection could otherwise lose a
power of two. In (B) the reduction of \(2^{j-3}Z_E\) is a
nonzero rank-one nilpotent whose kernel and image are the line
towards the disk lattice. This is the isolated root at \(t=2\)
and the line to the other centre at \(t=3\). Both are binary.
The two slicing axes are conjugate nonbinary lines. Thus in
their basis the image vector and a covector killing it each
have both entries nonzero modulo 2. In particular
\(v_2((Z_E)_{11})=3-j\). Changing the frame acts by conjugation
on each matrix and preserves the volume up to a unit. Hence
(L1) evaluates on a saturated tangent basis with valuation
\[
                        (3-j)-2+(j-3)=-2 .
\]
At \(j=1\) even \(\omega_0\) suffices. At \(j=2\) it alone
would lose one power.

\section{A quadratic residual point}\label{quadratic}
At a quadratic point the matrices already have a nonzero
nilpotent part. One cannot read off the integral conjugation
directions at the vertex. We record two tools before moving
the completion.
\subsection{The support and three generators}

On a field-valued point of the special fibre
of (R), the dyadic trace and determinant are those of an unramified
pair \(\alpha,\alpha^{-1}\) after a coefficient extension, where
\(\alpha(F)+\alpha(F)^{-1}=S\). Indeed all traces are pulled
back from the disk by the framed identification,
and (E) makes the disk representation unramified modulo 2.
All quadratic twists used here disappear on reduction. A local
invariant line exists even if the matrices on the new lattice
are ramified. Over an algebraic closure, if \(S\ne0\), diagonalize
Frobenius. Traces with and without Frobenius determine the two
diagonal entries of each group element as the two character
values. Applying this also to products forces every upper entry
times every lower entry to vanish. If \(S=0\), all matrices are
unipotent. In a basis with one nonidentity matrix \(I+E_{12}\),
its product with each other matrix has trace zero, forcing every
lower entry to vanish. The line in either argument is defined
over a finite extension. This also handles the part \(2=q=0\).

Write \(R_3\) for the ring of (R) at trivial residue for a
single sign, and \(D_3\) temporarily for the common nilpotent
locus on three generators. That cone is parametrized by one
line and three amplitudes, including their common zero.

The support of \(R_3/2\) has two parts, each generically reduced.

\smallskip\noindent\(\bullet\)\ Where the Frobenius trace is nonzero, \(q\) is invertible.
  Diagonalize \(X\) after separable extension in (R). Its roots
  are distinct since \(r\bmod2=S\). The trace equations make
  \(Y\) off-diagonal and its entries have product zero. The
  nonzero \(Y\) locus is dense there, with the two choices of
  axis interchanged as necessary. The equations have full rank
  there. The pseudo is an unramified pair, and inertia acts by
  upper unipotents in a common ordering, by the
  special-fibre argument.
  Inertia is generically nontrivial since otherwise the matrices
  would be generated by Frobenius alone, giving dimension at most three.

\smallskip\noindent\(\bullet\)\ At zero Frobenius trace the four-dimensional part is the
  common nilpotent cone \(D_3\), reduced at its generic point by
  (V)
  on the nonzero \(Z\) locus. Intrinsically, on three minimal
  pro-2 generators the matrices are \(1+b_iN\) for one nonzero
  square-zero matrix \(N\). Indeed the trace test forces this,
  and the full locus is irreducible of dimension four by the
  parametrization of \(D_3\). Consequently all three amplitudes
  are generically independent once the nilpotent line is normalized.

The rings have pure special fibres in the sense of minimal primes
by flatness, generic equidimensionality and catenarity. No assertion
about embedded primes is needed.

We also need the choice of generators for the pro-two quotient.
In the following argument \(\eta\) is either of the characters
of \(\Q_2(i)\) and \(\Q_2(\sqrt{-5})\), for later use.

Choose \(B,C,F\) over \(-1,5,2\) in arithmetic reciprocity, also
writing the same letters for their matrices. Thus
\[
  \det B=-1,\quad \det C\equiv1\bmod4,\quad\det F=1,\qquad
                  \eta(B)=-1,\quad\eta(C)=1 .
\]
Here \(B,C\) lie in inertia. The three elements generate
the maximal pro-two quotient by Kummer theory and the
Frattini quotient, for any such lifts. Indeed they are
dual to the square classes \(-1,2,5\) by the Hilbert symbol.
In these coordinates the cup product of two continuous additive
characters is
\[
             \langle b,v\rangle
                =b_Bv_B+b_Cv_F+b_Fv_C .                         \tag{Cup}
\]
Indeed \((-1,-1)_2=(2,5)_2=-1\) and all the other
unordered pairs give \(1\). We write the invariant additively
and extend scalars to \(k\).

\subsection{The exceptional disk at a quadratic residual point}

Use the signed order (A)
and the equations (R), charts (Z) and volume (U)
at exponent three, transported by fixed twist at four and six.
Here we must complete at the \emph{actual} nonzero triple. Use an
upper triangular binary basis with residual action
\(1+\xi E_{12}\). Write \(B_0,C,F\) for the three generators over
\(-1,5,2\) of the pro-two calculation,
so that \(\xi(C)=v_2(\Delta_E)\bmod2\) by the Hilbert symbol.

\subsection{Which completions occur}

Over \(q=0\bmod2\) the triples are common square-zero multiples
by the equations. In particular at the residue they have the
form \(X=xN,Y=yN,Z=zN,\ N=E_{12}\), with \(X=F-dI\) in
the notation of (A). Here are details ensuring that the split
calculation applies away from its vertex.

\smallskip\noindent\(\bullet\)\ The calculations of (V), flatness and (U) work before completion
  over \(O[[q]]\) at all these triples. The monomial argument is
  polynomial on the \(Z\)-ideal, the two-nilpotent dimension bound
  is global, and \(D_m\) is smooth away from its vertex by the
  line and amplitude coordinates. Thus the same depth and
  associated-prime proofs apply. Alternatively the special-fibre
  rings are homogeneous at \(q=0\) in that argument. The
  \(q\)-open and nonzero off-diagonal \(Z\)-opens still contain
  all height-one points needed for (U).

\smallskip\noindent\(\bullet\)\ Evaluating the order on common nilpotent triples sends any group
  element to \(I+\lambda_g N\) with \(\lambda_g\) linear in
  \(x,y,z\). Indeed all products of two of the nilpotents vanish,
  the scalar constant is 1 by the split section, and the same
  order substitution as for (R) is continuous. The three
  \(\lambda_{B_0},\lambda_C,\lambda_F\) form a basis. The generators
  determine the additive character and the matrices \(X,Y,Z\)
  themselves belong to the span of the group over the trace base.
  Read the coefficient for \(C\) directly in (A).
  On the disk write \(C=I+2D\) by (E). Then
  \[
    C-I=2D_{22}I+2D_{21}X+
       (D_{11}-D_{22}-rD_{21})Y+2jE_{12},
           \quad j=D_{12}-qD_{21}\in(4,q).
  \]
  The \(Y\)-coefficient vanishes modulo \((2,q)\), since
  \(r\) does and \(\det C\equiv1\bmod4\) makes
  \(\operatorname{tr}D\) even. In the last term the two
  generators \(8E_{12}=Z\) and \(2qE_{12}=YX-rY\) evaluate
  to \(zN\) and zero respectively. Hence \(\lambda_C\) is
  a multiple of \(z\), necessarily nonzero by the basis assertion.

\smallskip\noindent\(\bullet\)\ This identifies the unique residual triple even for a
  representation for which no exponent-three elliptic lift was
  specified. Substitution gives continuous matrices in its
  completion. In detail the disk order is finite and compact,
  and its linear evaluation in the complete local algebra is
  continuous by the finite presentation. Generic conjugacy gives
  multiplicativity by flatness. The matrix entries recover \(q\)
  and all variables. Conversely any coefficient lift of that
  sign has the signed disk trace, hence gives the integral triple
  by the same order expressions and has the indicated residue.
  The density and generic conjugacy proof for (R) now identifies
  the framed closure. The unramified-pair support follows from the
  disk as at split residue.

In particular for \(\xi(C)=1\) the special fibre is smooth,
of multiplicity one, with reduced tangent the common nilpotent
tangent, by (Z). We denote this smooth germ by \(D_{\rm nil}\).
This description is in the actual Galois coordinates by the
invertible linear change of amplitudes above and conjugation
of the common line.

\subsection{The two charts with zero residual Z}

Suppose \(Z=0\) residually. If \(Y\ne0\) residually, write,
after a lower shear,
\[
 Y=\begin{pmatrix}2&l\\0&0\end{pmatrix},\quad
 X=\begin{pmatrix}r_0-u&b_0\\2u/l&u\end{pmatrix},\quad
 Z=zE_{12},
\quad uz=4l,\qquad q=u(u-r_0+2b_0/l).
\]
Here \(l\) is a unit and \(r_0=a-d\) is the disk function in
(A). The second column of \(Y\) gives the shear, the trace of
\(XY\) determines the lower left entry, and \(ZY=0,ZX=4Y\)
give the remaining equations. Substitution verifies (R).
Eliminate \(q\) by its unit pivot. Both \(u,z\) have valuation
one at the section, so the hypersurface gradient has depth one.
Adjunction gives \(g=1\).

Otherwise \(X\ne0\) residually and \(Y/2\) at the section is an
integral idempotent. Diagonalize it with \(Y_E=2E_{11}\).
Then \(X_{22}=0\) at the section by the mixed trace. Either
off-diagonal unit gives a cyclic basis, with two free frame
parameters given by the image of the chosen cyclic vector.
Normalize the unit to one using diagonal scaling at the section.

\smallskip\noindent\(\bullet\)\ For \(X_{21}\) a unit take \(X=\left(\begin{smallmatrix}r_0&q\\1&0\end{smallmatrix}\right)\).
  Write \(Y_{22}=y,Y_{21}=p\). Then \(Y_{12}=r_0y-qp\).
  The determinant gives \(dy=0\) at the section in characteristic
  zero. From \(ZX=4Y\) we get \(qZ_{21}=4y,\ Z_{11}=r_0Z_{21}-4p\)
  and \(Z_{12}=4(2-y)-r_0Z_{11}\). Here \(Z_E=8E_{12}\),
  and \(ZY=0\) gives \(dZ_{21}=0\) even at \(q_E=0\).
  Thus \(dq,dp\) are free on the saturated tangent beside the
  two frame entries. The first-row residue volume \(\omega_0\)
  of (Vol) is \(dq\wedge dp/2\) up to a unit and frame volume,
  by the determinant derivative in \(y\). This formula continues
  across \(q_E=0\) since the first-row pivots after inverting 2
  are still units there.

\smallskip\noindent\(\bullet\)\ For \(X_{12}\) a unit take \(X=\left(\begin{smallmatrix}r_0&1\\q&0\end{smallmatrix}\right)\).
  Write \(Y_{22}=y,Y_{12}=l\). Then \(Y_{21}=r_0y-ql\),
  \(Z_{11}=4l,\ Z_{21}=4y,\ qZ_{12}=4(2-y-r_0l)\).
  Put \(z=Z_{12}\), \(i=v_2(q_E)\). As \(q_Ez_E=8\)
  with both entries even, \(i=1,2\). Again \(dy=0\) and
  \(q_E dz+z_E dq+4r_{0,E}dl=0\) is the only further
  restriction, by generic dimension. The index of the integral
  projection to \(dq,dl\) has valuation \(\max(0,2i-3)\).
  Here \(\omega_0\) gives \(dq\wedge dl/2\) up to a unit
  and frame volume. Use \(\omega_0\) at \(i=1\) and
  \((z/4)\omega_0\) at \(i=2\) by (U).

These changes of coordinates have unit Jacobian because the
cyclic basis is recovered integrally with unit determinant, and
the mixed trace eliminates one entry with unit coefficient.
In each case \(g=1\), which suffices since \(c\le4\) and \(h=1\).

\subsection{Odd discriminant and the Kummer test}

We record two facts for a quadratic local image. At \(n=8\)
the discriminant valuation is odd. At defect 24 in the twist
family of exponent three, if the valuation is odd then one can
write the \emph{actual} curve as
\[
 y^2=x\big((x+D_0 A)^2-32 D_0^2 d_0\big),\qquad
 A,d_0\in\mathbf Z_2^\times,\qquad D_0=1\ \text{or}\ 2 .             \tag{Quad}
\]

Here are the details. Move the rational root to zero and write
\(x(x^2+a x+B)\). Up to quadratic twist normalize \(v(B)=0,1\).
Then \(2v(a)\ge v(B)\), since otherwise the discriminant of the
quadratic is square. The unit twists can be absorbed into the
parameters. Use Tate's steps as in the triples
and the twist rules there.

\smallskip\noindent\(\bullet\)\ If \(v(B)=1\) the origin gives III by \(v(b_8)=2\). The
  discriminant valuations are 8 for \(v(a)=1\), 9 otherwise,
  giving \(n=7,8\) respectively.

\smallskip\noindent\(\bullet\)\ If \(B\) is odd and \(a\) odd the image is unramified, already
  covered by the triples. For \(a=2A\) with \(A\) even, translate
  \(x\) by 1. The constant \(1+2A+B\) gives II if 2 modulo
  four, otherwise \(B\equiv3\bmod4\) and \(3+4A+B\) gives
  III by \(v(b_8)=2\). The discriminant valuation is six.

\smallskip\noindent\(\bullet\)\ For \(A\) odd let \(m=v(A^2-B)\ge1\). At \(m=1\)
  the same constant gives II and \(n=7\). At \(m=2\) take
  \(A\equiv1\bmod4\) by a unit twist. Then \(B\equiv5\bmod8\).
  Translating by 1 and replacing \(y\) by \(y+x\) gives
  \(2\mid a_1,\ 4\mid a_2,\ a_3=0,\ 4\mid a_4,\ 8\mid a_6\).
  Thus the algorithm reaches at least the starred cubic test,
  and with discriminant valuation eight gives \(n\le4\)
  (at least five components from \(I_0^*\) onwards).

\smallskip\noindent\(\bullet\)\ At \(m\ge3\), \(B\) is square. The local quotient by the
  rational point has roots \(0,2(A\pm\sqrt B)\) by the
  two-isogeny calculation.
  Dividing roots by four gives minimum distance valuation zero
  and closest depth \(m-2\). The split list rules out exponent
  eight even after twisting. For defect 24 the depths are two
  and three. The discriminant valuation of the original model
  is \(6+m\), so odd parity forces \(m=5\).

These calculations use \(v(\Delta)=4+2v(B)+v(a^2-4B)\).
Quadratic twisting preserves its parity, and twisting an exponent
at most six cannot give seven or eight by the break bound. This
proves both assertions.

When \(z\) is a unit the chart (Z) gives \(g=0\). Its binary
tangent is exactly the tangent of \(D_{\rm nil}\). Variation of
the common line is conjugation. Varying the amplitudes gives
cocycles in \(\mathbf F_2 E_{12}\), which project to the fixed
line \(L\subset V\). The image of \(H^1(L)\) in \(H^1(V)\)
has dimension two (the connecting kernel is generated by \(\xi\)).
It is the kernel of pairing with the rational two-torsion point.
On the Kummer plane that pairing is the class of \(x\) by
the halving formula,
with \(D_0^2(A^2-32d_0)\) at zero, a square. The latter value
also follows by taking a sufficiently close nonzero point.

In (Quad) at \(D_0=1\), nonzero valuations of \(x\) must be even,
and factoring out the dominant square from the parenthesis
forces \(x\) square. For unit \(x\), depth one of \(x+A\)
again forces square class 1, depth two fixes \(x\equiv4-A\bmod8\),
and greater depth gives odd valuation five of the parenthesis.
At \(D_0=2\), for \(v(x)\ne1\) the same dominant-square
argument works since \(v(x+2A)\le1\). For \(x=2w\) with \(w\)
a unit, the valuation of \((w+A)^2-32d_0\) must be odd, so
\(w\equiv-A\bmod8\). Thus in either case the pairing has rank
at most one. The two-dimensional Kummer plane intersects the
fixed-line image in dimension at least one, so (D) gives \(c\le3\).
Together with \(h=1\) this suffices at the smooth point too.

\section{Trace, multiplicity and the remaining types}\label{cycles}
On a smooth chart an ordinary volume is available without a
division. On a singular chart the special fibre sometimes
provides a division for free. We give a criterion that does
not assume the ring is Cohen--Macaulay.

\paragraph{Lemma (Trace divisions).}

For the reduced flat framed ring \(D\) above, suppose all
multiplicities in \(Z(D/2)\) are even. Then one can take \(g=1\).
Suppose further that the reduced fibre is smooth at the closed
point, with a single component and multiplicity divisible by four,
and the unramified quadratic twist preserves \(D\). If its scalar
cocycle \(\nu I\) belongs neither to \(W\) nor to the tangent of
the reduced fibre, one can take \(g=2\). In either construction
multiplication of the class by \(2^g z\) still gives a canonical
class for \emph{any} \(z\in D[1/2]\) integral over \(D\), also after
finite coefficient extension.

\par\noindent\emph{Proof.} Choose four functions \(t_i\) giving a finite map from
\(B=O[[t_1,\ldots,t_4]]\) to \(D\) whose differentials are
independent on \(W\). For the first assertion take general linear
forms in ambient variables centred at the section. Avoid the
projectivized tangent cone of the special fibre by the common
kernel and impose the open determinant condition on \(W\).
A finite residue extension suffices. Finiteness follows by
completeness since the linear forms are parameters modulo 2.
Equidimensionality and flatness give dominance on each component.

In the second assertion take invariant functions. With \(x\) a
unit matrix entry on a Frobenius lift, write \(P\) for the invariant
ring. As in (Q2) below
we have \(D=P\oplus xP,\ x^2\in P\), using the entries normalized
by \(x^{\nu(g)}\). On binary matrix variations their differentials
have common kernel exactly the scalar unramified variation.
Consequently general linear combinations of the normalized entries
work on both four-spaces. On the smooth reduced special fibre
these parameters even give an isomorphism by formal inversion.

For a finite map as above, finite duality gives
\[
             \omega_D=\operatorname{Hom}_B(D,B)\,dt_1\wedge
                                      dt_2\wedge dt_3\wedge dt_4 .
\]
For example present over \(B[[Y_1,\ldots,Y_m]]\), with \(D\)
finite over \(B\). Resolve the commuting variable actions on
\(D[[Y]]\) by the Koszul complex of the differences, exact by
successive evaluation. The derived dual of \(D[[Y]]\) is obtained
by extending a finite free \(B\)-resolution and dualizing. On
its Ext modules the transposed differences again give cohomology
only in Koszul degree \(m\), by the same evaluation (the actions
are topologically nilpotent by finiteness and completeness).
In total degree \(m\) this gives the displayed Hom. Adjoining
the \(t_i\) with their graph equations preserves adjunction by
the unit pivots. On the étale open the trace corresponds to the
ordinary pullback volume, as one sees after splitting into sections.

The total trace to \(B\) lands in \(B\) by normality, also for
integral \(z\) times elements of \(D\). For its divisibility on
\(D\) localize at \((2)\). The module is now free over a DVR.
Modulo two its trace is the sum of the residue-field traces
multiplied by the lengths at the generic vertical points, by
filtering the Artin algebra. Thus it is even. The same proof works if
each odd length has inseparable residue extension, since its
field trace vanishes. In the invariant
case the trace is twice the trace on \(P\) of the constant
coefficient. The generic special fibre of \(P\) over \(B\) has
one residue field equal to \(\operatorname{Frac}(B/2)\), since
this holds upstairs and \(P/2\hookrightarrow D/2\). Its length
is half the upstairs length by freeness, hence even. This gives
divisibility by four. These divisibilities hold in \(B\) itself.
The divided trace therefore gives \(dt_1\wedge\cdots\wedge dt_4/2^g\)
on the generic étale open, which includes the section by the
differential test. The undivided integral trace proves the last
assertion. \(\square\)

\subsection{One numerical input}

The two extension closures in an irreducible inertial type
are exchanged by unramified twisting. Their cycles modulo two
are equal as cycles in the same ambient space. They add to
the cycle for the whole inertial type. Indeed the injection
of the reduced flat inertial ring into the product has cokernel
killed by a power of two, whose kernel and cokernel under
multiplication by two have equal lengths at the generic vertical
points.

We will recover the lengths we need from Hilbert--Samuel
multiplicities. At the split quaternionic point this comes down
to one equation in two nonnegative integers,
\[
                             8r+6s=28 .
\]
The only solution is \(r=s=2\). The coefficients are unequal
because the determinant varies differently on the two components.

Fix the actual binary matrices, including their extension class.
For the comparison at five and seven we use (Pair) of
Appendix~\ref{oddcycles}. It compares cycles with determinant
fixed. The next calculation shows why the same relation holds
for multiplicities with determinant varying, without assuming
that forgetting the determinant is smooth at two.

\begin{lemma}\label{detcut}
Let \(A_\tau\) be the framed ring with varying determinant
and \(D_\tau\) the one with determinant \(\chi\), both before
sign selection. Work over a splitting DVR with uniformizer
\(\pi\), denoting reduction by a bar. The determinant parameter
defines a flat map to a disk with central fibre \(D_\tau\).
For each four-dimensional reduced component \(P\) of
\(\overline D_\tau\), let \(m_P\) be the length of
\(\overline D_\tau\) at its generic point.
In \(P[[z]]\), writing \(P\) also for its ring, let \(J\)
be generated by the entries of the matrices after unramified
twist of Frobenius value \(1+z\), minus their residual values.
Then
\[
  2e(\overline A_\tau)=\sum_P m_P w_P,\qquad
                      w_P=e(J,P[[z]]).                          \tag{Det}
\]
The weights thus depend only on the reduced components and
their positions in the common framed space.
For irreducible inertia we can cancel the 2 on the left by
using the lengths for just one sign on the right.
\end{lemma}
\begin{proof}
The determinant ratio \(\det\rho/\chi\) is unramified by
Section~\ref{weiltraces}. Put \(1+d=(\det\rho/\chi)(F)\).
Adjoin a square root and untwist by the corresponding
unramified character. This gives
\[
 A_\tau[[z]]/\big((1+z)^2-1-d\big)
                   \simeq D_\tau[[z]] .
\]
Indeed the cover is free quadratic, étale after inverting two.
Both sides are reduced and flat over the DVR. Twisting and
untwisting preserve type on coefficient points, so descend by
density and remain inverse. Setting \(z=0\) gives
\(A_\tau/d=D_\tau\) integrally. Flatness of \(A_\tau\) over
the determinant disk follows by faithfully flat base change
\(d\mapsto 2z+z^2\), since the right side is flat over the
\(z\)-disk by the local flatness criterion.

Modulo \(\pi\), powers of the maximal ideal downstairs give
twice the colength upstairs by freeness. Its extension is
precisely the ideal in (Det). A formal variable preserves
generic length by flatness with field fibre at the extended
prime. Additivity of the leading term along a prime filtration
now gives (Det). Indeed Artin--Rees bounds the induced filtration
on each submodule between two fixed shifts of its ideal filtration.
Lower-dimensional factors, including embedded ones, disappear.
The same point criterion and characteristic-zero separability
give base change of the flat closures under finite coefficient
extension. Reduction over the new uniformizer just extends
residue fields, preserving the lengths by separability.
We use splitting coefficients only to compute these lengths.
The trace divisions take place back over the unramified DVR,
where the elliptic sign is defined by Section~\ref{weiltraces}.
\end{proof}

\paragraph{Which compact type enters the formula?}
For a supercuspidal representation \(\pi\) here the inertia
determines one unramified twist class. For irreducible
inertia use Schur's lemma. For two lines exchanged by
Frobenius, match the Frobenius squares and rescale one
line. Thus the crystalline type \(\sigma\) in
Emerton--Gee, Theorem 8.2.1, occurs once in each member
of this class and nowhere else.

Here is a tree proof of the case of Pašk\=unas
\cite[Theorem 1.3]{PasType} we need. Twist both \(\pi\)
and \(\sigma\) to make \(\pi\) primitive. Let \(K(m)\)
be the principal congruence subgroup of level \(2^m\).
For conductor exponent \(2m\) or \(2m-1\) we claim
\[
                        \sigma=\pi^{K(m)}.                       \tag{KType}
\]
Work over algebraically closed coefficients of characteristic
zero. By Loeffler--Weinstein \cite[Theorems 3.3, 3.5--6 and
Proposition 3.4]{r3018}, \(\pi\) is compactly induced
from \(\lambda\) on the vertex stabilizer \(ZK\) or the
edge stabilizer \(H\), respectively. The right side \(V\)
is irreducible. In the vertex case it is the fibre at
the base vertex \(o\). In the edge case it is the sum of
the three incident fibres, \(\operatorname{Ind}_I^K(\lambda|_I)\).
Indeed these spaces are fixed by \(K(m)\) by the inducing
level, and are \(K\)-stable.

First compare dimensions. Extend both types to \(ZK\)
by the central character of \(\pi\). Their compact inductions
to \(G\) are isomorphic. For \(V\) the induction is \(\pi\)
in the vertex case and the sum of \(\pi\) and its unramified
quadratic twist in the edge case, by inducing from \(ZI\)
back to \(H\). These exhaust the unramified twists with
that centre since the quadratic twist is trivial on \(ZK\).
The edge summands are distinct since reciprocity gives
\(\dim\operatorname{Hom}_K(V,\pi)=1\) by irreducibility
at level \(K(m)\). The induction of \(\sigma\) has exactly the same
simple quotients with the same multiplicities. They are
projective at fixed centre by compact induction and averaging
modulo the centre. Split them off. Any nonzero remainder
would have a simple quotient since it is a summand of a
finitely generated module.

Write inverse intertwiners \(A,B\) in vertex blocks, with
\(A\) going from the induction of \(\sigma\) to that of
\(V\). For each vertex \(y\),
\[
 \operatorname{tr}(B_{oy}A_{yo})
     =\operatorname{tr}(A_{yo}B_{oy})
     =\operatorname{tr}(A_{oy}B_{yo})
\]
by equivariance under an element of \(G\) exchanging
\(o,y\) (swap the two axes and rescale in elementary
divisor coordinates).
Summing gives \(\dim\sigma=\dim V\), since a vertex fibre
is finite dimensional and its image has finite support.

This dimension is \(2^{m-1}\) or \(3\cdot2^{m-2}\),
strictly less than \(2^m\). Thus the upper translations
by \(2^m\Z_2\) act trivially on \(\sigma\). A character
of higher conductor would have at least \(2^m\) conjugates
under diagonal units. The same holds for all \(K\)-conjugates
of this subgroup.

In the vertex case a vertex at distance \(j>0\) lies
in the \(K\)-orbit of \(\operatorname{diag}(2^j,1)o\).
On its fibre the translations just tested include, in
base coordinates, upper translations by \(2^{m-1}\Z_2\).
They have no fixed vector since the upper characters of
\(\lambda\) all have conductor \(2^m\). In the edge case
move the base edge from \(o\) to \(\operatorname{diag}(1,2)o\)
out by \(\operatorname{diag}(1,2^j)\), \(j>0\).
These orbit descriptions follow by elementary divisors,
using the farther endpoint for edges. Use lower translations
instead. The lower translations by
\(2^{m-1}\Z_2\) on the base fibre are exchanged by \(w\)
with upper ones by \(2^{m-2}\Z_2\), again without invariants
by \cite[p.~8]{r3018}. Thus in either case the copy of
\(\sigma\) in \(\pi\) is supported on \(V\), proving (KType).

Write \(e_3\) for the varying-determinant multiplicity at
exponent three. Its compact type has reduction
\(\mathbf1+\mathrm{St}\) by (E). For the odd exponents
\(n=5,7\) the compact class is \(b(\mathbf1+\mathrm{St})\)
as computed below. Cancelling the common factor two for the signs in
(Pair) gives the length comparison directly. We also
record the numerical implication used below, which requires
only the weighted sums. By (Pair) and (Det) we have
\[
                  e(\overline A_\tau)=b e_3 .                    \tag{BM}
\]
The quadratic chart constructs the exponent-three ring even
without an elliptic lift of exponent three.

\paragraph{Finding the ramified self-twist.}
For \(e=8\) compute on \(E[3]\). By Section~\ref{localwd} the
three-adic and dyadic parameters of the dual Tate modules at 2
both give \(\operatorname{rec}(\pi_2\otimes|\det|^{-1/2})\) over
\(\mathbf C\) for the packet of \(E\). A power of Frobenius
centralizes irreducible inertia, hence is scalar. Thus we lose
nothing by semisimplification. Dualize back. Reduction is faithful on inertia
of order eight since the kernel is pro-three. On the four lines
\(\mathrm{PGL}_2(\F_3)=S_4\), with sign given by determinant.
Inertia has determinant one and contains \(-I\), the only
involution in \(\mathrm{SL}_2\). Its projective image is
therefore the four-group of double transpositions. A Frobenius
lift is odd, so it fixes just one of these three involutions
under conjugation. Call it \(u\). Inertia fixes it too.
The two lifts in the inertia image differ by sign, so either
lift \(U\) satisfies for every Weil element \(g\)
\[
               gUg^{-1}=\eta(g)U,\qquad \eta(g)\in\{\pm1\}.
\]
Thus \(U\) intertwines the twist by \(\eta\). Dualizing
preserves the identity since \(\eta^2=1\), as does passage
to the other extension by unramified twist.

The orbits of \(u\) form two pairs. Write \(\delta\) for the
sign of the action on the two pairs. Then
\(\eta=\delta\,\mathrm{sgn}\). Indeed in the centralizer of
\(u\) in \(S_4\), of order eight, the elements commuting with
the lift modulo three come from \(\F_9^\times\), since the
lift squares to \(-I\). Projectively these form a cyclic group
of order four. A generator is odd and swaps the pairs.
The other two double transpositions are even and swap them.
This proves the identity and shows that \(\eta\) is ramified.

Write \(y^2=x^3+Ax+B_0\) and let \(p,q\) be the products
of the abscissae in the two pairs. The sum \(p+q\) belongs
to the ground field since the partition is stable. For
Serre's resolvent \cite[p.~305]{Ser}, factor the three-division
quartic by these pairs. The tangent condition \(x(2P)=x(P)\)
gives
\[
  3(X^2-tX+p)(X^2+tX+q)
      =3X^4+6AX^2+12B_0 X-A^2 .
\]
Put \(d=2A-3(p+q)\). Comparing coefficients gives
\[
  d+4A=-3t^2,\qquad 9(p-q)^2=d^2-4Ad+16A^2 .
\]
Multiplying and using \(t(p-q)=4B_0\) gives
\(d^3=-64A^3-432B_0^2=\Delta\).
After removing the common power of two from \(d,4A\),
the quadratic form is odd. Thus \(p-q\ne0\) and detects \(\delta\). The permutation sign cuts out
\(\Q_2(\sqrt{-3})\) by the Weil pairing. Thus \(\eta\) has square class
\[
             -3(d^2-4Ad+16A^2).                                  \tag{Tw}
\]
It is a ramified unit class, either \(-1\) or \(-5\), since
5 gives the unramified quadratic extension.

\subsection{Which components can occur?}

Write \(D_3\) for the one-sign exponent-three ring. For odd
exponent \(2m-1\) the pro-two group \(I\) has only trivial
simple reductions. Induction therefore gives
\(a=b=2^{m-2}\) by the permutation representation on three
letters. Hence (BM) multiplies the exponent-three number by
two at five and four at seven. At six for \(e=8\) untwist
to five. A quadratic twist acts trivially on the entire
framed special fibre.

\paragraph{Support from the compact calculation.}
For all these types and those at eight the reduced trace lies
on the same special-fibre disk as at three. To see this,
take the compact module \((P'\otimes L)_K\) of
Section~\ref{compact} for a stable type lattice \(L\).
Its reduction has a filtration with factors the spherical
module modulo two. Indeed compact projectivity gives exactness
on the composition series of the reduced type. The only simple
weights are the trivial one and the plane. They give isomorphic
modules by (E), since the permutation representation is their
direct sum and the two copies in the tree proof are interchanged
by \(w\). More explicitly on the dual
\(J^I=J^K\oplus wJ^K\), the constants contribute \(J^K\),
leaving another copy. This argument commutes with residue
extension.

Thus the compact module is finite over the lifted parameter
disk by compact Nakayama. Its central support contains the
traces of all absolutely irreducible coefficient lifts with
determinant \(\chi\) by the evaluation pairing. The reduction of that support lies on
the indicated disk by Nakayama. This applies to every
coefficient lift for irreducible Weil representation. In the
principal series case reducible lifts also have unramified
residual semisimplification. Indeed their characters are
unramified twists of fixed cyclotomic powers times the finite
characters of the type, in finitely many orders. At fixed determinant
each family is finite over the trace disk, hence has closed
image. Indeed the free value on Frobenius reduces to 1
and satisfies \(X^2-\operatorname{tr}(F)X+1=0\).
Their reductions lie on the disk since the finite characters
have two-power order. Taking the union with the compact support,
reducedness and density prove the assertion on every component.

At local \(S_3\) this leaves just the framed crystalline special fibre
by absolute irreducibility. It is smooth of dimension four
and occurs with length one for \(D_3\). Thus at exponent five
the one-sign length is two by (Det) and (BM). This gives
\(g=1\), and \(c\le3\).

\paragraph{Where the Frobenius roots are distinct.}
For trivial or quadratic residue the disk gives an unramified
pair. Use \(B,C,F\) from (Cup). We claim that wherever
\(\operatorname{tr} F\ne0\) in characteristic two,
\[
   C-I=H_*(\operatorname{Ad}F-1)(B-I),\qquad H_*(T)\in T k[[T]],       \tag{In}
\]
with a single series independent of type. Here \(k\) is the
residue field. In particular these components cannot meet a
residual point with \(C\ne I\).

Indeed in the maximal pro-two quotient let \(N\) be inertia.
The quotient splits by \(F\) and \(N\) is normally generated
by \(B,C\). Thus the maximal elementary abelian quotient of
\(N\) is generated by \(B,C\) over \(\F_2[[T]]\), with
\(1+T\) conjugation by \(F\). Relations have zero constant
terms by (Cup). Their linear terms span exactly the line
\(TC\). To see this, a functional on \(B,C\), extended by
zero at \(F\), lifts to a crossed homomorphism in
\(\F_2[T]/T^2\) with unramified action \(1+T\) precisely
when it kills the linear coefficients of the relations.
Indeed restriction gives an equivariant homomorphism on
\(N\), and conversely one extends it by zero on the splitting.
The obstruction is cup product with unramified parity, by
taking the coefficient of \(T\). The test on the absolute group
is the same since the crossed maps together with their action
land in a finite two-group. By (Cup) this is evaluation
at \(C\). Hence there is a relation \(T(C-H_*(T)B)=0\).

On a component with distinct roots the inertia differences
lie on a single upper nilpotent line in an eigenbasis of
\(F\), by the trace argument of Section~\ref{quadratic}.
They add on multiplication and \(T\) acts invertibly on that
line. This gives (In). The series converges in the original
complete ring since \(\operatorname{Ad}F-1\) is residually
nilpotent. Its reduction kills \(B-I\) since the residual
matrices commute.

Put \(Y=B-I\). Consequently such a component is a quotient
of the completed chart
\[
  \det F=1,\quad \operatorname{tr}Y=\det Y=
                                   \operatorname{tr}(FY)=0 .    \tag{Ord}
\]
Indeed \(F,Y\) recover all three generators by (In).
At zero Frobenius trace the only possible component is the
common nilpotent cone \(D_{\rm nil}\) of Section~\ref{quadratic},
since that cone is irreducible of dimension four, smooth away
from its vertex. All components under consideration have
dimension four by flatness and catenarity.

\paragraph{Two weights at the vertex.}
At trivial residue (Ord) is a domain of dimension four.
Eliminate a diagonal entry of \(F\) and write
\(Y=\left(\begin{smallmatrix}y&p\\q&y\end{smallmatrix}\right)\).
The initial equations in the six remaining variables are
\[
                  y^2+pq=0,\qquad F_{12}q+F_{21}p=0 .
\]
They form a regular sequence, hence define the graded ring
by successive passage to initial forms. This ring is a domain.
The first equation is irreducible, and on \(p\ne0\) both
\(q,F_{21}\) can be eliminated. Setting \(p=0\) drops
dimension, so \(p\) is regular by the complete intersection
property. Thus there is at most one component of each kind.
Both occur for \(D_3\) with length one by
Section~\ref{quadratic}.

In (Det) put \(F'=(1+z)F\). On (Ord) the ideal \(J\)
is generated by \(F'-I,Y\) by (In). The twisted chart is
free quadratic over the ring in \(F'-I,Y\) with equations
\[
             \operatorname{tr}Y=\det Y=\operatorname{tr}(F'Y)=0 .
\]
Indeed adjoin \(z\) with \(z^2=\det F'-1\) and recover \(F\).
After the linear elimination the two homogeneous quadrics
are a regular sequence, of multiplicity four by their Hilbert
series. Thus \(w_{\rm ord}=8\).

On the cone, \(\det(F'-I)=z^2\) belongs to \(J^2\).
Consequently the maximal ideal \(\mathfrak m=J+(z)\)
satisfies \(\mathfrak m^{j+1}\subset J^j\) for \(j\ge1\),
so both ideals have the same multiplicity. The cone has
degree-\(j\) dimension \((2j+1)\binom{j+2}{2}\) by (V).
Its multiplicity is six, unchanged by a formal variable.
Thus \(w_{\rm nil}=6\). The exponent-three number is
\(8+6=14\). At five the two lengths, allowing zero for
absence, therefore satisfy \(8r+6s=28\), as promised.
This proves (Q1) below. Section~\ref{quat} will give
\(g=2\) in the conjugate slicing basis. Here \(c\le5\) and
the extra sign gives \(h=1\).

\paragraph{Quadratic residue.}
At five the ramified self-twist gives even lengths on both
parts by the free quadratic calculation (Q2) below. That
argument uses only the common line and the two supports for
evenness. Thus \(g=1\) by the trace lemma.

Away from the vertex \(w_{\rm nil}=1\) whenever inertia is
nontrivial. Indeed a nonzero inertia difference recovers the
line in the complete local ring by one unit entry. The action
of \(F'\) on it recovers \(1+z\), so \(J\) is the maximal
ideal of the smooth chart.

At seven the residue is ramified. If \(C\ne I\) residually,
only this last component occurs, with one-sign length four
by (BM) and (Det). Otherwise \(B-I\ne0\) residually. In (Ord) the
unit entry of \(Y\) gives the line and one amplitude.
Frobenius is upper triangular in that basis. Thus (Ord)
is smooth of dimension four and the same quadratic calculation
with arbitrary triangular \(F'\) gives \(w_{\rm ord}=2\).
Both components occur with length one for \(D_3\) by
the chart \(uz=4l\) in Section~\ref{quadratic}. Hence
\(2r+s=12\), so at least the cone length is even.

If \(r\) is even the trace lemma already suffices. Suppose
\(r\) is odd. If \(c\le3\), an undivided
volume suffices. Otherwise \(W\) cannot be tangent to (Ord).
Indeed take \(Y=E_{12}\) at the residue and replace \(F\)
by \(FB^{-1}\) if necessary to have residual identity.
This changes neither the invariant line nor the action on
the elementary abelian inertia quotient. On the tangent of
(Ord) both variations have lower entry zero by differentiating
the determinant and mixed trace equations. The variation of
\(C\) vanishes by (In), since the trace-zero upper triangular
variation of \(F\) commutes with \(E_{12}\). Thus the plane
class only sees upper entries on \(B,F\), and the \(B\)
entry is a coboundary since \((B-I)V\) is the upper line.
Thus \(\dim pW\le1\) and (D) gives \(c\le3\) if
\(W\) is tangent.

So when \(c=4\), choose a function vanishing on (Ord) with
nonzero differential on \(W\). Lift it as the first trace
parameter of the trace lemma, adding the square of a general
linear form to avoid vanishing identically on any component.
Complete to parameters by general linear forms independent
on \(W\). These open choices are possible by prime avoidance
after residue extension. On the distinct part the first
parameter is a square modulo two, though it is not a square
in the fraction field of the parameter ring modulo two.
The finite residue-field
extension over the parameter field is therefore inseparable,
with zero field trace. On the cone the length is even.
Thus the same trace proof gives \(g=1\) whenever needed.
Throughout the quadratic cases \(c\le4\) and \(h=1\).

\subsection{The common cone at exponent eight}

Here \(\xi(C)=1\) by odd discriminant valuation. By (In)
only the common nilpotent cone occurs. We need divisibility
of its length, which follows directly by twisting.

At defect eight use the ramified self-twist \(\eta\)
of (Tw), preserving the chosen extension. At defect four
use unramified parity \(\nu\) and a second twist \(\eta\).
Indeed the inertia characters have order four and are inverse
to one another, since the determinant on inertia is trivial
and the only involution in \(\mathrm{SL}_2\) is \(-I\).
Their common square is nontrivial and Frobenius invariant.
Extend it quadratically by giving a Frobenius lift value one.
Twisting interchanges the characters, preserving the whole
inertial condition, both for supercuspidals and for principal
series. Thus the group of twists used has order \(2^a\)
with \(a=1,2\), respectively.

For completeness take generators of the maximal pro-two
group dual to these characters and complete to a basis
modulo squares and commutators. This is just an invertible
change of the three generators. Choose a diagonal unit entry
\(x_i\) of each of the first \(a\) matrices in the residual
triangular basis. As in (Q2), normalizing those matrices
by their respective \(x_i\) makes them invariant, and the
ring is free over its invariants on the square-free monomials
in the \(x_i\). Generation follows by adjoining the units
with their squares prescribed. Independence follows by
character projection after inverting two and torsion freeness.

At the generic point of the cone there is no residue-field
extension. An unused generator has a nonzero amplitude,
since the three amplitudes are independent and the change
is invertible over \(\F_2\). Its matrix is invariant.
Subtract the identity to recover the common line over the
lower field. The normalized matrices act on that line by
\(1/x_i\), recovering all the units. There is only one
prime above the lower prime by pure inseparability.
Hence the generic length is divisible by \(2^a\) by
localizing the free extension. At defect eight the trace
lemma gives \(g=1\), sufficient with \(c\le4\) and \(h=1\).

\paragraph{The principal series.}
For \(e=4\) the other possibility is the pair of unit
characters \(\mu,\mu^{-1}\) of order four. Their equal conductor
exponents sum to eight. Twist by \(\mu\) on the determinant.
This preserves reduction and gives \(1,\psi\) with
\(\psi=\mu^2\) of conductor 8, since 5 generates
\((\mathbf Z/16)^\times/\{\pm1\}\). We allow any detecting type.

The compact restriction is the union by local constancy of
\(V_j=\operatorname{Ind}_{K_0(2^j)}^K\psi(d)\), \(j\ge3\),
with \(d\) the lower-right entry. For unit characters
\(\alpha\beta=\psi\), the dimension of Hom from \(V_j\)
to the principal series of \(\alpha,\beta\) is
\[
             \max(0,j+1-c(\alpha)-c(\beta))
\]
where \(c\) is the conductor exponent. Indeed upper triangular
orbits on lines modulo \(2^j\) have representatives
\([1:-2^i]\), \(0\le i\le j\), by the truncated valuation of the lower
entry. Conjugate an upper triangular matrix with entries
\(a,b,d\) by the lower shear of entry \(2^i\). Its new
lower-right entry is \(u=d+2^i b\), and the lower-left
entry is \(2^i(a-u)\). Thus \(a/u\) and \(d/u\) range
independently over units congruent to 1 modulo \(2^{j-i}\)
and \(2^i\), respectively. The orbit contributes one precisely
when \(\alpha(a/u)\beta(d/u)\) is identically one,
giving the formula.

For \(1,\psi\) the count \(j-2\) is \(\dim\operatorname{End}_K V_j\)
since \(V_j\) is exactly the \(K(j)\)-fixed space.
Thus \(V_3\) and all successive layers are irreducible
and distinct by semisimplicity. For \(\theta,\theta\psi\)
with \(\theta\) primitive modulo four the count is
\(\max(0,j-4)\). Hence every layer from \(j=5\) occurs
also for this different inertial pair. Only \(V_3\) and
\(V_4/V_3\) remain. Both reduce to four copies of
\(\mathbf1+\mathrm{St}\) in the Grothendieck group, by
induction through \(I\) of index \(2^{j-1}\) over \(K_0(2^j)\).
The length divisibility above works for either choice.

There is a finite check of the two Hom counts. Use the
\(3\cdot2^{j-1}\) lines over \(\mathbf Z/2^j\) as cosets.
In determinant-one frames an upper triangular matrix carrying
one chosen column to \(u\) times the next one has lower-right
correction \(ad/u\). Propagate values with sign
\(\psi(ad/u)\psi(d)\), including \(\theta(ad)\) for the second
test. Each orbit with consistent values contributes one.
The supplementary program \texttt{verification/types.py} uses
the translation by one and diagonal generators \(-1,5\) in
each position. It gives the stated counts for \(3\le j\le12\).

\paragraph{The numerical test at defect four.}
For both types of defect four the unramified twist preserves \(D\). The only
scalar characters in the common nilpotent tangent are multiples
of \(\xi\), from varying the common line. Indeed variations of
the amplitudes alone have just the upper entry, and the lower
shear gives \(\xi I\) in matrix variations. Thus \(\nu I\)
in cocycle coordinates is outside that tangent. If it is outside
\(W\) too, use \(g=2\) by the trace lemma. Otherwise it adds
a third independent vector to the kernel of plane projection
to cohomology on \(W\). The two framing coboundaries are there
already. Indeed the centralizer of the transvection has dimension
two. Commutators from \(E_{11}\) and \(E_{21}\), written as
cocycles, give \(\xi E_{12}\) and \(\xi(I+E_{12})\), respectively.
Both project to coboundaries in \(V\) and vanish on the kernel of \(\xi\), unlike \(\nu I\).
Now (D) gives \(c\le3\) and \(g=1\) suffices. This proves the
numerical test with \(h=0\).

\section{A second division at split quaternionic points}\label{quat}
We need a volume divisible by four. The ramified self-twist
makes a trace count twice. Its quotient has generically reduced
special fibre. There a single dependence among the four
differentials will give the other factor of two.

Which four coordinates should we use? If the off-diagonal entries
see all four tangent directions, they suffice. Otherwise we must
detect a scalar direction. We will show that inertia already sees
it, and use just the trace of \(BC\). The same coordinates work on both components.
Where Frobenius has distinct roots, we can move it while
fixing inertia. On the cone all three matrices commute.
There we use the fact that their common orbit contracts
to the identity.

Take trivial local residue, fixed cyclotomic determinant and weights
\(0,1\). Untwist exponent six locally to five throughout the local
proof. This preserves the framed problem up to isomorphism, the
saturated tangent in cocycle coordinates, and the conjugation action.
Use the ramified self-twist \(\eta\) of (Tw). In the split
case it is exactly the third square class \(z\) in (L).
Indeed at depth one we may take the cubic
\((x+a)(x^2-1)\) with \(a\) even. Quadratic twists preserve
the projective action and the derivative classes. Now
\(z=a^2-1,\ A=-1-a^2/3,\ \Delta=64z^2\), so
\(d/4\equiv1\bmod8\). Dividing (Tw) by 16 gives \(7\) or
\(3\) modulo eight according as \(a^2\equiv0\) or \(4\),
exactly \(z\). At quadratic residue we use only that the
class is \(-1\) or \(-5\).

Let \(R\) be the reduced flat framed closure for the extension
of the elliptic point over a finite \emph{unramified} coefficient DVR
\(O\) with residue field \(k\) containing \(\mathbf F_4\).

Write \(R_3\) for the one-sign exponent-three ring and \(R\)
for this one-sign exponent-five ring. The two weights in
Section~\ref{cycles} gave
\[
                        Z(R/2)=2Z(R_3/2).                        \tag{Q1}
\]
The two generically reduced parts of \(R_3/2\) were described
in Section~\ref{quadratic}. Use the generators chosen there. Fix
a frame with axes conjugate over the binary field, as in the
cyclic calculation. The construction in this frame works also
on a strict slice by an unramified coefficient extension.

\subsection{The integral self-twist quotient}

Write \(\epsilon(g)=(1-\eta(g))/2\), \(x=B_{11}\) in the global
slicing basis of (J), and \(P=R^{\eta}\) for the fixed subring
under twisting. The notation denotes invariance under the
involution, with no division by two understood. We have
\[
                 R=P\oplus xP=P[X]/(X^2-x^2).                    \tag{Q2}
\]
Indeed \(x\) is an odd unit for the involution. Use as even
generators the entries of \(g/x^{\epsilon(g)}\) on the three
generators and \(x^2\). The closed subalgebra they generate is a
complete Noetherian quotient of a power series ring, and adjoining
\(x\) as in (Q2) surjects by completeness. Independence follows
by applying the involution and using torsion freeness. This
also identifies the fixed subring. Everything respects diagonal
conjugation weights.

The argument through the length comparison also works for
quadratic residue at five, taking \(B\) upper triangular
modulo two so that \(x\) is still a unit. At each generic
point of \(P/2\) the residue field is the same
as that upstairs. The possible extension is purely inseparable
of degree at most two. On the common nilpotent cone \(C-I\)
recovers the common line. On the distinct locus the common line
is a Frobenius eigenline, hence separable over the lower field
(use the normalized Frobenius). It is defined upstairs by the
nontrivial inertia, so descends. Indeed trivial inertia would
leave just Frobenius, hence dimension at most three. Knowing
the line recovers \(x\) since \(B\) acts by 1 there.
Over each lower prime the quadratic equation is purely
inseparable, so there is just one upper prime. Localizing gives
a free rank-two extension of Artin rings. With identical residue
fields the upper length is twice the lower length. This proves
evenness at quadratic residue as required in Section~\ref{cycles}.

Return to split residue. By (Q1) the upper length is two,
so the lower length is one. The vertical height-one rings of
\(P\) are DVRs with uniformizer 2.

\subsection{Which generator detects a scalar tangent?}

Consider an integral fixed-determinant tangent at \(\rho_E\).
Since the residual representation is trivial, a scalar reduction
has the form \(v(g)I\) for an additive character \(v\) with values
in \(k\). We claim
\[
           v(B)=0,\qquad v(F)=b_F v(C)=c_F v(C).                 \tag{Q3}
\]
Here we temporarily use the binary root axes of (L). Write
\(D_g=(\rho_E(g)-I)/2\) and reduce its entries to \(k\). The upper and
lower off-diagonals \(b_g,c_g\) and
\(t_g=\operatorname{tr}(D_g)\bmod 2\) are additive, since
\(D_{gh}=D_g+D_h+2D_gD_h\). The determinant gives
\((t_B,t_C,t_F)=(1,0,0)\), and \(b_C=c_C=1\) since the first
two classes in (L) have odd valuation at depth one.

Write the trace-zero cocycle of the lift as
\[
 Z_g=d\rho(g)\rho_E(g)^{-1}=s_g I+2Y_g,\qquad
 s_g=(Z_g)_{11},\quad \operatorname{tr}Y_g=-s_g .
\]
Expanding the adjoint action gives
\[
 Z_{gh}\equiv Z_g+Z_h+4(D_gY_h-Y_hD_g)\pmod8 .
\]
In particular \(s\bmod4\) is additive. Since \(B\) has order two
in the abelianization, \(v(B)=0\).

For the upper entry use \(M=(O/4)(1)\). Indeed
\(\chi_{\rm cyc}(g)=1+2t_g\bmod4\). Writing
\(y_g=(Y_g)_{12}\bmod4\) gives
\[
         y_{gh}=y_g+\chi_{\rm cyc}(g)y_h+2b_gv(h).
\]
Here doubling identifies \(k\) with \(2M\), using any lift.
By Kummer theory \(\bar y\) lifts to a cocycle \(u\) in
\(M\). In each coefficient coordinate the map on classes
is passage from fourth-power to square classes, and the
residual action is trivial. Write \(y=u+2w\). Cancelling
\(u\) gives
\(w_{gh}=w_g+w_h+b_gv(h)\), so \(b\cup v=0\).
The lower entry gives \(c\cup v=0\) in the same way.
Now (Cup) gives (Q3).

Thus every nonzero scalar reduction has \(v(C)\ne0\).
If the self-twist has class \(-5\), then \(z=3\) and the first two
have product 5, so \(b_F+c_F=1\) and there is no such direction.
The argument applies to the saturated lattice since its elements
are integral tangents satisfying the cocycle and determinant
identities. Scalar reduction is independent of the frame.

\subsection{The half-trace on the cone}

Return to the slicing basis and put
\[
 T=\operatorname{tr}(BC)/x\in P,\qquad
 \alpha=\operatorname{tr}(BC)/2=x(T/2)\in R[1/2].
\]
Here \(\eta(BC)=-1\). Both inertia matrices are unipotent
on a common line on both parts of the reduced fibre. Thus
\(T\) vanishes in each vertical residue field of \(P\).

Lift parameters modulo two to give a finite map
\(A=O[[t_1,\ldots,t_4]]\to P\). Since \(P\) is reduced and
each component dominates by dimension, \(P_*=P\otimes_A A_{(2)}\)
is free over the DVR. By (Q2) its reduction is a product of
the vertical residue fields. Thus \(T/2\in P_*\). Its characteristic
polynomial has coefficients in \(A_{(2)}\) by freeness and in
\(A[1/2]\) by normality and integrality there. Their intersection
is \(A\). Thus \(\alpha\) is integral over \(R\), without assuming
\(T/2\in P\).

At the generic point of the common cone write \(K\) for the
common residue field in (Q2), \(r=\overline{T/2}\),
\(x_0=\bar x\) and \(H=x_0r\). We claim
\[
                         H\in k.                                 \tag{Q4}
\]

Parametrize the cone with a scale variable \(z\),
\[
 B=I+zbN_l,\quad C=I+zcN_l,\quad F=I+zfN_l,\quad
 N_l=g_l E_{12}g_l^{-1},\quad
 g_l=\begin{pmatrix}1&0\\l&1\end{pmatrix}.
\]
This embeds the completed cone ring in \(L[[z]]\) for
\(L=k(l,b,c,f)\) by dominance and separation of homogeneous
degrees in \(z\). By integrality \(H\in L[[z]]\).

Clear denominators in \(u\alpha=v\) with \(u,v\in R\) and
\(u\) nonzero on the cone, using \(T/2\in P_*\). Formal
conjugation near the identity acts on \(R\) by density of
coefficient points. It preserves this equality with the same
\(\alpha\) since \(2\alpha\) is a trace and 2 is regular.
Reduce coefficientwise at the generic point. The conjugated
denominator is a unit there by its constant term, so the ratio
remains \(H\). Now \(g_l\operatorname{diag}(1+U,1)g_l^{-1}\)
scales \(z\) by \(1+U\). Thus \(H\) is constant in \(z\)
since \((1+U)^j\ne1\) for \(j>0\). At \(z=0\) its monic
equation specializes over \(k\), so this element of \(L\)
belongs to \(k\), proving (Q4).

Thus \(dH=0\) in \(K\) itself. For \(w=\overline{B_{12}/x}\) we have
\[
 x_0^{-1}=1+lw,\qquad l=\frac{\bar C_{21}}{\bar C_{11}-1}.
\]
Indeed \(x_0=1+zbl\) and \(z,c,l\) are nonzero.
Thus \(r=H(1+lw)\) gives
\[
        dr\wedge dw\wedge d\bar C_{21}\wedge d\bar C_{11}=0
                          \quad\text{in }\Omega^4_{K/k}.          \tag{Q5}
\]
This computation uses the parametrization only for identities
of field elements. No separability of its field extension is
needed.

\subsection{The fourth direction and a weight-zero form}

\paragraph{Proposition (Quaternionic volume form).}

At the split elliptic section there is an integral canonical class
of conjugation weight zero evaluating on the saturated four-space
with valuation \(-2\). The two-sign marked problem has such a
class with valuation \(-3\).

\par\noindent\emph{Proof.} Write \(\mathcal T\) for the lattice cut out on the
ambient integral tangent by the generic tangent equations of
\(R\). It is free of rank four by generic smoothness and saturated
by construction. We use nine variables, three entries of each
generator with the remaining diagonal entry solved by determinant.
The three weights on each are \(0,1,-1\). There are three integral
vectors
\[
           g\longmapsto [X,(\rho_E(g)-I)/2],\qquad
                   X=E_{11},E_{12},E_{21},
\]
independent modulo two by (F).
A unit minor splits off their span. We never need to compute
the fourth vector.

Put \(W=\mathcal T/2\) and project by \(p\) to all the
off-diagonals. In the slicing basis coefficient conjugation
interchanges the two lists up to units on \(W\), since the
elliptic representation and its sign descend and the axes are
conjugate. On matrix variations
at the identity, normalizing \(g\) by \(x^{\epsilon(g)}\)
does not change the off-diagonal entries.

\paragraph{Both divisions in one trace.} Suppose
\(\Omega=du_1\wedge\cdots\wedge du_4\) with \(u_i\in P[1/2]\)
regular at all vertical height-one primes of \(P\). We claim
\[
 \bigwedge_i d\bar u_i=0\ \text{at every vertical generic point}
                   \quad\Longrightarrow\quad
                    \Omega/4\in\omega_R.                         \tag{Q6}
\]
We pull the form back to \(R[1/2]\). The \(t_i\) only test
integrality, so we need no independence on \(W\).

Choose the \(t_i\) with \(d\bar t_i\) a basis in every such
field. Indeed start with parameters \(z_i\) modulo two and power
series generators \(y_j\) in the maximal ideal of \(P\). Take
\(t_i=z_i^2+\sum_j z_1^{2n_{ij}}y_j\) with \(n_{ij}>0\).
They generate the ideal of the four squares by Nakayama.
Grouping over squares shows that \(d\bar y_j\) span. The
dimension is four since finite extension from
\(\operatorname{Frac}k[[\bar z_1,\ldots,\bar z_4]]\) preserves
the degree over squares. Thus each differential determinant is
a nonzero polynomial in the coefficients. The powers of
\(\bar z_1^2\) form a common infinite set, so we can avoid all
zeros at once.

Hence \(P_*/2\) is finite separable over \(\operatorname{Frac}(A/2)\).
Lift a primitive element of this product over an infinite field.
Its powers lift a basis and the derivative of its characteristic polynomial is a unit.
Thus \(P_*\) is étale and the coordinate derivations extend,
reducing to the dual basis. They respect formal differentiation
since one denominator clears their values on finite \(A\)-module
generators, hence on \(P\), giving continuity by the product rule.

Write \(\Omega=J\,dt_1\wedge\cdots\wedge dt_4\) generically.
The \(u_i\) belong to \(P_*\) by localization at its maximal
ideals, so the determinant \(J\) lies in \(2P_*\) by the
hypothesis. By finite duality in Section~\ref{cycles} the
functional for \(\Omega/4\) is, over \(\operatorname{Frac} A\),
\[
 a+xb\longmapsto
 \tfrac14\operatorname{Tr}_{R/A}\big(J(a+xb)\big)
       =\operatorname{Tr}_{P/A}\big((J/2)a\big),\qquad a,b\in P.
\]
The right side lies in \(A_{(2)}\) by freeness. On the smooth
generic fibre the form is regular. Thus finite duality over
\(A[1/2]\) gives a functional valued there even if \(J\)
has poles at ramification.
Intersecting gives (Q6). The class has the weight of the form
since \(\omega_R\) is 2-torsion free by finite duality.

\paragraph{Four plane directions.} If \(\dim pW=4\), take
\[
              d(B_{12}/x),\quad d(B_{21}/x)
\]
and complete them on \(W\) by the off-diagonal differentials
of normalized generators, one of each weight. Indeed the first
two are independent by conjugation since
\(\operatorname{tr}((B_E-I)/2)\) is odd. On their two-dimensional
common kernel the opposite lists span together and have equal
rank by conjugacy. Thus one from each can be chosen independently.
Write \(\Omega\) for the wedge of all four. It has weight zero
and unit value at the elliptic point. On every reduced vertical
component the first two differentials are dependent. In fact
\(B-I\) is a square-zero matrix and the ratio of its off-diagonals
is a square in the common residue field, by the determinant.
If one entry vanishes identically the conclusion is immediate.
By (Q6), \(\Omega/4\) is integral with valuation \(-2\).

\paragraph{Three plane directions.} Otherwise the three conjugations
together with a nonzero scalar cocycle \(vI\) span \(W\). Indeed the
kernel of projection consists of scalars by trace zero.
By (Q3) we can normalize \(v(C)=1\). Take
\[
 \Omega=d(T/2)\wedge d(B_{12}/x)\wedge dC_{21}\wedge dC_{11}.
                                                                    \tag{Q7}
\]
The weight is zero. At the cone the test in (Q6) is exactly (Q5).

At distinct roots conjugate by \(1+\varepsilon B/x\) with
\(\varepsilon^2=0\). Since \(B/x\) is invariant this induces
a derivation of \(P\). It fixes \(B,x,\operatorname{tr}(BC)\)
and hence \(T/2\) in the DVR. On reduction it fixes \(C\)
by the common inertia line. If \(\bar B=I\) the second row
vanishes. Otherwise the residue derivation is nonzero since
a nonscalar unipotent cannot commute with normalized Frobenius
with distinct roots. All four rows kill it, so are dependent.

At the elliptic point \(dT/2\) is integral on \(\mathcal T\)
and reduces to zero on the conjugations. Indeed the trace of
\(BC\) is zero modulo four since \(BC\equiv I\bmod2\) and its
determinant is \(-1\) modulo four. The derivative of the
normalizing unit therefore drops out, and
\[
             \frac12 d\operatorname{tr}(BC)
                 =\operatorname{tr}\big(Z_{BC}(\rho_E(BC)-I)/2\big)
\]
has reduction \(v(B)+v(C)=1\) on the scalar vector.

On conjugations the three remaining rows of (Q7) are independent. In fact
\(D_C=(\rho_E(C)-I)/2\bmod2\) has trace zero and in the binary
root axes both off-diagonals equal 1 by (L) since
the two classes have odd valuation. Thus it has just one
eigenline, binary, and both off-diagonals are nonzero in the
slicing basis. The \(C_{21}\) row reads a nonzero multiple of
\(\operatorname{tr} X\). With that set to zero the \(B_{12}/x\)
row reads \(X_{12}\), and then \(C_{11}\) reads a nonzero
multiple of \(X_{21}\), by the commutator formula. Thus (Q7)
has unit value on the four vectors. Again (Q6) gives an integral
class of valuation \(-2\).

Finally take the marked two-sign algebra
\[
                 R[a]/(a^2-1),\qquad
                 g\longmapsto a^{\nu(g)}\rho(g),                 \tag{Q8}
\]
where \(\nu\) is unramified parity. Its image in \(R\times R\)
is exactly the pairs agreeing modulo two, by interpolation.
The quotient by this image is \(R/2\), so the marked order
has one factor of two relative to the product (elementary
divisors \(1,2\) over \(R\)). The same calculation holds after
scalar extension of any fixed family matrix order by this mark since
the group generators differ by marked units. The derivative at
\(a=1\) is 2. Thus the saturated tangent has \(da=0\) and
adjunction gives the claimed valuation \(-3\).
\(\square\)

\section{Why the invariant ring is finite}\label{finite}
\subsection{From one supported curve to another}
A positive-dimensional special fibre would give a curve in
characteristic two. FM Theorem 7.1 \cite{r2846} requires a
characteristic-zero point. Instead we follow FM \S7 from one
curve to the next, proving the propagation rule at the end
of this section. Support means containment of the closed trace
image with determinant fixed.

\begin{lemma}\label{vertical}
For a characteristic-two curve in our problem with varying trace,
after solvable totally real base change split completely at two
the trace belongs to the support of completed definite forms at
a fixed tame level.
\end{lemma}
\begin{proof}
Normalize a one-dimensional domain quotient of \(A_0/2\).
Traces and marks generate by the matrix basis argument for
\(S_3\) and Section~\ref{global} for cyclic image. The marks
are monic over traces, including by the Frobenius equation at
ordinary two. Thus the trace varies.

For cyclic image lift to matrices. Factor the rank-one matrix
\(u\) over the DVR using an entry of least valuation. After
ramification distribute this valuation so both vectors vanish
residually. Every homogeneous relation holds since multiplying
by opposite monomials brings it to weight zero. For \(u=0\)
use two zero vectors. This also works for coefficient points.

At two our trace lies on an unramified or supersingular
disk. This follows from Section~\ref{good} for semistable reduction,
Section~\ref{compact} for cubic inertia, (E) at exponent three
and Section~\ref{cycles} for the other wild types. Quadratic
twists disappear. In particular cyclic global image gives an
unramified local pair, possibly coincident. The varying trace
is then generically absolutely irreducible. Otherwise both
characters have trivial inertia at two and bounded odd inertia
by local class field theory, hence are constant by Kronecker--Weber.

\paragraph{One integral normalization.}
Write \(\varepsilon\) for the cyclotomic character as in FM.
Its Table~1 assigns to global determinant \(\chi_{\rm FM}\)
the central character \(\chi_{\rm FM}\varepsilon\) on completed
forms and local block determinant \(\chi_{\rm FM}\varepsilon^2\).
For the block of Section~\ref{compact} take
\[
  \chi_{\rm FM}=\varepsilon^{-1},\qquad
  \psi=1,\qquad \det_{\rm block}=\varepsilon .
\]
Our deformation determinant stays cyclotomic. Both choices
are trivial in characteristic two.

Our proof uses only this determinant and \(F[2]^{\rm ss}\),
even for CM. Allow 11 alongside the bad and auxiliary primes
for support only, so at least one odd prime is always available.

\paragraph{The fields and the charts.}
Let \(\Sigma\) be the resulting set of odd primes. We use
totally real abelian two-extensions \(\Q\subseteq A\subseteq B\)
split completely at two. Write \(d_L=[L:\Q]\) and \(u_L\)
for the number of allowed odd places of \(L=A,B\).
Put \(d=d_B,\ u=u_B\). We can make \(d_A\) arbitrarily large
with \(u_A,u\) bounded.

For \(S_3\) one field suffices. As in FM \S6.1 choose \(n\)
large and an odd prime \(\ell\) outside \(\Sigma\) splitting completely
in \(\Q(\zeta_{2^{n+1}},2^{1/2^n})\), with each prime in
\(\Sigma\) a nonsquare modulo \(\ell\). Chebotarev applies since
every nontrivial product of the indicated square roots
generates a quadratic field ramified at an odd prime. The
splitting field above is unramified there.
Take \(A=B\) of degree \(2^n\) in \(\Q(\zeta_\ell)\). In the
cyclic quotient, \(-1\) and 2 are trivial and each allowed
odd prime is a generator. Thus \(u=|\Sigma|\). The field is
disjoint from the residual field by total ramification at \(\ell\).
There is no need to allow ramification at \(\ell\) for the restricted
representations.

For \(C_3\) let \(\alpha\) be the ratio of the two residual
characters. It has order three. Use Lemma~\ref{fields} below,
allowing all places over the same enlarged rational odd set
in both fields. If \(\alpha_2=1\), mark the \(m=[B:A]\)
places over one distinguished dyadic place \(v_0\) of \(A\).
In all other cases, including \(S_3\), take \(m=0\). Choose
\[
  d_A>u_A+4,\qquad d>2m+u+1,\qquad m>u+1\quad\text{if marked}.
\]
This is possible since \(m/d=1/d_A\) when marked.

\paragraph{Traces before choosing a basis.}
Restriction can make the closed residue scalar. We therefore
start with identities valid even when all traces vanish.
Compare Chenevier \cite[Lemma 1.9 and Theorem 2.22]{ChDet}.
For \(G=G_{L,S_L}\) and a finite local \(O\)-algebra \(D\),
a continuous two-dimensional determinant amounts to a continuous
character \(\chi\) and a continuous cyclic trace \(T\) with
\[
 T(1)=2,\qquad T(g)T(h)=T(gh)+\chi(h)T(gh^{-1}).
\]
Indeed the quadratic law on \(\sum t_g g\) has square
coefficients \(\chi(g)\) and cross coefficients
\(f(g,h)=\chi(h)T(gh^{-1})\) by factoring out \(h\).
Multiplicativity forces the identities by comparing
coefficients. Conversely \(f\) is symmetric and scales by
\(\chi\) under common left or right translation. The only
remaining coefficients of multiplicativity say
\[
 f(ag,bh)+f(ah,bg)=f(a,b)f(g,h),
\]
the trace identity at \(b^{-1}a,gh^{-1}\) multiplied by
\(\chi(bh)\).

The linear trace descends by cyclicity and this identity to
the quotient by the closed ideal
\[
 E=D[[G]]/(g+\chi(g)g^{-1}-T(g):g\in G).
\]
Here \(g^*=\chi(g)g^{-1}\) gives an anti-involution,
\(a+a^*=T(a)\) and \(aa^*\) equals the quadratic law on
any finite sum by expansion.

Start with the semisimple residual kernel \(U_0=\ker\bar\rho\) and let \(U_{i+1}\) be the
closed subgroup generated by squares in \(U_i\). Each quotient
\(U_i/U_{i+1}\) is elementary abelian and finite by Kummer
theory (finite class group and finitely generated \(S\)-units
in the field of \(U_i\)). For \(g\in U_0\) the trace reduces
to zero, so \(g^2=1\) modulo \(\mathfrak m_D E\).
Representatives of \(G/U_1\) span \(E\) modulo \(\mathfrak m_D\)
by density, hence over \(D\) by nilpotence.

For fixed residue form the pseudo-ring \(R\) by imposing
the identities on finite quotients and taking the inverse
limit over these and all maximal ideal truncations, with
surjective transitions. Over dual numbers \(U_1\) maps
into \(1+\mathfrak m_D E\), of exponent at most two,
and \(\chi(U_1)=1\). Hence \(T,\chi\) factor through
\(G/U_2\). Differences from fixed lifts
for representatives of \(G/U_2\) span every relative
cotangent space, so generate each truncation over
\(O\) by Nakayama and the limit by compactness. Thus \(R\)
is Noetherian and the same representatives span \(E\) over
\(R\) by passage to the limit. Fixing \(\chi\) takes a quotient.
For framed matrices use the actual residual kernel instead.
Tangent matrices already factor through \(G/U_1\). The same
proof works locally by local Kummer theory.

After scalar extension to a local ring where some trace is
a unit, scalars inject into \(E\) by the linear trace.
Whenever an element has split characteristic polynomial
with unit root difference, its spectral idempotents \(p,q\)
are exchanged by \(*\) and both have trace one. Thus \(b+b^*=T(b)\) gives
\(b=T(b)p\) on \(pEp\), and similarly on \(qEq\).
If opposite corners pair to a unit, rescale one pair to
get matrix units by cyclicity. They span since the diagonal
corners are lines. In this basis \(T\) is ordinary trace,
\(*\) is adjugation and \(gg^*=\chi(g)\) recovers determinant.

\paragraph{Trace charts in characteristic two.}
We prove the cases of FM Proposition 3.1 and Lemma 3.2
needed here and at the crossing.
Return to characteristic two, \(\chi=1\), \(L=A,B\) and
\(k\supset\F_4\). Fix a lift \(z\) of a three-cycle. It has unit trace
and splits by Hensel. Over any trace curve field, if opposite
corners pair to zero the diagonal entries give two characters.
Otherwise we have the full matrix algebra. Either way the
realization is continuous by finiteness of \(E\) over \(R\),
and compactness gives a stable lattice.

Over \(B\) take the scheme \(Y\) of framed representations of
this algebra with the prescribed trace and determinant and
one invariant line per mark. It has finite type over \(R\)
by imposing the algebra and line equations on finitely many
matrices and lines. Completion at a residual point recovers
the continuous problem by finiteness and Cayley--Hamilton.
Call the point transverse if no marked line is globally invariant
over the algebraic closure. At each mark the residual action is
then trivial since a global line and the local line split it.

By Lemma~\ref{levelsupport} below an irreducible closed
characteristic-two trace locus over \(B\) is potentially
pro-modular if it contains a potentially pro-modular
curve with non-virtually-solvable generic image and finite images
at the allowed odd places. Here pro-modular means contained
in the trace support of completed definite forms at one tame
level, hyperspecial outside the allowed odd places, with full
variation at two. Containment is set-theoretic. As in FM,
p.~9, \emph{potentially} permits a further solvable totally
real base change split at two.

\paragraph{Finding the curves for propagation.}
For \(L=A,B\) fix the residual Frobenius trace at each allowed
odd place. Any closed trace locus left in characteristic two
of dimension \(>d_L\) contains a curve with the two required
image properties. Here is a direct proof in our cases.

Let \(H\subset G\) be the inverse
image of the cyclic subgroup of order three in the residue.
Thus \(e=[G:H]\) is one or two. The free pro-two abelian rank
of \(H\) is at most
\[
                        (e-1)d_L+1 .
\]
Indeed by class field theory the dyadic units of the field
of \(H\) contribute \(e d_L\) before dividing by global units.
Class groups and the pro-two parts of the remaining local units
are finite. Already the units of \(L\) remove \(d_L-1\).
Here is why their dyadic logarithms have full rank.
By the real logarithm and Dirichlet's theorem the rational unit
module is the regular representation of \(\operatorname{Gal}(L/\Q)\)
minus the trivial summand. It is multiplicity free since this
group is abelian. Each rational constituent stays irreducible
over \(\Q_2\), since the cyclotomic polynomials of two-power
order stay irreducible there by translation and Eisenstein.
A nonzero kernel of the simultaneous dyadic logarithms would
therefore contain a rational constituent, hence a nontorsion
unit. This is impossible even at a single embedding. This
also proves the rank bound one for \(G\) itself.

A varying curve with virtually solvable image has trace on
\(H\) of the form \(a+a^{-1}\) for a character \(a\), and
trace zero off \(H\). Indeed the identity component fixes
a line by triangularization. Three fixed lines would make
it scalar, hence trivial by the determinant, giving constant
trace. A unique line is globally invariant, possible only in
the cyclic case. For two lines the group permutes them.
An element swapping them has trace zero, so every lift of
a three-cycle preserves both. These lifts generate \(H\)
since their quotients include the residual kernel. In the
\(S_3\) case global irreducibility forces the other coset to swap.

To make this test closed, order the roots of \(z\) as
\(\lambda,\lambda^{-1}\) and set
\[
 a(g)=\frac{T(zg)-\lambda^{-1}T(g)}{\lambda-\lambda^{-1}}
                   \qquad(g\in H).
\]
On a character sum this selects the character with value
\(\lambda\) at \(z\). Impose multiplicativity, the trace sum
and vanishing off \(H\). The values of \(a\) are continuous
and generate the quotient since traces do. Dividing by the
constant residue character gives a principal-unit character,
so on the reduced quotient it factors through the free
pro-two abelian part. One rank disappears. For Frobenius \(f\)
over 11 the value at \(f^e\) is constant by the prescribed
trace, yet \(f^e\) has infinite cyclotomic image. Thus at
most \((e-1)d_L\) parameters suffice.

Take a component of dimension \(>d_L\) and a finite Noether
normalization over a power series ring. The bad closed set
has proper closed image. After finite residue extension take
a line avoiding it generically, using the lowest homogeneous
part of a nonzero equation of the image. Lift the generic
point by lying over and normalize its closure. The resulting
curve has varying trace and non-virtually-solvable image.

At an allowed odd place kill the residual lattice action by
finite extension. The image becomes pro-two, so inertia is
procyclic and tame. Frobenius conjugates a generator to its
\(q\)-th power for residue size \(q\). Its eigenvalues are
therefore roots of unity and its unipotent part squares to
one. Thus inertia was finite downstairs. So is the original
Frobenius by the prescribed trace and determinant.

\paragraph{One lattice of definite forms.}
We give the trivial-centre case of FM Proposition 4.1.
Work over any of our even-degree fields \(L\) with the quaternion
algebra ramified precisely at infinity. Fix tame level \(U\).
Write \(W\) for the continuous \(O\)-valued functions on
\[
  D^\times(L)\backslash D^\times(\mathbf A_{L,f})/
             \mathbf A_{L,f}^\times U .
\]
Here \(D\) denotes the algebra over \(L\) and \(U\) acts away
from two. For finite tame transformation laws first take
the kernel level. At two let
\(K=\prod_{v\mid2}\mathrm{GL}_2(\Z_2)\).

There are finitely many \(K\)-orbits. Indeed at maximal level
these are covered by right ideal classes. For an ideal \(I\)
in a maximal order \(\mathcal O_D\), a shortest nonzero
\(x\in I\) gives bounded \([I:x\mathcal O_D]\) by the lattice
point bound, since the determinant of left multiplication
has degree \(4[L:\Q]\). Thus \(x^{-1}I\) ranges over finitely
many overlattices of \(\mathcal O_D\). Smaller levels have
finite index. Projective stabilizers are finite by the adjoint
representation, integral up to bounded denominators at finite
places and compact at infinity. Thus a sufficiently small
torsion-free principal subgroup of \(\prod_{v\mid2}\mathrm{SL}_2(\Z_2)\)
acts freely with finitely many orbits, since unit squares are
open. The compact dual of \(W[1/2]/W\) is finite free over
its completed group ring.

\paragraph{A test at eight.}
At each dyadic place fix a character \(\eta\) of order four
on \(\Z_2^\times\), trivial on \(-1\), and extend by
\(\eta(2)=1\). Thus \(\nu=\eta^2\) has conductor eight.
Use on \(J=K_0(8)\) the character
\(\nu(a)\eta^{-1}(\det g)\) for \(g\) with upper left entry
\(a\). This kills the centre. Any irreducible smooth
representation containing it is principal series with unit
characters \(\eta,\eta^{-1}\).

Indeed twist by \(\eta\circ\det\). On the \(\nu(a)\)-space
write \(n,l\) for upper and lower translations, \(t=\operatorname{diag}(2,1)\),
and put
\[
 U_+=\sum_{x=0,1}n(x)t,\quad U_-=\sum_{y=0,1}l(8y)t^{-1},
 \qquad U_-U_+=2.                                            \tag{Eight}
\]
The two sums preserve the space by the two coset decompositions
of \(Jt^{\pm1}J\). The intersections with \(t^{\pm1}Jt^{\mp1}\)
require respectively even upper right entry and lower left
entry divisible by 16. Conjugation preserves the diagonal. In the product the two terms with
\(x=0\) act trivially. Those with \(x=1\) cancel, since
\[
 l(8)n(1/2)=n(1/10)\operatorname{diag}(1/5,5)l(8/5),
 \quad 1/10-1/2\in\Z_2,\quad \nu(5)=-1 .
\]
Thus the space injects into upper unipotent coinvariants.
Indeed \(U_+^r\) is \(2^rt^r\) times averaging over
\(n(2^{-r}\Z_2)\) on these vectors. A finite sum of
unipotent differences is killed for large \(r\).
Torus characters in this part of the Jacquet module restrict
to \((\nu,1)\). A character quotient of that unit type exists.
Indeed Iwasawa decomposition gives finite generation over
the torus from the compact span of one vector, and projection
to a unit type is a direct summand. Frobenius reciprocity
and distinct inertia give the assertion on untwisting.
The dual test gives the same unordered pair.

\paragraph{Density and interpolation.}
Extend coefficients to contain \(i\) for the tests alone.
Take the product \(\sigma\)
of the inductions of these characters to the compact groups.
Matrix coefficients of algebraic representations of trivial
central character form a dense algebra on \(K/Z(K)\).
Indeed the integral adjoint entries separate points. On
\(\Z_2\) the polynomials \(\binom{x}{2^s}^{2^r}\) tend uniformly
as \(r\) grows to bit \(s\) of \(x\), by expanding \((1+X)^x\)
modulo two and using continuity. Hence polynomials approximate
indicators of residue boxes.
The same holds on closed subsets by extending locally constant
functions. Multiplying by the entries of \(\sigma\) still gives
a dense span, since they have no common zero and one can divide
locally on a clopen partition. Average over each finite projective
stabilizer in characteristic zero.

These products are classical vectors. Explicitly for an algebraic
factor \(V\), automorphic functions \(f\) with
\(f(\delta g)=\delta f(g)\) in \(V\) give the coordinates of
\(g_2^{-1}f(g)\), with \(g_2\) the dyadic part. Conversely
evaluation against \(V^\vee\) on each compact orbit gives this
description, with left invariance imposed by the same averaging.
Here one identifies the real algebraic factors over an algebraic
closure with the dyadic ones. Since the centre is trivial they
are the self-dual \(\operatorname{Sym}^{2j}\det^{-j}\).
The smooth part contains a constituent of \(\sigma\), by
decomposing at its finite level. Thus (Eight) applies.

For transfer in \emph{both} directions use Badulescu--Renard
\cite[Theorem 4.1, Remark 9.6, \S13.1 and Theorem 18.1(a)]{BR}.
The discussion of \cite[Theorem 16.1]{JL} is a formal sketch.
Here all finite factors are unchanged. The transferred discrete
packet is cuspidal since the only residual spectrum for
\(\mathrm{GL}_2\) consists of determinant characters
\cite[before Proposition 18.2]{BR}, excluded by (Eight). At infinity full
principal inductions have zero transfer, and a cuspidal factor
is generic. Thus the real factors are discrete series of
weights \(2j+2\), giving regular algebraic packets.
Conversely these discrete series have nonzero transfer and
preserve central characters, so all such cusp forms occur at
their indicated finite levels.

Use \cite[Theorem 2.1.1]{BLGGT} with automorphic polarization
\(1\). For Satake parameters \(\alpha,\beta\) at norm \(q\),
the twist by \(|\det|^{-1/2}\) gives geometric Frobenius trace
\(q^{1/2}(\alpha+\beta)\), the unscaled double coset, and
determinant \(q\alpha\beta=q\), giving
global determinant \(\varepsilon^{-1}\). At two use only
the semisimplification in \cite[Corollary 1.2]{LGC}.
Distinct inertia forces monodromy zero and separates the Weil
lines, so we obtain the crystabelian comparison also for
weight two.

Close the good Hecke operators in the product of endomorphism
rings on finite-level functions modulo powers of \(\pi\).
The resulting algebra is compact. It has finitely many local
factors since every nonzero idempotent acts nontrivially on
the invariants modulo \(\pi\) of the small pro-two subgroup
above. Indeed idempotents lift along surjections of finite
commutative rings, and any nonzero summand modulo \(\pi\)
has such invariants. Each integral operator has norm at most
one, so evaluation on the dense classical eigenvectors is
continuous, by approximation by finite-level functions.
These eigenvectors exist by classical spectral decomposition
at each weight and level. The algebra therefore embeds in
the product of their coefficient fields.

In the product of the global Galois group and this algebra
close the graph of good geometric Frobenii with their Hecke
operators, including conjugates. Projection to the group
is onto by compactness and Chebotarev. Each fibre is a singleton,
since on every classical test its value is the continuous
Galois trace. Thus the graph gives a continuous integral
trace \(T\). With the fixed determinant it defines a
two-dimensional determinant by testing the polynomial
identities on the same vectors. The cross coefficient at
\(g,h\) is \(T(g)T(h)-T(gh)\). Each residual factor is an
inverse limit of finite local rings. Apply universality on these
rings. The global pseudo-ring surjects by compactness as its image
contains the generators. This also identifies the support
as the closure of the classical tests and gives the same
trace on any other classical packet by continuity.

\paragraph{Producing one curve in the support.}
For a regular cuspidal packet of trivial centre use solvable
Galois base change \cite[Lemma 2.2.2]{BLGGT} when the Galois
representation stays absolutely irreducible. The alternating
pairing has multiplier \(\varepsilon^{-1}\). The new central
character is trivial by the determinant comparison at almost
all primes and class field theory. At the real places regularity,
unitarity and genericity give discrete series, so the transfer
above applies.

For the weight-two form of \(F\) this condition holds over \(A\)
even with complex multiplication. By Faltings
\cite[Sätze 3--4]{Fal}, \(V_2(F)|_{G_A}\) is semisimple with
scalar centralizer, since an endomorphism over a real field acts
by a real number on the tangent line, hence by a scalar integral
matrix on the period lattice. Arithmetic Frobenius on the
Tate module and geometric Frobenius on its dual have the
same polynomial at good places. Thus the dual gives the
required normalization and \(T_2(F)^\vee(1)\simeq T_2(F)\)
integrally by the Weil pairing. At odd places outside the
allowed set the restriction stays unramified. Scaling to a
unit value selects a nonzero residual summand.

\paragraph{From classical vectors to the integral action.}
We need two consequences of FM Proposition 4.2, here and
after propagation. We derive both from the same lattice.
Shrink tame level to remove tame characters. With trivial
centre the function model and its Hecke operators extend by
scalars. Start with the unramified \(O\) of
Section~\ref{compact}, splitting the residual blocks.

Write \(W\) for the integral forms in a residual Hecke
summand, \(M\) for the Pontryagin dual of \(W[1/2]/W\)
and \(\mathbb T\) for its Hecke algebra. At \(v\mid2\) take the full projective
generator \(P_v\), with \(E_v=\operatorname{End}(P_v)\).
For the local pseudo-ring \(R_v\) with determinant
\(\varepsilon\) use the map \(R_v\to Z(E_v)\) of PT
Theorem 1.2, (1). Its restriction to \(P'\) gives (CH)
by PT Corollary 6.4 and Proposition 6.6. For \(g\) in
the local Galois group our assertion on \(M\) is
\[
           T_v^{\rm ps}(g)=\varepsilon(g)T_{\rm glob}(g),
                                                               \tag{Act}
\]
where the right side uses the interpolated Hecke trace above.
This includes the scalar block with its character.

\paragraph{Which character gets the twist?}
Apply (Order) of Section~\ref{compact} to the packets of
(Eight), comparing FM pp.~27--28. At weight \(2j+2\) take
\(V=\rho_v\otimes\varepsilon\), with jumps \(-j-1,j\) by
\cite[Theorem 2.1.1(3)]{BLGGT}. Distinct inertia gives
crystallinity over a cyclotomic extension. For its Weil
characters \(\alpha,\beta\) the smooth factor is upper
unnormalised induction of \((\alpha,\beta|\cdot|^{-1})\).
Indeed removing \(|\cdot|^{1/2}\) from both characters
recovers the normalized inducing pair. The square root of
the Borel modulus restores this factor on the first and
removes it again on the second. Thus the local completion
has exactly the central trace in (Act). The classical maps
are continuous on each finite-dimensional level of the
locally algebraic source.

\paragraph{Returning to the lattice.}
PT Proposition 6.9 allows a finite coefficient extension with
the original block centre acting. The residual semisimplification
selects our block.

A classical map extends from this completion. Scale it to
send a stable lattice into the integral forms and take
\(O\)-linear coordinates in the coefficient extension.
Thus we have bounded maps \(f:\Theta\to W\) intertwining
the source action on the left of (Act) with the target action
on the right. Indeed the scalar identity holds on the dense
classical subspace of the completion before taking coordinates.
The reductions of \(\Theta\) are locally finite in this block
by PT \S6.2, (19).

The images need not span \(W\) integrally. Given \(y\in W\)
and \(n>0\), density gives a finite direct sum of these maps
and a common denominator \(2^r\) with
\[
             2^r y\equiv f(x)\pmod {2^{n+r}W}.
\]
Here one may project any finite extension back onto \(O\)
fixing 1, which is primitive. Inside \(W/2^{n+r}W\), the
cyclic span of this class at \(v\) is a quotient of the finite-length span of \(x\) modulo
\(2^{n+r}\). It belongs to the block and the actions agree
on it by naturality. Multiplication by \(2^r\)
embeds \(W/2^nW\) in that larger quotient. This proves both
assertions at every depth, hence on the compact dual. No
choice of a common lattice for the classical packets is needed.

\paragraph{One place at a time.}
Let \(R,E_{\rm loc},P\) denote the completed products over
\(O\) of \(R_v,E_v,P_v\). We claim
\[
 M\simeq L\widehat\otimes_{E_{\rm loc}}P,\qquad
 L\text{ finite over }R\text{ and finite faithful over }\mathbb T .
                                                               \tag{Prod}
\]
Use the integral equivalence of PT \S4.1 and the paragraph
before Corollary 6.7. It takes the compact dual of a
locally finite object to a compact right \(E_v\)-module
by \(\operatorname{Hom}(P_v,-)\). Its inverse tensors with
\(P_v\). Let \(L\) be the result of applying these Hom
functors to \(M\) successively.

To iterate, work first on smooth duals. A vector generates
a quotient of the tensor of its one-place cyclic spans,
by commutation of the actions. Filtering these spans gives
only tensors of split simples as factors, by right exactness.
Such tensors are simple. Indeed the orbit span of a tuple
of independent vectors of a split simple is the whole
direct sum, since any proper submodule would give a scalar
linear relation. This lets us isolate a pure tensor.

On smooth duals the equivalence is exact and preserves
filtered unions. It sends a simple tensor to the tensor of
the remaining factors, since the basic generator sends the
one-place simple to a line and the other factors are unions
of finite vector spaces.
Thus each finite-length filtration above gives one for the
remaining factors. Their actions stay smooth by taking the union of
their open-subgroup invariants before applying the functor.
The same argument with open ideals preserves continuity of
the earlier algebra actions. Conversely, in
\(X\widehat\otimes_{E_v}P_v\) a continuous functional
factors through a finite \(O\)-quotient in the second variable.
Evaluation at lifts of its generators embeds the span under
the remaining groups into finitely many copies of \(X^\vee\).
Thus the inverse also preserves the required local finiteness
and blocks. The unit and counit respect commuting actions by
naturality. This proves the product equivalence and the
isomorphism in (Prod). Regrouping the tensors with any
\(P_v\) last shows that (Act) acts on \(L\) by the same
central element, by balancing. Indeed either grouping represents
the same continuous balanced multilinear maps.

There are finitely many residual simples, each of finite
multiplicity in the smooth socle by admissibility. A map
from a simple is detected on one compact-fixed generator.
Thus the maximal semisimple quotient of \(L\) is finite. Indeed
modulo the sum of the local radicals the algebra is a product
of copies of \(k_0\), and that sum is nilpotent in every
finite continuous quotient, since the ideals commute and
each has nilpotent image. Compact Nakayama gives finiteness
over \(E_{\rm loc}\), hence over \(R\) by PT Corollary 6.4.
Restricting the global pseudocharacter and twisting by
\(\varepsilon\) gives \(R\to\mathbb T\). With determinant fixed,
traces generate, so (Act) identifies the two \(R\)-actions on
\(L\). The same generators suffice over \(\mathbb T\), and
faithfulness follows from the equivalence. In particular
\(\mathbb T\) is finite over \(R\) inside
\(\operatorname{End}_R(L)\).

\paragraph{How large is this summand?}
We give a tree proof of the bound of FM Proposition 4.4 in
our blocks. Write \(D\) for the ring of any irreducible
component of the completed Hecke summand. We claim
\[
                        \dim D/\pi\ge2d_A ,
\]
where \(\pi\) is the coefficient uniformizer. One local
factor of the full space grows in three directions, but on a
simple smooth representation at most one remains.

Indeed let \(H_n\) be the principal subgroup of level
\(2^n\) in \(\mathrm{SL}_2(\Z_2)\). On each smooth residual
simple over the residue field \(k\),
the space fixed by \(H_n\) has dimension \(O(2^n)\).
By Section~\ref{compact} it suffices to check this on the
vertex module of the lattice tree modulo \(T-a\), with
\(T\) adjacency. At \(a=1\) summing coefficients gives the
trivial quotient since the valency is three. Its kernel is
therefore Steinberg, so the bound passes to it.

For \(n\ge1\) divide out the \(H_n\)-stable span of the root
and its three neighbours.
This costs at most four dimensions of invariants and separates
the three branches, since every remaining relation stays in
one branch. In each branch choose coordinates identifying its
level \(j\ge1\) with \(2\Z_2/2^j\Z_2\) by reduction of lines.
The upper shear \(u\) translating by two acts transitively. Put \(X=u-1\)
and write \(v_j\) for the vertex at zero. Its two children
differ by \(u^{2^{j-1}}\), so
\[
             v_{j-1}=a v_j-X^{2^{j-1}}v_{j+1}\qquad(j\ge2).
\]
Thus the span of each finite initial segment is generated over \(k[X]\)
by its last two levels, one vertex from each. The kernel of
\(X^b\) has dimension at most \(2b\) by rank-nullity, since
the cokernel is generated by two elements over \(k[X]/X^b\).
Take the union and use \(u^{2^{n-1}}\in H_n\), whose
difference from the identity is \(X^{2^{n-1}}\).
For \(d_A\) factors the tensor description above gives
\(O(2^{nd_A})\) on every finite-length object by left exactness.

By freeness before localization, \(M\) is a summand of a finite free
module over \(O[[H_c^{d_A}]]\) for \(c\) sufficiently large.
Modulo the Hecke maximal ideal \(M\) has finite length in
the product block. Indeed exactness takes the quotient by
its finitely many generators to the same quotient of \(L\),
finite-dimensional by (Prod).

Choose a Hecke element vanishing on all other components
and nonzero on ours by reducedness and prime avoidance. Its action is
nonzero by faithfulness. If the operator is \(\Theta\), choose
\(j\) maximal with \(\Theta M\subset\pi^jM\). Division gives
a Hecke- and group-equivariant map
\(M\twoheadrightarrow N\subset M/\pi M\) by reducing
\(\pi^{-j}\Theta\). Its image is nonzero and the action factors
through \(D/\pi\) since the component prime kills \(\Theta\).

Let \(I\) be the augmentation ideal of
\(k[[H_c^{d_A}]]\), with \(k=O/\pi\). Its graded ring is
polynomial in \(3d_A\) variables. Indeed successive congruence
quotients are the trace-zero matrices in each factor and
squaring identifies successive layers for \(c\ge2\). Thus
lifts of a basis generate, and commutators lie two layers
deeper, generated by fourth powers. In the finite group
algebra modulo level \(c+t\), the graded ring is therefore
commutative, generated in degree one with \(2^t\)-th powers
zero. Its dimension equals the group order \(2^{3td_A}\)
by nilpotence of the augmentation ideal. Hence there are
no further relations. These finite quotients compute each
fixed degree for large \(t\), since the kernel is generated
by differences of \(2^t\)-th powers.

Consequently \(\dim_k N/I^b N\) grows at least as \(b^{3d_A}\).
Multiply one nonzero vector by monomials up to degree
\(b-1\) minus its initial degree in the ambient free module.
Their initial forms are independent since the polynomial
ring is a domain. In the other direction
let \(J\) be generated by \(r=\dim D/\pi\) parameters.
The quotient \(N/JN\) has finite length in the block since
each maximal-ideal layer is a quotient of finitely many
copies of \(M/\mathfrak m_{\mathbb T}M\) by the surjection above.
Each Hecke layer
\(J^iN/J^{i+1}N\) is a quotient of one copy per monomial
of degree \(i\) of this module. Modulo \(I^b\) each copy
has dimension \(O(b^{d_A})\) by the invariant bound, since
\(I^b\) contains the differences from level
\(c+\lceil\log_2 b\rceil\) by powering. Finally
\(J^{Cb}N\subset I^bN\) for a fixed \(C\), since \(J\)
acts nilpotently on the finite space \(N/IN\) and commutes
with \(I\).
Counting monomials of degree less than \(Cb\) gives
\(3d_A\le r+d_A\), as claimed.

\paragraph{The four traces.}
The surjection above makes this component a closed trace locus.
Impose characteristic two and the residual Frobenius trace
at every allowed odd place of \(A\), including those over
the auxiliary conductors. When marked we need only an invariant
line at \(v_0\). Choose lifts \(x,y,z\) of three generators
of the maximal pro-two quotient there, using Kummer theory
and the Frattini quotient. Impose
\[
           T(x)=T([x,y])=T([x,z])=T([y,z])=0 .
\]
All four vanish residually. With \(r_0=4\) in the marked
case and zero otherwise the remaining dimension is at least
\[
                        2d_A-u_A-r_0>d_A .
\]
The preceding test gives a supported curve with both image
properties. Call it the seed.

In the marked case the image at \(v_0\) is pro-two. The reduction
on a stable lattice is an extension of trivial characters,
and the congruence kernel is pro-two. Hence the three chosen
elements generate the image topologically. Each pair preserves
a common line over the algebraic closure. Indeed for determinant-one
matrices \(U,V\),
\[
         \det(UV-VU)=2-\operatorname{tr}([U,V]).
\]
In a diagonal basis for nonscalar \(U\) vanishing forces one
off-diagonal entry of \(V\) to vanish. In nonscalar upper Jordan form
it forces the lower left entry to vanish. For scalar \(U\)
any eigenline of \(V\) works. Now \(x\) is unipotent. If it
is nontrivial its unique line works for all three. Otherwise
use the common line of \(y,z\).

\paragraph{Putting both curves in charts.}
Without marks use any stable lattice. With marks both curves
are absolutely irreducible over \(A\). This holds for the seed
by construction. For our curve the invariant lines after
restriction would be permuted by normality. One line would
descend and three would give scalar restriction despite the
distinct cubic characters. A pair swapped transitively is
impossible since lifts of three-cycles have nonzero trace
and generate the group in the cyclic case.

Both curves have an invariant line at \(v_0\) after finite
coefficient extension. For ours this follows from the
unramified local character pair, even for coincident roots.
A nonzero vector on the chosen line generates a lattice
under \(G_A\) by compactness and irreducibility. Its reduction
is nonzero and belongs to no globally invariant line, since its
orbit spans the reduction. Restriction to \(B\) introduces no new
invariant line. The order-three ratio stays nontrivial on
a subgroup of two-power index, so restriction on extension
classes is injective by inflation--restriction. Thus nonsplit
extensions stay nonsplit and the split pair stays distinct.
Normality now gives transversality at every transported line
above \(v_0\).

\paragraph{How large are the intersections?}
Here is a short variant of FM \S7.3 for our two cases.
Keep the local rings with their nilpotents. At any transverse
residual point over a finite field \(k\), the completed chart
has a presentation over \(k\) with
\[
             \#\text{variables}-\#\text{equations}
                         \ \ge\ 2d-m+3 .                         \tag{C}
\]
Indeed each real place contributes two by the involution
calculation. At a mark move the line by one slope and work
in the adapted basis. The determinant-one upper triangular
group is smooth with two-dimensional Lie algebra, a trivial
residual module. Kummer theory gives \(h^1(\Q_2,k)=3\), hence
six tangent coordinates. Local duality gives \(h^2(\Q_2,k)=1\),
hence at most two relations. Explicitly, lift the upper triangular matrices
with determinant one across the small extension of
Section~\ref{global}. Their multiplication errors give the
two obstruction classes. If these vanish, correction by a
cochain gives the lift, so the same test on the relation
space applies. Thus each mark contributes at least
\(1+6-2=5\).

Take \(T\) to consist of the real places and the marks.
The relative count of Section~\ref{global} applies with one
global frame and the marked lines included in the local data.
Restriction on \(H^2\) is onto. Indeed a place over 11 is
outside \(T\), so its summand in Poitou--Tate can cancel
any prescribed image in the dual of the global invariants.
Thus for \(D_0=\operatorname{ad}^0\bar\rho\) of the actual
residual matrices the relative surplus is at least
\[
 3(1-d-m)-\chi_{\rm glob}(D_0)+\sum_T\chi_v(D_0)
       =3(1-d-m)+3d-3m=3-6m.
\]
The real terms cancel and each marked place contributes
\(-3\) by \cite[I.2.8, I.4.10, I.5.1]{r387}. Adding
\(2d+5m\) gives (C).

By connectedness \cite[Tag 0ECR]{Conn}, components of this
completion can be joined through intersections of dimension
at least
\[
                         h=2d-m+2.
\]
Indeed the ambient power series ring is a complete local
domain and the cohomological dimension of the ideal is at
most the number of equations by the \v Cech complex. Every component has dimension at least \(h+1\) by the
height theorem. A partition into two groups meeting in
dimension less than \(h\) would therefore disconnect the
spectrum on removing their intersection, contrary to the
cited bound.

The reducible locus has dimension less than \(h\). It is empty
for \(S_3\). For \(C_3\) choose an element with distinct
residual roots. Its two eigenlines lift by Hensel. Requiring either
one to be globally invariant gives two closed tests covering
geometric reducibility. Fix the global line in an adapted
basis, allowing one parameter for its position. The two
diagonal characters with fixed product cost at most one
dimension by the unit argument above. With these
characters fixed, an infinitesimal upper extension is a
cocycle for \(\alpha\) or \(\alpha^{-1}\). At a mark its
restriction vanishes. Indeed an upper triangular matrix
with diagonal \(a,d'\) and upper entry \(b\) preserves the
moving line \([s:1]\) exactly when \(b=(d'-a)s\). Both
diagonal entries are fixed at one in this test. Thus its class lies in the group
with zero local conditions at the marks and full conditions
at the other allowed places. Add one coboundary and \(m\)
line parameters. By Lemma~\ref{fields} we obtain
\[
 \begin{array}{ll}
 d+u+3<h & (m=0),\\
 2d-3m+u+3+m<h & (m>0).
 \end{array}
\]
Here the tangent bound with fixed characters bounds the number
of relative generators by complete Nakayama. Only the dimension
of the character base enters.

\paragraph{Crossing an intersection.}
Take an irreducible piece of dimension at least \(h\) of
a successive intersection. It is generically absolutely
irreducible. Count directly in the completed chart. Let \(C\)
be the quotient by this prime, \(L'\) its fraction field and
\(K'\) the fraction field of the trace image \(R'\subset C\).
We claim
\[
                   [L':(L')^2]\le 2^{3+m}[K':(K')^2].
\]
The group matrices and marked slopes generate \(C\)
topologically over its finite residue field, since they give
the traces too.
A finite subset suffices by Nakayama. Grouping power series
over squares, these elements generate \(L'\) over \((L')^2\).
Two slopes specify the eigenlines of our three-cycle lift \(z\). Normalize a vector
on each by a unit coordinate. In this basis write the entries
as \(a_g,b_g,c_g,d_g\) in row order. The traces of \(g,zg\)
give both diagonal entries in \(K'\). Now
\(b_g c_j=a_{gj}-a_g a_j\in K'\), and neither list vanishes
by irreducibility. Fix \(b_i c_j\ne0\). One entry \(b_i\) gives each
\(c_h=(b_i c_h)/b_i\), then each \(b_g=(b_g c_j)/c_j\). Together with the slopes this gives at most \(3+m\)
generators over \((L')^2 K'\), proving the claim.
Finite power series normalization gives degrees
\(2^{\dim C}\) and \(2^{\dim R'}\) over squares. The finite
degree cancels by the tower law.

Thus prescribing the \(u\) residual Frobenius traces in the
closed trace image leaves dimension at least
\[
                       h-3-m-u=2d-2m-1-u>d.
\]
We obtain a curve with the two image properties in both
closed trace images. Potential pro-modularity passes to it
from the first component and to the second by Lemma~\ref{levelsupport}.
This takes place in the unrestricted pseudo-ring. No lift
of this curve with prescribed lines is required.

Thus we can cross between any components of \(Y\) through
one transverse point. Indeed faithful flatness and going
down identify the minimal primes of the local ring with the
set of contractions of minimal primes of its completion.
Contraction to the trace ring is unchanged.

\paragraph{Joining the two points.}
The seed stays a curve on restriction to \(B\), by the monic
trace identity below. It remains potentially supported
by (Gram) below, starting over \(A\) and including \(B\)
in the further extension.
Finite index preserves the identity component of algebraic
monodromy. At every allowed odd place of \(B\) the local image
is a subgroup of a finite image by our choice of places. Apply
Lemma~\ref{levelsupport} to the closed trace image of a component
containing it.

For \(S_3\) the two residual points differ only by a change
of frame, so we can take them equal. For \(C_3\) we can join
each to the same split point inside an irreducible family of
transverse residual points. Put the representation in upper
triangular form and multiply its extension cocycle by \(t\).
At the marks the matrices stay scalar. Vary \(t\) and the
marked lines together in
\(\mathbf A^1\times(\mathbf P^1)^m\), removing the closed
conditions that a marked line be globally invariant. This
open set contains the given point and the split point with
all lines \([1:1]\). The two orders of the characters give
the same split point after swapping axes. Allowing all frames
amounts to taking the product with \(\mathrm{GL}_2\).
These are algebraic families since the residual matrices factor
through a finite group and scaling the cocycle preserves the
group law and the pseudo. Each irreducible image lies in one
component, and the common split point is transverse. We can
therefore propagate first at the seed, then at the split point,
then at our point. Finite coefficient extensions to choose the
frames and lines commute with the function model above.

The component containing our curve now has potentially
pro-modular trace image. We need no finiteness of the odd
local images of our curve. The final application of Lemma~\ref{levelsupport}
already supplies one Galois extension and one tame level
for the whole component.
\end{proof}

\subsection{The fields for cyclic cubic image}
We owe the proof of the strict bound used in the reducible
count. We adapt the change of local conditions in FM
\S\S6.2--6.5. For order three the two dual problems are
conjugate over \(\F_4\). This lets us choose the first primes
all at once. Allowing one dyadic place then leaves at most
one dimension, which a single inert prime will remove.

\begin{lemma}\label{fields}
Let \(\alpha:G_\Q\to k^\times\) have order three, \(k=\F_4\),
and let \(\Sigma\) be a finite set of odd primes containing all its ramified primes.
There are totally real abelian two-extensions
\(\Q\subseteq A\subseteq B\) split completely at two.
Allow the real and dyadic places and all places over the same
finite set of odd primes containing \(\Sigma\) in both fields.
One can keep both odd counts \(u_A,u_B\) bounded as
\(d_A\) grows arbitrarily large.

If \(\alpha_2\ne1\), take \(A=B\) and \(M=\varnothing\).
Otherwise take \(M\) to be all places over one dyadic place
of \(A\), with \([B:A]\) also arbitrarily large.
Write \(S_B\) for the allowed places, \(d=[B:\Q]\),
\(u=u_B\) and \(m=|M|\). For \(\beta=\alpha^{\pm1}\)
one can arrange
\[
 \dim_k\ker\left(H^1(G_{B,S_B},k(\beta))\longrightarrow
               \bigoplus_{v\in M}H^1(B_v,k(\beta))\right)
 \le
 \begin{cases}
 d+u & M=\varnothing,\\
 2d-3m+u & M\ne\varnothing .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Write \(K\) for the cyclic cubic field of \(\alpha\).
It is real by odd degree and unramified at two since \(\Z_2^\times\) is
pro-two. A bar on a class squares the coefficients and
interchanges \(\alpha\) and \(\alpha^{-1}\). Pair opposite
characters by multiplication and the local invariant. The
cyclotomic twist modulo two is trivial. These \(k\)-valued
pairings are perfect and sum to zero on global classes, by
local and global duality \cite[I.2.3, I.4.10]{r387}.
Indeed composition with the field trace gives the binary
pairings. Scaling one argument recovers the \(k\)-valued
assertion.

\paragraph{First work over the rationals.}
Choose \(n>a>0\). Put \(E_n=\Q(\zeta_{2^{n+1}},2^{1/2^n})\).
For a prime \(p\) split completely in \(E_n\) let
\(\gamma_p:G_\Q\to\Z/2^n\) be a surjective cyclotomic
quotient of conductor \(p\). It kills complex conjugation
and the decomposition group at two. Its reduction modulo
two cuts out \(\Q(\sqrt p)\). Choose \(\ell\) as in the
\(S_3\) construction above, now also inert in \(K\).
The extra condition is independent by coprimality of degrees.
In the marked case choose a further prime \(q_0\equiv1\bmod8\)
inert in \(K\), outside \(\Sigma\cup\{\ell\}\), and put
\(D=\Q(\sqrt{q_0})\). Otherwise put \(D=\Q\).
At \(\ell\) and, when present, \(q_0\), local \(H^1\)
over \(\Q\) vanishes by duality and the Euler formula.
The character is unramified and nontrivial there.

Let \(X\) consist of classes in \(H^1(\Q,k(\alpha))\)
unramified at every odd prime and zero at two and infinity.
Write \(t=\dim_k X\), finite by the usual finiteness of
cohomology with restricted ramification. Choose \(t\) new
primes \(T\) split completely in
\[
                  K E_n D(\sqrt p:p\in\Sigma)
\]
so that evaluation on their Frobenii identifies \(X\)
with \(k^T\). Indeed restriction to the subgroup fixing the
compositum of \(K\) with any finite Galois two-extension is
injective. The quotient is \(C_3\times P\) for a two-group
\(P\), and averaging over \(C_3\) leaves no invariants and
no higher cohomology. The restricted classes are homomorphisms,
so evaluations separate them and span the dual. Choose a basis
of evaluations and apply Chebotarev to the finite quotient
recording the fields and cocycles, choosing a place at each
prime. We use the same injectivity over \(D\).

Set \(\gamma=\gamma_\ell+\sum_{p\in T}\gamma_p\)
and \(\delta=\gamma\bmod2\). At each prime of \(T\)
replace the unramified condition by the line \(k\delta\).
The local \(\alpha\) is trivial and the line is ramified.
Both the old and new lines pair to zero with themselves,
the former by unramified cohomology and the latter since
\(-1\) is a square there, by the Hilbert symbol identity
\((b,b)=(b,-1)\). They pair perfectly with each other.
The changed group is zero. Indeed pair any new class with
\(\bar y\) for every \(y\in X\). Only \(T\) contributes,
and the old evaluations are arbitrary. Thus the new class
vanishes on \(T\), belongs to \(X\), and is zero by the
evaluation isomorphism.

\paragraph{Allowing one dyadic place.}
In the marked case the same changed group over \(D\) is
still zero, with the new lines at both places over each
prime of \(T\). A nonzero group would have a nonzero class
fixed by the involution \(\sigma\), since the characteristic
is two. It descends by inflation--restriction as
\(\alpha|_{G_D}\ne1\). The real, dyadic and changed places
split, and unramified conditions descend elsewhere since
inertia is unchanged except at \(q_0\), where local \(H^1\)
downstairs is zero.

Write \(w_1,w_2\) for the places over two. Now allow arbitrary
restriction at \(w_1\) alone, obtaining \(W\). Localization
embeds \(W\) in \(H^1(\Q_2,k)\), of dimension three by
Kummer theory. For \(x,y\in W\) the pairing of \(x\) with
\(\bar y\) can contribute only at \(w_1\), hence vanishes
there too. Thus \(W\) and \(\overline W\) have orthogonal
images of equal dimension. In particular \(2\dim W\le3\).

Suppose \(W=kc\ne0\). Choose a prime \(r\) inert in \(D\)
but split completely in
\[
                    J=K E_n(\sqrt p:p\in\Sigma\cup T)
\]
at whose unique place in \(D\) the evaluation of \(c\)
is nonzero. To see existence, \(D\) is disjoint from \(J\)
by ramification at \(q_0\). Choose \(g\) fixing \(J\)
and inducing \(\sigma\). On \(N=G_{JD}\) we have
\[
            c((gh)^2)=c(g^2)+(c+\sigma c)(h)
                        \qquad(h\in N).
\]
Indeed \(\alpha(g)=1\) and \(g^2\in G_D\) acts trivially
on these restricted homomorphisms. The class \(c+\sigma c\)
is nonzero by its restriction at \(w_1\), hence remains
nonzero on \(N\). Choose \(h\) making the displayed value
nonzero and apply Chebotarev with representative \(gh\),
using the finite quotient recording also the conjugate
cocycle. Frobenius over \(D\) is the square. The evaluation
of \(\sigma\bar c\) is likewise nonzero since the place
is fixed by \(\sigma\).

Add \(\gamma_r\) to \(\gamma\), update \(\delta\) and
adjoin \(r\) to \(T\). At the old changed primes the lines
stay the same by quadratic reciprocity. At the new place
the line remains ramified over the unramified quadratic
extension. Pair any new class with \(\sigma\bar c\).
The dyadic supports are disjoint, so only the new place
can contribute. There the nonzero unramified evaluation
forces the new class to vanish locally. It therefore
belongs to the old \(W\) and has zero evaluation, so is
zero. This finishes the marked case. Conjugating coefficients
gives every vanishing for the opposite character too.

\paragraph{Passing up the tower.}
Let \(L\) be cut out by the final \(\gamma\).
It is cyclic of degree \(2^n\), totally ramified at
\(\ell\) and each prime of \(T\). Every prime in \(\Sigma\)
has generating Frobenius, by the nonsquare at \(\ell\)
and the squares at all the other conductors. Take \(B=DL\).
When marked take \(A=DL_a\), where \(L_a\subset L\)
has degree \(2^a\), and mark above any place of \(A\)
over \(w_1\). Otherwise take \(A=B\). The fields \(D,L\)
are disjoint by ramification. Use \(\Sigma\cup T\) in
both layers. Each odd count is at most \(2(|\Sigma|+t+1)\).

For either character, a class unramified outside \(S_B\)
and zero at \(S_B\setminus M\) must vanish. Even allow
all places over \(w_1\) in place of \(M\) when marked.
This enlarged group is stable under the cyclic two-group
\(\operatorname{Gal}(B/D)\), so if nonzero admits a nonzero
fixed class. It descends to \(D\) by inflation--restriction.
Over \(T\) its local restrictions lie in the kernel of
restriction to \(B\), exactly the ramified line \(k\delta\)
by total ramification and cyclicity. Over \(\ell\) the local
\(H^1\) over \(D\) is zero since the residue degree divides
two. Elsewhere unramified conditions descend, and real and
dyadic places split. This contradicts the vanishing just proved.

Finally use Poitou--Tate and the Euler formulas
\cite[I.2.8, I.4.10, I.5.1]{r387}. Globally \(h^0=0\)
and \(\chi=0\) since all real actions are trivial.
The kernel of localization in degree two vanishes by
duality with the opposite everywhere locally zero group.
Thus \(h^1=h^2\le\sum_{S_B}h^2_v\). Each real place
contributes one, each allowed odd place at most one, and
each dyadic place zero or one according as \(\alpha_2\)
is nontrivial or trivial. Localization onto the marked
\(H^1\)'s is surjective. Indeed an annihilating dual tuple
extended by zero is the localization of a global dual class
vanishing off the marks in \(S_B\), hence is zero. Subtract
three per mark. Extension of the finite coefficient field
preserves the bounds.
\end{proof}

\paragraph{A choice with a nonzero last class.}
Consider \(1849.\mathrm c1\) with coefficients
\([1,0,1,-39,-27]\) \cite{data}. Take
\(P(X)=X^3-X^2-14X-8\) and \(P(x)=0\).
The two-division cubic \(4Z^3+Z^2-154Z-107\)
has root \(7+x/2-3x^2/4\). The polynomial \(P\) is
irreducible modulo three with discriminant \(4\cdot43^2\),
so \(K=\Q(x)\) is cyclic. Including the auxiliary prime 11
gives \(\Sigma=\{11,43\}\).

Two splits as seen in the table below. The element
\((x^2+5x+6)/2\) satisfies \(Y^3-26Y^2+39Y+2=0\),
so the index of \(\Z[x]\) is even and the primes above
two are principal by conjugation. The Minkowski bound is
at most \(2\cdot43/9<10\), and \(3,5,7\) are inert.
Thus the class number is one. Restricting \(X\) to \(K\)
gives everywhere unramified characters split at infinity,
so \(X=0\) by class field theory.

Take \(D=\Q(\sqrt{89})\), \(n=6,\ a=3\),
\(\ell=65537\) and \(r=274817\). Both 89 and \(\ell\)
are inert in \(K\). At \(p=\ell,r\) we have
\(p\equiv1\bmod128\) and \(2^{(p-1)/64}\equiv1\bmod p\).
Both 11 and 43 are nonsquares at \(\ell\) and squares at
\(r\). To see the remaining class take
\[
             z=x^2+3+(1+x)(1-\sqrt{89})/2\ \in KD .
\]
It is integral with trace \(2x^2+x+7\) and norm
\((x-2)(x-3)\) over \(K\), hence totally positive
(two roots are negative and the third exceeds three).
Its absolute norm is 1024. The rows correspond to \(w_1,w_2\)
and the columns to the three roots, all modulo 1024.
Entries give the valuation of \(z\) and its odd part modulo
eight. Hensel's inequality \(v(f(b))\ge10+v(f'(b))\),
with \(v(f'(b))<10\), certifies the displayed residues
for \(P\) and \(X^2-89\).
\begin{center}\small
\begin{tabular}{rrrr}\toprule
$\sqrt{89}\bmod 1024$ & $x=76$ & $x=210$ & $x=739$\\\midrule
91 & $(1,5)$ & $(4,3)$ & $(3,7)$\\
933 & $(0,1)$ & $(0,1)$ & $(2,1)$\\

\bottomrule\end{tabular}
\end{center}
Thus \(z\) is a square everywhere over \(w_2\).
At \(r\), inert in \(D\), the roots of \(P\) are
\(134717,189659,225259\). The quadratic signs of
\((x-2)(x-3)\) there are \(-,+,-\), hence these are
also the signs of \(z\) over the quadratic residue extension.

Indeed the Kummer class of \(z\) over \(KD\) is unramified
at all odd places and zero at the real places and over
\(w_2\). Its evaluations at \(r\) form a nonconstant binary
triple. The two nontrivial \(C_3\)-projections over \(\F_4\)
are conjugate, so both have nonzero evaluations. After the
opposite character twist each projection descends by
inflation--restriction to \(D\). This gives \(\dim W=1\)
for this choice of \(D\) and local conditions before adjoining
\(r\), and \(r\) removes it. In \(D\),
11 splits and 43 is inert. Thus \(u_A=u=4\) and
\((d_A,d,m)=(16,128,8)\), satisfying all three inequalities.

\subsection{A single compact-open test}
We detect support at finite level, letting the dyadic
parameters vary independently. Compare \cite[Lemmas 3.3--3.6]{PM}.

Use (Act) and (Prod) on the final field, where two again
splits completely. The cyclotomic twist in (Act) disappears
in characteristic two.

\begin{lemma}[Independent trace disks]\label{independent}
At each dyadic place take a disk \(R_v\twoheadrightarrow
A_v=k_0[[s_v]]\) of Lemma~\ref{spherical}. Put
\(B=k_0[[s_v:v\mid2]]\) and let \(\mathcal I\) be the
product of the subgroups \(K_0(2)\) upper triangular modulo
two in \(K=\mathrm{GL}_2(\Z_2)\). Then
\[
  \operatorname{Supp}_B(L\otimes_R B)
       =\operatorname{Supp}_B(M_{\mathcal I}\otimes_R B).
\]
In particular \(\mathbb T\otimes_R B\) is finite-dimensional
over \(k_0\).
\end{lemma}
\begin{proof}
At a geometric point of \(\operatorname{Spec}B\) with field
\(\Omega\), put
\[
 N=L\otimes_R\Omega,\qquad
 U_v=E_v\otimes_{R_v}\Omega,\qquad
 C_v=(P_v)_{K_0(2)}\otimes_{R_v}\Omega .
\]
Write \(U,C\) for the tensor products of \(U_v,C_v\) over
\(\Omega\). Then
\[
                 M_{\mathcal I}\otimes_R\Omega\simeq
                         N\otimes_U C .                         \tag{Sph}
\]
Start with (Prod) over the integral rings. Each \(E_v\) is
finite over \(R_v\) by PT Corollary 6.4. Modulo the maximal
ideal of \(R_v\) the generator thus has finite length, with
admissible smooth dual. Compact Nakayama gives finiteness of
\((P_v)_{K_0(2)}\) over \(R_v\). Take a finite presentation
of \(L\) over \(E_{\rm loc}\) and apply closed coinvariants.
On each copy of \(P\) we impose the relations one factor
at a time. This gives the completed product of the local
coinvariants. Finite presentations over the \(R_v\) now give
ordinary tensors on the fibre. Only right exactness was used.

It suffices to show \(S\otimes_{U_v}C_v\ne0\) for every simple
right \(U_v\)-module \(S\). Indeed any nonzero \(N\) has a
simple quotient, a tensor product of local simples. The sum
of the local radicals extended to \(U\) is nilpotent and the
quotient is a product of matrix algebras over \(\Omega\).

First suppose the residue is scalar and \(s_v=0\). By the
same presentation argument and the integral equivalence
before PT Corollary 6.7, the test on a simple
gives the coinvariants of the corresponding compact simple,
extended from \(k_0\) to \(\Omega\). These are the duals of
the invariants in the trivial and Steinberg representations.
Both are nonzero. For Steinberg use the indicator of the
fibre of infinity under reduction of the projective line.
It is fixed by \(K_0(2)\) and nonconstant.

Everywhere else we can use \(K\). Let \(e\) select \(P'\)
in \(P_v\). Outside the scalar block \(e=1\). In the scalar
block \(P'\) omits the character, so we must show that this
omission is harmless where \(s_v\ne0\).

Put \(D=E_v\otimes_{R_v}A_v\). We claim
\[
                               s_v^2\in DeD .
\]
For \(j\ge1\) take the right module \(D/(DeD+s_v^jD)\).
Its compact object has finite length with only trivial factors
by PT \S4.1 and the same integral equivalence. The perfect group \(\mathrm{SL}_2(\Q_2)\)
acts trivially, since its image lies in the group of upper
unitriangular matrices. By determinant and the trivial central
character, the action factors through
\(\Lambda=k_0[\Q_2^\times/\Q_2^{\times2}]\).

Now the central Frobenius trace acts on \(\Lambda\) by
multiplication by an element of augmentation zero, since
it kills the trivial quotient. This element squares to zero
in characteristic two. By naturality the square of the trace
therefore kills every finite \(\Lambda\)-module, each a
quotient of copies of \(\Lambda\). On our object the trace
is \(s_v\). This proves the claim by separatedness of the
finite \(A_v\)-module \(D/DeD\).

Thus \(e\) is full in \(U_v\) wherever we are using \(K\).
Inserting \(1=\sum_i a_i e b_i\) gives
\[
 S\otimes_{U_v}C_v\simeq Se\otimes_{eU_ve}eC_v
    \twoheadrightarrow Se\otimes_{eU_ve}
                  (C_{\rm sph}\otimes_{R_v}\Omega)\ne0.
\]
Indeed \(Se\) is simple and nonzero by fullness,
\(eC_v\) surjects onto the spherical coinvariants of \(P'\),
and the last tensor is nonzero by (K).

Finally \(M_{\mathcal I}\) is finite over \(O\) by the free
action above, since \(\mathcal I\) contains those small
uniform subgroups. Its tensor with \(B\) is supported
at most at the closed point. Every point of
\(\mathbb T\otimes_R B\) lies over the support on the left
by finite faithfulness and Nakayama. The algebra is finite
over \(B\), proving the assertion.
\end{proof}

Return to Lemma~\ref{vertical}. Since two splits completely,
the local traces factor through the indicated disks,
giving a map from \(B\) to the normalized curve ring. At a
geometric generic point, support gives a Hecke eigensystem
with this restricted trace. The two maps agree on \(R\)
by (Act), so the trace takes values in a finite
field by the lemma. Yet restriction preserves variation. A fixed
positive power of every group element belongs to the subgroup,
and in determinant one the trace of that power is a monic
polynomial in the trace. This contradiction proves finiteness
of \(A_0\) by complete Nakayama.

\subsection{Propagation at finite level}
At a crossing we start in characteristic two. For modularity
in Section~\ref{generic} we will also have to leave that fibre.
We first count lengths on a single component by choosing tame
eigenvalues \(i,-i\). Then we change those eigenvalues to
\(1,1\) and recover all components by division at their
generic points modulo the uniformizer.

\begin{lemma}[Propagation at a curve]\label{levelsupport}
Over a totally real solvable field of even degree split
completely at two, use the global pseudo-ring with our residue,
inverse cyclotomic determinant and fixed allowed set.
Let a potentially pro-modular characteristic-two curve have
non-virtually-solvable generic image and finite images at
the allowed odd places. Every irreducible closed locus
containing it is potentially pro-modular, including loci
meeting characteristic zero.
\end{lemma}
\begin{proof}
We construct the auxiliary levels and use lengths in place
of patching in FM \S\S5.3--4.

\paragraph{One field for the whole locus.}
Here is the part of FM Lemma 3.9 we use. At each allowed
odd place pass to a finite local extension killing the
image in \(E/\mathfrak m_R E\) and the residual determinant
for each family. Both congruence kernels are pro-two, so
the trace and determinant see only pro-two tame inertia.
Frobenius conjugates its generator to its \(q\)-th power,
for residue size \(q\). Thus at every field point this
power permutes the two characteristic roots, by the trace
recurrence on powers. Both have order
dividing \(q^2-1\), so a tame extension of that ramification
index leaves unipotent inertia. Equivalently all inertia
polynomials are \((X-1)^2\) on the reduced family, first
on powers of the generator and then by continuity.

Realize the local requirements inside a totally real solvable
extension split at two. Local Galois groups of finite extensions
are solvable by the wild, tame and residue filtration, so
work up a tower of cyclic prime-degree steps. To prescribe
local characters to \(\Z/p\), including zero at two and
infinity, restrict them to every place above them after
adjoining \(\mu_p\). Kummer theory \cite[Appendix A]{MilCFT}
and weak approximation \cite[Theorem 7.20]{MilANT} give
one character there since local \(p\)-th powers are open.
Average its conjugates as additive characters. This preserves
the restrictions and descends by inflation--restriction
since the cyclotomic step has degree prime to \(p\).
Local restriction is injective for the same reason.
Composita and Galois closure preserve the required splitting
and solvability.

\paragraph{Moving the curve.}
Start over a field \(L\) supporting the curve with level
hyperspecial away from two and the allowed places. Apply the
construction to both the source and the supplying Hecke family. Take the new field \(L'\) Galois over \(\Q\), including
any prescribed further totally real solvable extension split at
two. Kill also the finite local images of the curve and include
an unramified quadratic extension at the allowed odd places.
The new norms there are one modulo four.

Here is the part of FM Lemma 4.6 we need. Nonvirtual solvability
persists on \(G_{L'}\). Choose \(g_1,\ldots,g_4\) there whose
matrices at the generic point of the curve span \(M_2\)
after scalar extension, by absolute irreducibility and Burnside.
In the supplying Hecke summand form
\[
           \mathcal D=\det\bigl(T(g_i g_j)\bigr)_{i,j=1}^4 .
                                                           \tag{Gram}
\]
It is nonzero on the generic curve since matrix trace pairs
opposite matrix units perfectly even in characteristic two.

Every classical test of (Eight) with \(\mathcal D\ne0\)
stays absolutely irreducible on restriction, by the same
matrix test. Thus solvable base change and definite transfer
above apply to it. At allowed odd places inertia acts
unipotently. By \cite[Theorem 2.1.1(2)]{BLGGT}, including
monodromy, the generic local factor is unramified principal
series or an unramified twist of Steinberg. Both have Iwahori
invariants. Elsewhere away from two the factors remain
unramified, even at new ramification of the field.

Pull any equation of the new Hecke support at this one level
back by restriction to the supplying summand, obtaining \(b\).
All transferred tests have the prescribed restricted residue.
Thus \(\mathcal D b\) vanishes on every classical test, hence
is zero by density. Cancel \(\mathcal D\) only on the generic
curve. This proves support on the entire restricted curve.

Write \(d\) for the new degree, \(u\) for the
number of allowed odd places and \(s=2d+u\).

\paragraph{Completion at the trace curve.}
Use one stable lattice of the curve representation \(\rho\)
and its restrictions, retaining the actual residual matrices
for local frames. Allow a finite curve extension and enlarge
\(O\) to contain \(i\), \(i^2=-1\), and the needed residue
coefficients. Write \(\pi\) for its uniformizer and \(k[[z]]\)
for the normalized curve with field \(K=k((z))\). We verify
the case of FM Lemma 3.4 needed here.

Carry the same variable \(z\) through every ring, even if
the local restriction is constant. For \(R=O[[X_1,\ldots,X_r]]/J\)
lift the coordinate values to \(a(z)\in zO[[z]]^r\).
Translation \(Y=X-a(z)\) gives at the graph prime
\(\mathfrak p=\ker(R[[z]]\to k[[z]])\)
\[
 \widehat{R[[z]]_{\mathfrak p}}
   =\mathcal L[[Y]]/J(a(z)+Y),\qquad
 \mathcal L=\widehat{O[[z]]_{(\pi)}}.                       \tag{G}
\]
Indeed reduce modulo powers of \((\pi,Y)\), using
\(\mathcal L/\pi^j=(O/\pi^j)((z))\).
The map from the original localization is faithfully flat,
being flat and local. An original component of dimension \(e\)
through the curve retains dimension \(e\) by catenarity.
Adjoining \(z\) adds one, the graph quotient has
dimension one and completion preserves dimension.

Take a finite-length local Artin \(\mathcal L\)-algebra
\(C\) with residue \(K\), in the Laurent series topology.
A local \(\mathcal L\)-map in (G) inducing the identity on \(K\)
substitutes nilpotent increments into
the original series. This is continuous since only finitely
many increment degrees survive and \(a(0)=0\).

Conversely the entries or trace and determinant of a continuous
lift form a compact set with residues in \(k[[z]]\).
Write \(B\) for the image of \(O[[z]]\) in \(C\).
Subtracting lifts in the compact ring \(B\) leaves bounded
differences in \(\mathfrak n=\mathfrak m_C\). They lie in
a finite \(B\)-module \(W\subset\mathfrak n\) by clearing
a common power of \(z\) in finite Laurent coordinates.
If \(\mathfrak n^j=0\), the order
\(B+W+\cdots+W^{j-1}\) is finite over \(B\), local with
quotient \(k[[z]]\) by its nilradical. Its compact topology
is the induced topology and is maximal-ideal-adic since
the quotient by \(z\) is Artinian. Thus the original universal
property applies. Extending by \(z\) gives the inverse map
in (G), independently of the order since two orders admit
a common enlargement.

Now the global trace and determinant classify lifts up to
strict conjugacy. Indeed \(\rho\) spans \(M_2(K)\) by
absolute irreducibility. In \(E\otimes_R C\) lift a linear
combination giving \(\operatorname{diag}(1,0)\).
Its trace is a unit and its polynomial splits by Hensel.
Project lifts of the two off-diagonal matrix units into
opposite corners. Their product has unit trace. Thus the
matrix units of
\S11.1 apply, even for scalar closed residue. These choices
can be made compatibly at all depths by lifting the initial
coefficients in \(\mathcal L\). The resulting matrices are
continuous by finiteness of \(E\) and (G). Every realization
factors through this algebra by Cayley--Hamilton over a
common order. In it lift the first basis vector in the first
summand and apply the lower matrix unit for the second.
This gives strict conjugacy and a scalar centralizer.
The correspondence respects restriction, determinant
equations and twists.
Adding \(s\) independent frames contributes \(4s-1\) smooth
variables by normalizing one diagonal entry of the first
frame against the common scalar.

\paragraph{The old quotient.}
Let \(R_0\) be the old global ring in the
special fibre with fixed determinant and unipotent bad
inertia. This is \(R_i^f/\pi=R_1^f/\pi\) in FM, since
\(i+i^{-1}\) and \(2\) agree there. We seek full support
over \(R_0\).

\paragraph{What the primes must do.}
Write \(F\) for the new field and \(S\) for the \(s\) places. At every depth \(n\ge1\) we need \(h\) auxiliary
places \(Q\), with \(h\) fixed, for two purposes. They must
cut down a dual Selmer group and supply \(h-2d+2\) independent
twists. We give a trace version of FM Lemmas 5.2--3.
One tower does both jobs.

\paragraph{Counting by finite duality.}
Use \(M=\operatorname{End}_K(K^2)\) with conjugation by
\(\rho\), since the determinant may vary. In
\(H^1(G_{F,S\cup Q},M)\) let \(X,Y\) be the kernels of
localization at \(S,Q\), respectively. We claim
\[
  \dim X-\dim Y=\tfrac12\left(\sum_Q h^1_v-\sum_S h^1_v\right),
       \qquad h^j_v=\dim_K H^j(F_v,M).                     \tag{Bal}
\]
Indeed take the endomorphism lattice \(T\) of a stable
\(k[[z]]\)-lattice. On \(T/z^aT\) use the matrix trace
pairing followed by extraction of the coefficient of
\(z^{a-1}\) and the field trace to \(\F_2=\mu_2\).
This is perfect. By Poitou--Tate
\cite[I.2.3, I.4.10]{r387} the localization image is
its own annihilator. Its projection to the \(Q\)-summand
has annihilator its intersection with that summand.
Subtracting the two projection dimensions gives (Bal)
at finite level.

Divide the \(k\)-dimensions by \(a\) and pass to the limit.
Indeed continuous cochains for \(T\) are inverse limits,
and cohomology commutes with the limit by finite-level
finiteness. It is finite over \(k[[z]]\) by compact Nakayama,
since reduction modulo \(z\) injects into cohomology modulo
\(z\). Inverting \(z\) gives the cohomology of \(M\) by
compactness of the cochain domains. Modulo \(z^a\) the
cokernel of the same injection is bounded by the torsion
in the next degree. Thus localization kernels also give
the asserted limits by elementary divisors. This proves
(Bal) and finiteness, including for \(Q\) empty.

\paragraph{Two undetected characters.}
Put
\[
 F_\infty=F(\mu_{2^\infty},2^{1/2^\infty}),\qquad
 U=\ker(G_{F,S}\to\operatorname{Gal}(F_\infty/F)).
\]
The tower over \(\Q\) is solvable and pro-two, unramified
away from two. Its quadratic subfields are exactly those
given by \(-1,2,-2\). None splits at two, so the tower is
disjoint from \(F\), since any nontrivial intersection
would contain a quadratic field.

For \(\sigma\in U\) with \(\operatorname{tr}\rho(\sigma)\ne0\)
test classes in \(H^1(G_{F,S},M)\) by
\[
           c\longmapsto\operatorname{tr}\dot\rho(\sigma),
              \qquad \dot\rho(g)=c(g)\rho(g).
\]
These tests kill coboundaries by cyclicity of trace. Such \(\sigma\) are dense in
\(U\). Indeed every open subgroup of \(U\) acts absolutely
irreducibly, since otherwise an open subgroup of \(G_{F,S}\)
would have solvable image by the solvable tower quotient.
The subgroup matrices span \(M\) by Burnside, hence so do those in
every coset.

If all tests vanish, take the \(K\)-span of
\(\rho(g)+e\dot\rho(g)\) for \(g\in U\), where \(e^2=0\).
It is an algebra projecting onto \(M\), with trace in \(K\)
by continuity. The projection has zero kernel since \(eA\) in the kernel
forces \(\operatorname{tr}(AB)=0\) for every \(B\).
Thus the span is the graph of a derivation \(D\).
It is inner. Indeed give \(B\) the columns \(D(E_{j1})e_1\).
Differentiating \(AE_{j1}=\sum_i A_{ij}E_{i1}\) gives
\(D(A)=BA-AB\). Thus \(c\) restricts to a coboundary on \(U\).
By inflation--restriction, since \(M^U=K\), the common kernel
consists exactly of the two scalar tower directions.

Choose a basis of the span of the tests and pad the list
to a fixed size \(h>2d-2\). By Chebotarev
\cite[V.3.23]{MilCFT} choose distinct primes outside \(S\)
with Frobenii close enough to preserve rank and nonzero
trace, splitting in \(F(\mu_{2^{n+1}},2^{1/2^n})\).
These open conditions use only finite quotients and the
tests are conjugacy invariant. Now \(Y\) has dimension
exactly two. Indeed its classes descend to \(G_{F,S}\)
since inertia acts trivially at \(Q\), and vanish on the new
Frobenius tests. Conversely the two tower
characters vanish locally at \(Q\).

\paragraph{The fixed old map.}
By local duality and the Euler formula
\cite[I.2.3, I.2.8]{r387}, \(h^1_v-2h^0_v\) is four at
two and zero at odd places. At a real place it is minus
four by the involution complex in characteristic two,
with ordinary \(h^0_v\). At \(Q\) nonzero trace gives
distinct eigenvalues, so \(h^0_v=2\). Thus (Bal) gives
\[
     \dim X+\sum_S h^0_v-1=2h+1 .                           \tag{Gen}
\]
This is the relative tangent dimension of the global
ring \(R_{i,n}\) over the product of the framed local rings
at \(S\). Allow ramification at \(Q\), fixing the determinant
only at real and dyadic places and on bad inertia. At bad
places impose inertia eigenvalues \(i,-i\) as in FM (6).
A relative lift is locally trivial at \(S\), so gives a
class in \(X\). Each such class admits local trivializations,
forming a torsor under \(\bigoplus_S H^0(F_v,M)\), modulo one
common scalar.

Adjoin \(2h+1\) variables to the local product to get \(H\).
By complete Nakayama we obtain
\[
  H\twoheadrightarrow R_{i,n}\twoheadrightarrow R_0,\qquad
              e=\dim H=8d+4u+2h+2 .
\]
We verify the dimension next. Fix the composite once and
for all by lifting fixed representatives of an old relative
cotangent basis. Complete to a basis with elements of the
actual kernel of \(R_{i,n}\to R_0\). Indeed relative
cotangents are maximal ideals modulo squares and the local
base ideal, both of which map onto their counterparts.

\paragraph{The ambient ring is a domain.}
Here is the part of FM Proposition 3.10 that we need.
First form the product of the real and dyadic factors
over \(O\), before completing at the curve. Each real factor
has trace zero and determinant \(-1\), equivalent to the
involution equation with that determinant. At scalar residue
its equation is \(a^2+2a+bc=0\). Its special fibre is a
normal surface by the isolated singularity criterion. At
nonscalar residue one off-diagonal entry is a unit and the
chart is smooth of relative dimension two.

For each dyadic factor use
\cite[Theorems 1.1 and 1.5]{BIP} over \(\Q_2\), with the
actual residual matrices and determinant \(\varepsilon^{-1}\).
This gives a flat complete intersection with normal special
fibre of dimension \(8-2=6\), subtracting the character
dimension. No irreducibility of the residue is required.

The combined equations are regular modulo \(\pi\), since
the variables are disjoint and completed tensor over the
residue field is exact here. Indeed each complete factor
is a product of copies of the field as a topological vector
space. Permuting \(\pi\) past the equations gives flatness.
The special fibre is normal by \cite[Theorem 3.3]{Tabaa}.
We work over a perfect field and the products are Noetherian
local by the power series presentations with common residue
field. Normality of the special fibre persists on adjoining
\(z\), localizing and completing by excellence. Thus the
enhanced base \(A_{\rm rd}\) is a domain by taking leading
\(\pi\)-adic terms. Its dimension is \(1+8d\) by (G).

\paragraph{Adding one tame factor.}
At an odd place where the curve is trivial, a lift over
\(C\) lands in \(1+M_2(\mathfrak n)\), of bounded two-power
exponent by its nilpotent filtration. Thus only tame
pro-two inertia remains. Conversely two lifts of the identity
satisfying the tame relation give a continuous representation
since both generators have finite two-power order.
Compare Shotton \cite[Proposition 0.9]{Sho}
for the special fibre.

Start with a complete Noetherian local domain \(D\) of
mixed characteristic \((0,2)\) containing \(i\). One bad
place adds four dimensions and preserves integrality.
Indeed in the raw equations of FM (6) put
\[
  \tau=\begin{pmatrix}i+x&v\\w&-i-x\end{pmatrix},\qquad
  \phi=\begin{pmatrix}1+a+(i+x)t&b\\c&1+a\end{pmatrix}.
\]
These are formal coordinates since \(i+x\) is a unit.
We have \(\tau^2=-1\), so \(\tau^q=\tau\) for \(q\equiv1\bmod4\).
The determinant and commutation equations are exactly
\[
 x(x+2i)+vw=0,\qquad
 \text{all minors of order two of }
       \begin{pmatrix}2&v&w\\ t&b&c\end{pmatrix}
       \text{ vanish}.                                      \tag{Min}
\]

First omit \(x\). The minor ideal is the kernel of
\((t,b,c)\mapsto(2r,vr,wr)\) over \(D[[a,v,w]]\).
Work homogeneously in the three variables. In positive
degree reduce modulo \(2\) and set \(t=0\). The remaining
relation on \(v,w\) is generated by \(vc-wb\). Indeed
reducing modulo \(v\) makes the coefficient of the pure
power of \(c\) divisible by \(v\). Trade \(vc\) for \(wb\),
factor out \(b\) and induct, cancelling the nonzerodivisor
\(v\). Lift and subtract that relation. The terms free of
\(t\) are now divisible by \(2\). Trade \(2b,2c\) for
\(vt,wt\), factor out \(t\) and induct, cancelling \(2\).
The homogeneous expressions sum in the completed ring.
The same proof with just \(2,v\) shows \((2b-vt)\) prime.
Thus the minor ideal has height two, strictly between this
prime and \((t,b,c)\) of height three.

Adjoining \(x\) by the monic equation is finite free of
rank two, so the injection persists. Its target is still
a domain. In fact set
\[
        x=y\ell,\qquad v=y,\qquad w=-\ell(y\ell+2i).
\]
Replacing every \(vw\) by \(-x(x+2i)\) converges since
order does not decrease. Terms involving \(v^j\) or
\(w^j\) for \(j>0\) now have exponent difference \(j\)
or \(-j\) in \(y,\ell\). Each coefficient series in \(x\)
is therefore recovered separately, since \(y\ell+2i\)
is nonzero. This gives an embedding into \(D[[a,r,y,\ell]]\).
The dimension assertion follows by catenarity.

Apply this successively over \(A_{\rm rd}\) with the
\(2h+1\) variables. This proves the dimension formula
and gives a domain \(H\) with \(\pi\ne0\).

\paragraph{The auxiliary module.}

Let \(N_n\) be the fixed-determinant block module of type
\(i\) at auxiliary ratio level as in FM \S5.2.
We prove the assertions of FM Lemma 4.5(1)--(2) needed
here. Put \(\Delta=(\Z/2^n)^h\) with generators \(U_j=1+V_j\).
Then \(N_n\) is finite over \(R_{i,n}^f\), flat over
\(\mathcal L[\Delta]\), and
\[
  U_j^2-T(\tau_j)U_j+1=0,\qquad
  N_n/(\pi,V_1,\ldots,V_h)N_n=C .                         \tag{Aux}
\]
Here \(T\) is the untwisted trace and \(\tau_j\) corresponds
to \(U_j\) by local reciprocity. The module \(C\) consists of
\(2^h\) copies of the old type \(1\) residue module, with its
original \(R_0\)-action. This last assertion fixes the action
of \(H\) independently of the auxiliary primes.

\paragraph{The integral lattice.}
At an auxiliary place let \(I_v\subset K_v=\mathrm{GL}_2(O_v)\)
be upper Iwahori. Use the kernel of the diagonal ratio
\(a/d\) modulo \(\lambda\) projected to the quotient of
order \(2^n\), with \(\lambda\) a uniformizer. At each bad odd place prescribe
the character of this ratio taking a tame generator to \(i\).

In the definite function model above shrink
the compact subgroup at two until projective stabilizers
vanish at the coarser Iwahori levels. There are only finitely
many to remove and a rational element scalar at two is central.
Thus above each compact orbit the finer level gives a free
\(\Delta\)-orbit of copies, since the ratios kill scalars.
The same description with the bad characters trivializes
their transformation law on each copy. In particular reduction
identifies types \(i\) and \(1\) modulo \(\pi\).
The compact dual is a product of copies of \(O[\Delta]\),
hence flat by the finite ideal test, and augmentation gives
exactly the Iwahori dual.

These assertions pass to the residual summand and through
the exact block functor of (Prod), applied to finite
presentations of the ideals. For (Act) and (Prod) at type
\(i\) first take the kernel level and extend coefficients.
On compact duals imposing the character is a quotient by
the transformation relations, by the same orbit description.
This needs no character idempotent. All comparisons commute
with the Hecke operators away from the specified levels,
hence with the interpolated traces by Chebotarev.

\paragraph{What a ratio detects.}
Use the dense regular cuspidal packets of (Eight). At odd places the comparison is
\(\operatorname{rec}(\pi_v\otimes|\det|^{-1/2})\)
\cite[Theorem 2.1.1(2)]{BLGGT}. Trivial centre gives the
polarization by \(1\). In particular geometric Frobenius
\(\phi\) has determinant \(q\), the residue size.

To check inertia at either level, let \(n(x)\) denote
upper translation, \(w\) the permutation matrix and
\(\Pi=w\operatorname{diag}(\lambda,1)\).
On vectors fixed by the inverse image of the upper unipotent
group, \(\Pi\) normalizes the level and the double coset
\(S=\sum_{x\bmod\lambda}n(x)w\) satisfies
\[
 S^2=q+S\sum_{b\in\kappa_v^\times}
                  \operatorname{diag}(b,-b^{-1}).
\]
Indeed for unit lifts use
\(wn(b)w=n(b^{-1})w\operatorname{diag}(b,-b^{-1})n(b^{-1})\).
Thus \(S\) is invertible on this finite-dimensional space. Moreover
\((S\Pi)^r\) sums \(n(x)\operatorname{diag}(\lambda^r,1)\)
over \(x\bmod\lambda^r\). A vector zero in upper unipotent
coinvariants is a finite sum of differences, so its average
over \(n(\lambda^{-r}O_v)\) vanishes for large \(r\).
Then \((S\Pi)^r\) kills it. Hence our vectors inject into
the Jacquet module.

A ratio character \(\nu\) therefore gives diagonal unit
characters \(\nu,\nu^{-1}\) there. Take a torus character
quotient of that direct summand over algebraically closed
coefficients. It exists since Iwasawa decomposition makes
the Jacquet module finitely generated over the torus from
one finite \(K_v\)-span. By Frobenius reciprocity our representation
embeds in the corresponding principal series. Its semisimple
inertia thus has characters \(\nu,\nu^{-1}\), including in
the special case \cite[Appendix A, \S A.1.2]{Hen}.
This proves the first identity in (Aux) by density and
torsion-freeness. Dualizing may invert the diamond, which
preserves the identity. At the bad generators the trace is
\(i+i^{-1}=0\), as required for \(R_{i,n}^f\).

\paragraph{Recovering the old action.}
At one auxiliary place write \(a\) for pullback from
vertices to oriented edges (hyperspecial to Iwahori),
\(b\) for the sum over \(K_v/I_v\) and \(W\) for the
action of \(\Pi\). Thus \(W^2=1\) and \(ba=c=q+1\).
Put
\[
   P=(a,Wa),\qquad D=\binom b{bW},\qquad A=bWa .
\]
On the two vertex copies and on edges respectively we have
\[
 (DP-c)^2=\begin{pmatrix}0&A\\A&0\end{pmatrix}^{\!2}
      =T(\phi)^2,\qquad (PD-c)^2=T(\phi)^2 .              \tag{Edge}
\]
Indeed on an unramified normalized principal series with
parameters \(\alpha,\beta\) and \(\alpha\beta=1\),
adjacency sums \(n(x)w\Pi\) and \(\Pi\), giving
\(q^{1/2}(\alpha+\beta)\). Its square is \(T(\phi)^2\)
by the comparison above. The two vertex lines span the
two Iwahori vectors by Bruhat decomposition. Coincident
lines would be stable under \(K_v\) and \(\Pi\), hence the
whole group, impossible for a cuspidal packet. Now
\((PD-c)P=P(DP-c)\). On a special factor the vertex space
vanishes and the Frobenius ratio is \(q^{\pm1}\), so
\(T(\phi)^2=(q+1)^2\). This exhausts the possibilities by
the preceding calculation with \(\nu=1\).

By density (Edge) holds integrally, hence on duals and
block modules. At the enhanced curve \(T(\phi)\) is a unit
by distinctness in characteristic two. For either composite
\(B\) we have
\[
          B(B-2c)=T(\phi)^2-c^2,
\]
whose right side is a unit. Thus both composites are invertible without dividing by
\(q+1\). Iteration gives \(2^h\) old copies with their
original trace action. To see the old quotient integrally,
choose four \(g_j\) whose matrices form a basis on the
absolutely irreducible curve. Their lifts in the universal
representation \(r\) of (G) remain a basis by Nakayama.
For each auxiliary inertia element \(\tau\),
\[
 T(\tau g_j)-T(g_j)=
   \operatorname{tr}\big((r(\tau)-1)r(g_j)\big).
\]
The trace pairing on matrices is perfect even in residue
characteristic two. Hence these four differences generate
exactly the entry ideal of \(r(\tau)-1\). Killing them
imposes unramifiedness before taking radicals, also after
adjoining the independent frames. This proves the second identity in (Aux).

\paragraph{Flatness at the curve.}
Finiteness follows from (Prod) and trace interpolation.
Flatness over \(A'=O[\Delta]\) survives adjoining the
variable by products, then localization, completion and
framing by flat base change on the commuting rings.
For \(B'=\mathcal L[\Delta]\),
the shared uniformizer and nilpotence of the augmentation
ideal modulo \(\pi\) for the two-group \(\Delta\) give
\(B'/\mathfrak m_{A'}B'=\mathcal L/\pi\), its residue field.
A free resolution of the residue field of \(A'\)
extends to one over \(B'\) by flatness. Thus
\(\operatorname{Tor}_1^{B'}(N_n,-)\) vanishes on the
residue field and hence on all finite length modules.
For an ideal \(J'\subset B'\) the kernel of
\(J'\otimes_{B'}N_n\to N_n\) therefore comes from
\((J'\cap\pi^t B')\otimes_{B'}N_n\) for every \(t\), by
testing \(B'/(J'+\pi^t B')\). It vanishes by Artin--Rees
and separation, since the tensor is finite over the
complete local deformation ring. Further finite extensions of
\(\mathcal L\) preserve flatness by scalar extension.

\paragraph{The starting dimension.}
Thus \(C\ne0\) and \(p=\dim\operatorname{Supp} C\ge
2d+4s-1\) as in FM (17). Indeed the old curve is supported.
The tree bound gives dimension at least \(2d\) on a
special-fibre component through it. By (G) this dimension
persists and independent frames add \(4s-1\)
at the absolutely irreducible curve.

\paragraph{The same primes supply the twists.}
There is a Galois quotient
\[
           A_n=(\Z/2^n)^b,\qquad b=h-2d+2 ,
\]
split at real and dyadic places and unramified outside \(Q\).
Indeed take the ordinary ray class group of modulus the
product of \(Q\) and kill the dyadic prime classes
\cite[V.1.7, V.5.3 and V.5.5]{MilCFT}. The map from the
product of the residue unit groups has kernel the image of
\(O_F[1/2]^\times\), of free rank \(2d-1\)
\cite[Theorem 5.11]{MilANT}. The element \(2\) is primitive
by its valuations. Both \(2\) and \(-1\) die in the cyclic
residue quotients of order \(2^n\) by our splitting
conditions. Thus only \(2d-2\) generators impose relations.
Elementary divisors give the claimed quotient first of the
image of the residue units, hence of the whole group.
Indeed a subgroup with this quotient forces at least \(b\)
cyclic factors of order divisible by \(2^n\).

\paragraph{Twist before counting.}
Give
\[
             M_n=N_n\otimes_{\mathcal L}\mathcal L[A_n]
\]
the \(H\)-action obtained by twisting by the tautological
character \(\theta_n\). It is trivial at real and dyadic
places and unramified outside the auxiliary set. This module
is finite over \(H\). Indeed twisting preserves the prescribed
local determinants and bad inertia, so is an automorphism
over the group algebra on the variable problem, with inverse
the opposite twist. Then impose the fixed determinant on the
untwisted side. Adjoining the finite group to the twisted
image thus recovers the whole acting quotient.

Put \(X_j\) equal to the \(j\)-th group generator minus one
and \(J=(\pi,V_1,\ldots,V_h,X_1,\ldots,X_b)\) in the commuting
operators. Write \(I=\ker(H\to R_0)\). On \(M_n/IM_n\),
evaluating the determinant divided by the fixed one on
elements mapping to the generators gives \((1+X_j)^2=1\),
so \(X_j^2=0\). The old quotient is unramified at the auxiliary primes.
Thus the twisted traces of the \(\tau_j\) vanish there, hence so do the untwisted ones since the multiplier
is a unit. Thus \(V_j^2=0\) as well. In particular
\[
 M_n/JM_n=C,\qquad J^rM_n\subset IM_n,\qquad
 r=1+h+b,\qquad p+r\ge e .
\]
Here \(2d+4s-1+r=e\). Modulo the maximal ideal \(\mathfrak m\)
of \(H\), monomials of degree less than \(r\) on lifts of
generators of \(C\) span by successive substitution. Thus
\(w\) generators suffice over \(H\) for some fixed \(w\).

\paragraph{The lower bound.}
For each \(q\) and all sufficiently large \(n\),
\[
             \ell_H(M_n/\mathfrak m^q M_n)\gg q^e .             \tag{Len}
\]
Indeed for \(0\le j\le q\) the \(j\)-th \(J\)-graded piece
is a sum of \(\binom{j+r-1}{r-1}\) copies of \(C\) with the
fixed \(H\)-action. The group relations \((1+Z)^{2^n}-1\) have
order tending to infinity in \((\pi,Z)\) by the binomial
formula. Thus the graded ring of the group algebra of the product
is polynomial in \(r\) variables through that degree. Before passing to graded pieces, \(M_n\) is flat over the
product group algebra by scalar extension from the diamond
group algebra. Multiplying
by monomials therefore gives the assertion and commutes with \(H\).

There is one constant \(c\ge1\) for all these layers.
For any extension \(P\subset W\) with quotient a sum of
copies of \(C\),
\[
         P\cap\mathfrak m^a W\subset\mathfrak m^{a-c}P
                          \quad(a\ge c).
\]
As in FM (19), lift a fixed free presentation of \(C\)
in that many copies to \(W\). An element on the left is,
modulo \(\mathfrak m^a P\), the lift of a relation in
\(\mathfrak m^a\) times the free module. Artin--Rees for
the fixed relation module gives the assertion, with the same
constant on direct sums. Iterating with \(W=J^j M_n\) and
\(P=J^{j+1}M_n\) gives
\[
      J^jM_n\cap\mathfrak m^q M_n
               \subset\mathfrak m^{q-cj} J^jM_n\qquad(cj\le q).
\]
Thus for \(j\le q/(2c)\) each copy contributes at least
\(\ell_H(C/\mathfrak m^{\lfloor q/2\rfloor} C)\gg q^p\)
by Hilbert--Samuel. There are \(\gg q^r\) copies, proving (Len).

\paragraph{What can be almost zero?}
Here is how to use the extra power in (Len). Write \(H_i=H\)
and \(M_{i,n}=M_n\). For these rings and modules we claim
\[
  f_nM_n\subset\mathfrak m^{k_n}M_n,\quad k_n\to\infty
      \quad\Longrightarrow\quad f_n\to0\ \text{in }H_{\rm red}.
                                                               \tag{A}
\]
All limits use maximal ideal powers. The implication also
holds on subsequences. Otherwise the \(f_n\) stay outside one
fixed power along a subsequence. Uniformly on it,
\[
                 \ell_H(H/(f_n,\mathfrak m^q))=O(q^{e-1}).
\]
By completeness, parameters modulo \(\pi\)
make \(H\) finite over \(P=\mathcal L[[y_1,\ldots,y_{e-1}]]\).
The map is injective by dimension. The order at the maximal
ideal of \(P\) is a valuation since its graded ring is
polynomial. Extend it to a normal closure of the fraction
field extension. Under each embedding of \(H\) this valuation
is centred at its maximal ideal by finiteness. Its values
on the \(f_n\) are bounded above. Indeed the valuation ideals
of increasing integral order have zero intersection, so lie
eventually in any fixed maximal ideal power by completeness.
To see this, their images stabilize at each depth by finite
length. A nonzero stable image would lift through the stable
images to a nonzero element in the intersection since ideals
are closed.

Thus the field norms of the \(f_n\) have bounded order in \(P\).
Each norm belongs to \(f_nH\) by the characteristic polynomial
and normality of \(P\). In the polynomial graded ring one
nonzero initial form of bounded degree leaves only \(O(q^{e-1})\)
monomials through degree \(q\), by division by its leading
monomial. A fixed generating set of \(H\) over \(P\) gives
the bound since \(\mathfrak m_P^qH\subset\mathfrak m^qH\).
Applied to \(w\) generators with \(k_n\ge q\), this
contradicts (Len) for large \(q\), proving (A).

Two observations let us change the ring. First, if fixed
positive powers tend to zero in a reduced quotient, so do their
bases. Indeed on a positive-dimensional component take a
discrete valuation centred at its maximal ideal, as above,
normalizing over the residue field for a vertical component.
Use the descending-ideal argument, then Artin--Rees for the
embedding in the product of the component rings. Second, (A)
passes to any fixed quotient \(H/L\) acting on \(M_n/LM_n\).
On \(w\) generators express the lifted action by entries in
\(L+\mathfrak m^{k_n}\). Its characteristic polynomial
evaluated at \(f_n\) annihilates \(M_n\) and agrees with
\(f_n^w\) modulo that ideal. Apply (A) upstairs and the first
observation downstairs.

Already for \(L=I\) this gives full support over \(R_0\).
Indeed an annihilator of \(C\) sends \(M_n\) into \(JM_n\),
so its \(r\)-th power kills the quotient. To reach the
characteristic-zero points we must retain \(\pi\).

\paragraph{Changing the tame character.}
Repeat the construction with trivial character in place
of order four at the bad odd places. Use subscript \(1\)
instead of \(i\). Take the raw inertia equations
\(\det\tau=1,\ \operatorname{tr}\tau=2\), so
\((\tau-1)^2=0\). Denote the fixed-determinant old quotient
in mixed characteristic by \(R_1^f\).
The presentation, the modules and their actions agree
modulo \(\pi\) in the two constructions. Indeed the tame
traces agree there. For (Gen) lift a fixed relative basis
for \(R_1^f\), extending by elements of the kernel as before.
Choose these lifts first modulo \(\pi\) in the common
auxiliary ring, then lift them also in the \(i\)-model.
This fixes \(H_1\to R_1^f\) independently of \(n\).
The function lattices have identical reductions with Hecke
and diamond actions. Interpolation gives the same traces,
hence the same matrices in the basis used at (G), and
framing and twisting commute with reduction.

The proof of (Aux) applies to type \(1\) too, with bad trace
two including on special factors. Before reduction, setting
all \(V_j=0\) on the untwisted module gives \(2^h\) copies
of the old type \(1\) module by (Edge). Flatness and the
polynomial layers are unchanged. By the quotient observation
for \(L=(\pi)\) we have (A) modulo \(\pi\) on this model.

\paragraph{Uniform division.}
Write \(H=H_1,\ M_n=M_{1,n}\) for the rest of the proof.
If \(\pi^t f_n\) satisfies the left side of (A) for fixed
\(t\), so does \(f_n\). Indeed for every fixed \(s'>0\)
and all large \(n\), multiplication by \(\pi^t\) embeds
\[
       M_n/J^{s'}M_n\ \longrightarrow\ M_n/J^{s'+t}M_n .
\]
On the polynomial layers it multiplies by a monomial.
The first nonzero homogeneous term proves injectivity and
strictness with the indicated shift. The cokernel is filtered
by fixed sums of \(C\) indexed by the remaining monomials.
Thus the uniform Artin--Rees argument of (Len) applied
through this filtration gives
\[
  f_n M_n\subset J^{s'}M_n+\mathfrak m^{k_n-c_{s',t}}M_n
\]
for a constant independent of \(n\). Since \(J^rM_n\subset
\mathfrak m M_n\), first taking \(s'\) and then \(n\)
large proves division.

\paragraph{A place to divide on each component.}
For each component domain \(D\) of \(H\) there is a prime
\(\mathfrak q\) above \(\pi\) on no other component, with
\(\mathfrak qD_{\mathfrak q}=\pi D_{\mathfrak q}\ne0\).
Here is a direct check for the raw equations.

At each bad place write \(N=\tau-1\). Then \(N^2=0\) and
\(\phi N=qN\phi\). Either set \(N=0\) with \(\phi\) free,
or mark a line and require in an adapted basis
\[
 N=\begin{pmatrix}0&u\\0&0\end{pmatrix},\qquad
 \phi=\begin{pmatrix}q(1+a)&b\\0&1+a\end{pmatrix}.
\]
These closed incidences are proper over the base and their
images cover it, since for \(N\ne0\) we can take its image.
For each pattern the incidence and its special fibre are
integral. Indeed on a product of slope charts complete along
the inverse image of the closed point. Over \(A_{\rm rd}\)
with the \(2h+1\) variables the remaining entries are free,
four per unmarked and three per marked place. The slopes
are polynomial variables at every finite depth. These
completions embed in full power series rings, also modulo
\(\pi\), by the calculation of \(A_{\rm rd}\). Hence the
local rings along the closed fibre are domains by flatness
of completion and lying over there. Every component and
any nonempty nilpotent support meet that fibre by properness.
The fibre is a connected product of projective lines, so
there is just one component in each assertion.

At the generic point modulo \(\pi\) all marked \(N\)'s
are nonzero and the unmarked Frobenius traces are nonzero,
by the free entries. This excludes every other pattern
since a marked trace is zero modulo \(\pi\).
On this open the projection is an isomorphism onto the
reduced image, recovering each line from a column.
This proves the claim and also excludes vertical components.

\paragraph{Recovering (A).}
Call a sequence negligible if some fixed positive power
satisfies the left side of (A). Such sequences form an ideal
by the binomial theorem. They include sequences tending
to zero and all sequences of nilpotents, and we may divide
out fixed powers of \(\pi\) by uniform division.
Modulo \(\mathfrak q\) a negligible sequence tends to zero
by (A) modulo \(\pi\).

Choose \(c,z\) outside \(\mathfrak q\) with
\(c\mathfrak qD\subset\pi D\) and \(z\) vanishing on
all other components. Given a negligible \(f_n\), subtract
a sequence tending to zero to put it in \(\mathfrak q\).
Then \(cf_n=\pi g_n+o(1)\) in \(D\), with arbitrary lifts
of \(g_n\) to \(H\). Multiplying by \(z\) gives the equality
upstairs up to nilpotents and \(o(1)\). Thus \(zg_n\) is
negligible. Iterating gives for each fixed \(j\)
\[
                 (cz)^j f_n\in\pi^jD+o(1).
\]
Artin--Rees for multiplication by \((cz)^j\) into
\(D/\pi^jD\), after dividing out its kernel, gives convergence
to zero modulo that kernel, hence modulo
\(D\cap\pi^jD_{\mathfrak q}\). These last ideals decrease
to zero, so the descending-ideal argument gives convergence
in \(D\). Combining components proves (A).

\paragraph{Removing the signs.}
Apply the quotient observation to \(H\to R_1^f\), now
writing \(I\) for its kernel. On \(M_n/IM_n\) we again have
\((1+X_j)^2=1\). Fixing the \(b\) signs gives \(N_{1,n}\)
with a quadratic twist, then quotient by \(I\).

Untwist \emph{before} this quotient. Indeed the quadratic
character of \(A_n\), viewed by reciprocity as a character
of ideles, acts on definite functions by multiplication
after reduced norm. It is trivial on the centre by squaring,
trivial at two and at infinity, and unramified away from the
auxiliary set. There it factors on Iwahori through the
diagonal ratio since product and ratio differ by a square
on residue units. Hence the map preserves the level and
intertwines every good trace with its twist. It commutes
with the dyadic block functor. By interpolation and (G)
this intertwines the full actions after twisting the
matrices and leaving the frames fixed. The sign reduces
to one, so the curve is unchanged. No invariance of \(I\)
under twisting is required.

In the untwisted quotient \(V_j^2=0\) by (Aux), since
auxiliary inertia has trace two. Modulo all \(V_j\) we
have old copies by (Edge). If \(x\in R_1^f\) kills the old
module, \(x^{h+1}\) thus kills each sign specialization.
The product of the \(2^b\) sign ideals acts by zero. Indeed
for each first sign the product over the remaining signs
lies in the first sign equation by induction, and the two
first equations multiply to zero. Apply (A) to the constant
sequence \(x^{(h+1)2^b}\). This proves full support.

The restricted reduced locus satisfies the old conditions
by construction. At its absolutely irreducible curve the
frames are smooth and the enhanced completed localization
is faithfully flat over the localization by (G). Thus every
Hecke support equation vanishes on the reduced germ, hence
on the entire locus since a domain injects into its localization.
\end{proof}

\section{From rigid points to Hecke operators}\label{generic}
\subsection{The characteristic-zero points}
Work first at a generically irreducible coefficient point.
At two the multiplicative chart is semistable. After untwisting
it gives an extension of \(1\) by \(\chi\), classified by
\(H^1(\Q_2,K(1))\) for the coefficient field \(K\).
All such extensions are semistable and the crystalline subspace
is the unit Kummer line \cite[Lemma 8.3.9 and Examples 9.2.8--9]{r2853}.
Every other chart is potentially crystalline. Thus the representation
is odd, finitely ramified, de Rham of weights \(0,1\).

\subsection{Modularity in weight two}\label{weighttwo}
We adapt FM \S\S7--8 \cite{r2846}. One unrestricted component
suffices. We approximate an ordinary vector by smooth ones,
allowing their characters on units to vary. A single bounded
operator remembers the subline through this limit. At a direct
sum we apply it to a whole infinitesimal neighbourhood.

Write \(V\) for the absolutely irreducible global representation
in our Tate convention. For definite forms use
\[
           r=V^\vee,\qquad \det r=\varepsilon^{-1},
           \qquad r\otimes\varepsilon\simeq V .
\]
Thus the global parameter is \(r\) and the one in (Act)
is \(V\).

\paragraph{The two-line case.}
If the connected algebraic monodromy is solvable it preserves
a line by Lie--Kolchin. It cannot act by scalars since the
weights remain distinct over finite extensions. A unique
line would be globally invariant. Thus two lines are exchanged
and \(V=\operatorname{Ind}_K^{\Q}\psi\) for a quadratic
field \(K\). In all other cases restriction to every finite
extension is absolutely irreducible, since a line stabilizer
is solvable.

Here is the classical form in the induced case, including
the square needed below. On sufficiently small dyadic units
\(x\), arithmetic reciprocity followed by \(\psi\) is
\(\prod_\tau\tau(x)^{-n_\tau}\) with cyclotomic exponents
\(0,1\) across the two embeddings. This is the character
criterion of Tate \cite[Appendix B, (B.1) and Proposition B.3]{ConChar}.
Odd inertia has finite image by local reciprocity. Hence
the ideal character sending good primes to arithmetic
Frobenius values sends \((x)\) to the chosen embedding of
\(x\) on a sufficiently small narrow ray subgroup, by
global reciprocity. Real quadratic \(K\) is impossible by
the infinite units in that subgroup. The values lie in one
number field by taking powers of finitely many ray class
representatives. Choose the complex embedding accordingly.
The primitive characters inducing this character and its
square give newforms of weights two and three by
Hecke--Shimura \cite[Theorem 1.4]{SchCM}. At split primes
the two Euler roots are the two ideal values. At inert primes
the factor is \(1-\psi(\operatorname{Frob}_{\mathfrak p})X^2\)
for the unique prime upstairs, and likewise for the square.
These are exactly the induction polynomials. Chebotarev gives
the desired representations in the arithmetic convention.

\paragraph{One descent test.}
Henceforth restriction stays absolutely irreducible. It
suffices to find a nonzero smooth vector in definite forms
over one totally real solvable Galois extension split at two,
of even degree, with the good Hecke traces of \(r\).
Indeed smooth vectors occur at finite level. As in
Section~\ref{finite}, the norm characters would give reducible
traces, so transfer \cite[Theorem 18.1(a)]{BR} gives parallel
weight two and the associated representation is the restriction
of \(r\) by \cite[Theorem 2.1.1]{BLGGT} and Chebotarev.
Apply solvable descent \cite[Lemma 2.2.2]{BLGGT} with the
alternating pairing of multiplier \(\varepsilon^{-1}\).
The weights and determinant give weight two and trivial
character over \(\Q\).

\paragraph{When there is a choice of lines.}
If \(r_2\) is reducible, write
\[
 r_2=\begin{pmatrix}\lambda&*\\0&\mu\end{pmatrix},
 \qquad\mu=\varepsilon^{-1}\lambda^{-1},
 \qquad\lambda\ \text{finite on inertia}.
\]
This is immediate on the multiplicative chart. In the
potentially crystalline case the two characters have
cyclotomic exponents \(0,-1\). If the subcharacter has
exponent \(-1\), pass to a finite Galois field of crystallinity.
The slope-one line is the filtration step of index one by
strictness. The complementary slope-zero part then splits
the filtered module, compatibly with descent.

\paragraph{One component for all local cases.}
Use \(A,B\) of Section~\ref{finite}. Over \(A\) take the
unrestricted framed chart in an integral basis at our point,
fixing determinant and imposing trace zero at infinity.
With just the real places in \(T\), calculation (C) gives
dimension at least \(1+2d_A+3\) on every component through
the point, including the coefficient DVR. Indeed the real
equations still contribute two variables net and 11 still
supplies the omitted place.

Passing to the closed trace image costs at most three.
Contract the component prime from the completed residual
chart to the finite type matrix scheme of Section~\ref{finite}
over the fixed determinant pseudo-ring, now over \(O\).
The generic representation there is absolutely irreducible
by (Gram) at our point. Its fibre over the generic trace
has dimension at most three by conjugacy. Thus over the
trace image domain \(D\) a presentation in \(a\) affine
coordinates has prime of height at least \(a-3\) over
\(\operatorname{Frac}D\), hence already before localization.
The residual local dimension is at most \(\dim D+3\),
unchanged by completion, which still surjects onto our
component. So \(\dim D\ge1+2d_A\).

Cut by \(\pi\), the \(u_A\) odd traces and, if marked, the
four traces at \(v_0\) used for the seed. The dimension left
is greater than \(d_A\). We get another curve with finite
odd images and non-virtually-solvable generic image, with
an invariant line if marked. The orbit lattice and joining
argument of Section~\ref{finite} applies verbatim over \(B\).
Thus the curve over \(A\) is potentially pro-modular. Now
apply Lemma~\ref{levelsupport} over \(A\) to the original
trace image. This time the locus through the curve contains
our characteristic-zero point.

\paragraph{From a quotient to a vector.}
At that point (Prod) gives a nonzero fibre of \(L\) by
faithfulness and finiteness. Take a simple quotient after
finite scalar extension. It is a tensor of simple right
modules for the local finite-dimensional algebra fibres
by splitting their semisimple quotients. By (Act), PT (20),
Corollary 6.10 and Proposition 6.11 \cite{r2847}, the factors
are
\[
           \operatorname{Hom}(P_v,\Theta_v^d)[1/2],
\]
where \(\Theta_v\) is an invariant unit ball in a simple
Banach representation with central trace that of \(V_v\).
The superscript denotes compact dual.

Here the lattice direction matters. Scale the quotient map
from the scalar extension of \(L\) into the tensor of the
displayed Hom lattices. Its image contains a fixed uniformizer
power times that tensor since the lattices are finite free
over the coefficient DVR. Indeed each is compact and
torsion-free of finite rank, so evaluation on finitely many
vectors embeds it in a finite free module. The exact inverse equivalence
in (Prod) gives a map from \(M\) into
\(\widehat\bigotimes_v\Theta_v^d\) with the same containment
and scalar Hecke action on the image. Pair with any pure tensor
of nonzero Banach vectors. This gives a nonzero eigenfunction
in \(W[1/2]\) by compact duality, smooth if each vector is
smooth.

If \(r_2\) is absolutely irreducible the factors are
nonordinary as in Section~\ref{compact}.
By \cite[Theorem 0.20]{r2850} and the same CDP normalization
the locally algebraic vectors are nonzero and smooth,
since the jumps are \(-1,0\). This settles that case.

\paragraph{Which line occurs?}
Suppose \(r_2\) is reducible. At every dyadic place
the two characters for \(V_v\) are
\(\lambda\varepsilon,\lambda^{-1}\). Use geometric
reciprocity as in (Order). PT Corollary 6.10 gives two
possible orders in continuous upper unnormalised induction,
\[
       (\lambda^{-1},\lambda)
          \quad\text{or}\quad
       (\lambda\varepsilon,\mu).
\]
When \(\lambda^2=1\) the first is replaced by its character
and continuous Steinberg constituents, twisted by
\(\lambda\circ\det\). These have smooth vectors, as does
the first induction. The second order would force a
\(\mu\)-subline. We use a form of the ordinary trace
relation in Pan \cite[Definition 5.3.2 and Lemma 5.3.3]{PanOrd}.
Compare \cite[Definition 2.5(3)]{CSOrd} and the dyadic
subcharacter argument in \cite[Lemma 3.1 and Proposition 3.3]{DieOrd}.
We give the operator argument since we need it with
nilpotent coefficients.

At a place with the second order, take in that induction
the function supported on \(B l(\Z_2)\) and equal to one
on \(l(\Z_2)\), where \(B\) is the upper Borel and \(l,n\)
denote lower and upper unipotents. Pair as above, choosing
arbitrary nonzero vectors elsewhere. The resulting \(f\)
is lower invariant, meaning fixed by \(l(\Z_2)\), and for
\[
 t=\operatorname{diag}(1,5),\qquad
 d=\operatorname{diag}(1,2),\qquad U=\sum_{a=0,1}l(a)d
\]
we have \(tf=\mu(5)f\) and \(Uf=\mu(2)f\), the latter by
subdivision as in FM \S8.2. Both eigenvalues are units.

\paragraph{An integral approximation.}
In fact let \(f\) be \emph{any} lower invariant vector
in \(W[1/2]\) with \(U^{m!}f\to f\). We claim it is
a uniform limit of smooth lower
invariant vectors in the unit part of \(U\) with all
\(t\)-characters of order greater than two.

First ignore \(U\). On the compact space of definite classes
of Section~\ref{finite} modulo \(l(\Z_2)\), no positive
power of \(t\) has a fixed point. Otherwise a projective
stabilizer would contain a triangular element with eigenvalue
ratio a nonzero power of 5, contradicting finiteness.
Take finite quotients by shrinking principal levels at
all dyadic places before taking lower orbits. The minimum
\(t^2\)-orbit length tends to infinity by compactness, and
all lengths are powers of two. Approximate \(f\) by a function
at one finite level. At a much deeper level subtract on
each \(t^2\)-orbit its sum at a single point. The correction
is uniformly small since each sum is a coarser sum times
the ratio of orbit lengths. The resulting function has no
\(t^2\)-invariant component. Project back to our residual
Hecke summand, which commutes with these actions.

On lower invariants \(U\) commutes with diagonal units,
since \(l(a+2b)d=l(a)d l(b)\). It preserves every finite
level given here by lower invariance, diagonal units
congruent to one modulo \(2^j\) and \(n(2^j\Z_2)\),
\(j\ge2\), with arbitrary fixed level elsewhere. Indeed
for \(x\in2^j\Z_2,\ y=1+xa\),
\[
 n(x)l(a)d=l(a/y)d\operatorname{diag}(y,y^{-1})n(2x/y).
\]
The powers \(U^{m!}\) are contractions and converge at
each finite level to the projection onto generalized unit
eigenvalues, by Jordan form. They tend to the identity
on \(f\). Applying the projections to our approximations
proves the claim without any assertion about lifting a
chosen torus character.

\paragraph{Reading the subline on smooth vectors.}
Decompose a smooth approximation into classical packets
and diagonal unit characters \((\chi^{-1},\chi)\), with
\(\chi(5)^2\ne1\). This excludes norm characters. On the
unit part passage to lower unipotent coinvariants is
injective. Indeed \(U^m\) is \(2^m d^m\) times averaging
over \(l(2^{-m}\Z_2)\), which eventually kills a finite
sum of lower differences. On coinvariants \(U\) acts by
\(2d\). As after (Eight), take a character quotient of the
Jacquet module for this unit type and a unit eigenvalue \(u\)
of \(U\) occurring there. Indeed the eigenvector survives
localization at its torus character, and the Jacquet module
is finitely generated over the torus. Frobenius reciprocity and swapping
the two axes give upper unnormalised induction of
\((\eta,\gamma)\), where
\[
           \eta|_{\Z_2^\times}=\chi,\qquad \eta(2)=u/2 .
\]
Indeed \(\eta\) is the \emph{second} diagonal character for
the lower Borel. Distinct inertia makes the induction
irreducible.

By the weight-two comparison of Section~\ref{finite} this
is the endpoint in (Order), with \(\beta=\eta\) of slope
\(-1\) and \(\alpha=\gamma|\cdot|\) of slope zero, exchanging
the two inducing characters in normalized induction.
The slope \(-1\) line is admissible and gives the
subcharacter \(\eta x\) for the packet parameter twisted
by \(\varepsilon\), with \(x\) the identity character.
Thus for the global parameter \(\rho\) itself the subcharacter
is \(\eta|\cdot|^{-1}\), equal to \(\chi\) on units.

Choose \(\tau\) in inertia over 5, so
\(\varepsilon(\tau)=5\), and let \(h\) range over its
local conjugates. For every global \(g\) we obtain
\[
  \operatorname{tr}\big((\rho(\tau)-\chi(5))
       (\rho(h)-5^{-1}\chi(5)^{-1})\rho(g)\big)=0 .          \tag{Line}
\]
Indeed the second factor maps into the line killed by the
first. On the full space the single operator
\[
  T(\tau hg)-5^{-1}t^{-1}T(\tau g)-tT(hg)+5^{-1}T(g)
\]
therefore kills every approximation, by expanding (Line).
The traces commute with \(t\) and all four terms preserve
the lattice. No bound on projections to individual unit
characters is needed. By continuity the operator kills \(f\).

\paragraph{The nonsplit case.}
Return to the vector from the second order. Now (Line)
holds for \(r\) with \(\mu(5)\) in place of \(\chi(5)\).

By absolute irreducibility over the chosen field and
the perfect matrix pairing the product of the first two
factors vanishes. The roots \(\lambda(5),\mu(5)\) are
distinct since only the former has finite order. Thus
the \(\mu(5)\)-eigenline of every \(r(h)\) is that of
\(r(\tau)\). This line is locally invariant, splitting
the extension. Thus for a nonsplit extension all factors
have smooth vectors and the descent test applies.

\paragraph{What can a split point remember?}
Now let \(x\) be our point with \(r_2=\lambda\oplus\mu\).
Both lines pass (Line). We test the second order where
the two diagonal entries are still characters but neither
eigenline is stable.
This requires a curve, a lattice on it, and the same operator
on a short quotient of that lattice.

First choose a map
\[
           \mathbb T\longrightarrow D=K[[u]]
\]
through \(x\), for some finite extension \(K\) of its coefficient
field, such that the global representation \(r_D\) has absolutely
irreducible generic restriction at every dyadic place. Here and
below we may enlarge coefficients. To see the choice, repeat
the density argument after (Eight) with the sign of
\(\mathrm{GL}_2(\mathbf F_2)\) at each place. The multiplier
is everywhere nonzero. No smooth principal series contains
this compact type, by Iwasawa decomposition since \(n(1)\)
has sign \(-1\). Taking the type is exact in characteristic
zero, so the smooth factors are supercuspidal. Thus their
Weil parameters are absolutely irreducible. The comparison
\cite[Corollary 1.2]{LGC} suffices, since any Galois line would
give a Weil line by exactness on de Rham representations.

These packets detect every nonzero Hecke operator, hence meet
each component away from the others by prime avoidance and
reducedness. On a component through \(x\) choose a product
of local determinants (Gram) nonzero at such a packet.
It survives on some branch of the completed local ring by
faithful flatness. This branch has positive dimension since
the product vanishes at \(x\). Take a Noether
normalization by power series and a line in the base
avoiding the zero set of a nonzero element of the contracted
principal ideal. Such an element exists by integrality, and
the initial form suffices to choose the direction. Lift by
lying over and normalize the resulting curve. This gives
\(D\). Lift matrix units as after (G). Absolute
irreducibility at \(x\) supplies a global basis and the trace
of the product of the opposite corners stays a unit. This
gives \(r_D\). All specializations modulo \(u^n\) are
continuous for the coefficient topology. Indeed the images
of the finitely many local power series variables of
\(\mathbb T\) are small modulo the nilpotent ideal, hence
topologically nilpotent. Their monomials tend uniformly to
zero, so substitution agrees even algebraically by Taylor
expansion at their constant terms through degree \(n-1\).

\paragraph{Keeping the noncharacter summands.}
Write \(e_v\) for the idempotent selecting \(P'_v\) in
\(P_v\), and \(e=\prod e_v\). No simple quotient of the
fibre \(L_x\) has a character at any \(v\). Indeed the
pairing above would give a nonzero continuous eigenfunction
invariant under \(\mathrm{SL}_2\) there. Strong approximation
for the norm-one group away from \(v\) and infinity
\cite[Main Theorem 28.5.3]{Voi} makes it invariant by all
finite norm-one elements. At any adelic argument approximate
the conjugated translation away from \(v\) by rational
norm-one elements and absorb the \(v\)-components by invariance.
The square of a good double coset then acts by \((q+1)^2\),
since every product of representatives differs from a central
element by a norm-one element. Chebotarev gives
\[
        (\operatorname{tr} r)^2=(1+\det r)^2 .
\]
On connected monodromy the sign is positive by evaluation
at the identity. This contradicts absolute irreducibility
on every open subgroup by Brauer--Nesbitt.

Thus \(L_x\) is generated by \(L_x e\), since otherwise the
quotient by its span under the algebra has a simple quotient
killed by \(e\). Set
\[
 H=(L\otimes_{\mathbb T}D)/(\text{\(D\)-torsion}),\qquad N=He .
\]
Finiteness and faithfulness in (Prod) give \(H\ne0\) by
localizing at the kernel of the arc. It is free over \(D\)
and generated by \(N\) by Nakayama. In particular \(N\)
is nonzero and free.

We will lift quotients from an idempotent \(p\) back to the
whole algebra. For a finite-dimensional algebra \(C\), suppose
\(Y=YpC\) and every composition factor of \(X\) survives \(p\).
Then any surjection \(Yp\to Xp\) over \(pCp\) extends uniquely
to a surjection \(Y\to X\). Indeed
\[
 X\longrightarrow \operatorname{Hom}_{pCp}(Cp,Xp)
\]
has kernel and cokernel killed by \(p\), so is injective.
The adjoint map from \(Y\) lands in \(X\) by generation
and surjects by the condition on its factors. We use the
joint image algebra on source and target including coefficient
scalars. This works also for just one place and \(p=e_v\).

\paragraph{Two arrows.}
By (Act) and (CH) the right corner action on \(N\) at \(v\)
is a left Galois action with the trace relations of
\(V_D=r_D\varepsilon\) there. Indeed \(d=1\) since the residual
semisimplification is reducible. The actions commute across
places. The first and second inducing orders give the following
characters on the noncharacter summand by (Dual).
\[
           +:\ \lambda^{-1}=\mu\varepsilon,\qquad
           -:\ \lambda\varepsilon .
\]
In the exceptional first order it is the Steinberg quotient
that survives, since the character is killed.

Diagonalize \(V_D(\tau)\) in this order by lifting its
distinct roots. Split \(N=N_+\oplus N_-\) by the corresponding
projectors at \(v\). Write
\[
 V_D(g)=\begin{pmatrix}a_g&b_g\\c_g&d_g\end{pmatrix},
 \qquad
 g|_N=\begin{pmatrix}a_g&B_g\\C_g&d_g\end{pmatrix}
 \quad(g\in G_v).
\]
To see the scalar diagonals, write \(z_+,z_-\) for
the roots at \(\tau\). Subtract \(z_-\) times the relation
\(g+\det(V_D(g))g^{-1}=\operatorname{tr} V_D(g)\)
from the relation for \(\tau g\) on the plus corner.
The inverse terms cancel, leaving \((z_+-z_-)a_g\)
on the right. Interchange signs for the other corner.
Multiplication now gives
\[
          B_g C_h=b_g c_h,\qquad C_h B_g=c_h b_g .          \tag{Arrows}
\]
Both scalar off-diagonals vanish at \(x\), and neither
vanishes identically by our choice of curve. Thus all joint
sign summands of \(N\) have the same positive rank. Over the
fraction field the two arrows for suitable \(g,h\) are inverse
up to a scalar and commute with the other places.

We claim \(B_g=0\bmod u\) for every \(g\). Otherwise put
\[
  i=\min_g\operatorname{ord}_u b_g,\quad
  j=\min_g\operatorname{ord}_u c_g,\quad
  A=D/u^{i+j},\quad \delta(g)=d_g\bmod u^{i+j}.
\]
Both orders are positive and finite. This choice of depth
kills all products \(b_gc_h\), so \(\delta\) is a character,
but keeps a nonzero entry in each direction. A row of a \(B_g\) nonzero
modulo \(u\) maps \(N_-\) onto \(A\) and kills every
\(C_h\) by (Arrows). Extend by zero on \(N_+\) and project
by the other idempotents first. This gives a quotient of
\((H\otimes_D A)e_v\) with Galois action \(\delta\).

\paragraph{Testing the two directions.}
Take \(\Pi_A=\operatorname{Ind}^{\rm cont}_B(\delta,\delta^{-1})\)
with \(A\)-values, viewed over \(K\), and write \(X\) for
its right module as in (Prod). Since \(\delta\) reduces to
\(\lambda\varepsilon\), the \(u\)-filtration has only the
simple second order as factors by exactness in the compact
picture. By (Dual), \(Xe_v\) is the free \(A\)-line with
Galois character \(\delta\), including on nilpotents.
Surjectivity in (CH) thus makes our row a corner map to
\(Xe_v\). The lifting argument gives an \(A\)-linear
surjection \(\varphi:H\otimes_D A\to X\) at \(v\).

It remains to retain the other places in (Prod).
Let \(J\) be the finite-dimensional \(K\)-algebra they
generate on \(H\otimes_D A\). Replace \(\varphi\) by
\[
           y\longmapsto [j\mapsto\varphi(yj)]
                      \ \in X\otimes_K J^* .
\]
With right action on \(J^*\) dual to left multiplication
this respects every place. On restriction to \(L\) no
nonzero scalar of \(A\) kills its image, since \(L\) spans
over \(A\) and evaluation at \(1\) recovers the surjection.
All actions here are continuous by finiteness in (Prod)
and continuity on the truncated curve. Choose stable
lattices by compactness, scaling the map into them. The
inverse equivalence in (Prod) gives a map on compact modules
with the same scalar annihilator after inverting two.
Indeed it is faithful and respects the action of each
scalar after clearing denominators. On tensors it acts
place by place. Dualizing therefore tests the map by pairing
\(\Pi_A\) with arbitrary vectors of the Banach dual at the
other places. Pure tensors separate the compact tensor
product, as torsion-free compact lattices are products of
copies of \(O_K\). Global traces on the resulting functions
act through the scalars \(\operatorname{tr}r_D(g)\bmod u^{i+j}\)
on the input.

Use the same disk vector and all its \(A\)-multiples. Here
\(t\) acts by \(\delta(\tau)^{-1}\) and \(U\) by a unit with
unit constant term, whose factorial powers tend to one by
Jordan form. Our bounded operator therefore kills the
images. After replacing \(t\) by its scalar, the resulting
scalar expression kills the images of every translate as
well by equivariance. These translates span densely with
\(A\)-coefficients by subdivision of the two charts. Hence
the scalar is zero in \(A\). By the perfect global pairing,
with a basis lifting one at \(x\), this says
\[
 (r_D(\tau)-\delta(\tau)^{-1})
 (r_D(h)-\delta(\tau)/5)=0\quad\text{over }A
\]
for every local conjugate \(h\) of \(\tau\).
The two roots of \(r_D(\tau)\) are
\(\delta(\tau)^{-1},\delta(\tau)/5\) in that order, with
unit difference. Thus every local translate of the first
line is that line over \(A\). This forces every \(c_g\)
to vanish modulo \(u^{i+j}\), a contradiction.

\paragraph{Back at the point.}
All the upper arrows now vanish modulo \(u\) at every
place. Projection onto the simultaneous plus summand of
\(N/uN\) is therefore a quotient, nonzero by (Arrows).
Any nonzero linear functional on it gives the tensor of
the corners for the first order by (CH). Lift with \(p=e\) to the
tensor of the corresponding simple modules, using Steinberg
where necessary. Since \(H/uH\) is a quotient of the original
fibre, the pairing gives a nonzero smooth eigenfunction.
This completes the descent test.

\subsection{Recovering the level}\label{localwd}
For a weight-two cuspidal packet \(\pi\) over \(\Q\) of trivial
centre take polarization \(1\) as in Section~\ref{finite}.
At \(p\ne\ell\), \cite[Theorem 2.1.1(2)]{BLGGT} identifies
\(\mathrm{WD}(r_\ell|_{G_p})^{F\text{-}\mathrm{ss}}\) with
\(\operatorname{rec}(\pi_p\otimes|\det|^{-1/2})\), retaining monodromy.
Here \(r_\ell\) is the dual in our convention by Chebotarev.
Geometric Frobenius has polynomial \(X^2-a_pX+p\) at good primes.

At \(p=\ell=2\), \cite[Corollary 1.2]{LGC} identifies the
semisimple Weil representations. In the retained additive types
inertia is nonscalar, having determinant one and order greater than
two. Thus both monodromies vanish, since a finite group commuting
with a single nilpotent Jordan block is scalar. In the semistable
charts Weil inertia is trivial. Hence \(\pi_2\) is spherical or
an unramified twist of Steinberg. Both have Iwahori invariants
(for Steinberg use one orbit on the projective line modulo constants),
so \cite[Theorem 2.1.1(4)]{BLGGT} supplies full compatibility here too.

\paragraph{Which Frobenius?}
Use Emerton \cite[\S\S1.3, 2.1--2.3, (4), Theorem 2.3.1 and \S2.5]{EmClass}.
For unramified twists of Steinberg the monodromy kernel in the
dual is dual to our unramified quotient. Thus geometric Frobenius
on it gives the arithmetic quotient eigenvalue \(U_p\).
For Weil characters \(\xi_1,\xi_2\), ordinary induction from
the lower Borel uses \((\xi_1,\xi_2|\cdot|)\)
\cite[pp.~286, 289]{EmClass}. Swap the axes and divide by
the square root of the upper modulus to obtain the normalized
pair \((\xi_2|\cdot|^{1/2},\xi_1|\cdot|^{1/2})\).
Hence the factor \(\sqrt p\) in Section~\ref{diff}.

\paragraph{One excluded pair.}
With zero monodromy a ratio \(|\cdot|^{\pm1}\) would give a
determinant character \cite[\S2.1.1]{EmClass}, even after a
common ramified twist. The first Fourier coefficient gives a
nonzero Whittaker functional by fixing the other factors.
Its nontrivial unipotent character rules this out.

At 2 the good chart gives exponent zero. In the multiplicative
chart a crystalline point would have Frobenius roots
\(\alpha,2\alpha\) with \(\alpha=\pm1\), exactly the excluded
pair. Likewise at \(p\in P\cup A\), zero monodromy would give
roots \(\alpha,p\alpha\) for the chosen sign. Thus all these
multiplicative conditions force exponent one.
At each \(p\in U\) the Swan
conductor is the same as for \(F\). Indeed wild inertia is pro-\(p\)
and the reduction kernel is pro-two. The ranks of invariants of all
positive ramification groups are preserved by averaging over their
finite odd images. The remaining conductor term is at most two,
attained for \(F\) since it is additive. This includes wild reduction
at 3. Thus every point has level dividing \(N_F\). At \(U\) send
\(U_p\) to zero. If the exponent drops to one or zero, take the
\(p\)-depleted old vector, respectively
\(f-a_pf(pz)\) or \(f-a_pf(pz)+p f(p^2z)\), possible because
\(p^2\mid N_F\). These choices commute for distinct primes.

We must also handle infinitesimal points. For the restriction \(W\) of
one of these modular representations to an odd finite place,
every adjoint class is unramified.
Indeed local duality and the Euler formula give dimension
\(h^0(\operatorname{ad}W)+h^0(\operatorname{ad}W(1))\), of which
the first term is the unramified dimension. The second vanishes.
With finite inertia a nonzero map \(W\to W(1)\) would have
rank one since the determinants differ. Its image is a twisted
subline of \(W\) and a quotient of \(W\). The corresponding
two composition factors would differ by the cyclotomic character
(the same factor cannot equal its own twist). This gives the
excluded pair with zero monodromy.
For special type, untwist to a nonsplit extension of \(1\) by \(\chi\)
with nonzero monodromy. A map to its cyclotomic twist must kill the
subline (the twisted quotient cannot split off), then vanish on the
quotient.

At additive two the prescribed type gives precisely the conductor
of \(F\) at two, with \(U_2=0\). For the local infinitesimal test
at a potentially crystalline point Kisin's finite-algebra condition
\cite[Corollary 2.7.7]{Kis08} makes the self-extension crystalline over a finite Galois extension.
The adjoint class therefore dies with \(B_{\rm cris}\) already over
\(\Q_2\), by restriction and corestriction. At multiplicative two
a nonzero trace pivot recovers the line over the dual numbers.

Straighten it by a change of basis reducing to the identity.
The differences then come from the upper \(K(1)\) via inclusion
in the adjoint. In an upper basis the derivative of
the upper entry times \(E_{12}\) is exactly the adjoint cocycle,
as is seen by multiplying by the inverse of the untwisted matrix.
The original extension has nonzero valuation
coordinate by noncrystallinity. Infinitesimal diagonal conjugation
adds any multiple of that extension class to the upper difference.
We can thus represent it by a unit class. This lies in \(H^1_f\)
by the Kummer calculation, and its image does too by functoriality.

Consequently the differences lie in adjoint \(H^1_f\). Use
Newton--Thorne \cite[Theorem 5.4(1)]{r1679} at non-CM points.

For clarity there is a separate argument at \emph{every CM point}.
Newton--Thorne Theorem 5.4(2) would omit CM fields in the
two-power cyclotomic tower. Write the Tate-convention representation
as \(\operatorname{Ind}_K^{\mathbf Q}\psi\) from the imaginary
quadratic CM field. The trace-free adjoint is the quadratic
character of \(K\) plus \(\operatorname{Ind}(\psi/\psi^c)\), by
the diagonal and off-diagonal matrices. The first summand has
zero finite Selmer group over the coefficient field by restriction
to \(K\) and class field theory (the finite condition on a trivial
character is unramified). Since \(\psi\psi^c=\chi_{\rm cyc}|_K\),
the second is \((\operatorname{Ind}\psi^2)^\vee(1)\). The square character in the two-line
argument above gives \(\operatorname{Ind}\psi^2\) in the
arithmetic convention. Its weights on the two lines are
0 and 2, so the induction is irreducible. Kato's (13.13.1)
at geometric Frobenius has the polynomial just computed at
arithmetic Frobenius. Thus for that weight-three newform
\(f\) the adjoint summand is \(V_\lambda(f)(1)\) in Kato's
cohomological convention.
Use Kato, \S\S14.1, 15.10--15.11 and Theorem 14.2(1)~\cite{r2468}
over \(\mathbf Q\), \(k=3,r=1\), at a place above 2. The theorem
asserts finiteness for any finite place at this noncentral twist,
including CM (\S15, in particular \S\S15.14--17, 15.23). Put
\(V=V_\lambda(f)(1)\), choose a stable lattice \(T\),
and fix a finite set \(S\) containing two, infinity and all
ramified primes. Write \(H=H^1_f(\Q,V)\subset H^1(G_{\Q,S},V)\).
By the lattice exact sequence and the local conditions,
\[
 H\big/\bigl(H\cap\operatorname{im}H^1(G_{\Q,S},T)\bigr)
             \ \hookrightarrow\ H^1_f(\Q,V/T).
\]
The left side is divisible and the right side finite. Thus
each class of \(H\) admits an integral representative, as
does each of its \(2^{-n}\)-multiples. A cocycle representing
the original class therefore differs from a coboundary by a
cocycle valued in \(2^nT\) for every \(n\). Coboundaries form
a closed subspace for the uniform norm, being the image of
the finite-dimensional space \(V\). Hence \(H=0\).

\subsection{The Hecke action}
In the strict case no tangent survives. On the cyclic slice
there remains only the one-dimensional diagonal orbit. At
irreducible points some upper and some lower entry are nonzero.

On inverting a
nonzero product the weight spaces are trivialized by a unit of
weight one, so the invariant points are simple. In detail the
entries on a fixed-weight component are polynomials in a chosen
weight-one unit and its inverse over localized invariants.
Infinitesimal invariant lifts therefore lift to matrices, fixing
that unit at its given value. Matrix identities and continuity can also be checked by convergent expansions in \(z,u\) times finitely many fixed-weight monomials.

The sign at two is simple, as are all odd signs, and the good
ordinary mark is the unique unit root. Hence the irreducible
generic invariant factors are fields. The elliptic packet occurs
once. Traces determine the representation and all marks at this
point, since the two extensions of irreducible inertia are
distinct. In the cyclic case diagonal conjugacy is exactly the
remaining freedom by the projectors at \(g_*\).

Let \(\mathbb T\) denote the full integral Hecke order on cusp
forms of weight two at \(N_F\). Map it to the product of the
irreducible fields using these packets and the depleted vectors.
Its image lies in the image of \(A_0\). At good odd primes use
traces, at multiplicative primes the signs, and at additive
primes zero. At good ordinary two use \(\alpha+2/\alpha\), and
at supersingular two use \(T\) by (Sat). Products of
these operators generate by the Hecke relations. Consequently
the integral functional constructed above restricts to the full
Hecke order. We have used no assertion that this order generates
the deformation ring.

\section{An integral differential}\label{diff}
Use \(E\) temporarily for the curve at the point of evaluation,
and \(N=2^n M\), \(M>1\) odd. Some integral coordinate
\(O\to\Z_2\) preserves the valuation of \(\Lambda(e_E)\) since
\(O\) is unramified. Compose with that projection. The coefficient
pairing \cite[\S3]{r1724} gives a cusp form \(Y\) with integral
expansion at infinity. Its coefficient at index \(m\) is evaluation
on \(T_m\), so the coefficient of index one after elliptic projection
has valuation \(v\Lambda(e_E)\). Distinct cuspidal systems away
from the level are orthogonal including their old translations,
by multiplicity one and self-adjointness.
\subsection{The coefficient at another cusp}

We first check that \(Y\) belongs to the dualizing lattice
at 2 when the local representation is fixed. Use
\v Cesnavičius--Neururer--Saha~\cite{r1757}
(CNS), the proof of Lemma 4.5, (4.6.1), Corollary 4.7 and
Proposition 5.14. For \(0\le i\le n\) take the cusp represented
by \(\gamma_i=\left(\begin{smallmatrix}1&0\\2^iM&1\end{smallmatrix}\right)\).
Its width \(w_i=2^{\max(n-2i,0)}\) is a power of two. At index
\(2^j m\), \(m\) odd, the coefficient in the expansion in
\(q^{1/w_i}\) is
\[
               a_m(Y)\,B_{\pi_2}(i,j,m).
\]
Here \(B\) is the single dyadic Whittaker factor including the
weight-two and width normalization and the common phase. To see the
factorization, in the adelic Fourier expansion translate the finite
vector by \(\gamma_i^{-1}\). At every odd prime it is fixed by this
matrix since the lower left entry is divisible by the odd level.
The index \(2^j m/w_i\) differs from \(m\) by an odd-place unit,
whose diagonal matrix also fixes the vector. Thus the product of
odd factors is the one at infinity for \(m\). The normalized dyadic
Whittaker function at the odd unit \(m\) there is 1. This argument
applies to arbitrary odd old vectors by linearity in the tensor
factor away from 2. At 2 there is just the conductor new line
by CNS \S3.1, since the central character is trivial.
The ratio of the weight factors is \(2^j/w_i\), exactly as in
the proof of CNS Lemma 4.5. This proves the formula on each
summand and hence on the combination, even with denominators.

The local bounds in the proof of CNS Theorem 4.6, specialized as
in Corollary 4.7, are uniform in \(j\ge0\) and the unit argument
of that Whittaker factor. They give \(v_2(B)\ge -n,\,i-n+1,\,0\)
for \(i=0,\,0<i<n,\,i=n\), respectively. These are precisely
(5.14.1). Applying Proposition 5.14 over
\(\mathbf Z_2\) proves the claim. Integrality of individual
normalized eigenforms alone would not justify this step.

Call this bound (Cusp). So far the argument applies at \(n\ge2\)
for a fixed dyadic packet. At \(n=0\) the expansion at infinity
suffices. For \(n=1\) all terms are new at two. At \(i=0\)
the width-two expansion is \(1/2\) times the expansion after
the normalized partial Fricke involution up to a common translation.
Indeed \(\gamma_0\operatorname{diag}(2,1)\) has lower left entry
\(2M=N\), determinant two and top left entry two. The exact identity
\[
 \gamma_0\begin{pmatrix}2&0\\0&1\end{pmatrix}
 \begin{pmatrix}1&1/2\\0&1\end{pmatrix}
       =\begin{pmatrix}2&1\\N&M+1\end{pmatrix}
\]
gives an Atkin--Lehner matrix at two since \(M\) is odd.
The half translation changes coefficients only by signs. On the
two-new subspace that involution acts by \(-U_2\), which preserves
integral coefficients. Thus the required lower bound \(-1\)
holds here too.

\subsection{Two extensions at once}
In the case \(h=1\) write \(a\) for the unramified sign in
\(A_0\). For any operator lift \(\widetilde T\) evaluate
\[
 \Lambda((1+a)\widetilde T),\qquad \Lambda((a-1)\widetilde T).
\]
These are well-defined integral functionals on the Hecke order
after restriction to irreducible factors as above. Compose with
the same coordinate projection. The forms \(Y_+,Y_-\) agree modulo
two and \(Y=(Y_+-Y_-)/2\). Their local packets are interchanged
by unramified quadratic twist and each is stable under coefficient
conjugation since the elliptic packet is rational. Write
\(h_i=\log_2 w_i\).

For the coefficient of index \(2^j m\) in the width parameter, the
dyadic argument is \(\operatorname{diag}(2^j m/w_i,1)\gamma_i^{-1}\).
Its determinant has valuation \(j-h_i\). Write
\(\omega_{\rm ur}(x)=(-1)^{v_2(x)}\). The normalized Whittaker
newvector of the twist equals \(\omega_{\rm ur}(\det g)W_\pi(g)\) by
\v Cesnavičius--Neururer--Saha (CNS), (3.2.1)~\cite{r1757}.
Indeed this function has the required equivariance, new level and
value one at the identity. The phases and weight factors are common.
The odd tensor factors give the coefficients at infinity for \(m\)
by the factorization above, also for old translates. The coefficient of
\(Y\) is consequently
\[
       B_\pi(i,j,m)\,
        \frac{a_m(Y_+)-(-1)^{j-h_i}a_m(Y_-)}{2}.                     \tag{W}
\]
Both signs of the numerator give an integral quotient. The argument
uses no integral projection onto either sign.

Thus (Cusp) applies without further division, even if the mark
is outside the Hecke image. For defect four with an unramified
inducing field the packet is unique since Frobenius exchanges
the two lines. The remaining case has varying packet.

\paragraph{Lemma (Variable principal series at conductor 256).}

The same dualizing conclusion holds at \(e=4\) for principal
series when using the divided trace class above.

\par\noindent\emph{Proof.} Write the normalized characters as
\(\mu|\cdot|^\sigma,\mu^{-1}|\cdot|^{-\sigma}\) with \(\mu(2)=1\)
and a fixed choice of the order-four character. Put
\[
                 \alpha=2^{1/2+\sigma},\qquad
                 \alpha'=2^{1/2-\sigma}.
\]
These two parameters, with their labels determined by inertia,
lie in \(D[1/2]\) after finite coefficient extension and are
integral over \(D\). We detail both assertions since pointwise
integrality of newforms does not suffice.

Use the same period module as in Section~\ref{weiltraces}.
After adjoining the character values, project onto the two
inertial lines by the usual character averages in the finite
inertia quotient. Each character extends to the Weil group,
so \(U_w\) preserves the lines. For either idempotent \(P\),
\(\operatorname{tr}(P U_w)\) belongs to the generic ring by
the trace calculation there. Choose the lift of geometric
Frobenius corresponding to \(2\) by reciprocity. In the
weight-two normalization these traces are the two inducing
characters evaluated at \(2\), multiplied by \(\sqrt2\).
They are \(\alpha',\alpha\), respectively, with product 2.
Both have nonnegative valuation at every coefficient point.
Indeed choose \(a>0\) such that \(w^a\) acts trivially on \(L\).
Then \(U_w^a=\varphi^a\). On each inertial line the induced
filtration has nonnegative Hodge numbers in the dual convention.
Weak admissibility gives nonnegative Newton number on that line,
so the valuation of its \(\varphi^a\)-eigenvalue is nonnegative.
Divide by \(a\).

To pass to integral dependence, take the characteristic polynomial
of multiplication over the fraction field of the finite parameter
base \(B\) of the trace lemma. Its coefficients lie in \(B[1/2]\)
after extending the constants, by normality there. On a dense
open where the algebra is finite free and étale they specialize
to integral values at every coefficient point. A power series
with bounded denominators on the open unit polydisk with this
property is integral. Indeed clear a minimal denominator. For
a primitive series specialize the variables to units times a
common uniformizer of arbitrarily small positive valuation,
choosing residues avoiding cancellation in the first nonzero
homogeneous piece modulo the coefficient uniformizer. One can
also avoid the finitely many vanishing conditions defining the
excluded closed set by the same test. The resulting valuation
can be made arbitrarily small. This proves the assertion.

Use CNS, \S\S3.3--5, 3.16, Type 5, pp. 606--608, and Lemma 4.5~\cite{r1757}.
We check \emph{independence} of the whole factor away from the
middle cusp, including the root of unity. Use the basic identity
after (3.5.1) for denominator exponent \(i\) and unit character
\(\kappa\) of conductor exponent at most \(i\). Only \(r=0\) on
the right contributes by the diagonal values in the proof of
Proposition 3.4. Thus \(G(2^{-i},\kappa^{-1})=0\) forces the
entire coefficient series to vanish. Here one can cancel a
nonzero Laurent polynomial since the series has a lower bound
in \(t\). Indeed for the finitely many right factors
\(g_{0,i,v}\) their translates of the new vector are all fixed
by a common open subgroup of the upper unipotents, so the
Whittaker character forces vanishing for sufficiently negative \(t\).

At \(i<4\) both \(a(\kappa\mu),a(\kappa\mu^{-1})\) equal four.
At \(i>4\) a nonzero Gauss sum requires \(a(\kappa)=i\) by
(2.1.1), so both exponents equal \(i\). In either case both
local \(L\)-factors in the identity are 1 and the powers of
\(2^\sigma\) in the two character epsilon factors cancel by
equality of conductors. The sole possible \(t\) is
\(-2\max(i,4)\). All coefficients and hence the whole dyadic
factor are independent of the varying parameter. The bounds
in (Cusp) therefore apply to the sum of packets at these cusps.

For \(i=4\) the width is one. At index \(2^j m\), \(m\) odd,
put \(t=j-8\). Up to the common phase the factor is \(2^j W\).
In the unit-character expansion of CNS the terms form a
polynomial in \(\alpha,\alpha'\) over the integers of a finite
extension. Explicitly the following table gives the valuation
of the constant after replacing \(2^{\pm d\sigma}\) by
\(2^{-d/2}\alpha^{d}\) or \(2^{-d/2}(\alpha')^d\), \(d\ge0\).
The unit arguments and epsilon factors for primitive dyadic
characters here have valuation zero by CNS Corollary 2.7(ii).

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{llll}\toprule
Character & Nonzero range & \(d\) & Constant valuation including \(2^j\) \\
\midrule
\(\kappa\ne\mu^{\pm1}\), primitive modulo 16 & \(t=-5\) & 1 & \(3-1-1/2=3/2\) \\
\(\mu^{\pm1}\) & \(t=-4\) & 2 & \(4-3/2-1=3/2\) \\
\(\mu^{\pm1}\) & \(t\ge-3\) & \(t+6\) & \(t+8-(t+7)/2-(t+6)/2=3/2\) \\
\bottomrule\end{tabular}\end{center}

Indeed in the first row the product conductors have exponents
2 and 3, and in the other two \(a(\mu^2)=3\). All other
characters have zero coefficient. Only nonnegativity is needed.

For this integral polynomial \(z\), the class \(2^g z\) times
our local form is integral by the trace lemma. Use it in the
\emph{same} Koszul cut. On every generic packet the functional
is multiplied by \(2^g z\), by localization of the Ext pairing.
Thus the coefficient after summing the packets is integral
after multiplication by \(2^g\), evaluating the modified
functional at a lift of the odd operator \(T_m\). This uses the
odd tensor factorization above, also on depleted vectors.
An integral coordinate projection on \(O\) is a trace against
an integral element since \(O\) is unramified. Apply the same
argument on each conjugate of the complex with the chosen local
character labels, then sum with these integral weights. The bound
\(-g\ge-2\) is sufficient for the required \(4-8+1=-3\) of
CNS Proposition 5.14. This proves the lemma. \(\square\)

\subsection{Passage to the N\'eron lattice}

\paragraph{Lemma (Hecke action on the differential quotient).}

Write \(N=2^n M\) with \(M>1\) odd. For every prime \(q\nmid 2N\),
\(T_q\) takes the dualizing lattice on \(X_0(N)_{\mathbf Z_2}\)
into the Néron lattice of its Jacobian.

\par\noindent\emph{Proof.} One application suffices because the two
exceptional branches agree on the scheme where the extra
automorphism lifts. We explain why that scheme sees the whole
obstruction.

By CNS Proposition 6.2 it suffices to extend the differential
to a regular resolution of the normal coarse model. Test this on
completed strictly local rings of the special fibre, as in the
proof of CNS Proposition 6.10~\cite{r1757}. By Theorem 6.12(c)
we may assume \(n\ge3\). Write \(W=W(\overline{\mathbf F}_2)\)
and use relative dualizing modules over \(W\).

Both finite maps in the correspondence are étale on the elliptic
stacks by unique lifting of prime-to-two level and the dual
isogeny. Pullback on coarse curves preserves dualizing forms.
Indeed on the generic fibre this is ordinary pullback, and at
vertical generic points the stabilizers are the common
\(\{\pm1\}\), so both maps are étale there. These tests suffice
by normality. Trace is evaluation at 1 under finite duality.
Thus pullback followed by trace gives the usual \(T_q\) on
differentials, with no division by the degree.

At a complete local ring \(B'\) of the target, any trace from a
finite regular cover extends to the resolution. Indeed normalize
the resolution in the covering field and resolve again. The
result dominates the regular source. Forms on that source pull up by
birational duality (a regular surface has rational singularities).
Trace down to the normalization, then to the resolution by finite
duality. This extends the field trace. Normalization is finite by
excellence.

By CNS (6.10.1) the local ring is the invariant ring of a regular
deformation ring. Odd stabilizer order modulo signs gives rational
singularities by Lemma 6.8. Otherwise the curve \(E_0\) is
supersingular. A 2-Sylow before dividing by signs embeds into
the units on a preserved odd prime line as in Lemma 6.9, since
\(M>1\). The stabilizer modulo signs is therefore a subgroup of
\(A_4\) with nontrivial cyclic 2-Sylow, hence of order two.
Lift its generator to \(\iota\), with \(\iota^2=-1\), and write
\(\sigma\) for its action on the regular deformation ring \(A\)
of the pair. Thus \(B'=A^\sigma\).

\emph{The fixed scheme.}
Use the universal pair over \(A\) from an étale chart of the
stack. For regular parameters \(u,v\) put
\(r=u-\sigma u,\ t=v-\sigma v\). They cut out the fixed scheme
since \(u,v\) topologically generate \(A\) over \(W\). On this
scheme \(\iota\) lifts preserving the level, by the definition
of a marked deformation. The lifts over Artin quotients are unique
by rigidity and give an automorphism over \(A/(r,t)\) since the
automorphism scheme is finite. The square is still \(-1\) by rigidity.
There is no characteristic-zero
point, since the square of a unit on the cyclic subgroup of order
four cannot be \(-1\). In characteristic two such an automorphism
forces \(j=0\), and the level map to the \(j\)-line is finite.
Thus \(r,t\) form a regular sequence.

Write \(A^-=\ker(1+\sigma)\) and \(L=(1-\sigma)A\). Restriction gives
\[
           H=A^-/L\ \hookrightarrow\ A/(r,t).
\]
Indeed if \(z=ra+tb\) is anti-invariant, then
\(r(a-\sigma a)+t(b-\sigma b)=0\). By regularity
\(a-\sigma a=ht,\ b-\sigma b=-hr\), with \(\sigma h=h\).
Hence
\[
             z=(1-\sigma)(ua+vb-h(\sigma u)v).
\]
Thus \(H\) has finite length, and \(2H=0\) since \(2z=(1-\sigma)z\) for \(z\in A^-\).

\emph{Why restriction suffices.}
The cokernel of \(\omega_A\to\omega_{B'}\) under trace is
canonically dual to \(H\). Indeed dualize
\[
 0\longrightarrow B'\longrightarrow A\xrightarrow{1-\sigma} L
 \longrightarrow0,\qquad
 0\longrightarrow L\longrightarrow A^-\longrightarrow H
 \longrightarrow0 .
\]
Both \(A\) and \(A^-\) have depth two over \(B'\), the latter
since \(A/A^-\) embeds in \(B'\). Thus the cokernel is
\[
 \operatorname{Ext}^1_{B'}(L,\omega_{B'})
 =\operatorname{Ext}^2_{B'}(H,\omega_{B'})
 =\operatorname{Ext}^1_W(H,W).
\]
These identifications respect automorphisms over \(W\) commuting
with \(\sigma\). To see the normalization, take a finite parameter
map \(W[[s]]\to B'\). By finite duality as in Section~\ref{cycles},
compute Ext over \(W[[s]]\) with target \(W[[s]]\,ds\).
The depth-two modules are free there. For \(H\) resolve the
action \(S\) of \(s\) by \(s-S\) on \(H[[s]]\). Dualizing
leaves \(\operatorname{Ext}^1_W(H,W)\) in degree two by
evaluation at the transpose action. This identification is
independent of \(s\). To compare two parameters use both graph
equations as in Section~\ref{cycles}. Interchanging them gives
the same sign on the Koszul determinant and the volume form.

\emph{The branches.}
Nonfixed orbits of lines in \(E_0[q]\) give regular branches,
since their stabilizers modulo signs are trivial. This accounts
for every line if \(q\equiv3\bmod4\). Otherwise write \(q=a^2+b^2\).
The action of \(\iota\) has characteristic polynomial \(X^2+1\)
by the Weil pairing. The fixed lines are the distinct kernels of \(a\pm b\iota\),
dual isogenies of degree \(q\). Both preserve the level subgroup
since \(\iota\) does and \(q\nmid N\). Both branches therefore
return to the same point and induce automorphisms of \(A\)
commuting with \(\sigma\), since the isogenies intertwine
\(\iota\) and both stack maps are étale. The maps downstairs are
isomorphisms on the completed rings by taking invariants.
On the fixed scheme the lifted \(\iota\) gives the same two
endomorphisms of the deformed pair. Their kernels are the unique
lifts of the two lines. Hence both quotient operations are the
identity there, including on nilpotents. Both act identically on
\(H\), so their sum vanishes on the trace cokernel. Thus the form is a
trace from the regular ring \(A\) and extends as claimed. \(\square\)

Choose an odd good prime \(q\) with three-cycle Frobenius on
\(V\) by Chebotarev. Then \(a_q(E)\) is odd.
Applying the lemma changes the elliptic
projection by a unit. Normalize the least-degree map at infinity,
and write the pullback of a minimal differential as
\(c_E f_E\,dq/q\). The constant \(c_E\) is integral by the smooth
Tate cusp. Pull back the resulting N\'eron differential by the
dual homomorphism \(E\to J_0(N)\). The other packets vanish
by adjointness, and \(f_E\,dq/q\) pulls back to \(m_E/c_E\)
times a minimal differential since the composition with the
quotient is multiplication by \(m_E\). Therefore
\[
                 v(m_E)\ \ge\ -v\Lambda(e_E).                     \tag{M}
\]
This also works at odd level without identifying the congruence
number with the degree.

\section{Returning to the given curve}\label{assembly}
\paragraph{Proof of Theorem~\ref{main}.}
Return to the target \(E\) and the base \(F\).
The local calculations of Sections~\ref{good}--\ref{quat}
give the conormal costs and the integral forms in (J).
Lemmas~\ref{vertical} and~\ref{levelsupport}, with the disk
test in Section~\ref{finite}, give finiteness. Section~\ref{weighttwo}
supplies the weight-two packets. Adjoint vanishing in
Section~\ref{generic} gives simplicity at irreducible points.
The comparison of Hecke operators with traces and marks there
restricts the integral functional to the Hecke order. Thus (M)
applies to \(F\).

By (J), (M) and the binary count, semistable two costs at most
two powers. At a multiplicative prime in the strict case the
cost is at most one whenever the torus splits or the depth is odd.
Here is the complete list for additive two on \(F\). Even and
odd refer to the valuation of the minimal discriminant. We record
usable gains, which may be smaller than the maximum.
\begin{center}\small
\begin{tabular}{llrrr}
\toprule
Defect & Local image or condition & \(c\le\)&\(g\)&\(h\)\\\midrule
3 & \(S_3\) or ramified quadratic &2&0&0\\
3 & unramified quadratic or \(C_3\)&3&1&0\\
24, 8 & split &5&2&1\\
24 & \(C_3\) or \(S_3\)&3&0&1\\
8 & \(S_3\)&3&1&1\\
8 & quadratic &4&1&1\\
24 at \(n=7\) & quadratic, \(c\le3\) &3&0&1\\
24 at \(n=7\) & quadratic, \(c=4\) &4&1&1\\
24 at \(n=3,4,6\) & quadratic, even &4&1&1\\
24 at \(n=3,4,6\) & quadratic, odd &3&0&1\\
4 & \(\nu I\notin W\)&4&2&0\\
4 & \(\nu I\in W\)&3&1&0\\\bottomrule
\end{tabular}
\end{center}
For cyclic cubic global image only the split and cubic entries
apply and \(c\) there bounds the unrestricted cost. In every
row \(c-g-h\le2\). Hence for \(S_3\) we obtain
\[
                    v(m_F)\ge s(E)-\lambda+b-1+\delta_2
\]
since at multiplicative reduction the strict change is at least
\(-1-\nu\). For \(C_3\) the bound is
\(v(m_F)\ge d+b-2\ge s(E)-\lambda+b-1\).
It remains to pay \(\lambda\) when the base is different.

\subsection{The two Manin constants}\label{liftmap}
In this subsection \(F\) may denote either the base or the
target. We show that its least-degree Manin constant \(c_F\)
is odd. In the semistable case the optimal Manin constant is odd by
\cite[Theorem 1.2]{r1756}. Every least-degree map factors through
the optimal quotient by multiplicity one, and the remaining
isogeny has cyclic kernel by minimality. It has odd degree since
an even cyclic kernel on the dual side would give a rational
point of order two on \(F\). The differential multiplier is
then a unit by the dual isogeny.

At additive reduction at two we give the transitive case
of the lifting argument of Tang \cite[\S2]{r2852}, following
Chi--Liu--Nie \cite{CLN}. If \(2\mid c_F\), lift the map analytically
through \([2]\) on the upper half plane, using the branch zero
at infinity. Its minimal parameter has integral expansion at
every odd place by formal inversion. At two the formal logarithm
and its inverse are integral. Indeed additive reduction gives
\([2](t)=2g(t)\) with \(g\) integral of linear term \(t\).
Comparing degree \(n\ge2\) in \(L(2g(t))/2=L(t)\) for the
formal logarithm gives the new coefficient times the unit
\(1-2^{n-1}\) in terms of integral earlier ones. The logarithm
of the lifted map is \((c_F/2)\sum a_n q^n/n\), integral since
\(a_n=0\) for even \(n\).

The rest of the lifting argument works through any isogeny
when the lifted parameter at infinity is integral everywhere.
On a global minimal model both \(t=-x/y\) and \(w=-1/y\)
of the lift have integral series, by the Weierstrass equation
solved successively for \(w\). The lift has finite monodromy
by translations in the kernel, so these functions are meromorphic
on a finite cover, algebraic by pullback of the isogeny.
Multiply by a nonzero integral polynomial in the modular
\(j\)-function to cancel all poles in the upper half plane
(the pole images are algebraic), and by a sufficient power
of the modular discriminant to clear cusp poles.
The unbounded denominators theorem
\cite[Theorem 1.0.1]{CDT} applies to both products. Thus the
monodromy character on \(\Gamma_0(N_F)\) vanishes on a principal
congruence subgroup of some level divisible by \(N_F\).

It also kills the upper translation and the lower translation
of step \(N_F\), since the covering extends over the cusps.
Modulo the common level these generate a group containing the
image of \(\Gamma_1(N_F)\). Indeed use the Chinese remainder
theorem and work at a prime power, with \(I=(N_F)\) locally.
If \(I\) is the whole ring use elementary generation. Otherwise
the upper left entry is a unit congruent to one modulo \(I\).
Eliminate the lower and upper entries. A diagonal with first
entry \(1+x,\ x\in I\), is obtained by the same elimination
on the product of the upper elementary matrix of step one with
the lower one of step \(x\).

The lift thus descends to the curve classifying embeddings of
\(\mu_{N_F}\), whose Tate cusp and diamond operators are rational.
It is rational over \(\Q\) by uniqueness at that cusp (equivalently
take the component of the pullback cover through zero). Its
diamond translates differ by rational points in the kernel.
Here this is \(F[2]\) with no rational nonzero point, so
the lift descends to \(X_0(N_F)\), contrary
to least degree.

\subsection{The cost of twisting}
For the nontrivial twists write \(h=v_2(D)=2,3\) for the
twisting discriminant \(D\), locally in this paragraph.
For the period lattice \(\Lambda_E\) of a minimal differential,
integrate \(\tfrac i2\omega_E\wedge\overline{\omega_E}\) under
the modular parametrization. The pullback \(2\pi i c_E f_E\,dz\)
gives
\[
  \frac{m_E}{c_E^2}=\frac{4\pi^2\|f_E\|^2_{N_E}}{\operatorname{area}(\Lambda_E)}
\]
as in \cite[Lemma 2.1]{r2675}. The lattices are homothetic over
\(\mathbf C\). If \(\Lambda_E=u\Lambda_F\), the discriminants
satisfy \(\Delta_E=u^{-12}\Delta_F\). Their valuations agree
at odd primes by unramified twisting. Hence
\(\operatorname{area}(\Lambda_F)/\operatorname{area}(\Lambda_E)
=2^A\) with \(A=(v_2(\Delta_E)-v_2(\Delta_F))/6\).
We give the norm calculation directly. Compare the odd-prime
calculation in Tang \cite[Proposition 5.4]{r2852}, whose statement
assumes rational two-torsion.

For a normalized weight-two newform \(f\) of level \(M\), put
\(I_M=M\prod_{p\mid M}(1+p^{-1})\) and let \(\|f\|_M^2\) be
the integral of \(y^2|f|^2\) against hyperbolic measure.
For real \(w>1\) unfold at infinity to get
\[
 \int_{\Gamma_0(M)\backslash\mathfrak H}
 \left(\frac12\sum_{\substack{(c,d)=1\\M\mid c}}
                 \frac{y^w}{|cz+d|^{2w}}\right)
 y^2|f(z)|^2\,\frac{dx\,dy}{y^2}
 =\frac{\Gamma(w+1)}{(4\pi)^{w+1}}\sum_{n\ge1}\frac{|a_n|^2}{n^{w+1}}.
\]
Indeed the primitive rows modulo sign parametrize translates of
a fundamental domain tiling the strip of width one. Integrating
in \(x\) leaves the squared coefficients.

Only a limit from the right is needed. The ellipse
\(|cz+d|^2/y\le T\) has area \(\pi T\). The density of primitive
pairs with \(M\mid c\) is
\[
  \frac1M\prod_{p\mid M}(1-p^{-1})\prod_{p\nmid M}(1-p^{-2})
  =\frac{1}{I_M\zeta(2)}.
\]
For fixed \(z\) this follows by counting residue classes for
finitely many primes and bounding the tail of common divisors
\(j>J\) by \(O_z(T\sum_{j>J}j^{-2})\) for nonzero pairs.
By partial summation the parenthesis times \(w-1\) thus tends
to \(3/(\pi I_M)\). To integrate the limit, majorize by the
level-one sum on each translate of its fundamental domain.
There for \(1<w\le3/2\) the scaled sum is \(O(1+y^{3/2})\).
Indeed the \(c=0\) term before scaling is \(y^w\), and summing
over \(d\) for each \(c\ne0\) by integral comparison gives
\(O(y^{1-w}|c|^{1-2w})\). Cusp decay gives domination on the
finitely many translates.

The ratio of squared norms is therefore \(I_{N_E}/I_{N_F}\)
times the ratio of the two residues. Take the quotient of
series \emph{before} passing to the limit. The odd Euler factors
cancel since the twist is unramified there. The new dyadic
factor is one. At good reduction the old series in \(X=2^{-w-1}\)
is \((1+2X)/((1-2X)((1+2X)^2-a_2^2 X))\) by the Hecke
recurrence. At multiplicative reduction it is \((1-X)^{-1}\).
At cubic inertia it is one. Substituting \(X=1/4\) only in this
local factor gives
\[
 \frac{\|f_E\|^2_{N_E}}{\|f_F\|^2_{N_F}}=
 \begin{cases}
  2^{2h-3}(9-a_2^2)& F\text{ good},\\
  3\cdot2^{2h-3}& F\text{ multiplicative},\\
  2^{v_2(N_E)-2}& e(F)=3 .
 \end{cases}
\]
Consequently \(v(m_E)-v(m_F)\) equals \(A\) plus the
valuation of the displayed ratio.
Indeed both Manin constants are odd. For good reduction
\(A\) is positive and congruent to \(h\) modulo two. For
multiplicative reduction \(A\) is half the new \(c_4\)-valuation
since \(j\) is unchanged and \(c_4(F)\) is a unit. This valuation
is positive and congruent to \(2h\) modulo four. It cannot be two,
since \(c_4=b_2^2-24b_4\) is odd or divisible by eight. Thus
both semistable cases give at least three. At defect three
\(v_2(\Delta_F)=4,8\), so \(A\ge0\) at \(h=2\) and \(A\ge-1\)
at \(h=3\). The conductor exponents are four and six respectively.
This gives at least two, and \(d_2\le1\) for cubic inertia.
In all cases the increment pays \(\lambda\).
Since \(b\ge1\) by Section~\ref{global}, this proves both
assertions of Theorem~\ref{main}.
\hfill\(\square\)

\subsection{How much of a twist remains}\label{gainsection}
The preceding proof paid for a twist by discarding the full
localization of a Selmer class. Often only one coordinate matters.
Here is the effect on the exponent.

\begin{corollary}[Dyadic twists]\label{gain}
Suppose \(E(\Q)[2]=0\) and \(E\ne F\)
in the choice of Section~\ref{global}. Let \(h=v_2(D)\) for
the twisting discriminant and put
\[
  G=A+2h-3+
  \begin{cases}
     v_2(9-a_2(F)^2)& F\text{ good at two},\\
     0& F\text{ multiplicative at two},\\
     1& F\text{ of defect three at two}.
  \end{cases}
\]
Here \(A=(v_2(\Delta_E)-v_2(\Delta_F))/6\).
Use the image \(G_2\) on \(V\) at two and write \([P]\) for the
indicator of \(P\). Then
\[
             v(m_E)\ge s(E)+b-1+G-\kappa ,
\]
where \(\kappa\) is given by the table. The improvement
\(G-\kappa\) is always positive.
\begin{center}\small
\begin{tabular}{lcc}\toprule
Base reduction at two & \(h=2\) & \(h=3\)\\\midrule
Good ordinary & 1 & \(1+[G_2=1]\)\\
Good supersingular & 0 & 1\\
Multiplicative & 0 & \([\text{global image } C_3]\)\\
Defect three & \([G_2=S_3]\) & \([G_2\ne C_3]\)\\\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proof}
The norm calculation gives \(v(m_E)-v(m_F)=G\), since
\(v_2(N_E)=2h\) in these cases. We need the bound at \(F\)
with loss at most \(\kappa\) from \(s(E)+b-1\).
Keep the odd tests unchanged. In the strict case the allowance
for the dyadic calculation is two dimensions, so a net cost
\(2+\kappa\) suffices. In the cyclic case it suffices to put
\(s(E)-\kappa\) Selmer dimensions in \(\mathcal P\), since the
real class still supplies one more.

\paragraph{Good ordinary.}
At a nonscalar residue, killing localization costs at most two
since \(d_2=1\). This already kills the connected pairing, saving
its one test in Section~\ref{good}. The remaining cost is at most
one, including the free mark where present.

At scalar residue we only need the two plane coordinates to be
unit characters. This costs at most two valuation bits. When
\(h=2\) the twist is by \(-1\). Over \(\Q_2(i)\) the pairing
with the connected vector becomes unramified by the finite flat
sequence of \(F\). Since the extension is totally ramified, the
unramified character there extends to an unramified character
of \(\Q_2\). The difference factors through the quadratic group.
Thus the pairing is a combination of the classes of \(5,-1\),
both units. Only the other valuation bit can cost a dimension.

\paragraph{Good supersingular.}
Here \(d_2=0\), so killing localization costs one. When \(h=2\) the
Kummer lines actually agree. Use \(f(x)\) and \(r_0\) of the
supersingular calculation in Section~\ref{good}. A model of the
twist is \(y^2=-f(x)\). Choose \(4x=-(1+4u)\) with
\(u\equiv A_2\bmod2\). Then \(-64f(x)\equiv1\bmod8\), giving
a local point. Its Kummer coordinate is \(-(x-r_0)\), as seen
by replacing \(x\) by \(-x\) to make the cubic monic. Thus
\[
             -4(x-r_0)\equiv1+\pi^4\bmod\pi^6 .
\]
This is the same nontrivial square-norm class calculated there.

\paragraph{Multiplicative.}
Over the quadratic field where \(E\) becomes split multiplicative the
pairing with the toric point vanishes by Tate uniformization.
It therefore lies in the span of the character of that field,
namely the twisting character times a possibly trivial unramified
character. Killing it costs at most one. For strict image
the calculation following (Shear) then costs only one more,
also at scalar residue. For cyclic image we need just a unit
pairing. This is automatic for \(h=2\) and costs at most one
for \(h=3\).

\paragraph{Defect three.}
Use the same tangent \(W\) at \(F\) but test it against the
Kummer space of \(E\) in (D). The unrestricted cost is
\(3+d_2\). At \(C_3\) the gain one pays the excess even for the unrestricted cyclic count. At
\(S_3\) the excess is one. At an unramified transvection
\(d_2=1\) and the gain is one. At a ramified transvection
the plane projection of \(W\) has dimension at most one by
the inertia calculation in Section~\ref{compact}, so (D) costs
at most three. This proves the \(h=3\) column.

For \(h=2\) and either transvection, the unramified plane
class used in Section~\ref{compact} is still Kummer. In the
unramified quadratic case negating the roots preserves the
depressed integral form. At formal parameter two the coordinates
\(4(x-r_j)\) are unchanged modulo eight under this sign change,
since \(4x\equiv1\bmod8\). In the ramified case use the
pre-depression model. The quadratic coefficient changes sign
and stays odd, so \(4x\equiv5\bmod8\) as before. The odd
rational root and the other roots of valuation one again give
a square and the class of \(5\), respectively. Thus the original
projected directions still pass the test.

Finally \(G\ge3\) for the semistable bases and \(G\ge2\) for
defect three by the preceding calculation. The table gives
strict improvement in each case.
\end{proof}

\subsection{Rational two-torsion at squarefree level}\label{torsion}

There is a second way to see the last factor of two. It works
when the three nonzero points no longer form one orbit.
Recall \(u(E)=s(E)-\dim_{\F_2}E(\Q)[2]\) and put
\(n=\omega(N)\).

\begin{theorem}\label{squarefree}
If \(N\) is squarefree and \(E(\Q)[2]\ne0\), then
\[
                 u(E)\le n-1,\qquad
                 v(m_E)\ge\max\{n-2,u(E)\}.
\]
\end{theorem}

We adapt Tang's descent and fixed point argument
\cite[\S\S2--4]{r2852}. The issue for Selmer groups is that the
rank can be zero. The cusp \(0\) need no longer map to the origin.
We will isolate one possible exceptional prime and detect parity
using just four-torsion.

\begin{proof}
\emph{Descent.}
For any nonzero rational point \(T\) of order two put
\(\eta:E\to E'=E/\langle T\rangle\). Use the two isogeny Selmer
groups in rational square classes. Call the group for
\(\widehat\eta\) the \(E\) side and that for \(\eta\) the \(E'\)
side, naming the targets. The sum of their dimensions is at least
\(u(E)+2\). Indeed in
\[
 0\longrightarrow E'(\Q)[\widehat\eta]/\eta E(\Q)[2]
 \longrightarrow \Sel_\eta(E)
 \longrightarrow \Sel_2(E)
 \longrightarrow \Sel_{\widehat\eta}(E')
\]
the first dimension is \(2-\dim E(\Q)[2]\). Exactness follows
from the kernel sequence and the local Kummer maps.

Each good prime contributes no valuation coordinate. At odd
good primes the kernels extend étale. At good two the closures
are Cartier dual of order two, one constant and one \(\mu_2\).
Indeed the point either specializes nontrivially or generates
the connected kernel of ordinary reduction. Supersingular
reduction has no rational point of order two, by the height-two
formal group. Properness and the finite flat Kummer sequence
give units on both sides, unramified classes on the side
with constant kernel.

At a multiplicative prime split the torus by an unramified
extension. If \(T\) lies in the identity component, the Tate
maps for \(\eta,\widehat\eta\) are squaring and the natural
projection from period \(q^2\) to \(q\). Thus the \(E\) side
is unramified. Otherwise the quotient adjoins a square root of
the period to the lattice, and the \(E'\) side is unramified.
This includes the prime two. At infinity exactly one side
requires positive classes. Indeed the two local cokernel
dimensions sum to one by the same kernel sequence for real
points and \(E(\mathbf R)/2E(\mathbf R)\).

This leaves one valuation per bad prime and one sign.
Hence \(u(E)\le n-1\). In case of equality, for \emph{every}
choice of \(T\), the two Selmer groups exhaust these spaces.
In particular
\[
 \text{every odd prime allowed on the side unramified at two
 is }1\bmod4.                                                     \tag{Sq}
\]
Indeed the positive prime itself is an allowed generator, and
an odd unramified square class at two is \(1\bmod4\).

\emph{Components.}
First take \(E\) optimal and normalize the optimal map \(\phi\)
at infinity. We use two facts about components, as in
\cite[Lemmas 2.3--4 and Proposition 2.5]{r2852}.
At a prime \(p\mid N\),
\[
 \phi(w_d\infty)\in E^0(\Q_p)\quad(p\nmid d),\qquad
 T\notin E^0(\Q_p)\quad\text{if \(T\) specializes to \(O\) at two}.
                                                               \tag{Cpt}
\]
Here \(w_d\) is the Atkin--Lehner involution. We give the
argument to specify the integral input. The first assertion
holds for any exact \(d\) at arbitrary level, for any map
normalized at infinity over a finite extension of \(\Q_p\).
The same generality applies to the diamond translations below.

Write \(N=p^r M\) with \(p\nmid M\). Use auxiliary full
level \(a\ge3\) divisible by \(M\) and
prime to \(p\), fixing the Weil pairing over an unramified
extension. On the smooth ordinary component take the connected
order-\(p^r\) subgroup. This component contains the Tate cusps
over \(\infty\) and \(w_d\infty\) with that subgroup. Indeed
the latter cusp has denominator \(N/d\) divisible by \(p^r\).
On \(\operatorname{Tate}(z^a)\) the two bases
\((\zeta_a,z)\) and \((\zeta_a z^{N/d},z)\) give the two
cusps on retaining \(\mu_{p^r}\) and the \(M\) part of the
first vector. These charts are smooth with parameter \(z\), and the component is
geometrically connected since the subgroup is the kernel of
the \(r\)-fold Frobenius on the ordinary fibre \cite[\S8.11, Corollary 10.13.12,
Proposition 13.4.4 and Theorem 13.4.7]{KM}.
The Néron mapping property gives the first assertion.

Suppose now that \(T\) specializes to \(O\) at two.
The dual isogeny has unit differential
multiplier everywhere. At two use the étale dual kernel in good
reduction and the projection of Tate curves in multiplicative
reduction. Thus the lift of \(\phi\) through \(\widehat\eta\)
has integral parameter at infinity by formal inversion, since
\(\phi\) extends to the Néron model on the smooth Tate chart.
The lifting argument of Section~\ref{liftmap} gives a map
from the curve with a specified embedding of \(\mu_N\).
Its diamond translations fill the dual kernel, since otherwise
the lift would descend and the optimal quotient would factor
through a nontrivial isogeny.

These translations lie in \(E'^0(\Q_p)\). Over the fine
auxiliary curve away from the supersingular points and cusps
specify \(\mu_{p^r}\hookrightarrow E_{\rm univ}[p^r]\). This
moduli problem is étale over the auxiliary curve. On the
ordinary special fibre the embedding identifies \(\mu_{p^r}\)
with the kernel of the \(r\)-fold Frobenius, since the quotient
is étale. By Cartier duality this specifies a generator of
the kernel of the \(r\)-fold Verschiebung. Thus the geometric
special fibre is the ordinary open of the connected smooth
Igusa curve \cite[\S4.9 and Corollary 12.6.2]{KM}.
Each diamond lifts by rescaling the embedding and multiplying
the auxiliary basis vectors by reciprocal units. Thus a point
and its translate map into the same component by the Néron
mapping property. If \(T\) were in \(E^0(\Q_p)\),
the nonzero dual point would be \(q\) modulo \(q^{2\Z}\),
outside \(E^{\prime 0}(\Q_p)\). This proves (Cpt).

\emph{One possible exception.}
Write \(W=\F_2^n\) for the Atkin--Lehner group, with
coordinates \(e_p(w_d)=1_{p\mid d}\). Comparing differentials gives
\[
       \phi w=\epsilon(w)\phi+t(w),\qquad t(w)=\phi(w\infty).
\]
On \(H=\ker\epsilon\) the translations form a homomorphism
into \(E(\Q)[2]\). If \(w_N\in H\), then \(t(w_N)=0\), since
\(w_N\) reverses the path between the cusps on the imaginary
axis and preserves the differential. Using complementary
divisors in (Cpt), all translations on \(H\) then lie in
every bad identity component. This bounds their dimension
by one by Tate uniformization.

Otherwise the restrictions \(e_p|_H\) are pairwise distinct.
Indeed a coincidence would make the sign character the sum
of two coordinates, trivial on \(w_N\). Reduction of \(t|_H\)
in the component group at \(p\) is either zero or the functional
\(e_p|_H\), by (Cpt) and cyclicity over the unramified splitting
field. If the image of \(t|_H\) had dimension two, every
such reduction would be nonzero. At multiplicative two, cyclicity of
the component group would put a nonzero rational point of order
two in the identity component. Its reduction there would be
trivial since the torus has odd order over \(\F_2\), contradicting
(Cpt). At good two there would also be a nonzero formal point,
since an elliptic curve in characteristic two has at most two
geometric points killed by two. This formal point lies outside
every bad identity component by (Cpt).
Only two linear forms on the image are nonzero on this point.
Thus \(n\le2\), impossible since \(\dim H=n-1\ge2\).

Factoring by the translation kernel gives \(v(m_E)\ge n-2\).
We are done unless \(u(E)=n-1,\ \epsilon\ne1\) and the image
on \(H\) is generated by one nonzero \(T\).
Then \(n\ge2\). At most one bad prime can have \(T\)
outside the identity component. Indeed each such prime must
read the same nonzero functional on \(H\), namely \(t|_H\)
in the basis \(T\). Thus (Cpt) excludes a formal \(T\) at two.
If two is bad it must be the exception, since the special
torus has odd order over \(\F_2\). All other bad primes are
\(1\bmod4\) by (Sq) on the \(E'\) side. If there is
an exception \(p\), the kernel on \(H\) is cut out by \(e_p=0\).
Choose a negative \(w\) avoiding \(p\), possible since \(e_p|_H\)
is nonzero. Without an exception choose any negative \(w\).
Put \(P=t(w)\).

\emph{The parity test.}
Suppose \(J\subseteq H\) and all primes used by \(J\) and \(w\)
are \(1\bmod4\). Every fixed point of \(w\) on \(X_0(N)/J\)
has even degree over \(\Q(i)\). Indeed a lift is fixed by
some \(w_d\in wJ\), with \(d>1\), hence \(d\ge5\).
No cusp is fixed. The resulting endomorphism \(\alpha\) of
the underlying elliptic curve has degree \(d\) and sends
the \(d\)-torsion onto its own kernel, by the definition
of \(w_d\). Cayley--Hamilton thus gives \(d\mid\tr\alpha\).
Since \(2\sqrt d<d\), we have \(\alpha^2=-d\).

Take a Galois element over \(\Q(i)\) fixing the quotient point.
It carries the lift to its translate by some \(w_e\in J\).
Identify the conjugate curve with the original on four-torsion
by inverting the degree-\(e\) isogeny. The resulting operator
has determinant one modulo four by the Weil pairing. It
conjugates \(\alpha\) to \(\pm\alpha\), with sign the action
on \(\sqrt{-d}\). Indeed transporting the conjugate endomorphism
back by the isogeny preserves its differential, and in
characteristic zero the differential is injective on the
rational endomorphism algebra. But \(\alpha\) is nonscalar
modulo two, since a matrix congruent to \(I\) squares to
\(I\) modulo four. In a basis \(z,\alpha z\) of four-torsion
an anticommuting operator has determinant
\(-a^2-db^2\equiv-1\bmod4\) if invertible. Hence the stabilizer
fixes \(\sqrt{-d}\), proving the claim.

Thus an equivariant map from this quotient to an elliptic curve
with a rational fixed point over \(\Q(i)\) has even degree.
Pull back that point. Nonfixed geometric points come in pairs
and the fixed ones have even Galois orbits, with equal multiplicities
within each pair or orbit.

If every bad prime is \(1\bmod4\), use \(J=H\) and descend
\(\eta\phi\) to \(E'\) with involution \(R\mapsto\eta(P)-R\).
The \(E\)-side class of \(P\) is \(\pm1\). Only the exceptional
prime could occur, and there \(P\) lies in the identity component
by (Cpt), so it lifts through the dual by taking a square root
of a unit over an unramified extension. Thus
\(\widehat\eta R=P\) over \(\Q(i)\), giving the fixed point.
The degree \(2m_E/|H|\) is even.

Otherwise the exceptional \(p\) exists and \(E(\Q)[2]\)
is cyclic. Indeed full two-torsion would supply a formal point
at two, excluded for even \(N\), and for odd \(N\) forcing
all primes \(1\bmod4\) by (Cpt) and (Sq) on its \(E\) side.
The cuspidal point \(P\) is torsion. Indeed for any good
prime \(\ell\) the operator \(T_\ell\) acts by \(\ell+1\)
on cusps, since a squarefree level has just one cusp of each
denominator, and by \(a_\ell\ne\ell+1\) on the quotient.
The order of \(P\) is odd since \(P\) lies in \(E^0(\Q_p)\) whereas \(T\) does not.
Take \(J=\ker(t|_H)\) and descend \(\phi\) itself, with involution
\(R\mapsto P-R\). Halve \(P\) in its cyclic group to obtain a fixed point. Thus \(m_E/|J|\)
is even. Both cases give \(v(m_E)\ge n-1\).

Finally the minimal map to any target factors through the
optimal one by a cyclic isogeny. Its source still has rational
two-torsion. Odd degree preserves \(u\) by the isomorphism
on two-torsion and local Kummer conditions. Even degree adds
at least one to \(n-2\), enough by descent on the target.
\end{proof}

\subsection{The primes that contribute twice}\label{torsiontwists}

At a prime of additive reduction the two isogeny descents can
both acquire a variable. How can one involution pay for two
variables? Following Tang \cite[\S\S3,5--8]{r2852}, we use
quadratic twists. We count only \emph{positive} discriminants.
The real place then does two jobs. It supplies one row of the
descent calculation and separates the original form from every
other form in the sum.

\begin{theorem}\label{torsionall}
For every elliptic curve \(E/\Q\) with \(E(\Q)[2]\ne0\),
\[
                v_2(m_E)\ge u(E)
                   =\dim_{\F_2}\Sel_2(E/\Q)-\dim_{\F_2}E(\Q)[2].
\]
\end{theorem}

By Theorem~\ref{squarefree} it remains to treat nonsquarefree \(N\).
Keep the least map \(\phi:X_0(N)\to E\) to the given target,
normalized by \(\phi(\infty)=O\). Let \(a\) count the odd additive
primes. We first prove the bound when
\[
               \phi(0)=O\qquad\text{or}\qquad a\ge2.             \tag{AtZero}
\]
Integration down the imaginary axis gives \(\phi(0)=O\) if
\(L(E,1)=0\). We use only this direction. The descent and
sign counts below apply to every target in the theorem.
We indicate exactly where (AtZero) gives a factorization.
Section~\ref{fricke} treats its complement.

\paragraph{Counting twice.}
Write \(m\) for the number of odd multiplicative primes and
\(f=v(N)\). For \(f=0,1,2,\ge3\) respectively put
\(j=0,1,0,2\). Fix the two descents of Section~\ref{torsion}.
At an odd additive prime the two local image dimensions sum to
two, by the same kernel sequence on local points. Indeed the
dimension modulo doubling equals the two-torsion dimension
by passage to a finite quotient by an open pro-\(p\) subgroup.
Let \(R\) consist of those odd additive primes at which both
images are lines containing a class of odd valuation. At every
other odd additive prime at least one valuation vanishes.

In \(\F_2^R\) take the subspace \(U\) of vectors \(x\) for which
\[
 D_x=\prod_{p\in R}(p^*)^{x_p}>0,\quad
 p^*=(-1)^{(p-1)/2}p,\quad
 \chi_x(q)=1\quad(q\in S),
\]
where \(\chi_x\) is the character of \(D_x\) and \(S\) consists
of the odd multiplicative primes together with two if \(j>0\).
Put \(h=\dim U\).
We claim
\[
                       u(E)\le a+m+j-1+h.                         \tag{Des}
\]

First check why \(j=0\) for \(f=2\). Additive reduction
with Swan conductor zero at two is potentially good, since a
ramified quadratic character there is wild. Tame inertia has
order three by the automorphism group of the good special fibre.
Over a strict unramified base the component group is therefore
killed by three. Indeed restrict to the totally ramified cubic
of good reduction and take the norm. Weil restriction of the
good model is smooth with connected special fibre, an elliptic
curve extended by two successive additive groups from the two
nilpotent layers. Thus the norm lands in the identity component.
This applies to both isogenous curves. Their distinguished points
of order two are nonsingular and cannot be formal by the integral
logarithm of Section~\ref{liftmap}. Complete the square integrally
(\(a_1,a_3\) are even) and move the point to zero. In
\(y^2=x(x^2+Ax+B)\) the linear coefficient \(B\) is a unit.
The Kummer value is \(x\) modulo squares by its divisor, with
value \(B\) at the point and \(1\) at infinity. Its valuation
is even by the equation, on either curve.

Now count both global square classes together. There are at most
\(2a+m+j+1\) coordinates by Section~\ref{torsion}, allowing
both valuations at two for \(f\ge3\) and just one free real
sign. Discard \(a-|R|\) coordinates as above. At \(p\in R\)
each line prescribes the quadratic residue symbol of the unit
part as a function of the valuation parity. Add the two linear
equations and restrict their sum to the free sign and the \(m\)
multiplicative coordinates, including also one available
coordinate at two if \(j>0\). The coefficients are the symbols
\((-1/p),(q/p)\) in additive notation, whichever side has the
coordinate. By reciprocity a combination of these rows vanishes
on the selected columns exactly when its vector belongs to \(U\).
Thus there are at least \(|R|-h\) more independent equations.
Subtracting two for the kernel sequence gives (Des).

\paragraph{The sign quotient.}
Use the full Atkin--Lehner group, adjoining \(s:z\mapsto z+1/2\)
if \(f\ge3\). Then \(s\) fixes infinity and acts by \(-1\)
on the form since all even coefficients vanish. It is rational
by the expansion at infinity. It normalizes \(\Gamma_0(N)\)
and commutes with the odd involutions, since conjugating
\(\left(\begin{smallmatrix}dA&B\\NC&dD\end{smallmatrix}\right)\)
of determinant \(d\) for odd exact \(d\) preserves this shape
(\(A,D\) are odd). For \(w=w_{2^f}\), the square of \(sw\)
equals that of \(sw_N\), represented by
\(\left(\begin{smallmatrix}N/4-1&-1/2\\N/2&-1\end{smallmatrix}\right)\).
Only its square belongs to \(\Gamma_0(N)\). Thus \(s,w\)
generate a dihedral group of order eight. Both preserve the
odd cusp types, so intersection with the odd group is trivial.

Let \(H\) be the kernel of the sign on the differential and
\(Y=X_0(N)/H\). Thus
\[
 \log_2|H|\ \ge\ a+m+j-1+\mathbf1_{f\ge2},                       \tag{H}
\]
with equality whenever the sign is nontrivial, in particular
for \(f\ge3\). Write \(W_q=w_{q^{v_q(N)}}\) where \(v_q(N)\)
denotes the conductor exponent. As before
\[
 \phi g=\epsilon(g)\phi+t(g),\qquad
 t(g)=\phi(g\infty),\qquad t(gg')=t(g)+\epsilon(g)t(g').
\]
Thus \(t|_H\) is a homomorphism, even in the dihedral case.
Factoring by its kernel gives the general estimate
\[
                  v(m_E)\ge\log_2|H|-\log_2|t(H)|.             \tag{Tr}
\]
The Atkin--Lehner values are torsion since a good \(T_l\)
takes each exact-divisor cusp to \(l+1\) copies of itself,
and \(l+1-a_l\ne0\). At an odd additive \(p\), the identity
component has no two-primary torsion by reduction to the additive
group. Thus \(t(w_d)\) has odd order if \(p\nmid d\) by (Cpt).

\emph{Where (AtZero) enters.}
For \(a\ge2\) every prime-power generator misses some odd
additive prime. For \(a=1\) only the generator at that prime
could give a translation of even order. Under (AtZero),
\(t(w_N)=\phi(0)=O\), so its translation also has odd order
by the composition law. In both cases \(t(s)=O\) when present,
so \(t(H)=0\) since \(H\) is a two-group. Whenever \(t(H)=0\)
write \(\phi=\psi\pi\) for the resulting factorization through
\(\pi:X_0(N)\to Y\).

For \(a=0\) under (AtZero) we must have \(f\ge2\). If \(f=2\) all rational
two-torsion lies in \(E^0(\Q_2)\). For any additive reduction at
two this group has at most two points of two-power order by the
formal logarithm and reduction to \(\F_2^+\). If \(f\ge3\),
commutation with \(s\) kills twice each odd translation, and
(Cpt) puts them in this same group. The relation \(t(w_N)=0\)
recovers \(t(w)\) from them. In either case \(\phi\) factors
through a subgroup of index at most two in \(H\), enough by
(Des) and (H) since \(h=0\).

\paragraph{A sum with a prescribed denominator.}
Assume \(a>0\). The following sign and sum calculations are
independent of (AtZero). At odd primes wild inertia acts trivially on
\(T_2 E\), since the mod-two stabilizer of a nonzero vector
and the kernel of reduction are pro-two. Odd additive primes
therefore have exponent two. Potentially multiplicative ones
become multiplicative under ramified quadratic twist. In the
potentially good case tame inertia has order two or four
(a cyclic two-group in \(\mathrm{SL}_2(\Q_2)\), where an
element of order eight would have trace \(\pm\sqrt2\)).
Order two becomes good. Order four stays additive even after
base extension of ramification index two.

Let \(g_x\) be the normalized form of the twist by \(D_x\).
It has the original signs at primes where the conductor exponent
stays positive and unchanged. Indeed an unramified quadratic
twist multiplies the local root number by
\(\chi_x(q)^{v_q(N)}\) \cite[Proposition 8(ii)]{Rohr}, trivial
here. At ramified order four the twist interchanges the two
inertia characters. For \(p\equiv-1\bmod4\) Frobenius exchanges
the lines and its square is unchanged, so the representation
is isomorphic. For \(p\equiv1\bmod4\) the unitary characters
are inverse and their root numbers multiply to the value of
either at \(-1\) by local duality \cite[\S1]{Rohr}, unchanged
by the twist. Here we use the weight-two identification of
local Atkin--Lehner signs with local root numbers.

For each drop from two to \(r=0,1\) replace the form \(g\) by
\[
                   g(z)+\epsilon_p\epsilon'_p p^{2-r}
                                  g(p^{2-r}z).
\]
Here \(\epsilon_p\) is the desired sign and \(\epsilon'_p\)
the sign before raising, \(1\) if \(r=0\). Indeed the Fricke
involution exchanges the two degeneracy pullbacks up to the
old Fricke sign by substitution, and the involutions away
from \(p\) commute with both pullbacks. Denote the resulting
form by \(F_x\). It has first coefficient one and all the
desired signs, including that of \(s\) when present.

At a raised prime every positive-power coefficient is even.
For \(r=1\) the two terms are odd, and for \(r=0\) the good
recurrence modulo two alternates \(1,0\) since rational
two-torsion gives \(a_p\) even. An additional unramified
quadratic twist multiplies the coefficient of \(p^i\) by
\(\chi(p)^i\), since for \(r=1\) it also changes
\(\epsilon'_p=-a_p\) by \(\chi(p)\).

Consequently for any dyadic integers \(b_p\equiv1\bmod2\),
even in an extension, we have coefficientwise
\[
           \sum_{x\in U}\Big(\prod b_p^{x_p}\Big) F_x
                            \in 2^h\mathcal O[[q]].              \tag{S}
\]
Indeed \(b^e=(1+b)/2+(-1)^e(1-b)/2\) for \(e=0,1\), so
it suffices to weight by characters. For a fixed index \(n\),
every odd additive prime dividing \(n\) must have dropped in
level or the coefficient vanishes. If there are \(k\) such
primes, this imposes \(k\) conditions \(x_p=1\), possibly
inconsistent. On the resulting affine space multiplicativity
and the preceding twist rule give a constant divisible by
\(2^k\) times a character, up to sign. Indeed the ratio of
two twists there is unramified at every prime of \(n\).
The character sum vanishes or contributes the size of that
space, of dimension at least \(h-k\).

Finally each \(F_x\) for \(x\ne0\) is orthogonal to \(F_0\).
Otherwise self-adjoint Hecke operators away from \(N\) would
give equal eigenvalues there, hence a rational isogeny to the
twist by the isogeny theorem. Over the real quadratic field
this gives a nonzero anti-invariant endomorphism. Every real
endomorphism acts by a real scalar preserving a period lattice,
hence by an integer, a contradiction.

\subsection{Putting the sum on the quotient}\label{torsionintegral}

Suppose \(a>0\) and \(t(H)=0\). This includes the remaining
cases of (AtZero). By (Des) and (H), for \(f\le1\) we need
\(h\) more powers of two in \(\deg\psi\). For \(f\ge2\) we
need only \(h-1\). This one unit of slack lets us divide a
map first and descend it afterwards.

\paragraph{Good or multiplicative at two.}
For \(f\le1\) descend \(2^{-h}\sum F_x\,dq/q\) to \(Y\).
We check that the resulting form belongs to the Néron cotangent
lattice of \(J_Y\), including at wild fixed points. We give
details following \cite[Lemma 6.2 and Proposition 6.3]{r2852}.

Over the completed strict unramified base the modular model
is smooth for \(f=0\). For \(f=1\) use the semistable model
before resolving the nodes, with two components interchanged
by \(w_2\), meeting at supersingular points
\cite[\S5.2, proofs of Lemmas 5.19--20]{r1724}.
The involutions extend by their moduli descriptions.
In each case \(H\) acts freely at the special cusp at infinity
and at its translates, since the odd involutions change the
prime-to-two cusp type. At \(w_2\infty\) when present the
same holds, and the same expansion works up to sign. Thus by
(S) the descended differential is integral at a smooth point
of every component of the quotient.

Here is the local justification that this test suffices. Over
the complete base \(B\) with uniformizer \(2\), take the
effective stabilizer of order \(n\). At a smooth point the
norm of a parameter has order \(n\) on the special fibre,
so generates the invariant ring over \(B\) by Weierstrass
preparation, the fixed-field degree and normality. At
\(xy=2^e\) first take a stabilizer preserving branches, of
order \(n\). The norms \(X,Y'\) equal \(x^n,y^n\) times
units by their divisors. They give a finite map to
\(XY'=2^{en}\), since the special closed fibre of the map
is finite. The degree is \(n\), as seen at the generic point
of one branch. There is one prime above it, uniformizer \(2\)
on both sides and residue degree \(n\) by the order of the
other parameter. Thus this normal ring is again the invariant
ring. If an involution \(\tau\) still exchanges branches,
\(X+\tau X\) has order one on each. It gives a finite free
map to a smooth disk of degree two by colength two modulo
\(2\) and Cohen--Macaulayness, hence gives the quotient.

So the quotient is normal with invertible relative dualizing
sheaf. The cusp tests exclude all vertical poles, and there
are no horizontal poles in characteristic zero. Resolving
thick nodes preserves dualizing sections, as \(dx/x=-dy/y\)
pulls back to logarithmic generators on the chain
(subdivide using \(x/2^i,2^{i+1}/x\)). On a regular
semistable model relative duality now identifies these
sections with the cotangent lattice, since the identity
component of the Néron model is the relative connected Picard
scheme by Raynaud.

Pull back by the polarization dual \(\psi_*^\vee:E\to J_Y\).
The result is
\[
                      \frac{\deg\psi}{2^h c_E}\,\omega_E .
\]
Indeed \(\psi_*\psi_*^\vee=[\deg\psi]\), and the other terms
vanish by orthogonality, which is preserved on descent since
pullback scales the pairing by \(|H|\). The dual extends to
Néron models and \(c_E\) is integral at two by the smooth
Tate chart. This proves \(v(\deg\psi)\ge h\).

\paragraph{Additive at two.}
Suppose \(f\ge2\). We may assume \(h\ge2\), hence \(a\ge2\).
First note two consequences of the lifting argument of
Section~\ref{liftmap}. For any elliptic curve \(A/\Q\) additive
at two let \(c_A\) be its least-degree Manin constant,
\(A_0\) its optimal curve and \(b=v(c_A)\). Independently of
the translations of the Atkin--Lehner group, we have
\[
 b=0\quad\text{if \(A\) is optimal or has an odd additive prime},
 \qquad v(m_A/c_A^2)\ge v(m_{A_0})-1.                            \tag{Man}
\]
Indeed lift through \([2^b]\) using the same logarithm.
Diamond translations lie in the identity components at bad
primes by Section~\ref{torsion}. Thus they vanish at an odd
additive prime, and in any case have image of order at most
two at two. Doubling the lift therefore descends, forcing
\(b\le1\) by minimality. For an optimal curve and \(b>0\)
monodromy would fill \(A[2^b]\) since the connected kernel
gives surjectivity on integral homology, impossible. Finally
\(b=1\) requires even isogeny degree from \(A_0\), since an
odd isogeny has unit differential multiplier at two. This
proves (Man).

Suppose some odd additive prime has inertia of order four.
Work over \(L=\Q(\sqrt{p^*}:p\in R)\), unramified at two.
That prime stays additive over \(L\), since the odd-prime
ramification indices divide two. Each \(F_x\) is realized by
a map to \(E_L\) taking infinity to zero, with differential
\[
                d_x\sqrt{D_x}\,F_x\,dq/q,\qquad
                   d_x\in\Q,\quad v(d_x)=0 .
\]
Indeed use the least map to the twist, the two degeneracy
pullbacks with their signs at each lowered prime, and the
twisting isomorphism. The factors \(p^{2-r}\) are already in
the pullbacks. The Manin constants are odd by (Man), and the
isomorphism contributes \(\sqrt{D_x}\) times a rational dyadic
unit by Galois conjugation and minimality over the unramified
dyadic base. Choose the roots multiplicatively and take \(\phi\)
for \(x=0\).

Weight the maps by integers \(n_x\) with \(n_0=1\) and
\(n_xd_x\equiv c_E\bmod 2^h\). The sum \(P\) has differential
divisible by \(2^h\) at infinity by (S), since
\((1+\sqrt{p^*})/2\) is integral. Even coefficients vanish.
Thus the logarithm lifts \(P\) through \([2^h]\) at all dyadic
places. At odd places use formal inversion on local minimal
models. For the unbounded denominators argument one can pass
to the Hilbert class field as in \cite[Lemma 2.2]{r2852}.
The ideal of minimal differentials becomes principal and
minimality persists under unramified extension. Scaling to its
generator and matching the remaining Weierstrass changes by
the Chinese remainder theorem gives a global minimal equation.
The lift on the curve with \(\mu_N\)-embedding is defined
over \(L\) by uniqueness at infinity. Its diamond translations
vanish at the surviving additive prime by the component argument.
We have obtained \(Q:X_0(N)_L\to E_L\) with \([2^h]Q=P\).

The differences under \(H\) are translations since all terms
have the same signs. For \(f=2\) these translations are killed
by two. For \(f\ge3\), \(Q s=-Q\), so twice each odd translation
vanishes, and write \(Qw=\epsilon(w)Q+T\).
For positive sign \(w^2=1\) gives \(2T=0\). For negative
sign \(Qsw=Q-T\), so \((sw)^4=1\) gives \(4T=0\).
Thus \(T\) has two-power order. It lies in the identity
component at the surviving
odd prime by (Cpt), hence is zero. Thus \([2]Q\) descends to
a map \(B:Y_L\to E_L\). Composing on Jacobians gives
\[
             [2^{h-1}]B_*\psi_*^\vee=[\deg\psi]
\]
by orthogonality as before. Acting on integral homology shows
\(2^{h-1}\mid\deg\psi\), as required.

\paragraph{When every odd additive prime can be removed.}
Twist by the product of \emph{all} their \(p^*\) to obtain
\(A\), with \(g\) primes now good and \(t\) now multiplicative,
\(g+t=a\ge2\). The norm calculation of Section~14.2 gives
\[
 v(m_E)\ \ge\ v(m_{A_0})-1+
 \sum_{\rm mult}v(p^2-1)+
 \sum_{\rm good}v\big((p-1)((p+1)^2-a_p^2)\big),                 \tag{N}
\]
summing only over the changed primes. Indeed substitute
\(X=p^{-2}\) in the same recurrence with \(p\) in place of
two and multiply by the index ratio \(p\) or \(p(p+1)\).
This gives the displayed factors up to powers of \(p\).
The period area ratio is a dyadic unit by unramified twisting
at two. Now apply (Man). Each summand is at least three, since
\(a_p\) is even in good reduction.

For \(f=2\) the sign kernel on \(A_0\) loses at most one
power to translations as above, giving \(v(m_{A_0})\ge m+t-1\).
Thus (N) gives at least \(m+2a-1\), enough by (Des).
For \(f\ge3\) write \(2^\ell\) for the size of its translation
image on the sign kernel. Then
\[
 v(m_{A_0})\ge m+t+2-\ell,\qquad \ell\le3.
\]
Indeed the odd translations together have order at most two
in the dyadic identity component, and the dyadic one has
order dividing four. We do not assume (AtZero) for \(A_0\).
If \(\ell\ge2\), four rational torsion points of two-power
order specialize injectively at each good \(p\). Hence
\(4\mid p+1-a_p\) and also \(4\mid p+1+a_p\). Each good
summand is then at least five. Subtracting the upper bound
\(m+2a+1\) in (Des) from (N) leaves at least \(g+2t-\ell\)
if \(\ell\le1\), and \(3g+2t-\ell\) otherwise. Both are
nonnegative since \(a\ge2\). This proves the bound under
(AtZero). The local norm factors in (N) apply also to a
single drop, before the use of (Man) or the count of primes.

\subsection{When the Fricke translation survives}\label{fricke}

It remains to prove Theorem~\ref{torsionall} for nonsquarefree
\(N\) when \(a\le1\) and \(t(w_N)=\phi(0)\ne O\). Thus
\(L(E,1)\ne0\) and \(\epsilon(w_N)=-1\), the latter also by
reversing the path from infinity to zero. Write \(u=u(E)\) and
\[
 B_0=a+m+j-1,\qquad
 \log_2|H|=B_0+\mathbf1_{f\ge2},\qquad u\le B_0+h
\]
by (H) and (Des). We have \(h=0\) when \(a=0\). When \(a=1\)
write \(p\) for the odd additive prime. Then \(h\le1\), and
\(h=1\) precisely when \(p\in R\) and
\begin{equation}\label{onesymbol}
 p\equiv1\bmod4,\qquad
 (p/q)=1\quad(q\text{ odd multiplicative}),\qquad
 p\equiv1\bmod8\quad\text{if }j>0 .
\end{equation}
Indeed the only possible nontrivial discriminant in \(U\)
is then \(p^*=p\). We keep \(E\) as target throughout.
Our first task is to recover the powers lost to \(t(H)\) in
(Tr). Only after that will we need the extra dimension \(h\).

\paragraph{Parity of the adjusted Selmer dimension.}
We will use parity only to pass from \(u\le1\) to \(u=0\).
By Dokchitser--Dokchitser \cite[Theorem 4.19]{DDpar} the
two-primary Selmer corank is even since \(L(E,1)\ne0\).
By Kummer theory this corank is the rank plus the corank of
the divisible part \(D\) of \(\Sha(E/\Q)[2^\infty]\).
The quotient by \(D\) is finite by cofiniteness. Its subgroup
killed by two has square order by Poonen--Stoll
\cite[\S1 and Theorem 8]{PSpar}, since the polarization comes
from the rational divisor \([O]\). Every such class lifts to
one killed by two, by subtracting a half in \(D\) of twice
any lift. Thus \(\dim_{\F_2}\Sha(E/\Q)[2]\) has the parity
of \(\dim_{\F_2}D[2]\), the corank of \(D\). Adding the rank
gives \(u\) by the Kummer sequence, so \(u\) is even.

\paragraph{Dyadic translations and the order-eight exception.}
Assume \(a=0\), so \(f\ge2\). For \(f=2\) all rational
two-torsion lies in the dyadic identity component by the cubic
norm in the proof of (Des). Thus \(|t(H)|\le2\) and (Tr)
gives \(m-1=B_0\).

For \(f\ge3\) the odd exact-divisor translations are killed
by two by commutation with \(s\). By (Cpt) they generate a
group \(C\subset E^0(\Q_2)\) of order at most two. Put
\(P=t(W_2)\). For positive sign \(2P=O\), and for negative
sign \(\phi sW_2=\phi-P\), so \(4P=O\) since
\((sW_2)^4=1\). The composition law gives
\(t(H)\subset C+\langle P\rangle\), even for noncommuting
words. Thus the loss in (Tr) is at most three powers.
For image of order at most two we obtain \(m+1=B_0\).
These bounds on the images use no Fricke hypothesis.

For larger images we can save a descent coordinate.
Complete the square in a global minimal equation, possible
integrally since \(a_1,a_3\) are even at additive two.
Move a chosen rational point of order two to \((0,0)\).
It is integral since at odd primes the formal kernel is pro-odd
and at two it is torsion-free. As in Section~\ref{split} we obtain
\begin{equation}\label{dyadicpair}
 E:y^2=x(x^2+Ax+B),\quad E':y^2=x(x^2-2Ax+D),\quad D=A^2-4B .
\end{equation}
The two Kummer maps use \(x\) modulo squares with values
\(B,D\) at the respective points \((0,0)\). If \(B\) or \(D\) is odd,
every Kummer value on that side has even valuation at two.
Indeed at negative valuation the cubic term dominates, and
at positive valuation the linear term dominates. Hence \(u\le m\).

If \(C\ne0\), choose its generator in \eqref{dyadicpair}.
It is nonsingular at two, so \(B\) is odd. This settles image
order four by (Tr). Order eight requires \(P\) of order four
and \(2P\notin C\). At every odd bad \(q\), \(2P\) lies in
the identity component by (Cpt). Its subgroup killed by two
has order at most two, by Tate uniformization over an unramified
splitting field. Thus the generator of \(C\) lies outside
that component at every such \(q\). Some odd prime-power
generator \(W_r\) gives this translation by the composition
law, yet (Cpt) puts it inside at every other odd bad prime.
Hence \(m\le1\), and parity finishes the case.

The loss of three powers occurs on \(X_0(24)\) itself.
The genus formula gives index 48, eight cusps, no elliptic
points and genus one. All proper divisor levels have genus
zero, so with its rational cusp this is an elliptic curve
of conductor 24. Its degree is one although \(m=1\).
The eight positive automorphisms act faithfully by rational
translations since they preserve the differential. In
particular the curve has rational two-torsion.

There remains \(C=0\) with \(P\) of order four. Choose \(2P\)
in \eqref{dyadicpair}. Duplication gives
\(B=b^2\), \(b=x(P)\), and \(A+2b=(y(P)/b)^2=c^2\ne0\).
Both \(b,c\) are integers since their squares are integral.
No odd prime divides \(B\), since \(2P\) would be singular
there, contrary to (Cpt). We may assume \(B,D\) even.
Then \(b,A,c\) are even and \(4\mid A\). If \(4\mid b\),
the substitution \(x=4X,\ y=8Y\) contradicts minimality.
Hence \(b=\pm2,\ B=4,\ A=4k\) with \(k\ge0\).
For \(k=0\) there is no odd bad prime, so \(u\le1\).
The case \(k=1\) is singular.

For \(k\ge2\) the quadratic factor on \(E'\) is positive
for negative \(x\), and \(D>0\). Thus only the \(E\) side
can carry the free real sign. But the class \(-1\) there
would require, for primitive \(r,s_0\) over \(\Z_2\),
\[
                w^2=-r^4+4kr^2s_0^2-4s_0^4
\]
by setting \(x=-(r/s_0)^2\). For odd \(r\) the right side
is \(3\bmod4\). Otherwise \(s_0\) is odd and division by
four gives the same contradiction. Neither exceptional
value \(1,B\) represents \(-1\). Thus the vector consisting
of the free sign alone is absent. The joint descent space
is proper in the coordinate space counted in (Des), so
\(u\le m\), exactly what (Tr) supplies.

\paragraph{Real fixed points with a marked \(p\)-line.}
Now \(a=1\). All prime-power generators outside \(p\) have
translations of odd order by (Cpt) at \(p\). Since \(t(s)=O\)
when present, the same holds for all words avoiding \(W_p\).
On \(H\) such translations vanish by two-power order. Thus
\(|t(H)|\le2\), with kernel exactly the subgroup avoiding
\(p\) if the image is nonzero. For \(f\ge2\), (Tr) already
gives \(v(m_E)\ge B_0\).

Suppose \(f\le1\) and \(t(H)\ne0\). Put \(J=\ker(t|_H)\),
of index two in \(H\). Multiplying \(w_N\) by a positive
element using \(p\) gives a negative involution \(w\)
avoiding \(p\). The induced map from \(X_0(N)/J\) to \(E\)
is equivariant for \(w\) and \(R\mapsto t(w)-R\).
The target involution has a rational fixed point since
\(t(w)\) has odd order.

We claim that \(w\) has no real fixed point on the quotient.
Otherwise lift one to a complex point. Some \(w_d\in wJ\)
fixes the lift and complex conjugation takes it to a translate
by some \(w_e\in J\). Here \(d>1\) is squarefree and
\(p\nmid de\). The lift cannot be a cusp since \(w_d\)
toggles the denominator at every prime of \(d\).
On the elliptic curve \(A\) of the lift the degree-\(d\)
isogeny followed by the identifying isomorphism gives an
endomorphism \(\alpha\) sending \(A[d]\) onto its own cyclic
kernel and preserving the line of order \(p\) in the cyclic
level subgroup. Cayley--Hamilton gives \(d\mid b=\tr\alpha\).
As \(d\) is squarefree, \(\alpha\) is nonscalar, so
\(|b|<2\sqrt d\). For \(d\ge5\) this gives \(b=0\).
For \(d=2,3\) the extra traces \(\pm d\) give discriminants
\(-4,-3\) respectively. In all cases \(p\nmid b^2-4d\).

The degree-\(e\) isogeny followed by its identification gives
\(\beta:A\to\overline A\) taking the marked line isomorphically
to its conjugate. As actual morphisms,
\[
                 \overline\alpha\,\beta=\beta([b]-\alpha).
\]
Indeed the conjugate of the complex scalar of \(\alpha\)
is \(b\) minus that scalar, and differentiation is injective
on homomorphisms in characteristic zero. This argument allows
any choices of the isomorphisms, including at elliptic points.
If \(\alpha\) acts by \(\lambda\) on the line, its conjugate
acts by the same integer modulo \(p\) on the conjugate line.
Thus \(2\lambda=b\) and \(\lambda^2-b\lambda+d=0\) modulo
\(p\), contradicting the discriminant test.

Pull back the rational fixed point of the target. Nonfixed
geometric points come in pairs and fixed ones in conjugate
pairs, preserving multiplicities. Thus \(m_E/|J|\) is even.
Together with (Tr) when \(t(H)=0\), this proves
\(v(m_E)\ge B_0=m+f\) for \(f\le1\).

\paragraph{The quadratic trace.}
Only \(u=B_0+1\) remains, forcing \eqref{onesymbol}.
First suppose the twist by \(p\) still has conductor exponent
two at \(p\). Put \(\chi=(\cdot/p)\) and \(K=\Q(\sqrt p)\),
with nonidentity automorphism \(\sigma\). Sum in the elliptic
group law over the nonzero squares modulo \(p\),
\begin{equation}\label{squaresum}
                   Q(z)=\sum_{\chi(b)=1}\phi(z+b/p).
\end{equation}
We obtain a map on \(X_0(N)_K\) taking infinity to zero, with
\begin{equation}\label{quadtrace}
                            Q+Q^\sigma=-\phi .
\end{equation}

Indeed write \(\tau_b z=z+b/p\). For
\(\gamma=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)
\in\Gamma_0(N)\) take \(b'\equiv bD/A\bmod p\). Then
\[
 \tau_b\gamma\tau_{b'}^{-1}
 =\begin{pmatrix}
 A+bC/p & B+(bD-Ab')/p-bb'C/p^2\\
 C & D-Cb'/p
 \end{pmatrix}\in\Gamma_0(N)
\]
since \(p^2\mid C\). The multiplier \(D/A\equiv D^2\bmod p\)
preserves squares. Individual summands extend over the cusps
on a common cover, for instance principal level \(Np^2\).
Their invariant sum thus descends as an algebraic map.
At infinity they substitute \(\zeta_p^b q\) into the rational
formal expansion of \(\phi\). The square subgroup preserves
the sum and a nonsquare exchanges it with the complementary
sum. This proves field descent and identifies the conjugate,
since the expansion at a rational smooth point determines the
map. Summing over all residues including zero gives a map
with zero differential since \(a_{pn}(E)=0\) for all \(n\).
It vanishes at infinity, proving \eqref{quadtrace}.

For \(p\nmid n\) the multiplier on the \(n\)-th differential
coefficient in \eqref{squaresum} is
\((-1+\chi(n)G)/2\), with \(G=\sum_b\chi(b)\zeta_p^b\).
The twist also has zero coefficients at multiples of \(p\).
Thus the differential is a linear combination of the two
newform differentials. Their signs agree by
Section~\ref{torsiontwists}. Indeed \eqref{onesymbol} controls
the unramified twists, the surviving inertia at \(p\) has
order four with \(\chi(-1)=1\), and \(s\) acts negatively
on both forms when present. For any involution \(g\in H\)
we obtain \(Qg=Q+U_g\) with \(U_g=Q(g\infty)\in E(K)[2]\).
By \eqref{quadtrace},
\begin{equation}\label{tracetrans}
                        -t(g)=U_g+U_g^\sigma .
\end{equation}

If \(g=w_d\) avoids a multiplicative prime, apply (Cpt)
to the two maps \(Q,Q^\sigma\) at the \emph{same} place
above it. Both terms belong to the same identity component,
whose subgroup killed by two has order at most two.
They are both zero or both nonzero, hence equal, even if
\(\sigma\) exchanges the places. Thus \(t(g)=0\). This
also works at additive two if two splits in \(K\), and for
\(g=sw_d\) avoiding two since \(Qs=-Q\).

Suppose \(t(H)\ne0\). Every positive element using \(p\)
has nonzero translation. In each of the following cases
we find an involution contradicting \eqref{tracetrans}.
\begin{itemize}
\item For \(f\le1\) the negative element avoiding \(p\)
gives a negative prime-power generator \(W_q\) outside \(p\).
Take \(g=w_N W_q\), avoiding the multiplicative prime \(q\).
\item For \(f\ge3\) take the positive one of \(W_p,sW_p\).
They are involutions since \(s\) commutes with \(W_p\),
and two splits by \eqref{onesymbol}.
\item For \(f=2,\ m>0\) choose an odd multiplicative \(q\).
If \(W_q\) is negative take \(w_N W_q\). Otherwise remove
\(q\) from a positive element using \(p\) by multiplying
by \(W_q\) if necessary.
\end{itemize}
For \(f=2,\ m=0\) parity already gives \(u=0\).
Thus we may take \(t(H)=0\). For \(f\ge2\) use (Tr).
For \(f\le1\) use the first part of Section~\ref{torsionintegral}
with \(h=1\). Indeed \(\phi\) factors through \(Y\), and
the half-sum of the forms is integral by (S) and descends
to the Néron cotangent lattice there. Orthogonality gives
\((m_E/(2|H|c_E))\omega_E\) on pullback. Hence
\(v(m_E)\ge B_0+1\). Only the factorization was needed.

\paragraph{Conductor-lowering twists and the integral order-four equation.}
Now \(F=E^{(p)}\) has exponent \(t=0,1\) at \(p\), with
\(m+t\) odd multiplicative primes, no odd additive ones and
the same exponent \(f\) at two. Write \(F_0\) for its optimal
curve and \(V(F)=v(m_F/c_F^2)\). The calculation giving (N),
before applying (Man), yields
\begin{equation}\label{singledrop}
 v(m_E)\ge V(E)=V(F)+G_p,\qquad
 G_p=\begin{cases}
 v\big((p-1)(p+1-a_p(F))(p+1+a_p(F))\big)&t=0,\\
 v(p^2-1)&t=1 .
 \end{cases}
\end{equation}
Here \(p\) is a positive fundamental discriminant, the twist
is unramified at two, and \(F\) still has rational two-torsion.
These are also the hypotheses of Tang \cite[Proposition 5.4]{r2852}.
In good reduction \(a_p(F)\) is even. By \eqref{onesymbol},
\(G_p\ge4-t\), improving to \(5-t\) for \(p\equiv1\bmod8\).

For \(f\ge2\), (Man) gives \(V(F)\ge v(m_{F_0})-1\).
The image bounds at the start of the dyadic argument give
\(v(m_{F_0})\ge m+t-1\) without any central value condition
on \(F_0\). Indeed the sign kernel has size at least
\(2^{m+t}\) for \(f=2\) and \(2^{m+t+2}\) for \(f\ge3\),
losing at most one and three powers respectively.
Thus \eqref{singledrop} gives at least \(m+2\) for \(f=2\)
and \(m+3\) for \(f\ge3\), sufficient in both cases.

For \(f\le1\) put \(n=m+f+t=\omega(N_F)\).
Theorem~\ref{squarefree} gives \(v(m_{F_0})\ge n-2\).
We need the differential multiplier to the actual twist \(F\).
As in Tang \cite[Lemma 1.2 and proof of Proposition 3.7]{r2852},
take the cyclic minimal isogeny \(F_0\to F\) with the two-primary
part first, in \(k\) steps of degree two. Each minimal differential
multiplier is \(1\) or \(2\) up to sign since the two dual
multipliers are integral with product two. In good ordinary
reduction there is only one possible connected kernel, and for
multiplicative reduction only the squaring Tate map is nonunit.
Good supersingular reduction is excluded as in
Section~\ref{torsion}. After a unit step its dual is therefore
the only nonunit direction and cyclicity forbids backtracking.
The nonunit steps form an initial segment of length \(b\).
The odd part has unit multiplier at two, as does the optimal
parametrization by Section~\ref{liftmap}. Thus
\begin{equation}\label{runloss}
                V(F)=v(m_{F_0})+k-2b\ge n-2-b .
\end{equation}

Apply the incoming-isogeny argument to the \emph{dual composite}
\(\nu:A\to F_0\) of those first \(b\) steps. Its differential
multiplier is a unit at every prime. Its whole cyclic kernel
of order \(2^b\) consists of rational points in every bad
identity component of \(A\), as in Tang \cite[Proposition 2.5]{r2852}.
Indeed formal inversion lifts the optimal map as in
Section~\ref{liftmap}. Its diamond translations fill the geometric
kernel since the optimal map surjects on integral homology,
and the diamond argument of (Cpt) puts them in those components.
Formal inversion also makes reduction of this kernel injective
at two. For \(f=1\) the special torus has odd order, forcing
\(b=0\). For \(f=0\) the group over \(\F_2\) has at most five
points, so \(b\le2\).

For \(b\le1\), \eqref{singledrop} and \eqref{runloss} give
\(v(m_E)\ge m+f+1\), as required. For \(b=2,\ t=0\) the
kernel injects at the good odd prime \(p\), so \(4\) divides
\(p+1-a_p(A)=p+1-a_p(F)\) and also \(p+1+a_p(F)\).
Thus \(G_p\ge6\), again sufficient.

Only \(f=0,\ b=2,\ t=1\) remains. A generator \(P\) of
\(\ker\nu\) has \emph{exact order four on the smooth reduction
at every prime}. At two we proved injectivity above. At odd
\(\ell\) the point belongs to the identity component even at
bad primes and the formal kernel is pro-\(\ell\).

On a global minimal model \(P\) is therefore integral everywhere.
Translate to \(P=(0,0)\), so \(a_6=0\) and \(-P=(0,-a_3)\).
Their reductions are distinct at every prime, hence \(a_3=\pm1\).
The shear of slope \(a_4/a_3\) is integral and makes the tangent
\(y=0\). In the resulting equation
\[
                 y^2+a_1xy+a_3y=x^3+a_2x^2
\]
the third tangent intersection \((-a_2,0)\) is \(2P=-2P\).
Negation gives \(a_3=a_1a_2\), so both factors are units.
Reversing \(y\) if necessary gives
\begin{equation}\label{integralfour}
 y^2+xy+dy=x^3+dx^2,\quad d=\pm1,\quad
             \Delta=1-16d,\quad c_4=17-16d .
\end{equation}
Compare the field-valued normal form in Barrios
\cite[Lemma 2.6 and Table 1]{BarTNF}. Here the unit calculation
keeps every change integral. The discriminants are squarefree,
so \(N_F=N_A\) is 15 or 17. Since \(t=1\), \(p\mid N_F\).
At level 15, \(p=3\) fails the sign condition in
\eqref{onesymbol}, and \(p=5\) fails \((5/3)=1\).
At level 17 we have \(p=17\), \(m=f=0\), so \(u\le1\)
and parity gives \(u=0\). This finishes Theorem~\ref{torsionall}.
\hfill\(\square\)

\section{How far the estimates go}\label{data}
The opening pair illustrates a real boundary. The first discriminant
is \(2^9\cdot71\), so Allen supplies \(s+1=2\). For \(92.\mathrm a1\)
there is one odd prime of odd depth and \(b=1\). The estimate
supplies \(s=1\), exactly the valuation of six. In particular one
cannot keep \(\omega(N)-1\) without some restriction on reduction.

\subsection{Two degrees from one Hecke operator}\label{examples}

Here are checks on the two opening curves independent of the large
tables. They use neither the bound of this paper nor Allen's theorem.

\paragraph{The Selmer dimensions.}
The discriminants in the order of the introduction are
\(2^9\cdot71\) and \(-2^4\cdot23\). At each odd bad prime reduction
is multiplicative of depth one. At two the first curve is split
multiplicative. For the second, translate the singular point by
\(x=X+1,\ y=Y+1\), giving
\(Y^2+2Y=X^3+3X^2+2X\). Here \(a_6=0,\ b_8=8,\ b_6=4\), so
Tate's algorithm gives type IV and conductor exponent two.
Both curves have points of infinite order, respectively
\((-3,5)\) and \((0,1)\). Indeed their point counts at 3 and 5
are \(7,10\) and \(7,8\), which exclude all rational torsion
by prime-to-characteristic reduction.

For the upper bounds use the square-norm description in
Section~\ref{good}. Let \(K\) be the field of a root \(r\)
of the monic two-division cubic, with coordinate \(z=4x\)
on the first curve and \(z=x\) on the second. The cubics are
\[
 z^3-3z^2-184z+976,\qquad z^3-z+1.
\]
At every odd prime the Kummer class \(z-r\) has even valuations.
Indeed a denominator of \(z\) has even valuation. Otherwise
only primes at a root reducing to \(z\) can occur. There is at
most one such prime and it has residue degree one, also at the
bad prime where the cubic discriminant has valuation one. The
norm is a square. We can avoid the exceptional points of the
coordinate formula by local continuity.

At two the second cubic is irreducible modulo two, so the norm
again forces even valuation. For the first curve the local algebra
is a line and a ramified quadratic field, by the simple root
modulo two and the discriminant. The rational coordinate is a
square since it pairs with the unique rational two-torsion point,
the toric point at split multiplicative reduction. The norm
now forces even valuation in the quadratic field too.

Both class numbers are one. For the second field the discriminant
is \(-23\) and the Minkowski bound is less than two. For the first
write
\[
 t^3-t^2-6t-2=0,\qquad r=5t^2-8t-18.
\]
Substitution gives the stated cubic. The polynomial for \(t\)
is irreducible modulo three, of discriminant \(568=8\cdot71\).
The order is maximal by Dedekind's test at two, where zero is
the only repeated root and the constant term is \(-2\).
The Minkowski bound is less than six. The primes above two
are generated by \(t,t+1\), three is inert, and the sole prime
of norm five is generated by \((t-2)/t\).

The Selmer classes thus come from units of square norm modulo
squares. The dimensions of these spaces are two and one by
the unit theorem, since \(-1\) has negative norm. In the first
field there is one more test. At the smallest root \(r\) a
Kummer coordinate must be positive, since a real point lies
on or to the right of that root. But \(1+2/t=t^2-t-5\) is a
unit of norm one and is negative there. Indeed the conjugate
\(-1/2<t<0\) gives the unique negative \(r\). Thus in each case
the Selmer dimension and rank are exactly one.

\paragraph{Why both targets are optimal.}
We can exclude all prime-degree rational isogenies directly.
Two is excluded already. Suppose there is a stable line at an
odd prime \(\ell\). For the semistable curve of level 142 both
diagonal characters are unramified outside \(\ell\), by the
Tate curve at multiplicative primes. At \(\ell\) one of the
two is unramified, again by the Tate curve if multiplicative.
At good reduction this follows as soon as some \(\ell\)-torsion
survives reduction, since inertia acts trivially on the reduction.

For the remaining possibility use the formal-group argument of
Serre \cite[Proposition 12]{Ser}. If all the torsion of order
\(\ell\) is formal, the first unit coefficient of \([\ell](t)\)
has degree \(\ell^2\) by Weierstrass preparation, counting the
\(\ell^2\) distinct roots including zero. The series is nonzero
on reduction because multiplication on the special fibre is
nonconstant. Its linear coefficient is \(\ell\). Thus every
nonzero torsion parameter has valuation \(1/(\ell^2-1)\) by the
Newton polygon, impossible for a point of the stable line, whose
field has degree at most \(\ell-1\).
Consequently one diagonal character is unramified at every finite
place and hence trivial. This would give eigenvalue one at each
good prime different from \(\ell\), excluded by the counts at
3 and 5 above.

At level 92 put \(\pi^3=2\) and substitute
\(X=\pi^2 u,\ Y=X+2v\) in the translated equation. This gives
\[
               v^2+\pi^2uv+v=u^3+\pi u^2 ,
\]
a good model. Over the maximal unramified extension, inertia
acts on the special fibre through the order-three automorphism
scaling \(u\) by a primitive cube root of unity and fixing \(v\).
It fixes just three geometric points, including infinity.
Frobenius inverts this automorphism, so a stable line has
trivial inertia character. Prime-to-two torsion reduces
injectively, forcing \(\ell=3\). But at 5 the Frobenius
discriminant \((-2)^2-20=-16\) is nonsquare modulo three.

Both targets are optimal by the cyclic-kernel argument of
Section~\ref{assembly}. For the valuations at two alone this
last odd-prime check could be omitted.

\paragraph{The integral projector.}
Put \(H=H_1(X_0(N)(\mathbf C),\Z)\). The projector onto the
elliptic plane in \(H_{\Q}\) has exact denominator \(m_E\).
Indeed the optimal quotient induces a surjection \(p\) on integral
homology by connectedness of the kernel. Its adjoint \(i\) is a
primitive injection by unimodularity. Pullback and norm give
\(p i=m_E\) on elliptic homology. Thus the orthogonal projector
is \(i p/m_E\). Its numerator takes a primitive value, so no
factor of the denominator cancels.

Here \(a_3=-3\) for both curves. Write \(T=T_3\) on \(H\).
Use the following polynomials, respectively,
\[
\begin{aligned}
 h_{142}&=X(X-3)(X-1)(X+1)(X^3-X^2-4X+3)(X^3+X^2-8X-3),\\
 h_{92}&=X(X-1)(X^2-5).
\end{aligned}
\]
Put \(B=h_N(T)\), \(D=h_N(-3)\). Integer matrix calculation gives
\[
     (T+3)B=0,\qquad B^2=DB,\qquad \tr B=2D.
\]
Thus \(B/D\) projects onto exactly the elliptic plane, since
it fixes that plane and has rank two. It is self-adjoint by
the prime-to-level Hecke correspondence. The triples
\((\operatorname{rank}H,D,\gcd_{i,j} B_{ij})\) are
\[
                    (34,-9072,252),\qquad (20,48,8).
\]
The denominators are \(9072/252=36\) and \(48/8=6\).

Here are instructions to reproduce these small integer calculations.
Use the Farey triangulation. Directed edges are indexed by bottom
rows \((c,d)\) in \(\mathbf P^1(\Z/N)\), since a matrix \(g\)
carries \(0\to\infty\) to its edge and left cosets are determined
by that row. The three permutations
\[
              (d,-c),\qquad(d,-c-d),\qquad(c,c+d)
\]
reverse an edge, cycle a face and preserve the terminal cusp,
respectively. The first two have cycles of lengths two and three
at both levels. This gives the cellular chains of the compact
surface by filling the cusps. Use a spanning tree on the cusps
and then a spanning tree of the dual graph avoiding the first
tree. Each remaining edge closes along the first tree. These
cycles give an integral basis modulo the face boundaries. Indeed
the non-tree edges freely parametrize cycles, and the incidence
matrix of the dual tree, omitting one face, has determinant
\(\pm1\). The sum of the oriented face boundaries is zero.

Apply \(T\) to each edge by summing the paths obtained on both
endpoints by \(z\mapsto3z\) and \(z\mapsto(z+b)/3\) for
\(b=0,1,2\), the four representatives of the Hecke correspondence.
Replace each path by the difference of the continued-fraction
paths from infinity to its two endpoints. Consecutive convergents
have determinant \(\pm1\), so their edges are in the list. The
change is a boundary by the triangulation in the upper half plane.
The supplementary integer calculation checks the images of every
face boundary as well as the three matrix identities.

\subsection{The population and the boundary of Allen's hypotheses}

We use all curves in Cremona's first three blocks \cite{data},
checking keys and repeated equations. For 725 curves we compare
conductor, label, minimal coefficients, rank, torsion order and
degree directly with the LMFDB. The 39 in \texttt{examples.csv}
cover the family and wild tables, each occupied wild image,
\(s\) above rank and eight fixed labels. Selection favours positive
rank, then smaller excess, conductor and label. Three also occur
among the 456 extrapolation failures. Nine twist pairs add 18
curves and the 120 numerical differences add 119. The examples
in Section~\ref{compact} add nine, Lemma~\ref{fields} one and the
split quaternionic test 20. The 58 split-prime examples and
eight nonsquarefree rational two-torsion examples are all new.

For each curve in the full range we recompute conductor and
torsion in PARI/GP. For every odd torsion order we perform a
two-descent. If \(\mathtt{ellrank}\) returns \((r_1,r_2,z,L)\),
then \(s=r_2+z\) in this case \cite{pari}. We check
\(r_1\le\operatorname{rank}\le r_2\). On 1,500 curves the Selmer
dimension exceeds the recorded rank.

In the first table let \(B\) be the rank in the first row, Allen's
exponent in the second, and \(s\) elsewhere. The three rows between
Allen and cyclic cubic consist of \(S_3\) curves outside Allen's
hypotheses. The columns count curves, positive ranks, the minimum
of \(v(m)-B\), equality with \(B\), equality with the refined bound
of Theorem~\ref{main} (rank in the first row), and failures of the
unrestricted extrapolation \(v(m)\ge s+\omega(N)-1\).
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrrl}\toprule
Family & Total & \(r>0\)& Min & Eq. & Refined & Fail & Example\\\midrule
Rational two-torsion & 100648 & 53256 & 0 & 106 & 106 & -- & \curve{65}{a}{1} \\
Allen & 15672 & 8259 & 0 & 3926 & 3926 & 0 & \curve{142}{a}{1} \\
Good at two & 23989 & 15328 & 0 & 319 & 2740 & 0 & \curve{37}{a}{1} \\
Other multiplicative at two & 24450 & 15986 & 1 & 0 & 0 & 0 & \curve{58}{a}{1} \\
Additive at two & 34229 & 20164 & 0 & 58 & 410 & 441 & \curve{92}{a}{1} \\
Cyclic cubic & 542 & 324 & 0 & 7 & 21 & 15 & \curve{196}{a}{1} \\

\bottomrule\end{tabular}
\end{center}
All 199,530 pass the rank test, with equality 487 times. All
98,882 with transitive image pass the refined bound, with equality
7,097 times. On Allen's 15,672 curves we recover his exponent,
with 3,926 equalities. On 200 of these curves \(s\) exceeds the
rank, and 42 of those attain Allen's exponent.
Of the 83,210 transitive curves outside Allen's hypotheses,
72,608 have a predicted exponent strictly greater than \(s\),
attained on 2,787 of them.

All 456 failures of the extrapolation have \(v_2(N)=2\),
defect three and a shortfall of exactly one. None satisfies
Allen's hypotheses. To see the role of the Selmer group, group
them by global image, rank \(r\) and dimension \(s\). The columns
\(U,C_3\) count unramified quadratic and cyclic cubic local images
at two. The equality column refers to Theorem~\ref{main}. The
final columns give the modular degree and its valuation for the
first example in each row, ordered by conductor and label.
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrrrrrrlrr}\toprule
Image & \(r\) & \(s\) & Total & \(U\) & \(C_3\) & Eq. & Example & \(m\) & \(v\)\\\midrule
\(S_3\) & 0 & 2 & 28 & 18 & 10 & 23 & \curve{4396}{c}{1} & 2328 & 3 \\
\(S_3\) & 1 & 1 & 288 & 161 & 127 & 288 & \curve{92}{a}{1} & 6 & 1 \\
\(S_3\) & 2 & 2 & 124 & 69 & 55 & 98 & \curve{916}{a}{1} & 132 & 2 \\
\(S_3\) & 3 & 3 & 1 & 1 & 0 & 1 & \curve{26284}{a}{1} & 5256 & 3 \\
\(C_3\) & 1 & 1 & 15 & 0 & 15 & 15 & \curve{196}{a}{1} & 18 & 1 \\

\bottomrule\end{tabular}
\end{center}
For 428 curves, even replacing \(s\) by the rank would leave the
extrapolation false. Every rank-one example in this table
attains the refined bound. The other 28 have rank zero and
\(s=2\). For instance \curve{4396}{c}{1} has \(b=2\) and
\(m=2328\), giving \(v(m)=3=s+b-1\). The rank bound alone
asks nothing of this curve. For a positive-rank example with
\(s>r\), outside this table, take \curve{26743}{b}{1}.
Here \(r=1,\ s=3,\ b=2\) and
\(m=13584=2^4\cdot849\), again attaining the refined bound.

For the next table restrict to global \(S_3\). Group by \(e,n\)
and then by the local image on two-torsion. Write \(U,R\) for the
two quadratic possibilities, as in Section~\ref{types}.
The last six columns concern \(U\cup R\) alone. They give the
count with odd discriminant valuation, the positive-rank count, the minimum of \(v(m)-s\), and an example
with its \(s\) and \(v(m)\).
\begin{center}\small\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{rrrrrrrrrrlrr}\toprule
\(e\)&\(n\)&1&\(U\)&\(R\)&\(C_3\)&\(S_3\)&Odd&\(r>0\)&Min&Example&\(s\)&\(v\)\\\midrule
24 & 3 & 138 & 1214 & 2255 & 1018 & 1527 & 1524 & 1923 & 2 & \curve{472}{a}{1} & 1 & 3 \\
24 & 4 & 42 & 500 & 1038 & 532 & 726 & 695 & 996 & 3 & \curve{208}{b}{1} & 1 & 4 \\
24 & 6 & 6 & 122 & 394 & 222 & 344 & 288 & 326 & 5 & \curve{3776}{b}{1} & 2 & 7 \\
8 & 5 & 16 & 200 & 1324 & 0 & 968 & 868 & 947 & 3 & \curve{416}{a}{1} & 1 & 4 \\
8 & 6 & 8 & 68 & 576 & 0 & 488 & 402 & 396 & 5 & \curve{832}{b}{1} & 1 & 6 \\
24 & 7 & 0 & 0 & 672 & 0 & 0 & 436 & 418 & 4 & \curve{1664}{a}{1} & 2 & 6 \\
4 & 8 & 0 & 0 & 164 & 0 & 0 & 164 & 110 & 4 & \curve{3328}{c}{1} & 2 & 6 \\
8 & 8 & 0 & 0 & 148 & 0 & 0 & 148 & 92 & 5 & \curve{3328}{a}{1} & 2 & 7 \\

\bottomrule\end{tabular}
\end{center}

For the 3796 global \(S_3\) curves with \(e=8\), here are the square classes
of the ramified self-twist. Use (Tw) with arguments \(12d,-c_4\)
in place of \(d,4A\), removing their common power of two.
Only the odd part of \(\Delta\) modulo eight is needed for
the unit of \(d\), since cubing fixes each odd residue.
\begin{center}\small
\begin{tabular}{rrrr}\toprule
\(n\)&\(-1\)&\(-5\)&Total\\\midrule
5 & 1246 & 1262 & 2508 \\
6 & 562 & 578 & 1140 \\
8 & 148 & 0 & 148 \\

\bottomrule\end{tabular}
\end{center}
We can test the choice of coordinates in Section~\ref{quat}
on all 24 curves in the split column with \(e=8,\ n=5,6\).
The checker independently recovers \(z\) from the two-division
cubic. The class \(-5\) already rules out a scalar
direction on twelve curves. For the other twelve, (Q3) leaves
just one candidate line. The table gives its possible generator
\((v(B),v(C),v(F))\), normalized by \(v(C)=1\). A dash excludes
such a line. The pair \(b_F,c_F\) is sorted. In each row we give
the example of least degree, breaking ties by label.
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{rrccrlrrr}\toprule
\(n\)&\(z\)&\((b_F,c_F)\)&Candidate&Total&Example&\(s\)&\(m\)&\(v(m)\)\\\midrule
5 & 3 & \((0,1)\) & -- & 8 & \curve{16096}{d}{1} & 1 & 576 & 6 \\
5 & 7 & \((0,0)\) & \((0,1,0)\) & 2 & \curve{13792}{c}{1} & 1 & 768 & 8 \\
5 & 7 & \((1,1)\) & \((0,1,1)\) & 6 & \curve{16096}{c}{1} & 2 & 768 & 8 \\
6 & 3 & \((0,1)\) & -- & 4 & \curve{27584}{e}{1} & 2 & 3840 & 8 \\
6 & 7 & \((0,0)\) & \((0,1,0)\) & 2 & \curve{27584}{j}{1} & 2 & 3072 & 10 \\
6 & 7 & \((1,1)\) & \((0,1,1)\) & 2 & \curve{27584}{a}{1} & 3 & 12032 & 8 \\

\bottomrule\end{tabular}
\end{center}
For this test take the monic two-division cubic \(f\) on
\(4x_E\). Each of three distinct residues \(a\bmod 1024\)
satisfies \(2^{10+j}\mid f(a)\) with \(j=v_2(f'(a))\le7\).
Hensel's lemma certifies a root in each disk and determines
the odd part of its derivative modulo eight. At the close pair
the valuations are odd. An odd part of 3 or 5 gives value 1 on
\(F\) by the Hilbert symbol with 2. As a check on (Cup),
for all 64 pairs of representatives \(a,b\) of valuation zero
or one we test
\[
           ax^2+by^2=z^2\pmod{32}
\]
with some coordinate odd. This is equivalent to solubility over
\(\Q_2\) with a nonzero vector. Scale to a primitive vector in
one direction and use Hensel in the other, since some partial
derivative has valuation at most two. Enumerating the nonzero
binary characters \(v\) with \(v(B)=0\) orthogonal to the two
close classes gives exactly the candidates shown. The equations
are binary linear, so extension to \(k\) preserves the dimension.
The test gives no assertion that a candidate lifts.

\paragraph{The squarefree case with rational two-torsion.}
For all 29,338 curves in this case we also compute
\(u=r_2+z\), subtracting the rational two-torsion dimension
from \(s\). All satisfy Theorem~\ref{squarefree}. The columns
count curves, those with \(u>r\), those with \(u>r\) and
\(u=\omega(N)-1\), and equalities in the degree bound
\(\max\{\omega(N)-2,u\}\). The example is the first curve
in the third count, ordered by conductor and label.
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrrrrrlrr}\toprule
\(N\)&\(r\)&Total&\(u>r\)&Extreme&Eq.&Example&\(u\)&\(v(m)\)\\\midrule
Odd & 0 & 4144 & 466 & 167 & 23 & \curve{195}{a}{1} & 2 & 7 \\
Odd & \(>0\) & 4692 & 17 & 14 & 25 & \curve{4305}{h}{1} & 3 & 13 \\
Even & 0 & 9586 & 1390 & 248 & 43 & \curve{66}{b}{1} & 2 & 4 \\
Even & \(>0\) & 10916 & 141 & 55 & 0 & \curve{1610}{g}{1} & 3 & 10 \\

\bottomrule\end{tabular}
\end{center}
For \(u=\omega(N)-1\) we check (Sq) on all 1,602 choices of
a nonzero rational point of order two. On the minimal equation
the point is formal at two if its abscissa has negative valuation.
At an odd bad prime the point is outside the identity component
if it reduces to the node. We also check the determinant sign
on all 96 pairs of matrices modulo four with the first squaring
to \(-I\) and the second invertible and anticommuting.

\paragraph{The other 71,310 curves with rational two-torsion.}
Here \(f=v(N)\) and \(a\) counts odd additive primes.
For a check using only the conductor, enlarge \(R\) in (Des)
to all odd additive primes. This can only increase \(h\).
Write \(h^+\) and \(D^+\) for the resulting dimension and
upper bound. All descents give \(u\le D^+\). The last two
counts give equalities in this test and in \(u\le v(m_E)\).
The example minimizes \(v(m_E)-u\) among curves with \(u>r\),
breaking ties by conductor and label.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccrrrrrlrr}\toprule
\(f\)&\(a\)&Total&\(u>r\)&\(h^+>0\)&\(u=D^+\)&\(u=v\)&Example&\(u\)&\(v\)\\\midrule
0 & \(<2\) & 7020 & 430 & 376 & 661 & 2 & \curve{1525}{c}{2} & 2 & 4 \\
0 & \(\ge2\) & 1652 & 96 & 642 & 57 & 0 & \curve{1521}{e}{3} & 2 & 7 \\
1 & \(<2\) & 15540 & 1008 & 76 & 197 & 0 & \curve{3050}{c}{2} & 2 & 7 \\
1 & \(\ge2\) & 2568 & 178 & 270 & 12 & 0 & \curve{2178}{c}{1} & 2 & 8 \\
2 & \(<2\) & 4694 & 159 & 140 & 731 & 21 & \curve{13340}{b}{2} & 2 & 5 \\
2 & \(\ge2\) & 464 & 12 & 258 & 14 & 0 & \curve{6084}{n}{2} & 2 & 8 \\
\(\ge3\) & \(<2\) & 37186 & 2063 & 110 & 85 & 2 & \curve{2944}{d}{2} & 2 & 5 \\
\(\ge3\) & \(\ge2\) & 2186 & 73 & 168 & 0 & 0 & \curve{8712}{d}{1} & 2 & 10 \\

\bottomrule\end{tabular}
\end{center}
All 71,310 pass the test \(u\le v(m_E)\), including the 30,288
of recorded rank zero with \(a<2\). Rank zero alone does not
identify the curves of Section~\ref{fricke}. We did not test
central vanishing or cusp translations. Together the three
populations give the comparison in Corollary~\ref{rank} on
all 199,530 curves. There are 490 equalities, comprising 384
with transitive image, 81 with rational two-torsion at squarefree
level and 25 with rational two-torsion at nonsquarefree level.
In the 22,810 models with \(f\ge3,\ a=0\),
the stronger test \(v(m_E)\ge m\), with \(m\) the number of
odd multiplicative primes, fails just for \(\curve{24}{a}{4}\).
The genus calculation in Section~\ref{fricke} explains this loss
independently of the table.

\paragraph{When both fixed lines matter.}
Among the transitive curves, 2,815 have \(8\mid N\) with all
odd prime divisors \(1\bmod4\), outside CNS Theorem 6.12(c).
Take the first odd good \(q\) with \(a_q\) odd. Point counts
and the absence of a root of the two-division cubic agree
throughout, with \(q\le31\). There are 2,387 inert and 428 split
choices in \(\Q(i)\). In 58 cases \(-\Delta_E\) is a square.
Then a three-cycle fixes \(i\), so every possible choice is
split. Of these 58 curves, 24 have defect eight or 24, so they
reach Section~\ref{diff} without a change of level. For instance
\(\curve{5408}{d}{1}\) has equation \(y^2=x^3+x^2-225x+1327\),
discriminant \(-10816^2\), \(a_3=-2\) and \(a_5=1\).
At level \(5408=2^5\cdot13^2\) choose a supersingular point
with \(\iota\) by taking an eigenline modulo \(13^2\) and the
unique cyclic subgroup of order 32. The two fixed branches of
\(T_5\) there come from \(1\pm2\iota\).

\paragraph{Testing the twist gain.}
For each of the 10,494 curves of Corollary~\ref{gain} we find
the unique twist by \(-4,8,-8\) with conductor exponent at most
two and locate its minimal model in the same data. The next
table gives the range of \(G-\kappa\) and counts equalities in
the stronger bound. The last columns give one equality in each
row, with \(s=s(E)\) and \(v=v(m_E)\). There are 1,108 equalities,
including 31 with \(s>r\). Since the gain is positive, these are
all new. Using the strongest estimate in each case therefore gives
\(7,097+1,108=8,205\) equalities among the 98,882 transitive curves.

\begin{center}\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{lrrrrrllrr}\toprule
Base & \(h\) & Curves & Min & Max & Equal & \(E\) & \(F\) & \(s\) & \(v\)\\\midrule
Ordinary & 2 & 339 & 5 & 5 & 7 & \curve{2224}{a}{1} & \curve{139}{a}{1} & 2 & 7 \\
Ordinary & 3 & 98 & 7 & 8 & 5 & \curve{7744}{c}{1} & \curve{121}{c}{1} & 2 & 10 \\
Supersingular & 2 & 951 & 3 & 3 & 220 & \curve{21200}{f}{1} & \curve{1325}{c}{1} & 2 & 6 \\
Supersingular & 3 & 464 & 3 & 3 & 115 & \curve{12608}{d}{1} & \curve{197}{a}{1} & 2 & 5 \\
Multiplicative & 2 & 4080 & 3 & 3 & 308 & \curve{2384}{a}{1} & \curve{298}{a}{1} & 2 & 5 \\
Multiplicative & 3 & 1606 & 6 & 6 & 224 & \curve{6848}{b}{1} & \curve{214}{a}{1} & 2 & 8 \\
Cubic & 2 & 2084 & 1 & 2 & 144 & \curve{11152}{a}{1} & \curve{2788}{c}{1} & 2 & 5 \\
Cubic & 3 & 872 & 4 & 5 & 85 & \curve{3776}{g}{1} & \curve{236}{b}{1} & 2 & 6 \\

\bottomrule\end{tabular}
\end{center}
We check each match directly. With \(u=\operatorname{sgn}(D)2^A\),
verify \(A\equiv h\bmod2\) and
\[
  (c_4,c_6,\Delta)_E=(u^2 c_4(F),u^3 c_6(F),u^6\Delta_F).
\]
Thus \(u/D\) is a square. We recover \(a_2(F)\) by counting
points on the reduced equation, including at bad reduction.

We can check the transfer independently of the Selmer count.
Write \(P\) for the squared norm ratio in Section~\ref{assembly}
times \(2^A\). Then \(P m_F/m_E=(c_F/c_E)^2\) should be an odd
rational square. We find 1 in 10,451 pairs, 9 in 40 and 25 in
three. For instance \(\curve{176}{b}{3}\) twists to
\(\curve{11}{a}{3}\). The equations in this order are
\[
             y^2=x^3+x^2-5x-13,\qquad y^2+y=x^3-x^2 .
\]
They differ by the twist by \(-1\), as one sees by completing
the square and changing the abscissa. Here \(h=2\), \(A=2\)
and \(a_2(F)=-2\), so \(P=40\). The recorded degrees are
\(m_E=8\) and \(m_F=5\). Replacing the quotients by the degrees
in the norm identity would miss a factor of 25.

We can check the difference of valuations directly. At level
176 one Hecke operator leaves too large an eigenspace. Since
\(a_3=a_5=1\), repeat the integral calculation of
Section~\ref{examples} with
\[
\begin{aligned}
 h(X)&=(X+1)(X^2-9)(X^2-X-4)(X^2+X-4),\\
 j(X)&=X^3-11X-6,\qquad B=h(T_3)j(T_5),\qquad D=h(1)j(1).
\end{aligned}
\]
For \(T_5\) use the six representatives obtained by replacing
3 by 5. On homology of rank 38 we get \(T_3B=T_5B=B\),
\(B^2=DB,\ \tr B=2D,\ D=2048\) and content 256.
The optimal degree is eight. At level 11 the whole homology
has rank two, giving optimal degree one. Both curves have odd
point count at 3, hence no rational two-torsion. The isogenies
from the optimal targets have odd degree by minimality, so the
difference really is \(3=v(40)\), independently of the records.

\paragraph{Reproducing the classification.} At odd multiplicative \(p\),
write \(d=v_p(\Delta)\). For even \(d\) the largest \(a\) giving
scalar Frobenius with the required sign and trivial inertia modulo
\(2^a\) is the largest with \(2^a\mid d,\ 2^a\mid p-1\) and
\[
           (\Delta/p^d)c_4^{-3}\in(\F_p^\times)^{2^a}
           \quad\text{after reduction}.
\]
Indeed the Tate parameter is \(1/j+O(1/j^2)\), and principal
units are uniquely two-divisible. If \(a=0\) the prime is in \(Q\).
Test splitness there by the local coefficient. We repeat the
odd count with integer power tests in the residue field and
test splitness by the square class of \(-c_6\), obtained from
the tangent cone at the node. At multiplicative two, \(a_1\)
is odd, the node has abscissa \(a_3\bmod 2\), and the tangent
splits precisely when \(a_2+a_3\) is even. These \(a_i\) are
Weierstrass coefficients.

For transitive image the discriminant distinguishes the global
groups. At two we count roots of the two-division cubic over
\(\Q_2\) and use the square class of its discriminant to separate
the two quadratic cases or the two transitive cases. We repeat
the root test in integer arithmetic. For \(X=4x\) the monic
cubic is \(X^3+b_2X^2+8b_4X+16b_6\), with the usual Weierstrass
invariants. For each binary root \(a\), accept a simple root by
Hensel's lemma. For a multiple root, discard the disk if the
value is two modulo four. Otherwise substitute \(X=a+2Y\)
and divide out the common power of two. Each continuing step
removes at least two powers of two, whereas the derivative
acquires only one from substitution. An infinite branch would
therefore give a common zero of the original cubic and its
derivative, contradicting nonsingularity. One root and the discriminant square class suffice.

Take the
minimum conductor exponent over the four local twists up to
unramified twist. The type table determines the wild defect
except at eight. There factor the three-division quartic.
Its roots label the four lines in \(E[3]\). Inertia acts through
its projective image since reduction on finite two-groups is
faithful modulo three. A cyclic order-four inertia generator
has square \(-1\), hence no eigenline over \(\F_3\). Its projective
orbit size is two. For quaternionic inertia all three projective
involutions act freely and the orbit size is four. Thus twice the
ramification index at two of a quartic root field gives the defect.

The supplement includes input hashes, code and tables. Its 629
records replay the local tests, descents, second table, nine
pairs and degree differences. Batches of 24 and 58 cover split
quaternionic points and the cases forcing both fixed lines.
The twist counts and completeness require the full population.

PARI's numerical \texttt{ellmoddegree} gives \(q=m/c^2\).
In the full run \(m/q=1\) on 199,410 curves. The remaining
120 ratios are 4, 9, 16 and 25 with counts 91, 26, 2 and 1.
Among transitive curves the ratio is 9 on 24 curves, including
nine in Allen's family, and 25 on \(11.\mathrm a3\) alone.
Thus \(v(q)=v(m)\) throughout the transitive sample. On all
10,494 pairs \(q_E/q_F=P\). These diagnostics do not certify
degrees or supply any premise of the proof.

\paragraph{Scope of formal checking.}
Lean checks auxiliary algebra under stated hypotheses. This
includes the maximal minor bound, final counts, kernels in (P)
and (K), identities in (Tw), length equations over the integers
and matrix and series calculations in (Q3)--(Q7). In Section~\ref{finite}
it checks the determinant pairing, denominator cancellation
in (Act), the kernel bound given two generators modulo \(X\),
the line tests, the inequalities from (C), the inner derivation
test, (Min) and inversion given (Edge). It also checks the
fixed-scheme and projector identities and the implication
from (Line) to invariance when the roots differ by a unit,
including the vanishing of the lower entry in (Arrows).
The geometry, modularity inputs and passage from deformation
rings to modular degree remain written arguments.

\appendix
\section{The multiplicity comparison at five and seven}\label{oddcycles}

We prove the part of Breuil--M\'ezard needed in Section~\ref{cycles}.
Keep the actual framed residue at two, determinant \(\chi\)
and weights \(0,1\). For the odd exponents \(n=5,7\) and the
residues used there, let \(D(n)\) denote the whole inertial ring,
including both signs. Then as cycles in the same framed space,
\[
                 Z(\overline{D(n)})=2^{(n-3)/2}Z(\overline{D(3)}).
                                                               \tag{Pair}
\]
A bar denotes reduction by the coefficient uniformizer. We can
enlarge coefficients as in Lemma~\ref{detcut}.

Here is why only two types have to be compared. At one place
leave the entire determinant-fixed lift unrestricted. Its framed
ring is a domain. A growth estimate will force support there
before any type is imposed. At both types every lift is
absolutely irreducible, so a supported point gives the required
smooth vectors. This avoids an ordinary lifting theorem.

We use the definite forms, (Eight), (Act), (Prod), the tree
estimate and the finite-level calculation through (Edge) of
Section~\ref{finite}. These arguments use the blocks and the
completion in Section~\ref{compact}, independently of (BM).
We do not use finiteness of the global ring, propagation at a
curve or the modularity assertion of Section~\ref{generic}.
Compare the patching in \cite[\S3.3]{Pa16} and
\cite[\S\S4--6]{r2419}. We give the support and specialization
arguments since a determinant condition on a twisting character
fixes its square and can leave several characters.

\subsection{An auxiliary modular representation}

We need a nonsolvable modular residue with the prescribed
restriction, with no demand of good reduction at two.
Here is a finite construction. For the split or quadratic
residue of square class \(d\) take
\[
 P=X(X^2-d)(X^2-4d),\qquad Q=21025X^4-52925dX^2+21316d^2 .
\]
For \(S_3\) take instead
\[
 \begin{split}
 P&=(X^3-2)(X^2+3),\\
 Q&=6912X^4+20016X^3+67705X^2+93312X+111747.
 \end{split}
\]
The following are integer tests for \(f=P+2^{16}Q\).
In each column the discriminant is a nonzero square, and the
two primes give square-free factor degrees as shown.
\[
\begin{array}{c|rrrrrrrrr}
 d&1&-1&5&-5&2&-2&10&-10&S_3\\\hline
 5&5&5&19&19&31&11&19&11&5\\
 1,1,3&7&13&41&7&7&37&13&13&17
\end{array}
\]
For reproduction, take the determinant of the Sylvester matrix
of \(f,f'\) and square its integer square root. At prime \(p\)
the degrees of \(\gcd(f,X^{p^j}-X)\) for \(j=1,2,3,5\) are
respectively \((0,0,0,5)\) and \((2,2,5,2)\).
Thus the group is \(A_5\), since a subgroup of order divisible
by 15 cannot have order 15 or 30 there.

At every root of \(P\) the derivative has valuation at most
five. Hensel lifting gives an equivariant matching of the roots
inside the local splitting field since each displacement has
valuation at least eleven, larger than every pairwise distance
valuation. In the last column the cubic gives the tame
\(S_3\)-extension (units of \(\Q_2\) are cubes and the
quadratic subfield is unramified). Under
\(A_5=\mathrm{SL}_2(\F_4)\) every involution is a transvection
and every \(S_3\) is conjugate to \(\mathrm{GL}_2(\F_2)\)
by the normalizer of its three-cycle subgroup. Automorphisms
of \(S_3\) are inner. Thus the restriction is the specified
representation after choice of basis, including its extension
class. The global representation is absolutely irreducible
and odd in characteristic two.

Apply Serre modularity \cite[Corollary 0.2]{KisBT},
\cite[Theorem 9.1]{KWI}. Pass to a real quadratic field
split at two. The image is unchanged by simplicity, so the
cuspidal lift base changes by \cite[Lemma 2.2.2]{BLGGT}
with the determinant pairing. By \cite[Lemma 3.29 and its
proof]{Pa16} we may use parallel weight two, unramified
principal series or unramified twist of Steinberg at both
dyadic places, with trivial centre. Indeed the residual
central character is trivial, so one takes the trivial lift
in the proof of that lemma. Only its first assertion is used.

Use the totally definite algebra split at every finite place.
Keep an auxiliary odd place \(v_1\) of large residue characteristic
with distinct residual Frobenius roots, outside the level,
with level upper unipotent modulo \(v_1\). Chebotarev gives
such places. This removes projective stabilizers, as in
\cite[Lemma 3.2]{Pa16}. Elsewhere at odd places use
\(K_0(\mathfrak n)\), possible by newvector theory with
trivial centre. Among divisors of this odd level take one
minimal for nonvanishing of the residual summand of completed
forms with both dyadic groups unrestricted. Keep this level
throughout. Retain all original primes in the allowed set.
Every old classical packet in that summand has a single
line at the chosen level away from \(v_1\) and two, since
a lower conductor would give the same packet at a smaller
level. At \(v_1\) the dimension is two. Indeed the Jacquet
calculation before (Edge) gives a principal series, since a
special pair would have equal residual Frobenius roots.
The two Bruhat cells each contribute one line for the
unipotent level.

At the two places over two write \(p\) for the varying place
and \(w\) for the other. Fix the detecting type of exponent
three at \(w\). The module with this type and also exponent
three at \(p\) is nonzero. The compact dual is projective
over the product of the compact groups modulo centre by free
orbits and projection to the residual summand. Hence taking
type coinvariants is exact on finite coefficient modules
and gives free coefficient lattices for free types. A nonzero
residual smooth representation contains a simple compact
subrepresentation. At each place the exponent-three type
reduces to the sum in the Grothendieck group of both possible
simples by (E). This proves nonvanishing. We use type lattices
in the convention of \(C_\sigma\), dualizing the test if
necessary. The types here are self-dual by trivial centre,
multiplicity one and (KType).

\subsection{The operators at auxiliary level}

Let \(S\) consist of the real, dyadic and allowed odd places
including \(v_1\), put \(s=|S|\) and take the auxiliary sets
of Khare--Wintenberger \cite[Lemma 5.10]{r2418} at depth
\(N+2\). Their hypotheses hold over this totally real field
split at two, with nonsolvable image and \(S\) containing all
ramification. Write
\[
 h=|Q_N|,\qquad j=4s-1,\qquad b=2-s+h .
\]
By part (a), \(h=\dim_k H^1(G_{F,S},\operatorname{ad}
\bar\rho)-2\) is independent of \(N\), writing \(F\) for the
real quadratic field. The primes have norms
\(1\bmod 2^{N+2}\) and distinct residual Frobenius roots,
all split by the same \(k\supset\F_{16}\) since the
polynomials are over \(\F_4\). Parts (e)--(g) give
two facts. With determinant fixed \emph{locally at \(S\)}
the global \(S\)-framed deformation ring allowing ramification
at \(S\cup Q_N\) is generated over the framed local product
by \(2h+1\) elements. There is a character quotient
\(A_N=(\Z/2^N)^b\) unramified outside \(Q_N\) and split at
\(S\). We order the primes and choose bases and Frobenius
roots, over an enlarged coefficient ring if necessary.

Use the ratio levels of (Aux), with quotient
\(\Delta_N=(\Z/2^N)^h\), retaining both refinements.
Take the residual summand of the compact dual with the
fixed type at \(w\). Use (Act) with the global representation
twisted by \(\chi\), so its determinant is \(\chi\) and its
local trace at \(p\) is the central trace. Matrices exist
over the integral trace algebra by absolute irreducibility,
as in (Gram), now with unit Gram determinant. Adjoin \(j\)
frame variables. Choose the global basis by two distinct residual eigenlines
lifted for a fixed element and by fixing the ratio of
a unit off-diagonal entry to a unit diagonal entry of a
second matrix. This is possible in \(\mathrm{SL}_2(\F_4)\)
and the normalization is invariant under scalar twists.

The \(s\) local changes of basis are then independent modulo
a simultaneous scalar, removed by fixing one unit entry.

For the local product use the following flat reduced factors.
\begin{itemize}
\item At \(p\) take the unrestricted framed ring \(U\) of
determinant \(\chi\). It has relative dimension six and
remains a domain under finite coefficient extension by
\cite[Theorem 1.5]{BIP}. Indeed the special fibre is normal
local and the ring is flat and separated.
At \(w\) take the whole ring \(D(3)\) of relative dimension
four. For the Hilbert packets with weight two at \(w\)
and possibly higher even weight at \(p\), use
\cite[Theorem 2.1.1(3)]{BLGGT} and
\cite[Corollary 1.2]{LGC} as in (Act). They are regular
algebraic, cuspidal and self-dual with trivial centre.
Semisimplification suffices at \(w\) since the type detects
irreducible inertia, forcing zero monodromy. The twist by
\(\chi\) leaves inertia of the Weil parameter unchanged. At real places use the odd rings of relative
dimension two \cite[Proposition 3.3]{r2418}.
\item At each odd place of \(S\) take the reduced union of
closures of the generic components of the fixed-determinant
ring containing a smooth coefficient point of relative
dimension three. This contains all classical points in use.
Indeed the obstruction space there is dual to the trace-zero
maps \(V\to V(1)\). Such a map vanishes by genericity if
monodromy is zero, since two Weil characters in ratio
cyclotomic would be a special pair. With nonzero monodromy
a map must commute with it, and its nilpotent line transforms
by cyclotomic whereas the map would require its inverse. Thus the obstruction vanishes
and the framed dimension is three by local Euler characteristic.
Here one can work directly with Artin lifts at the coefficient
point. They are the completed local functor by taking a
stable integral model: the nilpotent ideal has a lattice
containing the bounded differences of matrices and closed
under multiplication by adjoining the finitely many nonzero
degrees of products. Use full odd-place compatibility as in
Section~\ref{finite}.
\end{itemize}
These assertions on the compact module follow by density,
applying the classical tests of (Eight) at \(p\) with the
fixed smooth type at \(w\). Equivalently first take (Act)
on both groups and then the \(w\)-coinvariants. None of the
local conditions changes under a character split at \(S\).

Let \(R\) be this completed local product with \(2h+1\)
formal variables added. It maps onto the corresponding
global quotient at each level, by (e). In particular
\[
 R=U\widehat\otimes_O H_0,\qquad
 \dim R=1+3s+2+2h+1=1+j+h+b+2 .
\]
Here \(H_0\) collects all other factors and variables.
For clarity, dimensions add over the DVR by finite parameter
maps on the special fibres. Completed products preserve
injections of finite modules over the factors when the
other factor is flat over \(O\), by topological freeness
over \(O\) and passage to products. The characteristic-zero
completion at a pair of coefficient points is the product
of their formal deformation problems over the coefficient
field, by taking finite jets. Coefficient points detect
reduced flat quotients by \cite[Proposition 2.2 and
Corollary 2.3]{r2418}. Products of reduced flat rings here
are reduced: finite grids of coefficient evaluations detect
each factor to arbitrary maximal-ideal depth by completeness
and descending ideals, using saturated kernels. The finite
free images tensor injectively, hence the joint evaluations
separate. In particular the components of \(R\) are the
products of \(U\) with components of \(H_0\). To see the
domain assertion for such a product, evaluate two putative
zero divisors at coefficient points of the other component.
Each evaluation kills one factor since \(U\) remains a
domain. For either nonzero factor, vanishing on specialization
is contained in a proper closed subset, by taking a nonzero
coordinate in a topological \(O\)-basis of \(U\). Two such
subsets cannot cover.

\paragraph{The limit.}
Write \(V_i\) for the diamond generators. Take a small uniform
subgroup \(H\) of \(\mathrm{SL}_2(\Z_2)\) at \(p\) injecting
with open image modulo centre. Before character extension
the framed modules are finite free over
\[
            O[[\mathrm{frames}]][\Delta_N][[H]] .
\]
This follows from free orbits, projection to a summand over
a local ring, and the argument of (Aux). The rank is fixed
since augmentation gives \(2^h\) copies of the old module
by (Edge), the auxiliary traces being units. For each of
the two smooth types at \(p\) the same reasoning gives finite
freeness without \(H\), with rank allowed to depend on type.

Take compatible limits along a subsequence, obtaining \(M^0\)
finite free over \(O[[\mathrm{frames}, V_i-1]][[H]]\).
Here and below a limit means eventual constancy at every
fixed depth, without requiring maps between levels. Explicitly
choose bases and identify the augmented copies with the old
ones by (Edge). Reduce by powers of the coefficient and
variable ideal and by principal congruence coinvariants of
\(H\). At each fixed pair of depths the free modules have
the same finite model for large \(N\), by the binomial
formula. At those depths the action of \(R\) factors
uniformly through a fixed quotient by a maximal-ideal
power. In fact each simple layer for this local ring has
positive coefficient length, so the common coefficient
length bounds the nilpotence index. This applies also
after adjoining the character variables at fixed depth.
Keep the matrices of the commuting ring generators and
the group action. Compact group generators and
\(\operatorname{diag}(2,1)\) with inverse suffice. Each
fixed translate descends from a uniformly deeper congruence
level by conjugation. Thus diagonal extraction preserves
the group laws and continuity, since \(H\) already acts
continuously. It preserves the augmentations and smooth
type quotients: at finite coefficient depth these are
coinvariants at a fixed open kernel followed by finitely
many relations. Keep also the lifts to \(R\) of the operators
used below, extracting in the compact ring \(R\).

\paragraph{Which variables come from the ring?}
At each auxiliary place choose a tame inertia generator
corresponding to a diamond generator, up to inversion. It
preserves the two ordered Frobenius lines. Indeed its
residual matrix is trivial and the Frobenius relation,
in an eigenbasis and modulo successive maximal-ideal powers,
multiplies either off-diagonal entry by a residual root
ratio different from the odd norm modulo two. Equivalently
in \(A^q\) the off-diagonal entries of \(A\equiv I\) are
multiplied by a scalar congruent to \(q\), by
Cayley--Hamilton. Wild inertia is trivial here.

Let \(D_i\) be its eigenvalue on the first line before
twisting, an operator on \(M^0\). Then
\[
  D_i+D_i^{-1}=V_i+V_i^{-1},\qquad
  (D_i-1)M^0\subset(V_i-1)M^0.
\]
The trace relation is (Aux). For the inclusion augment
just this diamond. The two old copies are unramified by
(Edge) with the other levels unchanged. For matrices this
follows by pairing inertia differences against a lifted
residual matrix basis as in (Aux). Both assertions
pass through the finite quotients. Put \(X_i=D_i-1\).
In fact the two images are \emph{equal}. We have
\(X_i^2=D_iV_i^{-1}(V_i-1)^2\), and \(V_i-1\) is injective
on the limit. Dividing \(X_i\) by \(V_i-1\) as an operator
therefore gives an automorphism. This also works on the
two type modules. Thus freeness persists with variables
\(X_i\) in place of \(V_i-1\). Indeed the successive ideals
on the module agree, the sequence is regular and the same
basis lifts from the common quotient by successive expansion
in its associated graded module.

Extend at level \(N\) by \(O[A_N]\) and twist the global
matrices by the tautological character \(\theta\), as after
(Aux). This defines the action of \(R\) on the extended
limit \(M=M^0[[T_1,\ldots,T_b]]\), with \(1+T_a\) the
character variables. Extract the extended actions and the
values on auxiliary generators in the same subsequence.
Use the same global presentations at trivial twist and
at variable twist. The image now contains the frame variables and
\[
           Y_i=\theta(\tau_i)D_i-1,\qquad
           Z_a=(1+T_a)^2-1 .
\]
Indeed these lift from the ordered inertia values at \(\tau_i\)
and determinant ratios on elements mapping to the chosen
generators of \(A_N\). The frames are unchanged in the
chosen normalization. Put \(B=O[[\mathrm{frames},Y_i,Z_a]]\),
mapping to \(R\) by the chosen lifts. Changing \(X_i\) to
\(Y_i\) over the \(T\)-disk is invertible. The map on the
\(b\) remaining disks is finite free of degree \(2^b\) by
the monic equations. Thus \(M\) is finite free over
\(B[[H]]\), and the type modules \(M_\tau\) are finite free
over \(B\).

\paragraph{The old fibre.}
Kill the variables of \(B\) and invert two. On either type
module the result, as an \(R\)-module, consists of
\(2^{h+b}\) identical copies of the old type space on the
compact side. Indeed each \(1+T_a\) is now independently
\(1\) or \(-1\). At the trivial choice use the equality of
the two images above and (Edge). For any other choice
\(\xi\), multiplication of forms by \(\xi\) of the reduced
norm intertwines the twisted action with the untwisted one
as in \cite[Proposition 7.6]{r2418}. This is valid before
passing to the limit. The character is split at \(S\),
and at an auxiliary prime the determinant and the diagonal
ratio agree modulo squares. The residual summand is
unchanged. The equality for all global traces follows from
the good operators by Chebotarev, hence also for the framed
actions by the normalized basis. Keep these finitely many
intertwiners and their inverses in the extraction, specializing
at \(T_a=0,-2\) by continuity. This proves the assertion
without identifying the ideals for \(\theta=1\) and
\(\theta^2=1\).

The image on the old space separates its packets. For each
fixed global group element its trace lifts to \(R\) at
each level, so compactness gives a lift in the limit,
by the old identification at trivial twist. The action
there factors through the old trace algebra since this
closed condition holds at every level with frames fixed.
Thus over splitting coefficients the old fibre is semisimple
and every nonzero eigenspace has dimension
\[
                         m=2^{1+h+b}.
\]
Indeed strong multiplicity one separates the packets,
(KType) gives one line at each dyadic place and only
\(v_1\) contributes two lines.

\subsection{Support and rank}

The patched module still satisfies (Act) at \(p\). To see
this, reduce by powers of the uniformizer and the frame,
diamond and character variables. We must pass naturality through
the limit in the congruence level. Use here the original
diamonds and \(T_a\), so the reductions are the finite-level
quotients at each fixed congruence depth.

Take the filtration by powers of the variable and coefficient
ideal. Its layers are old copies by freeness and (Edge),
including in the limit. The simples there have finite smooth
presentations, meaning finitely many generators fixed by
specified open compact subgroups and finitely many further
relations. For the supersingular use the vertex presentation
modulo \(T\) of Section~\ref{compact}. For Steinberg use
indicators of directed edge shadows on the boundary modulo
constants. Opposite edges sum to zero and the outgoing star
sums to zero. Refining to a sphere gives exactly the locally
constant functions modulo constants. These relations have
finitely many orbits. For the trivial representation use
compact generation. Work throughout modulo centre.

Finite-length extensions preserve this property. Lift the
quotient generators and shrink their stabilizers. Recovering
the old stabilizers costs finitely many coset relations,
whose errors, like the errors of the other relations, are
expressions in submodule generators. This also proves local
finiteness through each layer. A finite set maps into a
finite-length subobject, and the finitely many errors lie
in one finite-length subobject below. Thus every vector
in the limit dual belongs to a finitely presented finite-length
object in the block. The images of its generators in the
finite models satisfy its relations for all large levels,
since these use only finitely many translations and compact
stabilizers at fixed depth. They give actual maps to the
finite-level smooth duals. Naturality carries the central
action along them. Comparing on the generators proves (Act)
by eventual agreement, since the local trace is unchanged
by \(\theta\).

Let \(L\) be the one-place module of (Prod) at \(p\),
with this \(R\)-action. It is finite over \(R\). Modulo
the maximal ideal the compact object has admissible smooth
dual by finiteness over \(B[[H]]\). Thus each simple occurs
finitely in the smooth socle. The local centre acts via the
residual pseudocharacter, so the endomorphism algebra acting
on this fibre of \(L\) is finite-dimensional by PT
Corollary 6.4. The socle bound and nilpotence of the radical
give a finite-dimensional fibre. Apply compact Nakayama.
Exactness applies to quotients by finitely many operators
as in (Prod).

Each component of \(\operatorname{Supp}_R L\) has dimension
at least \(\dim B+2\). Indeed isolate a minimal prime by an
element with that annihilator in the acting ring
\(R/\operatorname{Ann}L\). Take its image on \(M\), dividing
out the largest common uniformizer power before reducing.
This gives a nonzero submodule of a free module over
\((B/\pi)[[H]]\), killed by the prime. In the proof of
the tree estimate in Section~\ref{finite} include the
\(\dim B-1\) variables of \(B/\pi\) in the augmentation
ideal. This adds that many polynomial generators to the
lower bound. On a finite-length layer the upper bound
remains \(O(a)\) at ideal depth \(a\), by ignoring those
variables and using one tree. If the component modulo
\(\pi\) has dimension \(r\), the same parameter filtration
thus gives
\[
                        3+\dim B-1\le r+1.
\]
The prime does not contain \(\pi\) by freeness. This proves
the claim. Consequently the support is exactly the product
of \(U\) with some nonempty reduced union \(H_1\) of
components of \(H_0\).

For either type \(\tau\) the support of \(M_\tau\) in
characteristic zero is exactly the product of \(D(\tau)\)
with \(H_1\), writing \(D(\tau)\) for the corresponding
framed type ring. Containment follows from the preceding
support and classical type compatibility at finite level.
An element annihilating \(L\) annihilates \(M\), and the
fixed local type ideal annihilates the corresponding
coinvariants throughout the construction. Conversely take
any coefficient point of that product. A simple quotient
of the nonzero fibre of \(L\) gives the simple Banach
representation at its central trace as in the passage
from a quotient to a vector in Section~\ref{generic}.
Only the lattice argument there is needed. The scaled map
to the compact dual contains a uniformizer power of that
dual in its image. The parameter is absolutely irreducible
since its Weil representation is irreducible. By the
correspondence of Section~\ref{compact}, its weight-two
smooth vectors contain the test type. Pairing gives a
nonzero type functional at the point. Coefficient points
are dense, proving equality.

Every component in this product has generic rank \(m\) on
the type module. Indeed \(M_\tau\) is finite free over \(B\),
so its acting quotient is finite over \(B\) by the
endomorphism embedding. Every minimal component dominates
\(B\) by freeness. It therefore has a point above the old
characteristic-zero fibre. The ambient product of local
type rings and other factors there is regular. The odd-place
argument above applies to the actual old packet and the
dyadic rings are smooth by Section~\ref{weiltraces}.
Thus there is only one component through this point.
The localized module is maximal Cohen--Macaulay by the
regular sequence of variables of \(B\), hence free there.
Its rank is \(m\) by the old fibre calculation.

Finally the cycle of \(M_\tau/\pi\) is \(m\) times the
special-fibre cycle of this reduced product. Indeed the
module is torsion-free over \(B\) and its acting quotient
is generically reduced by regularity at the old points,
hence reduced. Embed \(m\) copies of the product ring in
the module by clearing a generic basis. In the
smaller-dimensional cokernel the vertical factors cancel
between kernel and cokernel of multiplication by \(\pi\),
and horizontal factors give smaller dimension. Exactness
on reduced types holds also in the limit. At finite levels
it follows from compact projectivity, and the modules for
each finite type are free over the frame and diamond
variables with a fixed rank by (Edge). Thus one may first
reduce at each fixed depth in these variables, where the
sequences stay exact by freeness, and then pass to limits.
Character extension preserves these sequences.

The common factor \(\overline H_1\) cancels. Take prime
filtrations in both special fibres and form their completed
products, exact over the field. Only pairs of top primes
contribute. Their product cycles are nonzero and supported
over that pair, since the completed product of the domains
is flat over each and dimensions add. Distinct pairs thus
have disjoint sets of generic points. The weight multiplicities
are \(1,1\) and \(2^{(n-3)/2},2^{(n-3)/2}\) by (KType)
and induction through the pro-two Iwahori. Cancelling also
\(m\) gives (Pair). \(\square\)

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.


\begin{thebibliography}{99}
\small\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\bibitem{Wat} M. Watkins, \emph{Computing the modular degree of an elliptic curve},
Experiment. Math. 11 (2002), 487--502.
\bibitem{CDT} F. Calegari, V. Dimitrov and Y. Tang,
\href{https://arxiv.org/abs/2109.09040v4}{\emph{The unbounded denominators conjecture}},
Theorem 1.0.1.
\bibitem{KM} N. Katz and B. Mazur,
\emph{Arithmetic Moduli of Elliptic Curves},
Annals of Mathematics Studies 108, Princeton, 1985.
\bibitem{CLN} Z. Chi, S. Liu and P. Nie,
\href{https://arxiv.org/abs/2610.25672v1}{\emph{On the Manin constant}},
\S\S4--5.
\bibitem{Liu5} T. Liu, \href{https://www.math.purdue.edu/~tongliu/pub/2BT.pdf}{\emph{The
correspondence between Barsotti--Tate groups and Kisin modules when
\(p=2\)}}, Theorem 2.2.1.
\bibitem{r387} J. S. Milne,
\href{https://www.jmilne.org/math/Books/ADTnot.pdf}{\emph{Arithmetic Duality Theorems}}.
\bibitem{MilCFT} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class Field Theory}},
v4.03.
\bibitem{MilANT} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\emph{Algebraic Number Theory}},
v3.08.
\bibitem{Conn} The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/0ECR}{\emph{Application to connectedness}},
Lemma 52.14.1, Tag 0ECR.
\bibitem{r1679} James Newton and Jack A. Thorne, arXiv 1912.11265v3,
\href{https://arxiv.org/abs/1912.11265v3}{\emph{Adjoint Selmer groups of automorphic Galois representations of unitary type}}.
\bibitem{r1724} Amod Agashe, Kenneth Ribet and William Stein,
\href{https://www.math.fsu.edu/~agashe/math/moddeg3.pdf}{\emph{The modular degree, congruence primes, and multiplicity one}}.
\bibitem{r1746} J. E. Cremona,
\href{https://johncremona.github.io/book/fulltext/chapter3.pdf}{\emph{Algorithms for Modular Elliptic Curves}}.
\bibitem{r1756} K\k estutis \v Cesnavičius,
\href{https://arxiv.org/abs/1703.02951v3}{\emph{The Manin constant in the semistable case}}.
\bibitem{r1757} K\k estutis \v Cesnavičius, Michael Neururer and Abhishek Saha,
\href{https://ems.press/content/serial-article-files/42577}{\emph{The Manin constant and the modular degree}}.
\bibitem{KWI} Chandrashekhar Khare and Jean-Pierre Wintenberger,
\href{https://www.math.ucla.edu/~shekhar/papers/results.pdf}{\emph{Serre's modularity conjecture (I)}}.
\bibitem{KisBT} Mark Kisin, Invent. Math. 178 (2009), 587--634,
\href{https://people.math.harvard.edu/~kisin/dvifiles/serre2.dvi}{\emph{Modularity of 2-adic Barsotti--Tate representations}}.
\bibitem{Pa16} Vytautas Pašk\=unas, Algebra Number Theory 10 (2016), 1301--1358,
\href{https://arxiv.org/abs/1509.00332}{\emph{On 2-dimensional 2-adic Galois representations of local and global fields}}.
\bibitem{r2418} Chandrashekhar Khare and Jean-Pierre Wintenberger,
\href{https://www.math.ucla.edu/~shekhar/papers/proofs.pdf}{\emph{Serre's modularity conjecture (II)}}.
\bibitem{EG} Matthew Emerton and Toby Gee,
\href{https://www.math.uchicago.edu/~emerton/pdffiles/moduli.pdf}{\emph{Moduli stacks of étale \((\varphi,\Gamma)\)-modules and the existence of crystalline lifts}}.
\bibitem{r2419} Shen-Ning Tung, arXiv 1908.06174v3,
\href{https://arxiv.org/abs/1908.06174v3}{\emph{On the modularity of 2-adic potentially semi-stable deformation rings}}.
\bibitem{EmClass} Matthew Emerton, Pure Appl. Math. Q. 2 (2006), 279--393,
\href{https://www.intlpress.com/site/pub/files/_fulltext/journals/pamq/2006/0002/0002/PAMQ-2006-0002-0002-a001.pdf}{\emph{A local-global compatibility conjecture in the \(p\)-adic Langlands programme for \(\mathrm{GL}_2/\Q\)}}.
\bibitem{r2468} Kazuya Kato, Astérisque 295 (2004),
\href{https://www.numdam.org/item/AST_2004__295__117_0/}{\emph{p-adic Hodge theory and values of zeta functions of modular forms}}.
\bibitem{r2487} Patrick B. Allen, manuscript, Theorems 1.2 and 4.3,
\href{https://patrick-allen.github.io/research/watkins.pdf}{\emph{Powers of 2 in the modular degree via 2-adic \(R=T\)}}.
\bibitem{r2675} Jose A. Esparza-Lozano and Hector Pasten,
\href{https://arxiv.org/abs/2102.04185}{\emph{A conjecture of Watkins for quadratic twists}}.
\bibitem{Fal} Gerd Faltings,
\href{https://doi.org/10.1007/BF01388432}{\emph{Endlichkeitssätze für abelsche Varietäten über Zahlkörpern}},
Sätze 3--4.
\bibitem{JL} Hervé Jacquet and Robert Langlands,
\href{https://doi.org/10.1007/BFb0058988}{\emph{Automorphic Forms on \(\mathrm{GL}(2)\)}}.
\bibitem{BR} Ioan Alexandru Badulescu and David Renard,
\href{https://arxiv.org/abs/0905.4143v1}{\emph{Unitary dual of \(\mathrm{GL}(n)\) at archimedean places and global Jacquet--Langlands correspondence}}.
\bibitem{LGC} Thomas Barnet-Lamb, Toby Gee, David Geraghty and Richard Taylor,
\href{https://arxiv.org/abs/1105.2242v1}{\emph{Local-global compatibility for \(l=p\), II}},
Corollary 1.2.
\bibitem{BLGGT} Thomas Barnet-Lamb, Toby Gee, David Geraghty and Richard Taylor,
\href{https://arxiv.org/abs/1010.2561v4}{\emph{Potential automorphy and change of weight}},
Theorem 2.1.1 and Lemma 2.2.2.
\bibitem{ChDet} Gaëtan Chenevier,
\href{https://arxiv.org/abs/0809.0415v2}{\emph{The \(p\)-adic analytic space of pseudocharacters of a profinite group and pseudorepresentations over arbitrary rings}}.
\bibitem{BIP} Gebhard Böckle, Ashwin Iyengar and Vytautas Pašk\=unas,
\href{https://arxiv.org/abs/2110.01638v2}{\emph{On local Galois deformation rings}},
Theorems 1.1 and 1.5.
\bibitem{Tabaa} Mohamed Tabaâ,
\href{https://arxiv.org/abs/2002.02727v2}{\emph{On the completed tensor product of two algebras on a field}},
Theorem 3.3.
\bibitem{Sho} Jack Shotton,
\href{https://www.maths.dur.ac.uk/users/jack.g.shotton/papers/2-adic.pdf}{\emph{Local deformation rings for 2-adic representations of \(G_{\Q_\ell}\), \(\ell\ne2\)}},
Proposition 0.9.
\bibitem{Hen} Guy Henniart,
\href{https://www.imo.universite-paris-saclay.fr/~christophe.breuil/PUBLICATIONS/multiplicite.pdf\#page=74}{\emph{Sur l'unicité des types pour \(\mathrm{GL}_2\)}},
Appendix A to Breuil--Mézard, Duke Math. J. 115 (2002).
\bibitem{ConChar} Brian Conrad,
\href{https://math.stanford.edu/~conrad/papers/locchar.pdf}{\emph{Lifting global representations with local properties}},
Appendix B.
\bibitem{SchCM} Matthias Sch\"utt,
\href{https://arxiv.org/abs/math/0511228v5}{\emph{CM newforms with rational coefficients}},
Theorem 1.4.
\bibitem{PanOrd} Lue Pan,
\href{https://arxiv.org/abs/1901.07166v2}{\emph{The Fontaine--Mazur conjecture in the residually reducible case}}.
\bibitem{CSOrd} Frank Calegari and Joel Specter,
\href{https://msp.org/ant/2019/13-7/ant-v13-n7-p02-s.pdf}{\emph{Pseudorepresentations of weight one are unramified}}.
\bibitem{DieOrd} Luis V. Dieulefait,
\href{https://hexagonmath.org/pdf/2611.00067v1}{\emph{On the Fontaine--Mazur conjecture for 2-adic representations}}.
\bibitem{Voi} John Voight,
\href{https://jvoight.github.io/quat-book.pdf}{\emph{Quaternion Algebras}}, Main Theorem 28.5.3.
\bibitem{r2846} OpenAI, preprint of 6 October 2026, revision 4eaee875,
\href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/Fontaine-Mazur-modularity-at-the-prime-2-October-6-2026/paper.pdf}{\emph{Fontaine--Mazur modularity at the prime 2}}.
\bibitem{PM} OpenAI, preprint of 6 October 2026, revision 4eaee875,
\href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/Unrestricted-pro-modularity-at-the-prime-two-October-6-2026/two-adic-promodularity.pdf}{\emph{Unrestricted pro-modularity at the prime two}}.
\bibitem{r2847} Vytautas Pašk\=unas and Shen-Ning Tung, arXiv 2104.08948v2,
\href{https://arxiv.org/pdf/2104.08948v2}{\emph{Finiteness properties of the category of mod p representations of \(\mathrm{GL}_2(\Q_p)\)}}.
\bibitem{Kis08} M. Kisin,
\href{https://doi.org/10.1090/S0894-0347-07-00576-0}{\emph{Potentially semi-stable deformation rings}},
J. Amer. Math. Soc. \textbf{21} (2008), 513--546.
\bibitem{r2850} Pierre Colmez, Astérisque 330 (2010),
\href{https://webusers.imj-prg.fr/~pierre.colmez/kirilov.pdf}{\emph{Représentations de \(\mathrm{GL}_2(\Q_p)\) et (\(\varphi\), \(\Gamma\))-modules}}.
\bibitem{BerFil} Laurent Berger, Astérisque 319 (2008), 13--38,
\href{https://numdam.org/item/AST_2008__319__13_0.pdf}{\emph{Équations différentielles \(p\)-adiques et \((\varphi,N)\)-modules filtrés}}.
\bibitem{r2851} Pierre Colmez, Gabriel Dospinescu and Vytautas Pašk\=unas, Cambridge J. Math. 2 (2014),
\href{https://webusers.imj-prg.fr/~pierre.colmez/PCD.pdf}{\emph{The p-adic local Langlands correspondence for \(\mathrm{GL}_2(\Q_p)\)}}.
\bibitem{Rohr} D. Rohrlich, Compositio Math. 100 (1996), 311--349,
\href{https://www.numdam.org/item/CM_1996__100_3_311_0/}{\emph{Galois theory, elliptic curves, and root numbers}}.
\bibitem{DDpar} Tim and Vladimir Dokchitser,
\href{https://arxiv.org/pdf/math/0610290v3}{\emph{On the Birch--Swinnerton-Dyer quotients modulo squares}},
Theorem 4.19.
\bibitem{PSpar} Bjorn Poonen and Michael Stoll,
\href{https://arxiv.org/pdf/math/9911267}{\emph{The Cassels--Tate pairing on polarized abelian varieties}},
Ann. of Math. 150 (1999), 1109--1149.
\bibitem{BarTNF} Alexander J. Barrios,
\href{https://arxiv.org/pdf/2001.01016v3#page=7}{\emph{Minimal models of rational elliptic curves with non-trivial torsion}},
Lemma 2.6 and Table 1.
\bibitem{r2852} Qiyue Tang, preprint 2611.00285v1,
\href{https://hexagonmath.org/pdf/2611.00285v1}{\emph{Watkins's conjecture for elliptic curves with rational two-torsion}}.
\bibitem{r2853} Olivier Brinon and Brian Conrad,
\href{https://math.stanford.edu/~conrad/papers/notes}{\emph{CMI Summer School Notes on p-adic Hodge Theory}}.
\bibitem{r2908} Lassina Dembélé, Nuno Freitas and John Voight, 23 April 2025,
\href{https://jvoight.github.io/articles/inertial-types-042325.pdf}{\emph{On Galois inertial types of elliptic curves over \(\Q_p\)}}.
\bibitem{r2941} John Rognes and Charles Weibel,
\href{https://sites.math.rutgers.edu/~weibel/archive/papers-dir/RognesWeibel.pdf}{\emph{Two-primary algebraic K-theory of rings of integers in number fields}}.
\bibitem{PasType} Vytautas Pašk\=unas,
\href{https://arxiv.org/abs/math/0306124v1}{\emph{Unicity of types for supercuspidals}}.

\bibitem{r3018} David Loeffler and Jared Weinstein,
\href{https://math.stanford.edu/~conrad/JLseminar/refs/LW.pdf}{\emph{On the computation of local components of a newform}}.

\bibitem{Du} A. Dujella, \emph{Number Theory}, Zagreb, 2021.
\bibitem{Ser} J.-P. Serre,
\href{https://wstein.org/sage_summer/bsd_comp/Serre-properties_galoisiennes_des_points_dordre_fini_des_courbes_elliptiques.pdf}{\emph{Propriétés galoisiennes des points d'ordre fini des courbes elliptiques}},
Invent. Math. 15 (1972), 259--331.
\bibitem{data} J. E. Cremona, \href{https://github.com/JohnCremona/ecdata/tree/6fedd3ab463a70e52061ebc0b04832ad19fd2e01}{\emph{Elliptic curve data}}, revision 6fedd3ab,
first three conductor blocks. The LMFDB Collaboration,
\href{https://www.lmfdb.org/api/ec_curvedata/}{\emph{The L-functions and modular forms database}}, rational elliptic curves, December 2026.
\bibitem{pari} The PARI Group, \href{https://pari.math.u-bordeaux.fr/dochtml/html/Elliptic_curves.html}{\emph{PARI/GP}, elliptic curves}, entries for \texttt{ellrank} and \texttt{ellmoddegree}.
\end{thebibliography}
\end{document}